\documentclass[manuscript,screen,nonacm,acmthm=false]{acmart}
\usepackage{mathtools,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{pine}{HTML}{005B5D}
\definecolor{charcoal}{HTML}{172E35}
\definecolor{copper}{HTML}{8C3919}
\definecolor{foam}{HTML}{E6F3F2}
\hypersetup{colorlinks,linkcolor=pine,citecolor=pine,urlcolor=pine,
 pdftitle={Proof recovery and the counting hierarchy},pdfauthor={Brian Mingus},pdfsubject={Conditional entropy of private proofs, the counting hierarchy and quantum prediction}}
\newcommand{\DIP}{\mathsf{DIP}}
\newcommand{\DQIP}{\mathsf{DQIP}}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\QIP}{\mathsf{QIP}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Prob}{\operatorname{Pr}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\refurl}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\point}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\allowdisplaybreaks[1]
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\bit}{\{0,1\}}
\newcommand{\pagepart}{\par\penalty-120\relax
  \ifdim\pagegoal<\maxdimen
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<7\baselineskip\clearpage\fi\fi}

\newcommand{\EX}{\mathsf{EXPTIME}}

\newcommand{\npp}{\mathsf{NP}^{\mathsf{PP}}}
\newcommand{\MA}{\mathsf{MA}}
\newcommand{\game}{\mathsf{Game}}
\newcommand{\pred}{\mathsf{Prediction}}
\newcommand{\normerr}{\mathcal{E}}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\PP}{\mathsf{PP}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\SZK}{\mathsf{SZK}}

\newcommand{\SBP}{\mathsf{SBP}}
\newcommand{\PostBPP}{\mathsf{PostBPP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\RP}{\mathsf{RP}}

\newcommand{\AM}{\mathsf{AM}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\eSZK}{\exists\!\cdot\!\SZK}

\newcommand{\nppp}{\mathsf{NP}^{\PP^{\PP}}}
\newcommand{\recover}{\mathcal{R}}
\newcommand{\CH}{\mathsf{CH}}

\ExplSyntaxOn
\RenewDocumentCommand \code {m}
  { \group_begin:
    \tl_set:Nn \l_tmpa_tl {#1}
    \tl_replace_all:Nnn \l_tmpa_tl {.} {.\allowbreak}
    \tl_replace_all:Nnn \l_tmpa_tl {\_} {\_\allowbreak}
    \texttt{\small\tl_use:N \l_tmpa_tl}
    \group_end: }
\ExplSyntaxOff
\renewcommand\footnotetextcopyrightpermission[1]{}
\acmJournal{TOCT}
\begin{document}
\title{Proof recovery and the counting hierarchy}
\subtitle{A half-bit threshold in a short classical game}
\author{Brian Mingus}
\affiliation{\institution{Cognatory LLC}\city{Denver}\state{Colorado}\country{USA}}
\email{brian@cognatory.com}
\begin{abstract}
A polynomial-time classical verifier reads a private polynomial-length proof and asks one randomized question. An unbounded opponent knows the proof distribution and replies with one bit. On each \textsc{yes} input some distribution must guarantee acceptance at least $7/12$ with at most $h$ bits of conditional Shannon entropy $H$ in the proof given the question. On each \textsc{no} input one randomized reply strategy must cap acceptance at $1/3$ for every proof. Let $R$ be the best probability of guessing the proof from the question. Showing the opponent the proof reduces the same distribution's guarantee by $\Delta\le 1-R\le H/2$. The guarantee after disclosure is at least $1/3+(1/2-H)/2$. This lower bound meets soundness at half a bit. Larger fixed budgets give $\PS$ and smaller fixed budgets give $\eSZK$. At budget $h=1/2$ the class is $\nppp$, a witness followed by two nested majorities. Requiring $H<1/2$ on each \textsc{yes} input, averaged over questions, gives the same class. Under either rule, $O(\log n)$ verifier coins give $\mathsf{NP}$. Logarithmic proof length and coin count give $\mathsf{P}$ at every fixed target above $1/3$. With no coins, logarithmic workspace and one pass over a polynomial-length proof, the class is $\mathsf{NL}$. Exponential padding takes $\mathsf{P}$ to $\mathsf{EXPTIME}$ and $\PS$ to $\mathsf{EXPSPACE}$. One sound MajMajSAT verifier exceeds $7/12$ with $H<1/2$ on every \textsc{yes} input, keeping every proof possible after every question. A uniform inverse-polynomial entropy saving at $7/12$ on that problem would collapse the counting and polynomial hierarchies to Arthur--Merlin. Unless that collapse occurs, a computable rule selects infinitely many \textsc{yes} instances $x_i$ of increasing lengths $n_i$. Let $e$ index a sound verifier for this problem paired with a positive polynomial $q$. For that verifier on $x_i$ with $i\ge e$, every distribution guaranteeing $7/12$ with $H<1/2$ satisfies $0<1/2-H\le 2(R-3/4)\le 2(1/4-\Delta)<1/q(n_i)$. Every fixed sound verifier attaining $7/12$ with $H\le 1/2$ throughout the sequence uses $\ell_i$ private coins with $\ell_i/\log n_i\to\infty$.
\end{abstract}

\definecolor{atlasplum}{HTML}{713264}
\definecolor{atlasblue}{HTML}{234F90}
\newcommand{\classatlas}{%
\begin{tikzpicture}[x=24.2pt,y=23.3pt,font=\small,text=charcoal,inner sep=1.3pt,
 panel/.style={rounded corners=2.8pt,line width=.5pt,inner xsep=5pt,inner ysep=3.5pt,align=center},
 zero/.style={panel,draw=charcoal!44,fill=charcoal!4,inner xsep=4pt,inner ysep=2pt},
 mint/.style={panel,draw=pine!60,fill=pine!4},
 amber/.style={panel,draw=copper!61,fill=copper!5}]
\fill[foam] (0,0)--(8,0)--(8,6)--(0,9)--cycle;
\fill[pine!6] (0,9)--(8,9)--(8,6)--cycle;
\fill[copper!5] (8,0) rectangle (16,9);
\begin{scope}
\clip (0,9)--(16,9)--(16,3)--cycle;
\fill[atlasblue!4] (0,3) rectangle (16,9);
\foreach \j in {-6,-5.65,...,16} {
  \draw[atlasblue!16,line width=.27pt] (\j,3)--++(5,6);
}
\end{scope}
\draw[atlasplum!82,line width=.9pt] (0,0)--(0,9)--(16,9)--(16,0);
\draw[atlasplum!82,line width=.9pt] (0,0)--(16,0);

\draw[charcoal!68,densely dashed,thin] (6,1.41)--(6,6.75);
\draw[charcoal!65,thin] (-.14,6.75)--(0,6.75);
\draw[pine,line width=1.45pt] (0,9)--(8,6);
\draw[atlasblue,densely dashed,line width=1.05pt] (8,6)--(16,3);
\draw[copper,line width=1.4pt] (8,1.41)--(8,6);
\draw[pine,densely dotted,line width=.86pt] (8,6)--(8,8.35);
\draw[pine,line width=1.15pt] (0,9)--(8,9);
\draw[charcoal,line width=1.15pt] (8,9)--(16,9);
\foreach \X in {0,8,16} \fill[charcoal] (\X,9) circle[radius=2.15pt];
\node[zero,anchor=west,align=left,inner xsep=5pt,inner ysep=3.4pt] (zerobits) at (.61,5.72)
 {\textbf{Zero proof bits at $c=1/3$}\\[-.4pt]
  $\PP$ if the reply is ignored\\[-.4pt]
  $\PP^\PP$ if the reply is allowed};
\draw[charcoal!80,line width=.54pt] (0,8.94)--(.25,8.55)--(.25,5.72)--(zerobits.west);
\node[zero] at (4.08,8.62) {$\SZK$};
\node[zero] at (8,8.62) {$\SZK\cap\PP$};
\node[zero] at (12,8.62) {$\BPP$};
\node[zero] at (15.18,8.62) {$\mathsf{coRP}$};
\path (0,9)--(6,6.75) node[midway,sloped,below=1.2pt,text=pine,font=\normalsize]
  {$\nppp\quad c-1/3=1-r$};
\node[mint] at (3.07,2.43)
  {{\normalsize$\PS$}\\[.5pt]$\mathsf{EXPSPACE}$ with padding};
\node[mint,font=\normalsize] at (6.05,7.84) {$\eSZK$};
\node[amber,font=\large,inner xsep=8pt] at (13.3,3.22) {$\MA$};
\draw[copper,line width=.64pt] (8,2.48)--(8.61,2.48)
  node[amber,anchor=west,text=copper,font=\normalsize] {$\npp$};
\node[panel,draw=charcoal!85,line width=.8pt,fill=white,anchor=east,
  inner xsep=7pt,inner ysep=4pt] (halfbit) at (5.15,4.06)
  {\textbf{Half-bit threshold}\\[.4pt]$H\le1/2\ \Rightarrow\ R\ge3/4$};
\draw[charcoal,line width=.75pt] (6,6.75)--(5.56,4.06)--(halfbit.east);
\draw[white,line width=.85pt,fill=charcoal] (6,6.75) circle[radius=3.3pt];
\draw[copper,thin] (8,6)--(8.43,4.08)--(8.81,4.08)
  node[amber,anchor=west] {$(2/3,2/3)$};
\fill[copper] (8,6) circle[radius=2.55pt];
\node[panel,draw=atlasblue!66,fill=atlasblue!5,text=atlasblue,inner xsep=7pt] at (12.08,7.41)
 {{\normalsize$\NP$ with logarithmic verifier coins}\\[.5pt]
  Hatched region $c+r\ge 4/3$};
\foreach \Y/\R in {0/0,6.75/{3/4},9/1}
  \node[xshift=-12pt] at (0,\Y) {$\R$};
\node[rotate=90,yshift=26pt] at (0,4.5) {Recovery $r$};
\foreach \X/\C in {0/{1/3},6/{7/12},8/{2/3},16/1}
  \node[below,yshift=-3.25pt] at (\X,0) {$\C$};
\node[below,yshift=-2.2pt] at (12,0) {Acceptance $c$};
\draw[draw=atlasplum!63,fill=atlasplum!5,line width=.6pt,rounded corners=2.8pt]
 (.16,.12) rectangle (15.84,1.41);
\draw[atlasplum!48,line width=.5pt] (2.65,.26)--(2.65,1.27);
\node[align=center,text=atlasplum,font=\small\bfseries] at (1.42,.76) {All $r$\\[-.2pt]$c>1/3$};
\node[anchor=west] at (2.94,1.04)
 {\textcolor{atlasplum}{$\mathsf{NL}$} with logarithmic workspace, one pass over the proof and no coins};
\node[anchor=west] at (2.94,.49)
 {\textcolor{atlasplum}{$\mathsf{P}$} with logarithmic proof length and coin count\enspace$\longrightarrow$\enspace
 \textcolor{atlasplum}{$\EX$} with padding};
\end{tikzpicture}}

\begin{teaserfigure}
\centering
\classatlas
\caption{Require acceptance $c$ and recovery $r$ or better at soundness $1/3$. Grey labels add the restriction that the prover sends zero bits. The verifier still asks one question. Perfect recovery alone allows long proofs. The half-bit threshold is $(7/12,3/4)$. The copper segment includes $(2/3,2/3)$. Exponential padding prepends $2^{p(n)}$ zeros for a polynomial $p$.}
\label{fig:atlas}
\Description{Acceptance runs from one third to one and recovery from zero to one. The line through seven twelfths and three quarters separates PSPACE from existential SZK before the two-thirds threshold. Above and on the line logarithmic verifier randomness gives NP. With logarithmic workspace, one pass over the proof and no verifier coins the class is NL. When both lengths are logarithmic the class is P at every recovery level and every fixed acceptance target greater than one third. With exponential padding the same two logarithmic bounds give EXPTIME, and the unrestricted PSPACE region gives EXPSPACE. When the prover sends zero bits the left endpoint gives PP when the reply is ignored and PP to the PP when it is available. Reading rightwards gives SZK, SZK intersected with PP at two thirds, BPP, then coRP at one.}
\end{teaserfigure}
\maketitle
\clearpage
\pagepart
\section{The game}\label{sec:rules}

I am the verifier. You and your opponent have the input $w$ and my program. You send me a string $x$. I draw a tape $z$ of independent fair bits and ask the opponent $y=Q(x,z)$. I accept the answer $a\in\bit$ if $V(x,z,a)=1$. I suppress $w$ when it is fixed. The players have unlimited computation. I impose no sampling requirement on the proof distribution. I run in polynomial time, including computing the lengths of $x$ and $z$.

You choose a distribution $\mu$ on strings and your opponent a distribution $\nu$ on reply rules $D$. The draws of $x$, $z$ and $D$ are independent. By finite minimax the value is
\begin{equation}\label{eq:v}
 v(V)=\max_\mu\min_\nu\Pr_{\mu,\nu,z}\{V(x,z,D(Q(x,z)))=1\}
       =\min_\nu\max_x\Pr_{\nu,z}\{V(x,z,D(Q(x,z)))=1\}.
\end{equation}
Your opponent knows $\mu$ and sees only $w$ and $y$ in play. For fixed $\mu$ a deterministic rule suffices. I write $a(\mu)$ for acceptance against a minimizing rule, averaged over the proof and tape. When there is no proof, $x$ is the empty string.

\point{Why I allow a randomized reply}
Send me a bit $x$. I ask the same question every time. I accept if a private fair coin comes up heads and the answer equals $x$. Either fixed answer gives one proof acceptance $1/2$. A fair random answer gives \emph{both} proofs acceptance $1/4$. No fixed answer meets the $1/3$ bound for both proofs.

\point{One distribution does both jobs}
Let $X$ have law $\mu$ and $Y=Q(X,z)$. Define recovery by
\begin{equation}\label{eq:guess}
 R(X\mid Y)=\max_g\Prob\{g(Y)=X\}
          =\sum_y\max_x\Prob\{X=x,Y=y\}.
\end{equation}
Your opponent can choose a different $g$ for each input and each announced distribution $\mu$. I optimize the guess and the reply separately. I receive only the one-bit reply.

Write $\recover(c,s,r)$ for the languages recognized by one verifier with these guarantees.
\begin{itemize}
\item On each member some $\mu$ gives $a(\mu)\ge c$ and $R(X\mid Y)\ge r$.
\item On each nonmember some $\nu$ holds every proof to acceptance at most $s$. There is no recovery requirement on nonmembers.
\end{itemize}
For $p_y=\Prob\{Y=y\}>0$ put $p_{x\mid y}=\Prob\{X=x\mid Y=y\}$. Write
\begin{equation}\label{eq:condH}
 H_\mu(X\mid Y)=\sum_{y:p_y>0}p_y\sum_x\bigl(-p_{x\mid y}\log_2 p_{x\mid y}\bigr)
\end{equation}
with a zero summand at zero. For $\mathcal H(c,h)$ I fix $s=1/3$ and replace $R\ge r$ by $H_\mu(X\mid Y)\le h$. The same distribution must meet both requirements on a member.

\point{The price of disclosure}
I call the proof public when I give $x$ to your opponent along with $y$. The opponent can minimize separately for each proof. Write $v(V_x)$ for the value with proof $x$ fixed. For every finite game,
\begin{equation}\label{eq:bitprice}
 \boxed{\displaystyle
   \max_\mu\left(a(\mu)-\tfrac12 H_\mu(X\mid Y)\right)=\max_x v(V_x).}
\end{equation}
The opponent can guess $x$ and use the best reply for the guess. Giving away $x$ can help only on a wrong guess, which costs at most $1-R$ in acceptance by \eqref{eq:recover}. This is at most $H_\mu/2$ by \eqref{eq:equivocation}. A best fixed proof attains equality with zero entropy.

Any larger coefficient also gives equality since a fixed proof has zero entropy. No smaller coefficient works. Send me one fair bit. I toss a fair coin. On heads I show your bit to the opponent and reject. On tails I show nothing and accept if the opponent guesses your bit incorrectly. The conditional entropy is $1/2$ bit. Every reply rule gives acceptance $1/4$. A public proof gives zero against an opponent who reads it.


\pagepart
\section{Half a bit}\label{sec:halfbit}

Take acceptance $7/12$ on members and $1/3$ on nonmembers. The difference is a quarter. The budget in bits that interests me is twice that difference.

\begin{theorem}\label{thm:half}
Fix $h\ge0$. Then
\begin{equation}\label{eq:halfbits}
  \mathcal H(7/12,h)=
  \begin{cases}
     \PS   & h>1/2,\\[2pt]
     \nppp & h=1/2,\\[2pt]
     \eSZK & h<1/2 .
  \end{cases}
\end{equation}
I also get $\nppp$ under either requirement below, where $n$ is the input length.
\begin{enumerate}
\item $H_\mu(X\mid Y)<1/2$ on every member, with no lower bound prescribed for the saving.
\item $H_\mu(X\mid Y)\le1/2-2^{-p(n)}$ on every member, for a single polynomial $p$ with nonnegative integer coefficients.
\end{enumerate}
In each case I choose one verifier for the language. It must meet both acceptance requirements across all inputs. I may choose a new verifier when I change requirements. In the middle class I can also make both inequalities strict on the very same distribution. Acceptance exceeds $7/12$ and entropy falls below $1/2$ on every member.

All five statements remain true if I require a winning distribution on each member under which each question of positive probability identifies the proof or leaves two equally likely candidates. In this case the probability of getting two candidates is the conditional entropy in bits. Theorem~\ref{thm:full} shows how far I can go in the other direction at half a bit.
\end{theorem}

In the middle class I ask for a witness and take two nested majority votes. Limiting my private coin flips gives $\NP$ and limiting the proof length as well gives $\mathsf P$ (Theorem~\ref{thm:shorttapes}). The last class has a public proof and a test in statistical zero knowledge. I give the precise definitions below.

\point{Two different orders of quantifiers}
Suppose that on each member I get strictly below half a bit. The entropy saving may vary from one input to the next. The example in Section~\ref{sec:saving} shows why I allow a change of verifier. In the last row of \eqref{eq:halfbits} I have to name a positive saving that works on \emph{every} member.

One verifier for MajMajSAT wins with strictly less than half a bit on every member. Now choose any verifier sound on MajMajSAT nonmembers. You are free to use a different program. Fix a positive polynomial $q$. If on every member of length $n$ some distribution guarantees acceptance $7/12$ and saves at least $1/q(n)$ bits, then $\CH=\PH=\AM$. You can change the distribution with the formula. The same verifier and $q$ must work at every length.

\pagepart
\section{The recovery threshold}\label{sec:recover}

I first vary the acceptance and recovery requirements. I can use the answer for any fixed pair of lower bounds to determine the cost in bits.

\begin{theorem}\label{thm:turn}
Fix $1/3<c<2/3$ and $0\le r\le1$. Then
\begin{equation}\label{eq:rate}
\boxed{\displaystyle
  \recover(c,1/3,r)=
  \begin{cases}
     \PS   & c+r<4/3,\\[2pt]
     \nppp & c+r=4/3,\\[2pt]
     \eSZK & c+r>4/3 .
  \end{cases}}
\end{equation}
In all three cases I can choose a verifier with the following property. On each member there is a winning distribution under which every question of positive probability identifies the proof or leaves exactly two equally likely proofs. In the last row I can always reveal the proof.
\end{theorem}

I write $\eSZK$ for existential quantification over a promise problem in statistical zero knowledge. On members some polynomial-length string $x$ makes $(w,x)$ a yes instance. On nonmembers every $x$ makes $(w,x)$ a no instance. I require nothing of unused strings on a member.

\point{What the middle row says}
You give me a string $x$ of polynomial length. I have a polynomial-time test $F$. With independent uniform strings $z$ and $u$ of polynomial length, the decision is
\begin{equation}\label{eq:nested}
 w\in L\ \Longleftrightarrow\ \exists x\quad
 \Prob_z\!\left\{\Prob_u\{F(w,x,z,u)=1\}\ge\tfrac12\right\}>\tfrac12 .
\end{equation}
On a tie I count the inner vote for you and the outer vote against you. This is the existential double majority form of $\nppp$ \cite{kw}. I explain the convention in Section~\ref{sec:normal}.

\point{The arithmetic}
At the black point on page~1 the gap and the allowed error are both $1/4$. Send me a fair bit. Half the time I show your bit to your opponent. Otherwise I ask for a guess and accept a wrong answer. The opponent recovers the bit with probability $3/4$. The hidden half contributes half a bit of entropy and $1/4$ in acceptance, exactly $7/12-1/3$. With $c=1/2$ the corresponding recovery probability is $5/6$.


\pagepart
\subsection{From a guess to a number of bits}\label{sec:entropybridge}

For every distribution on proofs I have
\begin{equation}\label{eq:equivocation}
                2\bigl(1-R_\mu(X\mid Y)\bigr)\le H_\mu(X\mid Y).
\end{equation}
At the black point in Figure~\ref{fig:atlas}, $H_\mu\le1/2$ therefore implies $R_\mu\ge3/4$ for the same distribution $\mu$.

The converse fails even for a binary proof. If the question is constant and the proof probabilities are $3/4$ and $1/4$, I can guess correctly with probability $3/4$ but the entropy exceeds $4/5$ bit.

Equation~\eqref{eq:equivocation} is the linear error bound of Hellman and Raviv \cite{hellmanraviv}. Feder and Merhav \cite{federmerhav} give the sharp piecewise linear bound. Rioul \cite{rioul} surveys reverse Fano inequalities and distance to the uniform law. In Theorem~\ref{thm:stable} I bound the distance to a point mass or a fair pair by the slack in \eqref{eq:equivocation}.

\point{When I get equality}
For a single proof, entropy and error are both zero. For a fair pair the entropy is one bit and the error is one half. Under the guarantee in Theorem~\ref{thm:turn},
\begin{equation}\label{eq:fairchance}
 H_\mu(X\mid Y)=\Prob\{\text{the question leaves two proofs}\}=2(1-R_\mu).
\end{equation}

\point{Proof of the fixed budgets in Theorem~\ref{thm:half}}
For $0\le h\le2$ substitute $r=1-h/2$ into Theorem~\ref{thm:turn}. Equation~\eqref{eq:equivocation} gives the inclusion in the corresponding row. Equation~\eqref{eq:fairchance} gives the reverse inclusion by choosing the verifier with the one-or-two property. For $h>2$ the unrestricted game gives the same $\PS$ upper bound. The construction at $h=2$ suffices. For $1/3<c<2/3$ the threshold is $h=2(c-1/3)$.\hfill$\square$

\pagepart
\subsection{How many coin flips and proof bits?}\label{sec:shorttapes}

At the black point on page~1 I can limit two lengths. Keep the opponent unbounded. The prover may use an arbitrary distribution, even when I limit the number of private coins I toss as verifier.

\begin{theorem}\label{thm:shorttapes}
Keep soundness $1/3$. Require acceptance at least $c$ and recovery at least $r$ on members, with $0\le c,r\le1$ and $c-1/3\ge 1-r$. The class is
\[
 \begin{array}{cl}
 \NP & \text{with }O(\log n)\text{ private verifier coins},\\
 \mathsf P & \text{with }O(\log n)\text{ private verifier coins and }O(\log n)\text{ proof bits}.
 \end{array}
\]
With both lengths logarithmic the second equality extends below the line, as I show next. Both equalities hold if I replace the recovery requirement by $H\le h$ with $0\le h\le2(c-1/3)$. At $c=7/12$ the same two equalities hold both for $H\le1/2$ and for $H<1/2$ with no specified saving.
\end{theorem}

\begin{proof}
Let $x$ be one proof. I can compute its public score. For each coin string, write down the question and whether each of the two answers accepts. Group the strings by question. In each group count the acceptances for each answer and take the smaller count. The opponent can choose the minimizing bit separately for every question. The sum of the smaller counts divided by the number of strings is therefore the public score. With logarithmically many coins the whole calculation takes polynomial time.

On a member, disclosure leaves expected acceptance at least $c-(1-r)\ge1/3$. The entropy condition gives the same conclusion by \eqref{eq:equivocation}. Some proof has public score at least $1/3$. The denominator is a power of two, so its score strictly exceeds $1/3$. On a nonmember the common reply strategy holds every proof to at most $1/3$. Thus one proof is an $\NP$ certificate. With logarithmically many proof bits I can try all the proofs.

Conversely, check an ordinary $\NP$ certificate and ignore the answer. On members choose a point mass at a valid certificate. The verifier needs no coins. A deterministic polynomial-time decider also needs no proof. Both constructions attain acceptance and recovery one with entropy zero on members. They satisfy the strict entropy requirement as well.
\end{proof}

At half a bit, suppose I could replace every verifier in the first row by a verifier in the second row for the same language. I could then decide every language in $\NP$ in deterministic polynomial time. Conversely, if $\mathsf P=\NP$, I can always make that replacement. I only ask to preserve the language.

\point{Below the line}
Disclosure can lose the entire acceptance gap here. If I can enumerate both the proofs and the coin strings, I can settle the game without disclosing anything. I never have to enumerate the opponent's reply rules.

\begin{theorem}\label{thm:rectangle}
Fix $1/3<c\le1$. With $O(\log n)$ proof bits and $O(\log n)$ private verifier coins, the class at soundness $1/3$ is $\mathsf P$ for every recovery target $0\le r\le1$ and, separately, for every entropy budget $h\ge0$. The upper bound needs no recovery or entropy assumption.
\end{theorem}

\begin{proof}
On a given input let $M$ count possible proofs and $T$ count coin strings. Choose a positive integer $K$ with $K(3c-1)\ge1$. Start every proof $x$ with weight $u_x=0$. Run
\[
                   J=4MK^2+1
\]
rounds. Write $A_x(D)$ for the number of coin strings on which I accept proof $x$ against reply rule $D$. Choose $D$ minimizing $\sum_x u_x A_x(D)$. I only need the $MT$ records. Within each question sum the weights of the records accepting each reply and choose the reply of smaller weight. Update all weights at once,
\begin{equation}\label{eq:weightstep}
                 u'_x=\max\{0,u_x+3A_x(D)-T\}.
\end{equation}
After $J$ rounds accept if $K u_x\ge JT$ for at least one $x$.

On a member, fix a winning distribution $\mu$. Against every $D$, the expected increment before truncation is at least $(3c-1)T\ge T/K$. Truncation can only increase it. Thus $K\mathbb E_\mu u_x\ge JT$ after the last round, so some proof passes.

On a nonmember, one randomized reply strategy holds every proof to a third. The minimizing $D$ does at least as well against the current weights. Writing $b_x=3A_x(D)-T$, I have $\sum_x u_x b_x\le0$ and $-T\le b_x\le2T$. Hence
\[
  \sum_x (u'_x)^2\le\sum_x u_x^2+2\sum_x u_x b_x+\sum_x b_x^2
                    \le\sum_x u_x^2+4MT^2 .
\]
After the last round, $K^2u_x^2\le 4JMK^2T^2<J^2T^2$ for every proof. None passes.

The weights never exceed $2JT$. The algorithm runs in polynomial time even with unary counters. It also works if the verifier supplies a polynomially bounded positive integer $K$ in polynomial time and guarantees $K(3c-1)\ge1$ on members. Conversely, an ordinary deterministic decider uses zero bits of either kind and reaches acceptance and recovery one with zero conditional entropy.
\end{proof}

\point{One pass over a long proof}
Suppose I can read a polynomial-length proof once, but I can only keep $O(\log n)$ bits. As I read I send the opponent a question, one bit per step. I cannot reread the question either. I toss no coins. The opponent sees the whole question before replying with one bit.

\begin{theorem}\label{thm:readonceatlas}
For every $0<c\le1$ and $0\le s<1/2$, the one-pass game with completeness $c$ and soundness $s$ gives $\mathsf{NL}$. I can impose any recovery target $r\le1$ and any entropy budget $h\ge0$, even simultaneously.
\end{theorem}

I use the read-once certificate model of $\mathsf{NL}$~\cite{readonlynl}. The machine has finite control, a fixed number of read-only input heads and a fixed number of binary work tapes with logarithmically many cells each. Its polynomial clock depends on the input length. At each tick the verifier consumes one letter from a fixed finite proof alphabet and emits one question bit. The final state specifies which replies accept. In the nondeterministic machine a local choice replaces each proof letter.

\begin{proof}
Guess two proofs a letter at a time. I check that they generate the same question, that the first proof accepts reply 0 and that the second accepts reply 1. The two proofs may coincide. I run two copies of the verifier and keep one bit recording whether the question prefixes still agree.

If no such pair exists, the opponent can reject every proof. On each question the opponent replies 1 if any proof generating that question accepts 0, and replies 0 otherwise. Thus positive completeness forces a pair. Conversely, a pair guarantees at least $1/2$ by choosing either proof with equal probability. This contradicts soundness on a nonmember, irrespective of any restriction on winning distributions on members. The two-copy machine therefore recognizes the language.

For the reverse inclusion, send me the choices of an accepting computation. I emit the same bit every step and ignore the reply. A single proof suffices, with acceptance and recovery one and conditional entropy zero. On a nonmember no sequence of choices accepts.
\end{proof}

\point{What counts as the input?}
Fix a point strictly inside the $\PS$ region of Figure~\ref{fig:atlas}. With logarithmic proof and coin lengths I get $\mathsf P$. With polynomial lengths I get $\PS$. I can change the input length without moving the point.

For a polynomial $p$ with nonnegative integer coefficients put
\[
  E_p(w)=0^{2^{p(n)}}w,\qquad n=|w|,\qquad
  E(\mathcal C)=\{E_p^{-1}(B):p\in\mathbb N[X],\ B\in\mathcal C\}.
\]
The verifier decides $B$ on all words. I ask which languages of the original input $w$ I get by feeding it $E_p(w)$. The running time and both length limits refer to the length of the word the verifier receives.

\begin{theorem}\label{thm:padatlas}
Fix $1/3<c\le 1$ and $0\le r\le1$ at soundness $1/3$. With logarithmically many proof bits and private coins, exponential padding gives $\EX$. With polynomially many of both, it gives $\mathsf{EXPSPACE}$ throughout $c<2/3$, $c+r<4/3$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:rectangle} and the $\PS$ case of Theorem~\ref{thm:turn} reduce the claim to
\[
 E(\mathsf P)=\EX,\qquad E(\PS)=\mathsf{EXPSPACE}.
\]
To run a padded decider on $w$ I start with one zero and double the prefix $p(n)$ times. The time for these doublings and any polynomial in the final length $m=2^{p(n)}+n$ are bounded by a single exponential in a polynomial in $n$. This gives the two upper bounds, counting space for the second one.

Conversely, take a decider using time or space at most $2^{p(n)}$. On an arbitrary word of length $m$ count the positive integers $j\le m$ satisfying $2^{p(j)}+j\le m$. Call the count $k$. I can do this in polynomial time by capping each doubling at $m+1$. I run the decider on the last $k$ bits. Since $2^{p(j)}+j$ increases strictly, $k=n$ on $E_p(w)$, even when $w$ starts with zeros. On every word, $2^{p(k)}\le m+2^{p(0)}$, including when $k=0$. The simulation therefore uses polynomial time or polynomial space respectively, even on words outside the image of $E_p$.
\end{proof}

For example, with $p(n)=n$ the logarithmic allowances become linear in the original length. The opponent still sends one bit.


\pagepart
\subsection{How much can I save?}\label{sec:saving}

\point{Proof of the strict statement in Theorem~\ref{thm:half}}
An entropy bound strictly below half a bit implies the weak bound. I prove the converse at the level of languages by giving an explicit saving.

\point{Choosing how often to hide the proof}
Suppose a public proof gives acceptance at least $1/3+e$ on this member, where $e\ge0$. Use the verifier of Section~\ref{sec:calibrated} with $j=1$. Only the prover needs $e$. For any $0\le x\le1/4$, draw the branch bit with probability $4x$ of taking the private branch. The question identifies the proof or leaves a fair pair. By \eqref{eq:bothbranches} and \eqref{eq:fairchance},
\[
 a(\mu)\ge1/3+x+(1-3x)e,\qquad H_\mu(X\mid Y)\le 2x.
\]
For acceptance at least $7/12$, the largest saving certified by these two bounds is
\begin{equation}\label{eq:bestbias}
       S(e)=
       \begin{cases}
        e/[2(1-3e)] & 0\le e<1/4,\\
        1/2 & e\ge 1/4 .
       \end{cases}
\end{equation}
Indeed $x+(1-3x)e\ge1/4$ is equivalent on this interval to $1/2-2x\le S(e)$. I take $2x=1/2-S(e)$. For example, if the public test gives $1/2$ then $e=1/6$ and I can save $1/6$ of a bit.

\point{Why the guarantee comes in pairs}
For a language in $\nppp$ the public test in Section~\ref{sec:normal} uses $k=k(w)$ fair coins and gives at least $1/3$ on a good proof. Against any reply rule, acceptance is a multiple of $2^{-k}$. The first such multiple at least $1/3$ lies strictly above it. Let $e_k$ be its excess. With no coins $e_0=2/3$. For $j\ge0$,
\[
 e_{2j+1}=e_{2j+2}=\frac{1}{3\cdot2^{2j+1}}.
\]
Indeed $2^{2j+1}$ leaves remainder two on division by three. Doubling the denominator doubles the first acceptable numerator. Every integer count between zero and $2^k$ occurs for some Boolean test of the tape.

The constructed verifier therefore admits a winning distribution on each member with
\begin{equation}\label{eq:savebits}
 \tfrac12-H_\mu(X\mid Y)\ge S(e_k),\qquad
 S(e_0)=\tfrac12,\qquad
 S(e_{2j+1})=S(e_{2j+2})=\frac{1}{6(2\cdot4^j-1)} .
\end{equation}
The first four positive tape lengths give $1/6,1/6,1/42,1/42$ bits. Since $S(e_k)>1/(6\cdot2^k)$, if $k(w)\le P(|w|)$ I can take $p=P+3$ in Theorem~\ref{thm:half}.\hfill$\square$

\point{Improving both numbers at once}\label{sec:reserve}
At the largest certified saving, the lower bound on acceptance is exactly $7/12$ when $e<1/4$. I can keep some of each. Set $\eta=1/(24\cdot 2^k)$. The public proof gives at least $1/3+8\eta$. Take $x=1/4-\eta$ in the same verifier. Then
\begin{equation}\label{eq:room}
 a(\mu)\ge7/12+\eta,\qquad
 H_\mu(X\mid Y)\le1/2-2\eta .
\end{equation}
Both improvements hold for one distribution on each member.

\point{Keeping the verifier fixed}
A verifier can force equality. Take any language I can decide in polynomial time. I reject every nonmember. On members send me one bit $X$. I toss three fair coins to get one of eight equally likely outcomes.
\[
\begin{array}{c|ccc}
 & \text{hide }X & \text{show }X\text{ and accept} & \text{show }X\text{ and reject}\\ \hline
 X=0 &3&4&1\\
 X=1 &6&0&2
\end{array}
\]
When I hide $X$, I send the same blank question for either bit and accept if the opponent guesses wrong. Write $t=\Pr(X=0)$. The reply to a blank is the only choice that matters. Replying 1 gives acceptance $7t/8$. Replying 0 gives $3/4-t/4$. For both to reach $7/12$ I need $t\ge 2/3$ and $t\le 2/3$.

At $t=2/3$ each bit contributes probability $1/4$ to the blank. Half the time the opponent knows the bit and half the time the opponent faces a fair pair. The only winning distribution therefore gives
\[
       a=7/12,\qquad H(X\mid Y)=1/2,\qquad R(X\mid Y)=3/4,\qquad \Delta=1/4.
\]
These are simultaneous equalities at the black point in Figure~\ref{fig:atlas}. After disclosure, keeping the same distribution, acceptance drops to $1/3$.

If I run the decision procedure alone, the proof is empty and its entropy is zero. The language is the same. The verifier that forces equality cannot give me a strict saving by a change of distribution.

\begin{theorem}\label{thm:saving}
For a language $L$ the following are equivalent. Each condition allows its own verifier and keeps soundness $1/3$.
\begin{enumerate}
\item At acceptance $7/12$ I can save at least $1/q(n)$ of a bit below $1/2$ on every member, for some positive polynomial $q$.
\item A public proof gives acceptance at least $1/3+1/q(n)$ on every member, for some positive polynomial $q$.
\item A polynomial number of distributions per member suffices in Theorem~\ref{thm:distributionlists}.
\end{enumerate}
For $L=\text{MajMajSAT}$ any one condition implies $\CH=\PH=\AM$.
\end{theorem}

\begin{proof}
Both conversions work for margins that depend on the individual input. A saving of $\delta$ bits gives $1-R\le1/4-\delta/2$ by \eqref{eq:equivocation}. Making the proof public in \eqref{eq:recover} leaves acceptance at least $1/3+\delta/2$. Conversely, a public surplus $0<e\le2/3$ gives a saving of at least $S(e)>e/2$ by \eqref{eq:bestbias}. Only the proof distribution uses $e$. Theorem~\ref{thm:distributionlists} gives the remaining equivalence and the consequence.
\end{proof}

\pagepart
\subsection{Guessing a proof without ruling any out}\label{sec:support}

Can I infer from half a bit of entropy that the opponent only has to consider two proofs? I can arrange for that to happen. I can also arrange for every proof to have positive probability after every question.

\begin{theorem}\label{thm:full}
Fix a polynomial $b$ with nonnegative integer coefficients. At the half-bit threshold I still get exactly $\nppp$ if I impose the following requirements. The verifier reads at least $b(n)$ proof bits on inputs of length $n$. For one polynomial $P$ put $\delta_n=2^{-P(n)}$. On each member one distribution must give
\begin{equation}\label{eq:full}
\begin{aligned}
 a(\mu)&\ge 7/12+\delta_n,& H_\mu(X\mid Y)&\le 1/2-2\delta_n,\\
 R_\mu(X\mid Y)&\ge 3/4+\delta_n,&
 \Pr_\mu(X=x\mid Y=y)&\ge\delta_n
\end{aligned}
\end{equation}
for every proof string $x$ of the prescribed length and every question $y$ the verifier can ask. Soundness remains $1/3$.
\end{theorem}

The last two inequalities have different quantifiers. The opponent guesses the proof correctly more than three times out of four \emph{on average}. For \emph{each} question, any list guaranteed to include the proof has to contain every proof string. Taking $b(n)=n$ gives a list of at least $2^n$ strings.

\point{Where the strings come from}
I prefix your proof by $b(n)$ fair bits. Ordinarily I send the prefix to your opponent along with the original question. Very rarely I use a fresh uniform proof, prefix included, to form the question and reject regardless of the answer. If the probability of replacement is $\rho$, two different prefixes give probabilities differing by $1-\rho$ for the event that I send the first prefix. Thus strings with different prefixes induce different question distributions. The prefixes can accompany a single argument for membership.

\point{What happens to the one-or-two guarantee}
The verifier in Theorem~\ref{thm:half} can arrange for all but two proofs to have probability zero. The verifier here gives every proof positive probability. Both recognize the same language. I prove Theorem~\ref{thm:full} in Section~\ref{sec:fullproof}.


\pagepart
\subsection{A better than even guess after every question}\label{sec:eachquestion}

At half a bit your opponent can guess the proof correctly at least three times out of four on average. In the construction with a fair pair, some questions can still leave the opponent with a coin toss. Can I give the opponent an advantage after \emph{every} question?

For each question $y$ of positive probability write
\[
 m_y=\max_x\Pr(X=x\mid Y=y),\qquad H_y=H(X\mid Y=y).
\]
The guess that attains $m_y$ is a proof string. The opponent still sends me one bit.

\begin{theorem}\label{thm:each}
Keep $a(\mu)\ge7/12$, $H_\mu(X\mid Y)\le1/2$ and soundness $1/3$. In each column impose the extra requirement in that column on every question of positive probability under the same $\mu$. For fixed $0<e\le1/2$ the resulting classes are
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{Guessing probability} & \text{Entropy in bits} & \text{Class}\\
\midrule
m_y\ge1/2   & H_y\le1 & \nppp \\
m_y>1/2     & H_y<1   & \nppp \\
m_y\ge1/2+e & H_y\le1-2e & \eSZK .
\end{array}
\]
In the middle row I can impose both requirements at once and make the two average bounds strict. For each language in $\nppp$ one verifier works on all inputs. On each member one distribution attains all four strict bounds.
\end{theorem}

\pagepart
\subsection{Identifying the proof half the time}\label{sec:odds}

Knowing the proof with certainty and guessing it correctly give different numbers. I can control both in the same experiment.

\begin{theorem}\label{thm:odds}
A language belongs to $\nppp$ if and only if it has a sound verifier and a polynomial $P$ with nonnegative integer coefficients for which the following holds. Take $P(n)\ge n+2$ and put $d=2^{-P(n)}$. On each member of length $n$ one distribution guarantees acceptance at least $7/12$ and gives this split.
\[
\begin{array}{c@{\qquad}l}
\text{Probability} & \text{Proof probabilities given the question}\\
\midrule
 1/2 & 1 \quad\text{on one proof}\\
 1/2 & 1/2+d,\ 1/2-d \quad\text{on two distinct proofs}
\end{array}
\]
Each row describes a set of questions of total probability $1/2$. For binary entropy $H_2$,
\begin{equation}\label{eq:exactodds}
 R_\mu=\tfrac34+\tfrac d2,\qquad
 H_\mu(X\mid Y)=\tfrac12H_2(\tfrac12+d) .
\end{equation}
The entropy saving satisfies
\begin{equation}\label{eq:oddssharp}
 \frac{d^2}{\ln 2}<\tfrac12-H_\mu(X\mid Y)<
 \frac{d^2}{(1-4d^2)\ln 2}.
\end{equation}

In particular $0<\tfrac12-H_\mu(X\mid Y)<4^{-(n+1)}$. No fixed positive saving is required.

I can choose one verifier that lets you specify any $0<d\le 2^{-P(n)}$. For each $d$ I can offer both of the following.
\begin{enumerate}
\item One distribution gives the displayed split and acceptance at least $7/12+8d$.
\item Another gives the same two possible kinds of posterior, with
\begin{equation}\label{eq:odds}
 a(\mu)\ge 7/12+d,\qquad H_\mu(X\mid Y)\le 1/2-4d .
\end{equation}
Here I let the probability of a pair vary.
\end{enumerate}
\end{theorem}

\point{The rate matters}
A language admits the displayed split with $d=1/q(n)<1/2$ for some positive polynomial $q$ and acceptance at least $7/12$ if and only if it satisfies Theorem~\ref{thm:saving}. The verifier can change between conditions. The equivalence still holds for the whole interval and both choices above. It also holds if I retain $a(\mu)\ge7/12$ and $H_\mu(X\mid Y)\le1/2$ and add just one condition. I can require $m_y\ge1/2+1/q(n)$ after every question of positive probability, or $H_y\le1-1/q(n)$ after every such question.

For MajMajSAT any one of the inverse-polynomial guarantees implies $\CH=\PH=\AM$. I give the proof in Section~\ref{sec:eachproof}.

\pagepart
\section{One sequence for all verifiers}\label{sec:tail}

I could give you a different hard input each time you brought me a new verifier. Instead I choose one sequence in advance. You can then choose the verifier knowing the whole sequence. Give me the programs first and I can find an input for all the sound ones in the list (Corollary~\ref{cor:seek}). You can choose which verifier to use after you see the input (Corollary~\ref{cor:after}).

Fix a language $L$. Call a verifier sound if on each nonmember one reply strategy holds every proof to acceptance at most $1/3$. Write $a_w(\mu)$ for the least acceptance probability on input $w$ for a proof drawn from $\mu$, and $H_w(\mu)$ for the conditional entropy in \eqref{eq:condH}. Write $R_w(\mu)$ for the largest probability of guessing the proof from the question. The decoder knows $w$ and $\mu$. It guesses an entire proof string.

\begin{theorem}\label{thm:tail}
For every language exactly one of the following holds.
\begin{enumerate}
\item There is a sound verifier and a positive polynomial $q$ such that on every member $w$ of length $n$ some $\mu$ gives
\[
       a_w(\mu)\ge 7/12,\qquad H_w(\mu)\le 1/2-1/q(n).
\]
\item There is a sequence $w_0,w_1,\ldots$ of members with strictly increasing lengths $n_i$. For every sound verifier $V$ and every positive polynomial $q$ there is an index $j$ such that for every $i\ge j$ and every $\mu$,
\begin{equation}\label{eq:tail}
       a_{w_i}(\mu)\ge 7/12
       \quad\Longrightarrow\quad
       \begin{cases}
        H_{w_i}(\mu)>1/2-1/q(n_i),\\[2pt]
        R_{w_i}(\mu)<3/4+1/(2q(n_i)).
       \end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

\point{Both advantages are positive}
Suppose you do get strictly below half a bit on $w_i$. You also have to meet the acceptance requirement. For the same starting index as in \eqref{eq:tail}, every such choice satisfies
\begin{equation}\label{eq:margins}
        0<1/2-H_{w_i}(\mu)\le 2\bigl(R_{w_i}(\mu)-3/4\bigr)<1/q(n_i).
\end{equation}
The middle inequality is \eqref{eq:equivocation}. You can choose a different distribution on every input. The opponent gets to see that distribution before choosing how to guess. Both advantages are positive, and neither can stay above an inverse polynomial. Take the one MajMajSAT verifier in Theorem~\ref{thm:half} that gets strictly below half a bit on every member. Choose one winning distribution with this property for each member, before choosing $q$. For that verifier and those distributions, \eqref{eq:margins} holds eventually for every positive polynomial $q$. The upper bound also applies to every verifier sound on MajMajSAT nonmembers, on any listed inputs where it achieves the required acceptance.

\point{What it costs to reveal the proof}
I can also tell you how much acceptance you lose if I show the proof to your opponent. Keep $\mu$ fixed. Write $\Delta$ for the difference between your guaranteed acceptance before and after disclosure. In the notation of \eqref{eq:recover},
\[
           \Delta=a_w(\mu)-\mathbb E_X v(V_{w,X}).
\]
On the very same inputs, every distribution guaranteeing $7/12$ satisfies
\begin{equation}\label{eq:actualcost}
 \frac14-\frac1{2q(n_i)}
   < \Delta \le 1-R_{w_i}(\mu) \le \frac{H_{w_i}(\mu)}2.
\end{equation}
Thus when you get strictly below half a bit, the actual loss, the best guessing error and half the entropy all approach $1/4$ from below. Each is within $1/(2q(n_i))$ of $1/4$.

How much of the saving can go toward greater acceptance? On the very same sequence I get the following bound for \emph{all} proof distributions, even those that fail to reach $7/12$. With $a=a_{w_i}(\mu)$, $R=R_{w_i}(\mu)$ and $H=H_{w_i}(\mu)$, eventually
\begin{equation}\label{eq:sumroom}
  1/2-H \ \le\ 2(R-3/4) \ \le\ 2(1/4-\Delta)
  \ <\ 1/q(n_i)-2(a-7/12).
\end{equation}
The sum $(1/4-\Delta)+(a-7/12)$ is the excess over $1/3$ after disclosure. For a winning distribution with $H<1/2$, the gains $a-7/12$ and $R-3/4$ are nonnegative and the second is positive. Their sum is less than $1/(2q(n_i))$. See \eqref{eq:atblack} for the two gains measured from the black point in Figure~\ref{fig:atlas}. One verifier for MajMajSAT achieves both gains on every member, even if I require every proof to remain possible after every question (Theorem~\ref{thm:full}).

The first alternative is condition 1 in Theorem~\ref{thm:saving}. In the second, $j$ can depend on $V$ and $q$. You can choose $\mu$ after seeing $w_i$. Your opponent can then choose any distribution over decoders. Even with these choices a single starting index works. I prove the alternative in Section~\ref{sec:tailproof}.

A single problem tests all three conditions for the entire counting hierarchy.
\begin{theorem}\label{thm:allcount}
Exactly one of the following holds.
\begin{enumerate}
\item MajMajSAT satisfies condition 1 of Theorem~\ref{thm:saving}. Every language in $\CH$ then satisfies all three conditions and
\[
                \CH=\PP^{\PP}=\PH=\AM.
\]
\item Some language in $\CH$ fails condition 1. One sequence of MajMajSAT members then satisfies \eqref{eq:tail} for every verifier sound on the nonmembers of MajMajSAT.
\end{enumerate}
In condition 1 each language gets its own verifier and positive polynomial. Both are fixed across inputs. In the second case the sequence is chosen before the verifier or polynomial.
\end{theorem}

I prove Theorem~\ref{thm:allcount} in Section~\ref{sec:counttower}. A separation of the hierarchies would imply the second case.

\point{One verifier with a positive saving on every member}
MajMajSAT belongs to $\nppp$ by Section~\ref{sec:normal}. Take the verifier and polynomial $p$ from the second requirement in Theorem~\ref{thm:half}. On each member choose a corresponding distribution $\mu_w$ with only singletons and fair pairs. The guessing advantage above $3/4$ is then exactly half the entropy saving. These choices keep acceptance at least $7/12$ on members and soundness $1/3$ on nonmembers. Suppose any language in $\CH$ lacks an inverse-polynomial saving. Along the sequence from Theorem~\ref{thm:allcount}, for every positive polynomial $q$, eventually
\begin{equation}\label{eq:squeeze}
 \begin{aligned}
   1/2-1/q(n_i)&< H_{w_i}(\mu_{w_i}) \le 1/2-2^{-p(n_i)},\\
           3/4 &< R_{w_i}(\mu_{w_i}) < 3/4+1/(2q(n_i)).
 \end{aligned}
\end{equation}
On every member the entropy is strictly below half a bit and the opponent can guess the proof with probability strictly above $3/4$. The two opposite bounds eventually hold for every distribution attaining $7/12$ on the chosen sequence. They require no entropy cap.

\point{The largest available saving}
For a fixed verifier put
\[
 B_V(w)=\sup\bigl(\{0\}\cup\{1/2-H_w(\mu):a_w(\mu)\ge 7/12\}\bigr).
\]
This is zero for a verifier that always rejects and positive on every member for the verifier in \eqref{eq:squeeze}. On the same sequence, for every sound $V$ and every positive polynomial $q$,
\begin{equation}\label{eq:decay}
              q(n_i) B_V(w_i)\longrightarrow 0.
\end{equation}
Suppose the verifier can get strictly below half a bit at each $w_i$ while retaining acceptance at least $7/12$. Choose any such distribution $\nu_i$ on each input. Then
\[
   0<1/2-H_{w_i}(\nu_i)\le B_V(w_i).
\]
Hence every such choice approaches half a bit from below faster than any inverse polynomial in $n_i$. One starting index works for all the distributions on the remaining inputs.

\pagepart
\subsection{Finding the sequence}\label{sec:findsequence}

Can I give you the algorithm before you design the verifier? I can decide, at each length, whether to skip it. Give me a decision procedure for $L$. On input $n$ I return one member of length $n$ or leave the length blank. I use the decision procedure only on words of length at most $n$.

\begin{theorem}\label{thm:scan}
The same algorithm works for every decidable $L$. Let $C_L$ consist of the words returned, in order of increasing length.
\begin{enumerate}
\item $C_L$ is infinite exactly when $L$ has no uniform inverse-polynomial saving. In that case the enumeration satisfies \eqref{eq:tail} and \eqref{eq:sumroom}.
\item If $S\subseteq L$ admits a uniform inverse-polynomial saving, $S\cap C_L$ is finite. In particular, no infinite subset of $C_L$ admits such a saving.
\end{enumerate}
\end{theorem}

For MajMajSAT I can decide membership by counting the two votes. If $\CH$, $\PH$ and $\AM$ are not all equal, Theorem~\ref{thm:allcount} makes the list infinite. Every sound verifier can be chosen with full knowledge of the algorithm. The conclusion concerns the distributions the verifier can use on the listed inputs. I place no polynomial time bound on finding those inputs.

Book and Du call an infinite subset satisfying part 2 a proper hard core for the given class \cite{bookdu}. I adapt their cancellation argument to the public tests in \eqref{eq:covered}. Those tests have a gap between two acceptance thresholds. A passing score must reach the upper threshold. I can rule out a test as soon as it exceeds the lower threshold on a nonmember. The proof below bounds how many selected words a single test can cover and transfers the bound to private proofs.

\point{A starting index for all the programs}
Suppose I give you the algorithm and you give me a stack of verifier programs. You can include one that accepts every input. I do not ask you to label the sound programs. I keep the sequence I computed before I saw any of your programs.

\begin{corollary}\label{cor:seek}
A program number represents a verifier $V$ and a requested precision $q$, as in Section~\ref{sec:searchproof}. Every pair consisting of a sound verifier and a positive polynomial has a representation. Given a finite list of numbers, let $b$ be the largest listed number or zero for an empty list. Number the outputs from zero. Every output $w_i$ with $i\ge b$ satisfies both bounds in \eqref{eq:tail} for every represented pair with a sound verifier. This includes $i=b$ even if $w_b$ is the last output. The same starting index gives \eqref{eq:margins} for winning distributions below half a bit and \eqref{eq:sumroom} for all proof distributions. If $C_L$ is infinite, to obtain an input of length at least $N$ search for output number $\max\{N,b\}$. The search terminates on all lists and lower bounds exactly when $L$ admits no uniform inverse-polynomial saving.
\end{corollary}

I can run the same search again after you inspect the answer and change the list. Set $N$ to one more than the length of the previous answer.

\point{How many private coins?}\label{sec:tapecost}
Take any sound entry $(V,q)$ in Corollary~\ref{cor:seek}. On output $w_i$ at or after its program number, let $\ell_i$ be the number of fair coins $V$ tosses. Each of the $2^{\ell_i}$ possible strings of coin flips is one random tape. The sloping line in Figure~\ref{fig:atlas} gives a lower bound on the number of possible tapes. For every proof distribution,
\begin{equation}\label{eq:tapecost}
   a+R\ge4/3 \quad\Longrightarrow\quad 2^{\ell_i}>\frac{2q(n_i)}3 .
\end{equation}
This includes $a\ge7/12$ and $H\le1/2$, even at equality. Fix the verifier and give me any positive polynomial $P$. Taking $q=2P$ shows that eventually the number of tapes exceeds $P(n_i)$ on every output where the verifier reaches the line. In particular, suppose the sequence is infinite. If a fixed sound verifier achieves $a\ge7/12$ with $H\le1/2$ on each selected input, then $\ell_i/\log n_i\to\infty$. Indeed, take $P(n)=(n+1)^d$ for each positive integer $d$.

\point{Choosing the verifier after seeing the input}
Suppose you want to see the input before choosing a verifier. Give me a finite list for the first input, another for the second and so on. The lists can grow as fast as you like. Give each verifier its own positive polynomial $q$ too. You can put a verifier on a list more than once with different polynomials.

\begin{corollary}\label{cor:after}
Suppose $C_L$ is infinite. Prescribe any sequence $F_0,F_1,\ldots$ of finite lists of pairs $(V,q)$ with $V$ sound for $L$. There is a subsequence $v_0,v_1,\ldots$ of the outputs such that for every $i$, every $(V,q)\in F_i$ and every distribution $\mu$ guaranteeing $7/12$ on $v_i$,
\[
 H_{v_i}(\mu)>\frac12-\frac1{q(|v_i|)},\qquad
 R_{v_i}(\mu)<\frac34+\frac1{2q(|v_i|)}.
\]
The subsequence also satisfies \eqref{eq:tail} for each fixed pair, whether or not it appears on a list.
\end{corollary}

Write $v_i=w_{m_i}$. If the first three selected words are $w_4,w_{10},w_{20}$, you use lists $F_0,F_1,F_2$ on them in that order. In round $i$ you see $w_{m_i}$, choose from $F_i$ and choose the proof distribution. Your opponent can use the best decoder for that distribution.

Suppose all you give me is a finite list of sound verifiers for each position. You can wait until \emph{after} I have chosen the subsequence to tell me the polynomial as well. At position $i$, starting with zero, I use
\[
                 q_i(n)=(n+2)^{i+1}.
\]
For every verifier on list $i$, every winning distribution leaves more than $1/2-1/q_i(n)$ bits and gives optimal recovery below $3/4+1/(2q_i(n))$, where $n=|v_i|$. Every fixed polynomial is eventually bounded above by $q_i$ at all nonnegative integer arguments. The two bounds therefore hold eventually for each positive polynomial, uniformly over every choice from each list.

\point{A fixed list for all inputs}
Suppose you have a fixed finite list of sound MajMajSAT verifiers, each with its own positive polynomial $q$. For every member of length $n$ you can choose a verifier from that list and a distribution guaranteeing $7/12$ with either $H\le 1/2-1/q(n)$ or $R\ge3/4+1/(2q(n))$. Then $\CH=\PH=\AM$. Otherwise, use the same list in every round of Corollary~\ref{cor:after}. On the first selected input every verifier on the list fails both tests. You can even make the choice between entropy and recovery after seeing the formula.

\pagepart
\subsection{What the question tells the opponent}\label{sec:shape}

If I tell you that the opponent guesses the proof correctly three times out of four, you might think I give the opponent a choice between two proofs with odds three to one. That posterior has more than half a bit of entropy. Here is what the half-bit budget forces.

Let $P$ be the joint law of the proof $X$ and question $Y$. In a comparison law $Q$ on the same alphabets, questions of total probability $1/2$ determine the proof. Every other question of positive probability leaves two equally likely proofs. An optimal guess under $Q$ succeeds with probability $1/2+(1/2)(1/2)=3/4$. I measure distance by
\[
          d(P,Q)=\tfrac12\sum_{x,y}|P(x,y)-Q(x,y)|.
\]
$Q$ is a reference distribution. It need not be generated by the verifier.

\begin{theorem}\label{thm:shape}
For any language $L$, the following are equivalent.
\begin{enumerate}
\item No sound verifier for $L$ can save an inverse polynomial below half a bit on all members while retaining acceptance at least $7/12$.
\item I can choose one sequence of members $w_i$ of strictly increasing lengths $n_i$ before you choose a verifier. Fix any sound verifier for $L$ and any positive polynomial $q$. There is an index $j$ such that on every $w_i$ with $i\ge j$, every proof distribution giving acceptance at least $7/12$ and entropy at most $1/2$ induces a law $P$ with
\begin{equation}\label{eq:shape}
              d(P,Q)<1/q(n_i)
\end{equation}
for some comparison law $Q$.
\end{enumerate}
The index may depend on the verifier and $q$. The comparison law may also depend on the input and the proof distribution. On the same tail of the sequence, the actual optimal guessing probability lies in $[3/4,3/4+1/q(n_i))$.
\end{theorem}

For MajMajSAT the first condition holds exactly when \emph{some} language in the counting hierarchy lacks an inverse-polynomial saving. By Theorem~\ref{thm:half} one sound verifier for MajMajSAT admits a winning distribution with entropy strictly below half a bit on every member. I can use the same sequence for \eqref{eq:tail} and \eqref{eq:shape}.

\point{Why the starting index matters}
Give me any finite set of MajMajSAT members. I put those formulas into the verifier and accept them outright. I keep the verifier from Theorem~\ref{thm:half} on the other inputs. The modified program is polynomial time, is still sound and admits a strict saving on every member. On a listed member I can concentrate the distribution on one proof. Guessing it succeeds with probability one, so every comparison law is at least $1/4$ away. I can include any proposed starting input in the table.

\point{Why a strict saving is compatible with the limit}
For every comparison law $Q$ the optimal guessing rule under $P$ gives
\begin{equation}\label{eq:tvtest}
 d(P,Q)\ge R_P-3/4\ \ge\ (1/2-H_P(X\mid Y))/2 .
\end{equation}
Indeed, the probability of guessing correctly changes by at most $d(P,Q)$, and no rule beats $3/4$ under $Q$. The second inequality is \eqref{eq:equivocation}. For the verifier and choices of proof distribution in \eqref{eq:squeeze}, eventually
\[
                  2^{-p(n_i)-1}\le d(P,Q)<1/q(n_i)
\]
for some $Q$ on each input. The positive lower bound holds for every $Q$. Thus the joint laws of this verifier can approach the comparison laws without ever equalling one.

\pagepart
\subsection{What a guessing probability of 76 percent tells you}\label{sec:shaperadius}

Suppose the opponent guesses the proof correctly at most $76\%$ of the time, even with the best rule. I also tell you the entropy is at most half a bit. How far can the distribution of proof and question be from the split in Section~\ref{sec:shape}?

\begin{theorem}\label{thm:radius}
Put $C=3\log_2 3-4$ and $K=2+4/C$. Let $P$ be the joint law of proof and question in any finite game. Suppose $H_P(X\mid Y)\le 1/2$ and $R_P\le 3/4+\varepsilon$, where
\[
              0\le\varepsilon\le\frac{C}{12\log_2 3}.
\]
There is a comparison law $Q$ with $d(P,Q)\le K\varepsilon$. For each such $\varepsilon$ there is a game with six proofs and three questions for which every comparison law is at least $K\varepsilon$ away.
\end{theorem}

At $76\%$, the largest possible distance to the closest comparison law is $K/100$, about $7.30$ percentage points.

\noindent\begin{minipage}{\linewidth}
To see where the loss comes from, let the verifier send the question in the first column for each proof in the second. The proofs in each row have equal probabilities, with $t=6\varepsilon/C$ and $A=\log_2 3-1$.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
Question & Proofs & Question probability\\
\midrule
$0$ & $0$       & $1/2+At$\\
$1$ & $1,2$     & $1/2-(1+A)t$\\
$2$ & $3,4,5$   & $t$\\
\bottomrule
\end{tabular}
\end{center}
No question in a comparison law has probability above $1/2$. The first row therefore costs at least $At$. A comparison law also has to omit at least one proof in the last row. That costs another $t/3$. These losses add to $K\varepsilon$.
\end{minipage}

Section~\ref{sec:shapemix} proves the matching upper bound and gives the improvement when the entropy is strictly smaller.


\pagepart
\section{One question, the same two proofs}\label{sec:listintro}

Keep the requirement on nonmembers. On members replace the fixed pair $(7/12,3/4)$ by a choice of targets. For each additional percentage point of recovery I give up a percentage point of acceptance. I can go all the way to $(1/3,1)$.

I choose my verifier once for the language. You give yourself a list of distributions on each member. For every $d\in[0,1/4]$ some distribution $\mu$ on the list has to give
\begin{equation}\label{eq:listpair}
       a(\mu)\ge 1/3+d,\qquad R_\mu(X\mid Y)\ge 1-d .
\end{equation}
Here $a(\mu)$ is acceptance against the best reply. You choose the entry after you learn $d$. Your opponent knows the entry. My program gets your sampled proof. I supply it with neither $d$ nor an index. One reply strategy on each nonmember must still hold every proof to acceptance at most $1/3$.

\begin{theorem}\label{thm:oneextra}
Suppose the verifier admits a finite list on every member. I can replace the verifier once for the language. On any member where $m$ distributions suffice, the new verifier needs at most $2m$. For the new list the following hold.
\begin{enumerate}
\item Each question identifies a proof or leaves two equally likely proofs. The identities and the probabilities are the same for every entry that can produce the question.
\item Given the question, the joint distribution of the proof and my entire random tape is the same across all possible entries. One rule for guessing the proof and one rule for minimizing acceptance are optimal for every entry.
\end{enumerate}
\end{theorem}

I can double the number of entries by adding one bit to the index. This counts the choices available to you. The proof itself can be long and even one distribution can give positive probability to exponentially many proofs.

A question can tell the opponent something about which entry you chose. Once the opponent has the question, naming the entry adds no information about which proof you sent.

\pagepart
\subsection{How long does the list have to be?}\label{sec:lengthlist}

\begin{theorem}\label{thm:distributionlists}
For \eqref{eq:listpair} I get the following classes, with or without both requirements in Theorem~\ref{thm:oneextra}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Distributions per member of length $n$ & Languages\\
\midrule
One or any constant bound & $\eSZK$\\
Polynomial in $n$ & Public proofs with an inverse-polynomial gap\\
At most $2^{\mathrm{poly}(n)}$ & $\nppp$\\
\bottomrule
\end{tabular}
\end{center}
For the middle row I require a public proof with acceptance at least $1/3+1/q(n)$ on each member for some positive polynomial $q$. Soundness remains $1/3$. If MajMajSAT belongs to this row then $\CH=\PH=\AM$.
\end{theorem}

\point{The price of a short list}
I ask for the $m+1$ values
\[
                 0,\ \frac1{4m},\ \frac2{4m},\ \ldots,\ \frac m{4m}.
\]
One entry works twice. Say it works at $d<d'$. Keep the recovery at $d$ and the acceptance at $d'$. The sum is at least $4/3+1/(4m)$. I use this excess to give the opponent your proof and retain acceptance at least $1/3+1/(4m)$.

\point{How I use the public proof}
Fix the same public proof for the whole list. Send one more bit with a different bias for each entry. I can make the question reveal the bit. Conditional on the bit, everything I do has the same distribution across the list. The trick is to choose the biases so that doubling the number of entries always suffices. I give the construction and count the entries in Section~\ref{sec:listproof}.

\pagepart
\section{Which targets are known in advance?}\label{sec:whenknown}

I can vary the same two numbers without ever asking for equality in \eqref{eq:rate}. Let
\begin{equation}\label{eq:openregion}
             1/3<c<2/3,\qquad 0\le r<4/3-c .
\end{equation}
For every individual pair in \eqref{eq:openregion} I get $\PS$. Suppose I tell you only one of the numbers.

\begin{theorem}\label{thm:commit}
Fix the language and soundness $1/3$. For \emph{every} admissible assignment of the specified targets choose a polynomial-time verifier. For each member choose one proof distribution. Those choices must meet \emph{every} completion of the assignment satisfying \eqref{eq:openregion}. The class depends on which coordinates were specified.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $r$ specified & $r$ withheld\\
\midrule
$c$ specified & $\PS$ & $\nppp$\\[3pt]
$c$ withheld & $\npp$ & $\eSZK$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:commit}\par\smallskip
\small Table~\thetable. When I choose the verifier and when you choose the distribution.
\end{center}
Here $\npp$ uses a witness followed by one majority vote. If I must choose my verifier before either target is given but you can choose your distribution after learning both, the class is $\npp$.
\end{theorem}

\point{One bit to the prover}
I can do a smaller experiment. I choose my verifier. On a member I tell you which pair of lower bounds I want,
\[
         (c,r)=(5/8,5/8)\qquad\hbox{or}\qquad(c,r)=(3/8,7/8).
\]
My program receives no target bit. The opponent knows your choice of distribution and can use any reply rule. If you choose your distribution after learning the pair, I get exactly $\PS$. If the same distribution must meet both pairs, I get exactly $\eSZK$.

Sections~\ref{sec:commitproof} and \ref{sec:targetbit} give the proofs. I first establish the classifications at and on either side of the equality in \eqref{eq:rate}.

\pagepart
\subsection{How far can I go?}\label{sec:strength}

Take a Boolean formula in two groups of variables. Does a majority of assignments to the first group make a majority of assignments to the second group satisfy the formula? This is MajMajSAT. I can move past the middle row on \emph{every} yes instance. The amount matters.

\begin{theorem}\label{thm:hierarchy}
Fix $1/3<c<2/3$ and let $r_*=4/3-c$. Every language in the middle row of \eqref{eq:rate} admits recovery at least $r_*+2^{-p(n)}$ on every member of length $n$, for some polynomial $p$. The acceptance bounds and the one-or-two guarantee still hold.

Conversely, take any verifier for MajMajSAT with soundness $1/3$. On every member suppose some distribution $\mu$ on proofs gives
\begin{equation}\label{eq:noticeable}
       a(\mu)+R(X\mid Y)\ \ge\ \frac43+\frac1{q(n)}
\end{equation}
for a positive polynomial $q$, where $a(\mu)$ is acceptance against the best reply. Then
\[
             \CH=\PP^{\PP}=\PH=\AM .
\]
Here $\CH$ is the counting hierarchy, $\PH$ the polynomial hierarchy and $\AM$ the Arthur--Merlin class.
\end{theorem}

In $\AM$, Arthur sends a random challenge and Merlin answers it. Arthur checks the answer in polynomial time. In \eqref{eq:noticeable} I allow a different division of the sum on each member. For example I can keep $a(\mu)\ge7/12$ and ask for $R\ge3/4+1/q(n)$ throughout.

\point{A fixed improvement}
For any fixed $c$ in Theorem~\ref{thm:turn} the following statements are equivalent.
\begin{enumerate}
\item For every language in the middle row there is a constant $\epsilon>0$ and a verifier giving recovery at least $r_*+\epsilon$ with the original acceptance bounds.
\item Every such language has a public proof at the same bounds.
\item $\CH=\eSZK$.
\end{enumerate}
The constant in the first statement can depend on the language.

\pagepart
\subsection{The two tests can be run separately}\label{sec:separate}

For a language $L$, can I ever meet the two requirements with different proofs but fail to meet them with the same proof distribution? It matters whether you let me change the verifier.

Write $\mathcal V(a)$ for the languages I can check with a private proof and completeness $a$. Write $\mathcal U(a)$ for the corresponding class with a public proof. In both cases I fix soundness at $1/3$ and put no condition on recovery. I allow $a$ to go below $1/3$.

\begin{theorem}\label{thm:factor}
For every $1/3<c<1$ and $0\le r\le 1$,
\begin{equation}\label{eq:factor}
\boxed{\displaystyle
 \recover(c,1/3,r)=\mathcal V(c)\cap\mathcal U(c+r-1).}
\end{equation}
The two verifiers on the right may have different proof lengths, random tapes, questions and strategies. The verifier on the left uses one proof distribution per member to meet both bounds.
\end{theorem}

At $c=7/12$ and $r=3/4$, for example, I need a private proof attaining $7/12$ and a public proof attaining $1/3$. One third is also my upper bound on a nonmember. A finite number of fair coins makes a tie in the public test impossible. I will use the distance to that missing value twice.

I prove the easy direction next. Sections~\ref{sec:factorproof} and \ref{sec:independent} give the converse and its extension to input-dependent targets. The extension lets me choose both verifiers first and meet a whole range of requirements with one replacement.

\pagepart
\subsection{Giving the proof to the opponent}\label{sec:gapdecode}

Write $V_x$ for my verifier when I fix your proof to $x$. The public score is $\max_x v(V_x)$. I can achieve this score with one proof, since the opponent can minimize separately at every $x$.

\point{The cost of disclosing the proof}
Keep your proof distribution fixed. Let $g$ minimize the probability of guessing your proof incorrectly, averaged over the proof and my private coins. For each $x$ let $D_x$ be a reply rule minimizing acceptance when you send $x$. The opponent can answer $Y$ using $D_{g(Y)}$. This rule differs from the reply with your proof in hand only if the estimate is wrong. The rule using $g$ gives me at least $c$. Replacing it by the informed reply can cost me at most one on each mistake. Consequently
\begin{equation}\label{eq:recover}
   \max_x v(V_x)\ \ge\ \E_X v(V_X)\ \ge\ c-(1-R(X\mid Y)).
\end{equation}

The middle term is what you get if I show your proof to the opponent on every play, with no change to the way you sample it. At $c=7/12$ and $H(X\mid Y)\le 1/2$ this term is at least $7/12-1/4=1/3$, by \eqref{eq:equivocation}. If you save $\delta$ bits you get at least $1/3+\delta/2$. Even if the opponent draws a fresh reply rule from a different distribution at each proof, the average for that proof cannot fall below the minimum over its reply rules.

For a proof with a fixed value $x$ the error is zero. Choosing a proof of maximum public score proves the reverse bound after optimization. For every finite verifier,
\begin{equation}\label{eq:jointscore}
 \max_{\mu}\bigl(a(\mu)+R(X\mid Y)\bigr)=1+\max_x v(V_x).
\end{equation}
The maximization of the sum is easy to describe. The harder part is meeting the two prescribed bounds at once.

On nonmembers I can keep the old reply strategy and ignore the proof. Hence the same upper bound $s$ holds. At $s=1/3$ this proves the forward inclusion of \eqref{eq:factor}.

\point{Above the threshold}
Fix $s=1/3$ and $1/3<c<2/3$. If $r>1-(c-s)$, my new completeness $c-1+r$ still exceeds $s$ by a constant. Section~\ref{sec:select} gives the upper bound $\eSZK$ for this public game using Hu and Liu's statistical difference theorem \cite{hl}. Section~\ref{sec:announce} gives the converse with a public proof at completeness $2/3$. The proof itself gives recovery one.

\point{At the threshold}
Take $c+r=4/3$. I get a public score at least $1/3$ on members and at most $1/3$ on nonmembers. Why does this say anything? My verifier uses a fixed number $k$ of fair bits on the input. Every deterministic row has value an integer divided by $2^k$. Minimizing over rules and maximizing over public proofs selects one such row. No row can equal $1/3$. In fact the distance is at least $1/(3\cdot2^k)$.

\pagepart
\subsection{Keeping polynomial space}\label{sec:belowdecode}

I need a game $B_j$ for every language in $\PS$ and every polynomial-time computable, polynomially bounded nonnegative integer $j$. Sections~\ref{sec:completepair} and \ref{sec:orient} give me the following two guarantees.
\begin{itemize}
\item On a member you can force acceptance at least $1/2$. Under the same strategy each question of positive probability leaves exactly two equally likely proofs.
\item On a nonmember one reply strategy holds every proof to acceptance at most $\Delta_j=4^{-j}/16$.
\end{itemize}
I use the transcript test with $m=2j+16$ and accept when the opponent guesses the hidden bit incorrectly. The error bound $2^{-m}$ suffices here. The transcripts have polynomial length even when $j$ depends on the input.

\point{Below the threshold}
Take $s=1/3$, $s<c<2/3$ and $r<1-(c-s)$. Choose dyadic constants
\[
  2(c-s)<a<\min\{2(1-r),2/3\},\qquad
  \frac{c-a/2}{1-a}<b<\frac{s}{1-a}.
\]
The first choice puts both endpoints of the second interval between zero and one in the stated order. Take $j$ large enough that $a\Delta_j+(1-a)b\le s$.

You send the proof for $B_j$. With probability $a$ I run $B_j$. Otherwise I give the opponent the proof and accept either answer with probability $b$. I say which experiment I ran. On members I get
\[
    \Pr\{\text{accept}\}\ge a/2+(1-a)b>c,\qquad
    R=1-a/2>r.
\]
On nonmembers the reply for $B_j$ gives the required bound. The unrestricted game already has the polynomial-space upper bound of Theorem~\ref{thm:threshold}. This proves the first row of \eqref{eq:rate}.

\pagepart
\subsection{Spending exactly a quarter}\label{sec:spend}

Call a public test $A$ \emph{exact at a third} for $L$ if
\[
                w\in L \quad\Longleftrightarrow\quad
                  \max_u v(A_u)>1/3 .
\]
I first give the construction at $c=7/12$. Take a language with this test and a polynomial-space decision procedure. I will remove the second assumption shortly. Suppose $A$ uses $k$ fair bits on $w$.

You send a pair $(u,x)$. I flip a fair coin and tell the opponent which of the following two things I did.
\begin{enumerate}
\item I run $A_u$ and send $(u,x)$ along with the question. I accept on a fresh heads or if $A_u$ accepts. I ask the question even when I know I will accept.
\item I run $B_k$ on $x$ and use its question and verdict.
\end{enumerate}

\point{On a member}
Fix a good $u$ and draw $x$ according to the winning distribution for $B_k$. The opponent can identify the pair in the first experiment. In the second there are two equally likely pairs. Thus $R=3/4$. My chance of accepting against any reply is at least
\[
                  \frac{1+1/3}{4}+\frac12\cdot\frac12=\frac7{12}.
\]

\point{On a nonmember}
For each $u$ take a best reply in the public test. Use the uniform soundness guarantee in the other experiment. Together the two replies give, for every pair,
\[
   \Pr\{\text{accept}\}\ \le\
     \frac{1+1/3-1/(3\cdot2^k)}4+\frac{\Delta_k}{2}
     \ \le\ \frac13.
\]
The unused fraction of a tape in the public test has paid for the entire soundness error in the private test. A randomized choice of the pair cannot increase this bound.

\pagepart
\subsection{Choosing a whole interval in advance}\label{sec:calibrated}

I first choose a precision $j$ on each input. Then I can specify any real target $c$ on that member in the closed interval from $1/3$ to $2/3-4^{-j}/3$. I can do this after I have specified the verifier. Only your distribution on proofs will change.

Take the same public test $A$ with tape length $k$. Let $j$ be a positive integer that I can compute in polynomial time in unary from the input. Set
\[
                 t=4^{-j},\qquad g=(1-t)/3 .
\]
I use $B_{j+k}$ for the private test. Send $(b,u,x)$, where $b$ is a bit, $u$ is a proof for $A$ and $x$ is a proof for $B_{j+k}$. I draw independent tapes for both tests.

\point{The bit you send}
If $b=0$ I reveal all three entries and ask the question of $A_u$. I use the verdict of $A_u$. If $b=1$ I generate $j$ independent base-four digits with two fair bits apiece. I compare the digit string to the string of $j$ ones.
\begin{center}
\begin{tabular}{@{}lccl@{}}
\toprule
Comparison & Probability & Question includes & Verdict\\
\midrule
Smaller & $g$  & $(b,u,x)$ and the question of $A_u$ & Accept\\
Equal   & $t$  & $(b,u,x)$ and the question of $A_u$ & $A_u$\\
Larger  & $2g$ & Only the question of $B_{j+k}$ & $B_{j+k}$\\
\bottomrule
\end{tabular}
\end{center}
I distinguish the two kinds of question. At the first differing digit one value is smaller and two are larger. The probability of no difference is $t$. This gives all three entries in the probability column.

\pagepart
\subsection{Choosing the two probabilities}\label{sec:allgaps}

On a member fix a good $u$ and use the winning distribution for $x$. Put $h=1/(3\cdot 2^k)$. If $b=0$ the acceptance probability is at least $1/3+h$. If $b=1$ it is at least
\[
              g+t(1/3+h)+2g/2=1/3+g+th .
\]
Draw $b$ independently of $x$ with $\Prob\{b=1\}=q$. Only the last row with $b=1$ withholds the proof. In that row $u$ is fixed, $b$ is known and the opponent has two equally likely choices for $x$. Consequently
\begin{equation}\label{eq:line}
       a(\mu)\ge 1/3+qg+th,\qquad R(X\mid Y)=1-qg.
\end{equation}

Given any $0\le d\le g$, take $q=d/g$. I get completeness at least $1/3+d$ and recovery $1-d$. The verifier never uses $q$. For any fixed $c<2/3$ with $c\ge1/3$ a constant $j$ suffices for $d=c-1/3$.

\point{The same reply for every proof on a nonmember}
Use a minimizing rule for each $u$ on the revealed questions and the soundness strategy of $B_{j+k}$ on the private questions. With $b=0$ this gives at most $1/3-h$. With $b=1$ it gives at most
\[
  g+t(1/3-h)+2g\Delta_{j+k}
       =1/3-t(h-2g\Delta_k)\le 1/3 ,
\]
since $\Delta_{j+k}=t\Delta_k$ and $h\ge 2\Delta_k$. The joint strategy can be drawn before the prover sends anything. This proves the middle-row construction as soon as I have the public test and the polynomial-space procedure.

\pagepart
\subsection{Two majority votes}\label{sec:normal}

I will show that the languages with a public test exact at a third are precisely the languages in \eqref{eq:nested}. First, here is how I use the standard class name.

With no existential block the problem on Boolean formulas is MajMajSAT, complete for $\PP^{\PP}$ under polynomial-time many-one reductions \cite{toran,survey}. Adding the existential block gives E-MajMajSAT, complete for $\nppp$ \cite{kw}. For membership in the latter class a nondeterministic machine guesses $x$. A $\PP$ computation draws $z$ and asks a $\PP$ oracle whether the inner vote passes. For hardness, use the E-MajMajSAT instance itself as the input to $F$ and evaluate its matrix on the three strings. This gives the oracle notation $\nppp$.

\point{The convention on ties}
I can add an unused bit to a vote so there are an even number $H$ of assignments. To ask for strictly more than half using a weak majority, I double the space and add $H/2-1$ accepting assignments. Then $a+H/2-1\ge H$ precisely when $a>H/2$. In the reverse direction add $H/2+1$ accepting assignments and use a strict majority. A comparison with a fixed binary rank implements either change.

\point{Why I have a polynomial-space procedure}
For each $x$ I can count the $z$ for which at least half the $u$ pass. I keep the strings, the two counters and the work tape for $F$. I reuse the inner counter at every $z$ and the outer one at every $x$. All have polynomial length. This supplies the procedure needed in Section~\ref{sec:spend}.

\point{Where the two votes occur}
For a fixed public proof a minimizing opponent compares two counts for each question. I can use the inner vote to select the reply. The outer vote then counts the tapes on which I accept that reply. The converse requires me to put an arbitrary inner vote in the hands of a minimizing opponent.

\pagepart
\subsection{Counting the best reply}\label{sec:innervote}

Fix a public proof $x$ and a tape $z$ in the test. Let $y=Q(x,z)$. For each reply $b$ put
\[
   p_b=\Prob_{z'}\{Q(x,z')=y,\ V(x,z',b)=1\}.
\]
The fresh tape $z'$ ranges over all $H=2^k$ possibilities. To minimize acceptance I want reply one if $p_1<p_0$ and zero otherwise. No conditioning or division by the probability of $y$ is needed.

\point{Deciding a tie}
I make a random bit $D$ with probability of one
\begin{equation}\label{eq:innerchoice}
           \frac12+\frac{p_0-p_1}{4}-\frac1{8H}.
\end{equation}
Here and below I can make a coin of bias $1/2-q/4$ from a test of probability $q$. On one quarter of the tapes return one. On a second quarter return the complement of the test. On the rest return zero.

Use a fair choice between the following constructions. In the first, take the event for $p_0$ or the complement of the event for $p_1$ with equal probability. In the second, use the coin just described with the event that two fresh tapes coincide. Its probability is $1/H$. This gives \eqref{eq:innerchoice}.

Distinct counts differ by at least $1/H$. Thus $D$ takes the minimizing value strictly more than half the time. So does the verdict $V(x,z,D)$ relative to the minimizing verdict, even if the two answers give the same verdict. I have the inner vote in \eqref{eq:nested}.

\point{The outer vote}
On a quarter of the outer tapes I pass the inner vote automatically. On the rest I choose $z$ and use the preceding construction. The fraction of outer tapes that pass is $(1+3v(V_x))/4$. A strict majority says exactly $v(V_x)>1/3$. The existential choice of $x$ finishes the upper bound.

\pagepart
\subsection{One count for every failed vote}\label{sec:countsquare}

For the converse fix $w,x,z$ in \eqref{eq:nested}. Let $H=2^h$ count the possible $u$ and write $p=\Pr_u\{F(w,x,z,u)=1\}$. I need to charge a fixed amount for a failed inner vote. The size of the shortfall must make no difference.

I choose $t$ uniformly from $0,\ldots,H-1$ and ask the opponent $(z,t)$ with $x$ public. Put $v_t=t/(2H)$. If $p<1/2$ there is exactly one match $p=v_t$, namely $t=2Hp$. If $p\ge1/2$ there are none. At a miss the distance is at least $1/(2H)$.

\point{An example with eight tapes}
For example, with $H=8$ and three acceptances the match is $t=6$. With four acceptances I would need $t=8$. There is no such ticket.

\point{What the reply buys}
Put $\alpha=1/(128H^2)$. Start with the following acceptance probabilities.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lll@{}}
\toprule
Reply & Acceptance & When optimal\\
\midrule
0 & $1/2$ & $p\ne v_t$\\
1 & $1/2+(p-v_t)^2/4-\alpha$ & $p=v_t$\\
\bottomrule
\end{tabular}
\end{center}
On a miss the quadratic term is at least $1/(16H^2)>\alpha$. A minimizing opponent therefore subtracts precisely $\alpha$ on the unique match and nothing on any other ticket. Averaging over tickets subtracts $\alpha/H$ for a failed inner vote. This is the reason to use the square. I can compare counts on both sides of a proposed value with one reply bit.

\pagepart
\subsection{Making the test with fair coins}\label{sec:fairvote}

The verifier does not know $p$. To implement reply one I draw a uniform word of $h+2$ bits. The first bit chooses between testing $F$ on the $h$-bit suffix and taking the complement of the following event. The second bit is one and the suffix has rank less than $t$. The event has probability $v_t$. My bit therefore has probability $(1+p-v_t)/2$ of being one.

Two independent bits made this way agree with probability
\[
       \left(\frac{1+p-v_t}2\right)^2+
       \left(\frac{1-p+v_t}2\right)^2
       =\frac12+\frac{(p-v_t)^2}{2}.
\]
Half the time I test agreement. Otherwise I use the coin of Section~\ref{sec:innervote} with the event that two independent words of $h+2$ bits both equal $00$ followed by the $h$ bits of $t$. Its probability is $1/(16H^2)$. Averaging gives exactly the second row of the table.

\point{The outer majority}
Half the time I use the table. The other half I accept either answer with probability $1/2+\alpha/(2H)$. For this last coin I complement the coin of Section~\ref{sec:innervote} with \emph{three} independent words required to equal the specified word. I always ask the same question $(z,t)$.

Draw $z$ uniformly. If $f_x$ is the fraction of failed inner votes, the minimum acceptance probability at $x$ is now
\begin{equation}\label{eq:twovote}
  \frac12\left(\frac12-\frac{\alpha}{H} f_x\right)
   +\frac12\left(\frac12+\frac{\alpha}{2H}\right)
   =\frac12+\frac{\alpha}{2H}\left(\frac12-f_x\right).
\end{equation}
The score exceeds $1/2$ exactly when the strict outer majority passes. Each test uses a constant number of evaluations of $F$ and polynomially many bits.

\pagepart
\subsection{Returning to one third}\label{sec:pricedvote}

With $K$ fair bits in the last construction, let $q_x$ be the score in \eqref{eq:twovote}. I always ask its question. I use the verdict with probability $1/2$ and accept automatically on a disjoint event of probability $(1-4^{-K})/12$. Otherwise I reject. This is a dyadic rule since $4^K-1$ is divisible by three. Section~\ref{sec:critical} gives the uniform implementation.

An affine change with positive slope preserves the minimizing rule. The new score satisfies
\[
       \frac{q_x}2+\frac{1-4^{-K}}{12}-\frac13
       =\frac{q_x-1/2}{2}-\frac{4^{-K}}{12}.
\]
With $q_x\le1/2$ this is negative. With $q_x>1/2$ I have $q_x-1/2\ge 2^{-K-1}$, so the expression is positive. I now have a public test exact at a third. The construction in Sections~\ref{sec:calibrated} and \ref{sec:allgaps} gives the required private verifier. This completes Theorem~\ref{thm:turn}.

\point{The cost of a tie}
When the outer vote ties, $q_x=1/2$. The term $4^{-K}/12$ puts that proof on the losing side. I have used the fact that the verifier has a polynomial bound on its number of fair coins. I can pad every shorter computation to the same length. A coin of probability exactly one third would invalidate the argument in Section~\ref{sec:gapdecode}.

\point{One vote less}
Ignore $u$ in \eqref{eq:nested} and I get the existential single-majority test for $\npp$. In Section~\ref{sec:shiftrecovery} I identify the acceptance requirement at which one vote suffices.

\pagepart
\section{A strict gain on every member}\label{sec:strictmore}

In \eqref{eq:line} I can decrease $q$ and still meet my promised acceptance probability. Write $d=c-1/3$, choose a constant $j$ with $g\ge d$ and take
\[
               e=\min\{d,th\},\qquad q=(d-e)/g.
\]
I still accept with probability at least $c$. The recovery probability has increased from $4/3-c$ to $4/3-c+e$. The verifier is the same for the two distributions. I have raised recovery while preserving both acceptance requirements. Since $d>0$ is fixed and $k$ is polynomially bounded, $e\ge 2^{-p(n)}$ for some polynomial $p$.

\point{An explicit margin at three quarters}
I can also leave your choice of distribution alone and change the verifier of Section~\ref{sec:spend}. For a good public proof the score is at least
\[
                     \frac13+\frac1{3\cdot 2^k},
\]
where $k$ is the number of random bits on this input. In Section~\ref{sec:spend} I used the extra distance from one third only on nonmembers. On a member my acceptance probability against any reply was actually at least
\[
              \frac7{12}+\frac1{12\cdot 2^k}.
\]

\point{One more way to reveal the proof}
Use $k+4$ extra independent fair bits. When they are all ones, give the opponent the whole proof, ask for a bit and reject either answer. On every other tape play the old game. Distinguish the two kinds of questions. Put $\eta=2^{-(k+4)}$.

The extra chance of rejection costs at most $\eta$ in acceptance. On a member $1/(12\cdot2^k)>\eta$. On nonmembers the old strategy still suffices. The winning distribution on a member gives recovery
\begin{equation}\label{eq:tinyrate}
           \eta+(1-\eta)\frac34
                 =\frac34+2^{-(k+6)}.
\end{equation}
Each possible question still determines either one proof or a fair pair. I added no candidates. The probability that I actually send the proof has gone from $1/2$ to $1/2+\eta/2$.

The positive term in \eqref{eq:tinyrate} depends on $k$. Even a linear tape length can make the term exponentially small. I next ask for the guarantee in \eqref{eq:noticeable} without prescribing how the verifier obtains it.

\pagepart
\section{The cost of changing the distribution}\label{sec:listproof}

Fix a member $w$. I can use a distribution $\mu$ at every $d$ in the interval
\[
            1-R_\mu(X\mid Y)\le d\le a(\mu)-1/3.
\]
If the lower bound exceeds the upper bound I cannot use $\mu$ at all. I need to cover $[0,1/4]$.

\begin{theorem}\label{thm:menuprice}
If $m$ distributions suffice then in the same game there is a public proof giving acceptance at least
\begin{equation}\label{eq:price}
                    1/3+1/(4m).
\end{equation}
Conversely suppose a public verifier with soundness $1/3$ accepts some proof with probability at least $1/3+e(w)$ on each member, where $e(w)>0$. I can construct one verifier with soundness $1/3$ for which
\begin{equation}\label{eq:loglist}
             M(w)=\left\lceil\frac{\log 4}{3e(w)}\right\rceil
\end{equation}
entries suffice with the two properties in Theorem~\ref{thm:oneextra}. The logarithm here is natural. I need no algorithm for computing $e(w)$.
\end{theorem}

\begin{proof}
Take the two values $d<d'$ in Section~\ref{sec:lengthlist} that use the same distribution. Apply \eqref{eq:recover}. I get a public score of at least $1/3+d'-d$, proving \eqref{eq:price}.

For the converse use the public verifier for $A$ in Section~\ref{sec:calibrated}. Set $j=1$, so $t=g=1/4$. A best deterministic reply to a fixed public proof uses a whole number of accepting tapes. With $k$ fair bits, on a nonmember my score on any such proof is at most $1/3-1/(3\cdot2^k)$. This gives precisely the deficit needed in Section~\ref{sec:allgaps}. The public test at a third puts the language in $\nppp\subseteq\PS$, so I have the private test $B_{1+k}$ as well.

\pagepart
\point{I keep the public proof fixed}
Choose the same good public proof $u$ and the same distribution for the private proof $X$ for the entire list. You send $(b,u,X)$ with $b$ independent of $X$. Only the bias $q=\Prob\{b=1\}$ varies. Write $e=e(w)$ and put $x=q/4$. The recovery error is $x$. With $b=0$ I use the public test on every tape. With $b=1$ I use it one quarter of the time. Keeping both contributions gives
\begin{align}
 a(\mu_q)&\ge (1-q)(1/3+e)+q(1/3+1/4+e/4)\notag\\
         &=1/3+x+(1-3x)e .\label{eq:bothbranches}
\end{align}
I can therefore use this entry throughout
\begin{equation}\label{eq:intervaloffer}
                  [x,F(x)],\qquad F(x)=x+(1-3x)e,\quad 0\le x\le 1/4 .
\end{equation}

\point{How to choose the biases}
If $e\ge1/4$ I take $x=0$. Otherwise start at $x_0=0$ and choose the left endpoint of the next interval to be the right endpoint of the last one. The endpoints are
\begin{equation}\label{eq:orbit}
             x_{i+1}=F(x_i),\qquad x_i=\frac{1-(1-3e)^i}{3}.
\end{equation}
Stop as soon as $x_i\ge1/4$. The last entry uses $x_{i-1}$, so every bias $4x_j$ used is in $[0,1]$. For $M$ as in \eqref{eq:loglist},
\[
         (1-3e)^M\le \exp(-3eM)\le 1/4.
\]
This proves that $M$ entries suffice. I can repeat the last entry if I stop early.

\pagepart
\point{What the index can tell your opponent}
My question reveals $b$. Either I show $(b,u,X)$ or I ask the private question, which occurs only for $b=1$. Each private question has the same two equally likely explanations in every entry where that question occurs.

Write $W$ for your whole proof, $Z$ for my fair bits and $Y$ for my question. For each $b$ write $K_b$ for the law of $(W,Z,Y)$ obtained by setting the flag to $b$ and otherwise running the same experiment. For a question $y$ write $b(y)$ for its flag. For every event $E$ concerning $(W,Z)$,
\[
 \Prob_q\{E,Y=y\} =
 \begin{cases}
     q K_1(E,Y=y) & b(y)=1,\\
     (1-q)K_0(E,Y=y) & b(y)=0 .
 \end{cases}
\]
Whenever $y$ has positive probability the factor cancels on conditioning. Thus the same conditional distribution of $(W,Z)$ works throughout the list.

\point{Any finite decision about the proof and the tape}
Take any finite set of actions and a loss $\ell(W,Z,a)$. Choose a rule optimal under $K_0$ and a rule optimal under $K_1$. Use the rule for $b(y)$. The resulting rule is optimal for every $q$. Even if an observer gets to see the index and use a different rule for each entry, the observer cannot improve the expected loss for any prior on the entries.

For the guess I use loss one for a wrong proof and zero for a correct one. For the reply I use loss one for acceptance and zero for rejection. This finishes the proof.
\end{proof}

\point{Proof of Theorem~\ref{thm:oneextra}}
Use the original verifier as $A$. By \eqref{eq:price} I can take $e=1/(4m)$ on a member where $m$ distributions suffice. The verifier in the construction depends on $A$ and the language. I can specify it before I know $m$. I need at most $\lceil(4\log 4)m/3\rceil\le 2m$ entries, since $\log 4\le3/2$.\hfill$\square$

\pagepart
\subsection{Can I do better by changing the biases?}\label{sec:optimalinterval}

Fix $e>0$. How many intervals of the form \eqref{eq:intervaloffer} are necessary to cover $[0,1/4]$? I know the exact answer for these guarantees, even though I do not know the best possible cost of replacing an arbitrary verifier.

\begin{theorem}\label{thm:intervalcount}
A cover by $m$ intervals of the form \eqref{eq:intervaloffer} exists if and only if
\[
                         \max\{0,1-3e\}^m\le1/4 .
\]
\end{theorem}
\begin{proof}
At least one interval is necessary. For $e\ge1/4$ one suffices. For $0<e<1/4$, the sufficiency follows from \eqref{eq:orbit}. Conversely suppose $x_m<1/4$. Set
\[
          \delta=\frac{1/4-x_m}{m},\qquad y_i=x_i+i\delta
          \quad (i=0,\ldots,m).
\]
I have $m+1$ targets between zero and a quarter. Since $F$ is increasing, an interval that contains $y_i$ ends no later than
\[
          F(y_i)=x_{i+1}+(1-3e)i\delta < y_{i+1}.
\]
No interval contains two targets. This rules out every cover by $m$ intervals and proves necessity.
\end{proof}

\point{An example}
Suppose your public proof has surplus $e=1/12$. The uncovered distance to $1/3$ is multiplied by $3/4$ at each step. Four steps leave $(3/4)^4>1/4$ of the original distance. Five leave $(3/4)^5<1/4$. Five entries suffice and four do not for these intervals. The proof distribution in the fifth entry still uses the same $u$ and the same law of $X$ as in the first.

\pagepart
\subsection{Three bounds on the list size}\label{sec:listupper}

I now prove Theorem~\ref{thm:distributionlists}.

\point{One distribution}
Any constant bound on $m$ in \eqref{eq:price} gives a public test with a constant gap. Section~\ref{sec:select} puts the language in $\eSZK$. Conversely, on members of any language in $\eSZK$ I can give the opponent your entire proof and still accept with probability at least $7/12$ by Section~\ref{sec:announce}. One public proof covers the interval.

In fact, whenever one distribution suffices, \eqref{eq:price} gives me a single proof in the original game with acceptance at least $7/12$ against every reply. You can put all your probability on that proof. I can tell the opponent exactly what you have sent.

\point{A polynomial list}
By \eqref{eq:price} a polynomial bound on the list size gives an inverse-polynomial public surplus. Conversely a public surplus of at least $1/q(n)$ gives a list of size at most $\lceil q(n)\log(4)/3\rceil$ by \eqref{eq:loglist}. For MajMajSAT the public proof from \eqref{eq:price} satisfies \eqref{eq:noticeable} when you put all your probability on it. Theorem~\ref{thm:hierarchy} gives the collapse.

\point{An exponential list}
Any list that covers the interval covers $d=1/4$. This is the middle row of \eqref{eq:rate} at $c=7/12$. Conversely the public test exact at a third for every language in $\nppp$ gives $e(w)\ge1/(3\cdot2^k)$ where $k$ is a polynomially bounded number of fair bits. A list of $\lceil2^k\log 4\rceil$ entries suffices by \eqref{eq:loglist}.

In the last two cases the construction already gives a common conditional distribution and common optimal rules. In the first case there is only one entry to consider. This proves both versions of the table.

\point{If I specify the budget in bits}
I can replace $R_\mu\ge1-d$ in \eqref{eq:listpair} by $H_\mu\le 2d$. Every list meeting the entropy condition meets the recovery condition by \eqref{eq:equivocation}. Theorem~\ref{thm:oneextra} supplies a list with at most twice as many entries for a replacement verifier. Each entry gives equality in \eqref{eq:equivocation}, so the entropy condition holds for that list. The three classes stay the same. With a single entry use the point mass above.

\pagepart
\subsection{Estimating the score of a public proof}\label{sec:sdmargin}

Suppose I have \eqref{eq:noticeable} for a language $L$. Write $\delta=1/q(n)$. I can decrease $\delta$ to the reciprocal of an integer polynomial bounded below by four. The identity in \eqref{eq:jointscore} gives
\[
   \begin{array}{ll}
    w\in L     & \exists x\quad v(V_x)\ge 1/3+\delta,\\
    w\notin L & \forall x\quad v(V_x)\le 1/3.
   \end{array}
\]

\point{The same two distributions used for prediction}
Fix $x$. Choose a reply bit $a$ fairly and compute my verdict. To sample $P_b$, return the verdict with $b$ if I reject. If I accept, return the verdict with the question and $b\oplus a$. Section~\ref{sec:public} proves $v(V_x)=1-d(P_0,P_1)$ for total variation distance $d$. The alternatives become
\[
 \exists x\quad d(P_0,P_1)\le 2/3-\delta
 \qquad\hbox{or}\qquad
 \forall x\quad d(P_0,P_1)\ge 2/3.
\]
The circuits have polynomial size. I can include the original input length by padding them, so the promise gap is at least inverse polynomial in their total size.

\point{Who checks the distance?}
Merlin sends $x$ first. Arthur and Merlin can now run a constant-round public-coin protocol for the close case with this gap \cite[Corollary~1.10]{bdrv}. The thresholds are computed from the input. On a member Merlin has a suitable first choice. On a nonmember every choice leads to the far case. The constant-round theorem of Babai and Moran \cite{bm} puts $L$ in $\AM$.

\pagepart
\subsection{Why one formula problem suffices}\label{sec:counttower}

Let $C_0=\mathsf P$, let $C_{j+1}=\PP^{C_j}$ and put $\CH=\bigcup_{j\ge0} C_j$ \cite{toran}. In particular $C_1=\PP$ and $C_2=\PP^{\PP}$. If MajMajSAT has the guarantee in \eqref{eq:noticeable}, every language in $C_2$ has it. Compute the many-one reduction, then use the verifier on the resulting formula. A polynomial upper bound on the new input length preserves an inverse-polynomial margin. Section~\ref{sec:sdmargin} gives $C_2\subseteq\AM$.

\point{The third vote and all later votes}
By Toda's theorem \cite{toda},
\begin{equation}\label{eq:chround}
      C_2\ \subseteq\ \AM\ \subseteq\ \PH\
         \subseteq\ \mathsf P^{\PP}\ \subseteq\ C_2 .
\end{equation}
If $C_j\subseteq\AM$, every $C_j$ oracle call has a deterministic polynomial-time implementation with a $\PP$ oracle. Substitute that implementation on each random tape. The substitution uses no additional randomness and preserves every verdict. Hence
\[
       C_{j+1}\subseteq \PP^{\mathsf P^{\PP}}
                         = \PP^{\PP}=C_2\subseteq\AM .
\]
The base case holds since $\mathsf P\subseteq\AM$. Induction proves $\CH=\AM$ and finishes Theorem~\ref{thm:hierarchy}.

\begin{proof}[Proof of Theorem~\ref{thm:allcount}]
Write $\mathcal U$ for the languages satisfying condition 1 of Theorem~\ref{thm:saving}. If MajMajSAT belongs to $\mathcal U$, the many-one reduction at the start of this section gives $C_2\subseteq\mathcal U$. The proof of \eqref{eq:chround} gives
\[
                C_2\subseteq\mathcal U\subseteq\AM\subseteq\PH
                    \subseteq\mathsf P^{\PP}\subseteq C_2 .
\]
The induction gives $\CH=C_2$, so $\mathcal U=\CH$. Theorem~\ref{thm:saving} supplies the public proof and polynomial list for each language.

If any language in $\CH$ lies outside $\mathcal U$, so does MajMajSAT. Apply Theorem~\ref{thm:tail} to MajMajSAT. Conversely the sequence rules out MajMajSAT itself, a member of $\CH$. This proves exclusivity.
\end{proof}

\point{An instance involving real variables}
Take a Boolean combination of sign tests on integer polynomials given by arithmetic circuits. Does some real tuple $x$ make the combination true for every real tuple $y$? OpenAI places this language in $\CH$ \cite[Theorem~1.1]{oaReal}. With that inclusion, an inverse-polynomial saving for MajMajSAT gives one for these sentences, a public test with inverse-polynomial surplus and a polynomial list. The input length counts bits in the formula and circuits. The verifier receives a binary proof.

\point{Allowing a different verifier}
I only used the bound \eqref{eq:noticeable} for the verifier offered for MajMajSAT. In particular the implication still holds if a new verifier abandons the transcript construction entirely and uses arbitrarily many candidate proofs at a question.

\pagepart
\subsection{Choosing the inputs before the verifier}\label{sec:tailproof}

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
The two alternatives cannot both hold. In \eqref{eq:tail} use the verifier and polynomial of the first alternative. At $i=j$ the first alternative supplies a distribution violating \eqref{eq:tail}.

Suppose the first alternative fails. I will choose the inputs using public proofs. For a sound verifier $V$ and a polynomial-time computable nonnegative integer $k(w)$ written in unary, put
\begin{equation}\label{eq:covered}
 S(V,k)=\left\{w:\ \max_x v(V_{w,x})\ge
                  \frac13+\frac1{k(w)+4}\right\}.
\end{equation}
Here I fix both the input and the proof before the opponent chooses a reply rule. I say that $(V,k)$ covers these inputs. Soundness puts $S(V,k)$ inside $L$.

\point{Combining two tests}
Give the prover an extra bit to select the test and room for both proofs. Draw both random tapes. Send the selected question tagged with the bit and use the corresponding verdict. On a nonmember the opponent can use the two soundness strategies according to the tag. On a member covered by either test, choose the bit and both proofs in advance. I can use $k_1(w)+k_2(w)$ for the new denominator parameter. This gives one test covering the union.

\point{Covering the short members}
For any fixed $m$ the members of length less than $m$ fit in a finite table. A verifier can accept precisely those words regardless of the proof and reply. Take $k=0$.

No finite collection covers all members. Otherwise combining the tests gives a public proof with an inverse-polynomial surplus over $1/3$ on every member. By Theorem~\ref{thm:saving} this gives the first alternative. Adding the finite table shows that every finite collection misses arbitrarily long members.

\point{What has to be counted}
I need only count the sets in \eqref{eq:covered}. The programs for the proof and tape lengths, question, two verdicts and $k$ have finite descriptions. For fixed programs I can identify the proofs and tapes with bit strings of the specified lengths. Encoding a question by a distinct string preserves the public guarantee. Any rule on question strings restricts to one on the original questions, and every original rule extends arbitrarily off the image. This accounts for all reply rules without enumerating them.

\point{Choosing one sequence}
Number the covered sets. At step $i$ choose a member longer than the last one outside every set numbered at most $i$. Every fixed set misses the entire sequence from its own index on. I need no algorithm to recognize sound verifiers in this argument.

Fix $V$ and $q$ as in the second alternative. Choose a polynomial $P$ with nonnegative integer coefficients with $P(n)\ge q(n)$ by rounding the absolute values of the coefficients upwards. Take $k(w)=2P(|w|)$. Beyond the index for $S(V,k)$, fix any law with guaranteed acceptance $a$. Write $R=R_{w_i}(\mu)$ and $H=H_{w_i}(\mu)$. By \eqref{eq:recover} and \eqref{eq:covered},
\[
 a-(1-R) \le a-\Delta=\mathbb E_X v(V_{w_i,X})
 \le \max_x v(V_{w_i,x})
 < \frac13+\frac1{k(w_i)+4}
 \le \frac13+\frac1{2q(n_i)}.
\]
Subtract $1/3$ and multiply by two to get \eqref{eq:sumroom}, using $H\ge2(1-R)$. Setting $a\ge7/12$ gives both bounds in \eqref{eq:tail}. The same error bound gives $R>3/4$ whenever $H<1/2$.
\end{proof}

For \eqref{eq:decay} take $\varepsilon>0$. Apply \eqref{eq:tail} with $q/\varepsilon+1$ in place of $q$. Taking the supremum gives, eventually,
\[
       0\le q(n_i)B_V(w_i)\le
         \frac{q(n_i)}{q(n_i)/\varepsilon+1}<\varepsilon.
\]

\pagepart
\subsection{Searching without a list of sound verifiers}\label{sec:searchproof}

\begin{proof}[Proof of Theorem~\ref{thm:scan}]
I enumerate programs, including programs that make false claims. Here is the finite check that lets me discard them.

\point{The two tests on a public proof}
Number descriptions starting at zero. A description gives six programs with polynomial clocks. Three compute the proof length, the random tape length and $k(w)$ in unary. One produces a question from the input, proof and tape. The last two give the verdicts for replies zero and one. Number triples of strings as well. On a word $z$ check the first three clocks on $z$ and the other three on the triple numbered $|z|$. Every triple will be checked. Interpret any unfinished computation by the contents of the output stack at the clock limit, while recording the failure.

Fix $w$ and a proof $x$. Let $T$ be the number of random tapes and $A$ the least number of accepting tapes over assignments of one reply bit per tape. Require equal bits on tapes giving the same question. Each such assignment extends to a reply rule, so $A/T$ is exactly the public value at $x$. For each $w$ I make two integer comparisons.
\begin{align*}
  \text{Cover } w &: \quad \text{some }x\text{ has }3(k(w)+4)A\ge (k(w)+7)T,\\
  \text{Reject the test at } w &: \quad w\notin L\text{ and some }x\text{ has }3A>T.
\end{align*}
An invalid description or a clock failure also rejects the test. Rejection at one word suffices.

\point{Why the remaining tests count}
A sound verifier and polynomial-time $k$ have a description that is never rejected. On a nonmember, for each public proof the soundness strategy averages at most $1/3$, so some deterministic reply rule suffices for that proof. Conversely, whenever a description survives every check, send $x$ along with the question. On a nonmember the opponent combines the rules for the separate proofs into one rule. On a member the prover can choose any covered proof in advance. Revealing $x$ preserves the value for that fixed proof. Thus the surviving descriptions cover exactly the sets needed in the finite-union argument.

\point{The search}
Start the counter $i$ at zero. At length $n$ inspect all words of length at most $n$ for rejections of tests $0,\ldots,i$. Among members of length $n$ return the first in lexicographic order missed by all remaining tests in this range. If there is one, increase $i$ by one. Otherwise leave $n$ blank and keep $i$. To answer the query at $n$, start at length zero and run through length $n$. All loops are finite.

Suppose there is no uniform saving. If the counter stayed at $i$, eventually every rejectable description among $0,\ldots,i$ would have a recorded rejection. The remaining finite family misses arbitrarily long members by the proof of Theorem~\ref{thm:tail}. The counter therefore advances. A surviving description numbered $j$ can cover only words among the first $j$ outputs. For a fixed sound verifier and $q$, take $j$ to be the index of its description with $k(w)=2P(|w|)$ as in Section~\ref{sec:tailproof}. The estimate following \eqref{eq:covered} gives \eqref{eq:sumroom} from output $j$ on, numbering outputs from zero.

Now let $S\subseteq L$ have a uniform saving. Its public test covers all of $S$ and is sound on every nonmember of $L$, since each is a nonmember of $S$. Its index thus bounds $|S\cap C_L|$, even if the search returns only finitely many words. Taking $S=L$ proves the converse in part 1.
\end{proof}

\point{Giving the decoder the distribution}
Choose an output $w$ with number at least $j$. Choose any law $\mu$ with acceptance guarantee $a$. For each deterministic decoder $f$, put $r_f=\Pr_\mu\{f(Y)=X\}$. A randomized decoder can choose $f$ according to any law $\rho$ depending on $w$ and $\mu$. Its success is a weighted average of the $r_f$, hence at most their maximum $R_w(\mu)$. By \eqref{eq:sumroom},
\[
         a+\mathbb E_{f\sim\rho}\,r_f
        <\frac43+\frac1{2q(|w|)}.
\]
At $a=7/12$ this gives the bound on recovery in \eqref{eq:tail}. The decoder may change at every step. The index $j$ was fixed before choosing $w,\mu$ or $\rho$.

\begin{proof}[Proof of Corollary~\ref{cor:seek}]
Let $b$ be the largest supplied number, using zero for the empty list. Search the lengths in order for output number $t=\max\{N,b\}$. At each length check the counter before incrementing it. There is exactly one such output when $C_L$ is infinite. Its length is at least $t$ since the search returns at most one word at each length and starts at zero. A finite $C_L$ fails this test for sufficiently large $N$ even with an empty list.

A number $j$ represents $(V,q)$ if the six programs run within their clocks, implement $V$ and supply $k$ with $2q(|w|)\le k(w)+4$ on every $w$. For any positive polynomial $q$, take a polynomial $P$ with natural coefficients majorizing $q$ and implement $k(w)=2P(|w|)$ in unary. Take any emitted word of index $i\ge b$. A sound entry $j\le b$ is still eligible when the word is chosen. Its public test must fail since $j\le i$. This argument uses only outputs through $i$. Apply the same public test with the actual acceptance guarantee of any proof distribution to get \eqref{eq:sumroom}. The algorithm uses only the numbers to set its stopping rule. A malformed entry or unsound verifier cannot invalidate the guarantee for the other entries.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:after}]
For each pair on list $i$ take the starting index in \eqref{eq:tail}. Let $b_i$ be the maximum of these indices and zero. Set
\[
  m_0=b_0,\qquad m_{i+1}=\max\{m_i+1,b_{i+1}\},\qquad v_i=w_{m_i}.
\]
Every pair on list $i$ has reached its starting index by output $m_i$. Each fixed pair still has its eventual guarantee since $m_i\ge i$.
\end{proof}

\point{Proof of \eqref{eq:actualcost}}
Fix a represented pair $(V,q)$. On the indicated tail every fixed proof has public score less than $1/3+1/(2q(n_i))$. The average of those scores under $\mu$ is at most their maximum. Subtract this average from the private acceptance guarantee, at least $7/12$, to get the strict lower bound. The other two inequalities are \eqref{eq:recover} and \eqref{eq:equivocation}.

\point{Proof of \eqref{eq:tapecost}}
If $a+R\ge4/3$, then disclosure leaves at least $a-(1-R)\ge1/3$ in expectation. Fix a proof with public score at least $1/3$. The minimizing deterministic reply accepts on an integer number $m$ of the $2^{\ell_i}$ tapes. Since $3$ does not divide $2^{\ell_i}$, we have $3m-2^{\ell_i}\ge1$. The failed public test gives
\[
 \frac{1}{3\cdot2^{\ell_i}}\le \frac m{2^{\ell_i}}-\frac13
       <\frac1{2q(n_i)} .
\]
This proves the bound for the same output index and for any fair-coin implementation of the verifier.

\point{Making the selection effective}
For a verifier and a precision program $k$, take any clocked description $j$ computing the six functions above. If a winning law on $w_t$ has
\[
 H_{w_t}(\mu)\le\frac12-\frac{2}{k(w_t)+4}
 \quad\text{or}\quad
 R_{w_t}(\mu)\ge\frac34+\frac{1}{k(w_t)+4},
\]
the public test covers $w_t$ by \eqref{eq:covered}. Soundness and the clocks keep this description in the search. Hence $j>t$. Given computable bounds $b_i$ on the description numbers we can use the same recurrence and keep just the outputs numbered $m_i$. To test an output numbered $t$, it suffices to check $m_0,\ldots,m_t$. This construction measures the description budget against the position on the list. The length of the selected input may be much larger.

\point{One subsequence for all precisions}
Pair each verifier on list $i$ with $q_i$ before applying Corollary~\ref{cor:after}. To see why this suffices, majorize a real polynomial by one with natural coefficients. For a term $a n^d$ use $a\le 2^a$ to get $a n^d\le(n+2)^{a+d}$. To add two such bounds, take the larger exponent and increase it by one. The resulting exponent depends on the polynomial alone.

\point{Why the list number matters}
What happens if you use list $F_{m_i}$ on $w_{m_i}$? A single verifier on each list suffices to defeat the bounds. On list $j$ put the verifier that accepts exactly $w_j$. Each verifier is sound on all nonmembers. On its designated word it accepts with certainty, reads the empty proof and leaves zero entropy. The opponent always recovers the proof. This violates the bounds already for the constant $q=4$.

Indexing the lists by input length also fails. For length $n$ put all members of length $n$ in one finite table. Accept exactly the words in the table. Each verifier runs in polynomial time. There is no bound here on the description size shared by all the verifiers.

\pagepart
\subsection{How close to one proof or a fair pair?}\label{sec:sharptv}

Fix the question and write $p$ for the conditional distribution of the proof. I rank the probabilities, breaking ties arbitrarily. Let $m$ be the largest and $s$ the second largest. Write $d$ also for total variation on the proof alphabet.

\begin{theorem}\label{thm:stable}
If $m\ge3/4$, let $p^*$ put all its mass on a most likely proof. Otherwise let $p^*$ be uniform on the two most likely proofs. Then
\begin{equation}\label{eq:sharpbound}
        (3\log_2 3-4)\, d(p,p^*)\le H(p)-2(1-m).
\end{equation}
No larger coefficient works, even if I let you choose any point mass or any fair pair.
\end{theorem}

For a uniform distribution on three proofs the distance to a fair pair is $1/3$ and the distance to a point mass is $2/3$. The right side of \eqref{eq:sharpbound} is $\log_2 3-4/3$. This proves sharpness. The inequality also characterizes equality in \eqref{eq:equivocation}. Every question of positive probability must leave a point mass or a fair pair, and either choice gives equality.

\begin{proof}
A singleton alphabet needs no argument. Otherwise put $A=\log_2 3-1$ and $C=3A-1$. We have $1/2<A<2/3$ by $2^3<3^2$ and $3^3<2^5$. Thus $1/2<C<3A/2$. By summing the overlapping mass of the two distributions,
\[
 d(p,p^*)=\begin{cases}
  1-m-s & m\le1/2,\\
  1/2-s & 1/2<m<3/4,\\
  1-m & m\ge3/4 .
 \end{cases}
\]
Write $u(x)=-x\log_2 x$, with $u(0)=0$. The estimates I need are
\begin{align*}
 u(x)&\ge x+3Ax(1-2x) &&(0\le x\le1/3),\\
 u(x)&\ge x+A(1-2x) &&(1/3\le x\le1/2),\\
 u(x)&\ge1-x &&(1/2\le x\le1).
\end{align*}
The last two are chords. For the first use $-\ln(3x)\ge1-3x$ and $2A\ln 2=2\ln(3/2)\le1$. In particular $u(x)\ge(1+A)x$ up to $1/3$.

\point{The largest probability is at most one half}
Put $t=1-m-s$. I get $H(p)\ge1+3At$ in all three cases below.
\begin{enumerate}
\item If $m\le1/3$, sum the first estimate. Use
\[
 \sum_x p_x^2\le m^2+s(1-m)\le (m+s)/2 ,
\]
where the last difference is $(m-s)(1/2-m)$.
\item If $s\le1/3\le m$, use the middle estimate on $m$ and the first on the rest, replacing $1-2x$ by $1-2s$ there. Subtracting $1+3At$ from the resulting bound gives $A(1-2m)(1-3s)\ge0$.
\item If $s\ge1/3$, use the middle estimate twice. Every remaining atom has mass at most $t\le1/3$ and contributes at least $1+A$ times its mass.
\end{enumerate}
Now $2(1-m)\le1+t$, which gives \eqref{eq:sharpbound}.

\point{The largest probability is above one half}
If $s\le1/3$, the third estimate on $m$ and the first on the rest give
\[
       H(p)-2(1-m)\ge 3A(1-m)(1-2s).
\]
For $m\ge3/4$ use $1-2s\ge1/2$. Otherwise use $1-m\ge1/4$. In both cases the right side is at least $(3A/2)d(p,p^*)$. If $s>1/3$, then $m<3/4$. The middle estimate on $s$ alone gives an excess of at least $A(1-2s)=2A d(p,p^*)$, since $u(m)\ge1-m$ and every remaining atom contributes at least its mass.
\end{proof}

\pagepart
\subsection{From guessing accuracy to the joint law}\label{sec:shapemix}

\begin{proof}[Proof of Theorem~\ref{thm:radius}]
Let $S=1/2-H_P(X\mid Y)$ be the entropy saving and let $e=R_P-3/4$. By \eqref{eq:equivocation}, $0\le S\le 2e$. I prove
\begin{equation}\label{eq:sharpradius}
               d(P,Q)\le Ke-2S/C
\end{equation}
for some comparison law whenever the right side is less than $1/2$. The range in Theorem~\ref{thm:radius} suffices since $K<7.30$ and $\varepsilon<1/20$.

\point{Keep the question probabilities}
Use the notation of Theorem~\ref{thm:stable} for a single question. Write $f=0$ if $p^*$ is a point mass and $f=1$ for a fair pair. It matters how much the replacement changes the probability of a correct guess. I claim
\begin{equation}\label{eq:couple}
 C\bigl(d(p,p^*)+|f-2(1-m)|\bigr)
            \le 2\bigl(H(p)-2(1-m)\bigr).
\end{equation}
When $m\le1/2$ the extra term is $1-2m\le1-m-s=d(p,p^*)$, so \eqref{eq:sharpbound} suffices.

For $m\ge1/2$, put $r=1-m$, $z=r-s$ and $B(m)=u(m)+u(r)-2r$. If $r=0$ the claim is immediate. Otherwise
\[
 H(p)-2r\ge B(m)+z.
\]
Indeed, each remaining positive atom $x$ satisfies $-\log_2(x/r)\ge 1-x/r\ge1-s/r$. Multiply by $x$ and sum. The concave function $B$ takes the values $0,(2-C)/4,0$ at $1/2,3/4,1$. The chords joining these three points give
\[
 B(m)\ \ge\ (2-C)\min(m-1/2,1-m).
\]
Since $3^5<2^8$, $C<4/5$ and $3C<2(2-C)$. The quantity multiplying $C$ in \eqref{eq:couple} is $3(m-1/2)+z$ for $m<3/4$ and $3(1-m)$ otherwise. This proves the claim.

\point{Restore the exact split}
Let $P^*$ retain the original question probabilities and use the new conditional laws. Put $D=d(P,P^*)$ and $b=\Pr(f=1)$. Averaging \eqref{eq:couple} over questions gives
\[
  C\bigl(D+|b-2(1-R_P)|\bigr)\le 2(2e-S).
\]
Consequently $D+|b-1/2|\le 2e+2(2e-S)/C=Ke-2S/C$. If the last expression is below $1/2$, both kinds of questions occur. Multiply their probabilities by $1/(2b)$ for pairs and by $1/[2(1-b)]$ for singletons. This changes $P^*$ by exactly $|b-1/2|$ in total variation, proving \eqref{eq:sharpradius}.


\point{Equality at a prescribed saving}
In the table in Section~\ref{sec:shaperadius}, move probability $S$ from the second row to the first. Take $0\le S<1/2$ and $0\le t\le (1/2-S)/(1+A)$. The entropy of the proof given the question is
\[
      1/2-S-(1+A)t+t\log_2 3=1/2-S.
\]
An optimal guess gets the entire first row, half the second and a third of the last. Thus $e=S/2+Ct/6$. Every comparison law loses at least
\[
 S+At+t/3=Ke-2S/C
\]
on the first and last rows together. This is strictly less than $1/2$ by the bounds on $S$ and $t$, so \eqref{eq:sharpradius} is sharp throughout the indicated range. Taking $S=0$ and $t=6\varepsilon/C$ proves the theorem. The numerical bounds $7.295<K<7.30$ follow from $2^{84}<3^{53}$ and $3^{147}<2^{233}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shape}]
Suppose no inverse-polynomial saving is possible. Use the sequence in Theorem~\ref{thm:tail}. Given $q$, apply \eqref{eq:tail} with $12(2q+2)$ in place of $q$. For every fixed sound verifier the laws under consideration eventually satisfy
\[
           0\le R_P-3/4<\frac{1}{24(2q(n_i)+2)}.
\]
The lower bound follows from \eqref{eq:equivocation}. By \eqref{eq:sharpradius}, some comparison law lies within $1/q(n_i)$ of each such law. Conversely, if a sound verifier saves $1/q(n)$ on every member, \eqref{eq:tvtest} keeps each corresponding joint law at distance at least $1/(2q(n))$ from every comparison law. This contradicts \eqref{eq:shape} with $2q$.
\end{proof}


\pagepart
\subsection{Keeping all proofs possible}\label{sec:fullproof}

\begin{proof}[Proof of Theorem~\ref{thm:full}]
The upper bound follows by dropping the added requirements. For the converse use the distribution in \eqref{eq:room} with $\eta=1/(24\cdot2^k)$. Prefix the proof by $b(n)$ independent fair bits and include the prefix in the question. Conditional on each prefix the original acceptance guarantee applies. The opponent knows the prefix, so the conditional entropy is unchanged. On nonmembers the opponent ignores the prefix.

Write $m$ for the new proof length, $\ell$ for the verifier's tape length at this stage and
\[
             d=2k+m+11,\qquad \rho=2^{-d}.
\]
I make two changes. First I use the replacement rule in Section~\ref{sec:support} when $d$ additional fair bits are all zero. I draw the replacement from $m$ fresh coins and keep the original $\ell$ coins to form the question. Second, with probability $\rho$ the prover independently substitutes a uniform $m$-bit string for the proof. Both changes use the same lengths on every play of the input.

\point{Acceptance}
The first change multiplies every acceptance probability by $1-\rho$, preserving soundness. The second changes only the prover's choice. Together they retain at least $(1-\rho)^2(7/12+\eta)>7/12+\eta/2$ on members since $\rho<\eta/4$ and $\eta\le1/24$.

\point{Entropy}
Each change mixes the previous joint law of proof and question with another law of weight $\rho$. The increase in $H(X\mid Y)$ is at most $\rho m+H_2(\rho)$, where $H_2$ is binary entropy. Indeed the entropy of the joint law is at most the weighted sum of the two entropies plus $H_2(\rho)$, by subadditivity of $u(x)=-x\log_2 x$ on nonnegative masses. The question entropy is at least its weighted average by concavity. Subtract and use $0\le H(X\mid Y)\le m$. For the upper bound I use the finite entropy lemma in \cite{oaEntropy} on each conditional distribution.

Since $u(1-\rho)\le 2\rho$ and $u(\rho)=d\rho$, each increase is at most
\[
        \rho(m+d+2)\le 15\rho\,2^{k+m}<\eta/4 .
\]
This leaves $H(X\mid Y)\le1/2-\eta$, giving $R\ge3/4+\eta/2$ by \eqref{eq:equivocation}.

\point{Probability of each proof}
Fix a question the verifier can ask. At least one proof and one original tape produce it. The prover sends any specified $x$ with probability at least $\rho 2^{-m}$. Independently, the verifier substitutes the proof just identified and draws the required tape with probability at least $\rho 2^{-m-\ell}$. Therefore
\[
       \Pr(X=x\mid Y=y)\ge\Pr(X=x,Y=y)\ge2^{-(2d+2m+\ell)}.
\]
Take a polynomial $P(n)$ bounding $2d+2m+\ell$ from above. Then $2^{-P(n)}\le\eta/2$ as well. All tape lengths can be computed in polynomial time. The verifier only splits strings, checks the extra coins and runs the original procedure.
\end{proof}


\pagepart
\subsection{Choosing the odds}\label{sec:eachproof}

\begin{proof}[Proof of Theorems~\ref{thm:each} and \ref{thm:odds}]
Suppose I can save $s$ bits below $1/2$ at acceptance $7/12$ on a given member, with $0<s\le1$. The public proof in Theorem~\ref{thm:saving} gives at least $1/3+s/2$. Fix the verifier in Section~\ref{sec:reserve}. You can choose any $0<d\le s/128$. Put
\[
          r=\frac{4d}{1-2d}.
\]
Then $r\le5d\le s/24$ and $8r\le s/2$. For the second choice in Theorem~\ref{thm:odds}, taking $x=1/4-r$ in Section~\ref{sec:saving} gives the two bounds in \eqref{eq:room} with $r$ in place of $\eta$. Call this distribution $\mu$.

\point{One bit separates every pair}
In the two explanations of a question, the tag on the first row of the submitted transcript takes opposite values. Equation~\eqref{eq:duplex} flips the tag when the order changes, even if the fresh move repeats the recorded move. Repetition preserves the first row. A question revealing the whole proof needs no tag.

Multiply the probability of every proof with first tag 1 by $1+r$ and normalize. Each pair now gives the tagged candidate probability
\[
                    \frac{1+r}{2+r}=\frac12+d .
\]
A question identifying the proof still identifies it. The new probabilities of events are between $1/(1+r)$ and $1+r$ times their old values. Apply the lower bound to acceptance against each reply rule. Apply the upper bound to the probability of seeing a pair, which was the old entropy. The new law $\mu'$ gives
\[
 a(\mu')\ge\frac{7/12+r}{1+r}\ge 7/12+d,\qquad
 H_{\mu'}(X\mid Y)\le(1+r)(1/2-2r)\le1/2-4d.
\]

\point{Exactly half the time}
For the first choice take $x=1/4$ and use the same tag multiplier. The prover now always selects the private branch of Section~\ref{sec:calibrated}. Two of the four equally likely outcomes give the private test. Every question of positive probability in that test leaves a pair. The other two outcomes reveal the proof. The tag changes the prior on private proofs. The two coins choosing the test remain fair and independent of that prior. Before reweighting, acceptance is at least $7/12+s/8$. Afterwards it is at least
\[
              \frac{7/12+s/8}{1+r}\ge7/12+s/16\ge7/12+8d .
\]
Averaging the larger posterior probability gives $R_\mu=1/2+(1/2)(1/2+d)$. The pairs account for the entire entropy in \eqref{eq:exactodds}.

Only the prover uses $s$ and $d$. An initial saving $2^{-p(n)}$ lets me take $P(n)=p(n)+n+7$. An initial saving $1/q(n)$ gives the interval up to $1/[128(q(n)+1)]$. The same verifier works throughout each interval.

\point{The price of a bias}
Put $L(x)=(1-H_2(1/2+x))\ln 2$. Then $L(0)=L'(0)=0$ and $L''(x)=4/(1-4x^2)$ for $0\le x<1/2$. To see why the saving is quadratic, subtract $L(d)x^2/d^2$ from $L(x)$. The difference vanishes at $0$ and $d$. Its derivative vanishes at $0$ and, by Rolle's theorem, at some $u\in(0,d)$. Applying Rolle's theorem again gives a $t\in(0,u)$ with $L''(t)=2L(d)/d^2$. Thus
\[
  \tfrac12-H_\mu(X\mid Y)=\frac{L(d)}{2\ln 2}
             =\frac{d^2}{(1-4t^2)\ln 2}.
\]
This proves \eqref{eq:oddssharp}. See also the two binary entropy estimates in \cite{paperlib}. For $d\le2^{-n-2}$, $(1-4d^2)\ln 2\ge (3/4)(1/2)>1/4$, giving a saving below $4d^2\le4^{-(n+1)}$. For $d=1/q(n)$ the lower bound alone gives an inverse-polynomial saving.

\point{A fixed advantage}
Write $m=m_y\ge1/2+e$. The binary entropy estimate in Section~\ref{sec:shapemix} gives
\[
 H_y-2(1-m)\ge B(m)\ge \min(m-1/2,1-m)\ge 2e(1-m).
\]
Here $2(1-m)\le1$ and $2e\le1$. Averaging gives $(2+2e)(1-R)\le1/2$, hence $R\ge3/4+e/6$. By Theorem~\ref{thm:turn} this gives $\eSZK$. Revealing the proof gives the reverse inclusion. The bound $H_y\le1-2e$ implies $m_y\ge1/2+e$ by \eqref{eq:equivocation} applied to a single posterior.

The same estimate for each input and \eqref{eq:recover} give a public surplus of at least $e/6$ even when $e$ depends on the input. For an inverse-polynomial advantage Theorem~\ref{thm:saving} gives the converse and the collapse for MajMajSAT. A saving of $1/q(n)$ in every $H_y$ gives advantage at least $1/(2q(n))$.
\end{proof}

\pagepart
\subsection{A fixed increase and full disclosure}\label{sec:allorfull}

I now prove the equivalence in Section~\ref{sec:strength}. Write $T=\nppp$ and $U=\eSZK$. We have
\[
              U\subseteq T,\qquad
              C_2\subseteq T\subseteq C_3 .
\]
A public proof has recovery one. I can ignore an existential witness to get the second counting level into $T$. For the last inclusion give the outer vote a fresh bit. On heads accept automatically. On tails draw the witness uniformly and ask the two-vote question. The resulting probability exceeds $1/2$ exactly when a good witness exists, even if there is just one.

By Theorem~\ref{thm:turn} a fixed positive improvement for every language in $T$ is equivalent to $T=U$. Any such improvement gives the public class, and a public proof gives full recovery.

Suppose $T=U$. By \eqref{eq:publicchain},
\[
       C_2\subseteq U\subseteq\AM\subseteq\PH\subseteq\mathsf P^{\PP}.
\]
Apply the substitution of Section~\ref{sec:counttower} with $U$ in place of $\AM$. It puts every $C_j$ in $U$. Conversely $U\subseteq C_3$. Thus $\CH=U$. If I start with $\CH=U$, then $T\subseteq C_3\subseteq U$ and I again have $T=U$.

\point{What can be shown without a collapse assumption}
The two bounds on the number of possible proofs in Theorem~\ref{thm:turn} hold directly. In Section~\ref{sec:lookups} I show an unconditional difference in the number of entries a verifier must read from a pair of lists when I change what the opponent sees.

\pagepart
\section{One verifier and two scores}\label{sec:threshold}

What can I predict if I draw the opponent's reply at random? I use the question and verdict from Section~\ref{sec:rules} to compare two quantum experiments. Both use the same proof as the game.

\point{How much does a second gate help?}
I keep exactly the same question $Q$ and decision rule $V$. I now draw the reply $a$ and another bit $B$ independently and fairly. I send a predictor the verdict and, on rejection, $B$. On acceptance I send the verdict and $(y,B\oplus a)$. The predictor sees the input and this message. The proof affects prediction only through the message.

Independently I choose the uniform two-bit label $(A,L_0)$ of a target qutrit gate. An auxiliary gate supplies $A\oplus B$. The predictor can call each available gate at most twice, choosing gates classically. After the calls I draw a uniform mask in $\{00,01,10,11\}$. I give the predictor the mask and ask for its inner product modulo two with $(A,L_0)$. I include the zero mask. Sections~\ref{sec:model} and \ref{sec:mask} specify the rotations and circuit.

Let $e_j(S,x)$ be the error of strategy $S$ with $j$ available gates at proof $x$, averaged over the draws and measurement outcomes. For $j=1$ I supply only the target. I keep the message rule fixed. My second score is
\begin{equation}\label{eq:ratiofront}
             E_j=\inf_S\max_x e_j(S,x),\qquad \normerr(V)=E_2/E_1 .
\end{equation}
The two strategies may differ. Within either experiment a strategy must work for every $x$. The denominator is a positive constant. A larger score means less benefit from the auxiliary gate.

\point{Recognition}
Choose $F=v$ or $F=\normerr$. I want one verifier with $F_w\ge c(w)$ on each $w\in L$ and $F_w\le s(w)$ on each $w\notin L$. I can also require these inequalities for both scores on the same verifier. The two scores can differ.

\point{Where recovery enters}
The recovery probability in \eqref{eq:guess} refers to the classical question $Y$, before I construct a prediction experiment. In Theorem~\ref{thm:turn} I require the bound on $v$ and the indicated recovery guarantee. I next describe a family where I can also impose both bounds on $\normerr$.

\pagepart
\section{Keeping exactly two proofs possible}\label{sec:classes}

The labels above Figure~\ref{fig:atlas} apply when the proof is empty. The opponent knows that string with certainty, so recovery is one. Recovery one alone also permits a nonempty proof. I next vary completeness. I also ask what happens if I give away the same amount of information on \emph{every} question.

Call a winning distribution \emph{fair on pairs} if, given any question of positive probability, exactly two distinct proofs are possible and each has conditional probability $1/2$. The pair can depend on the question. I impose this requirement on one winning distribution per member.

\begin{theorem}\label{thm:privacy}
Fix $s=1/3$ and a constant $1/3<c<1$. The classes recognized are
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lccc@{}}
\toprule
Proof & $c<2/3$ & $c=2/3$ & $c>2/3$\\
\midrule
Private & $\PS$ & $\npp$ & $\MA$\\
Private, fair on pairs & $\PS$ & $\npp$ & $\MA$\\
Public & $\eSZK$ & $\eSZK$ & $\MA$\\
Absent & $\SZK$ & $\SZK\cap\PP$ & $\BPP$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:public}\par\smallskip
\small Table~\thetable. One classical question and one reply bit.
\end{center}
Each construction meets the quantum prediction bounds of Section~\ref{sec:threshold} on the same verifier. In the public row the same proof works for both scores. The unrestricted private, public and proof-free rows hold for prediction alone as well.
\end{theorem}

I derive the constant-gap polynomial-space game from Liu's sampler theorem in Section~\ref{sec:liu} \cite{liu}. I give a direct construction here because I need to control what a question tells the opponent about the \emph{entire} proof.

\point{What one reply bit buys at the left endpoint}
Leave the proof empty. At $c=1/3$ I use the same threshold on members and nonmembers. For each question the opponent can choose the worse of the two replies. The resulting minimum is a count divided by a power of two. It can never equal a third, so the comparison still decides a language.

\begin{theorem}\label{thm:emptyedge}
For the classical game without a proof, at $c=s=1/3$ the class is $\PP$ if the decision ignores the reply and $\PP^{\PP}$ if it may depend on the reply. At $c=1$ and $s=1/3$ the class is $\mathsf{coRP}$.
\end{theorem}

\begin{proof}
If I ignore the reply and accept with probability $p$, accepting with probability $(1+3p)/4$ turns $p>1/3$ into a strict majority. In the other direction the test of Section~\ref{sec:pricedvote} moves a strict majority to a third, with ties on the rejecting side.

Now let the decision use the reply. In \eqref{eq:nested} take the length of $x$ to be zero. The conversion to two votes preserves this length. Conversely, the verifier for the two votes uses exactly the supplied $x$ as proof. With a single possible proof any minimizing reply works against the whole proof space. This proves both directions with the tie convention of Section~\ref{sec:normal}.

At $c=1$, every tape on a member must accept both replies. On a nonmember at most a third can accept both. Testing both replies gives the required randomized algorithm. Conversely I can run such an algorithm and ignore the reply.
\end{proof}


\pagepart
\section{Moving the threshold to two thirds}\label{sec:shiftrecovery}

I can also set completeness to $2/3$. The recovery error that uses up the whole gap is now $1/3$. The rule for guessing a proof gives the same upper bound above the threshold. At equality one majority vote suffices.

\begin{theorem}\label{thm:recover}
Fix $c=2/3$ and $s=1/3$. Require on every member a winning distribution with $R(X\mid Y)\ge r$, for a fixed $r\in[0,1]$. The class is
\[
 \begin{cases}
   \npp & r\le2/3,\\
   \eSZK & r>2/3 .
 \end{cases}
\]
The first row holds even if, for that winning distribution, every question of positive probability leaves just two proofs and the conditional probability of the more likely one strictly exceeds $2/3$. Alternatively, in the first row I can leave one proof or a fair pair and obtain the prediction guarantee as well. The second row allows any number of possible proofs.
\end{theorem}

\point{Why a fixed excess matters}
Apply \eqref{eq:recover} to the winning distribution. At $r=2/3+\epsilon$ I have a public proof with completeness at least $1/3+\epsilon$. Soundness stays at $1/3$. Sections~\ref{sec:select} and \ref{sec:announce} put this language in $\eSZK$ and restore completeness to $2/3$ with a public proof. The other direction uses $R=1$.

Thus if I could get any fixed excess over $2/3$ for every language in $\npp$, then $\PH=\AM$ by \eqref{eq:publicchain}. I show how to get a positive excess on \emph{every} member in Sections~\ref{sec:revealpass} and \ref{sec:skew}.

\pagepart
\section{How to leave two complete proofs}\label{sec:completepair}

I start with a polynomial-space computation. Use a public-coin interactive proof with $k$ random moves, perfect completeness and soundness at most $1/2$ \cite{shamir,vadhan}. I pad $k$ to a power of two. On a member fix a deterministic winning strategy. A tape $r=(r_1,\ldots,r_k)$ of verifier moves now specifies the entire transcript $T(r)$. The opposite inference is easy since the transcript contains the tape.

\point{One row of the proof}
You send the transcript and a tag bit $t$. You draw $r$ and $t$ independently and uniformly. I choose a uniform position $j$ and a fresh uniform move $u$ there. Let $r'$ be $r$ with $u$ substituted for $r_j$. Let $h_j$ include the conversation right up to the draw of $r_j$. I toss a fair coin $B$ and ask
\begin{equation}\label{eq:duplex}
\begin{array}{c@{\qquad}cccc}
 & \text{tag} & \text{first tape} & \text{second tape} & \text{test}\\
\midrule
 B=0 & t & r & r' & (j,h_j,r_j)\\
 B=1 & 1-t & r' & r & (j,h_j,u).
\end{array}
\end{equation}
I check the submitted transcript. If it is malformed or rejecting, I disclose $B$ in the test. I can read, copy and edit tapes in polynomial time. I never have to find a prover response to the substituted move.

\point{What the opponent can reconstruct}
If the first tape is the original, the proof is its transcript with the displayed tag. If the second is the original, take its transcript and complement the displayed tag. Knowing your strategy is enough to compute both. Even when $u=r_j$ the tags distinguish the proofs.

Each explanation is equally likely. Swap the two tapes, replace $u$ by $r_j$, complement $t$ and switch $B$. The substitution leaves $h_j$ intact. This probability-preserving involution of the honest draws gives exactly the same question. In particular the test in the last column always uses the first displayed tape.

\pagepart
\subsection{Why a longer proof still leaves one bit}\label{sec:orient}

Now send many rows. I use independent positions and fresh moves, and one value of $B$ throughout. I can switch all the rows at once in \eqref{eq:duplex}. The opponent has two explanations for the \emph{whole} proof. Switching an arbitrary subset would require me to have tossed a different coin for each row.

\point{What happens on a nonmember}
The opponent ignores the tags and both tapes and keeps the last column. Let $U(h)$ be the best chance of acceptance still attainable at history $h$ in the original interaction. On an accepting transcript the total increase at random moves satisfies
\[
 \sum_{j=1}^k \big(U(h_jr_j)-U(h_j)\big)\ge1/2.
\]
The initial value is at most $1/2$, the final value is one and choosing a prover response can only decrease the optimal value. For a fresh move the expected increase is zero at every history.

Score $(j,h,a)$ by $U(ha)-U(h)$. Score disclosures of zero and one by one and zero, respectively. For \emph{every fixed proof}, the mean score in a block of $192k^2$ rows has expectation at least $1/(2k)$ if $B=0$ and zero if $B=1$. Conditional on the bit, the variance is at most $1/(192k^2)$. Guess zero at or above $1/(4k)$ and one below. Chebyshev's inequality gives error at most $1/12$.

I use $2m$ independent blocks conditional on the bit and proof. The opponent returns one majority vote. Equation~\eqref{eq:vote} bounds the error by $2^{-m}$ uniformly in $B$ and the proof. This includes every possible choice of tags and any correlations among submitted transcripts.

\point{What the verifier needs}
The values $U(h)$ occur only in the opponent's calculation. I check the transcripts, construct all the rows and compare one bit. Appendix~\ref{sec:machine} gives the uniform construction of the original interaction. Section~\ref{sec:transcript} develops the last-column test separately.

\pagepart
\subsection{The same guarantee for quantum prediction}\label{sec:fare}

I can ask you to include a witness $i$ at the front of your proof. Fix this witness in the honest strategy. Independently of the transcript test, I run a polynomial-time check of $i$ with pass probability $p_i$. I tell the opponent whether the check passed and \emph{always} send the question in \eqref{eq:duplex} for all rows. On a pass I accept either reply. Otherwise I accept if the reply differs from $B$.

On a member, the witness and canonical padding are the same in both explanations. Disclosing the outcome of the check leaves the pair fair. Any reply rule gives acceptance $(1+p_i)/2$. The prediction score is at least the game value by \eqref{eq:trap}. On nonmembers the predictor can discard all the additional data and use the last-column decoder on a failed check. By \eqref{eq:joint} the two scores satisfy
\[
          v\le\normerr\le \max_i p_i+4096\cdot 2^{-m}.
\]
Choose $m=2j+16$ so the last term is $\Delta=4^{-j}/16$.

\point{Below two thirds}
Use $p_i=(1-4^{-j})/3$ for all witnesses. Choose a fixed $j$ with $(1+p_i)/2\ge c$. Then $p_i+\Delta<1/3$.

\point{At two thirds}
Use the existential majority test for $\npp$ with $j$ random bits and acceptance probability $q_i$ at witness $i$. Section~\ref{sec:critical} gives the fair-coin check
\[
                     p_i=q_i/2+(1-4^{-j})/12 .
\]
A strict majority gives $p_i\ge1/3+\Delta$. Without a strict majority $p_i\le1/3-\Delta$.

\point{Above two thirds}
Amplify the $\MA$ test to $p_i\ge c$ on a good witness and $p_i\le1/4$ on nonmembers. Take $j=0$. All three classes have polynomial-space computations. The unrestricted upper bounds apply to the very same games. This proves the second row of Table~\ref{tab:public}.

\pagepart
\subsection{Revealing the proof when the answer cannot matter}\label{sec:revealpass}

I will need a single verifier at $2/3$ with recovery at least $2/3$. Here is a way to get it that works for the prediction problem as well.

\begin{theorem}\label{thm:revealpass}
For every language in $\npp$ I can choose a verification game and a polynomial-time unary function $j(w)$ with the following properties. On a member one proof distribution gives both acceptance and recovery at least
\[
                      b(w)=\frac23+\frac{4^{-j(w)}}{32}.
\]
Every question of positive probability identifies the proof or leaves two equally likely proofs. The corresponding prediction score is also at least $b(w)$. On nonmembers the two scores are at most $1/3$.
\end{theorem}

\begin{proof}
On a pass in the construction of Section~\ref{sec:fare}, send the proof. On a failure send just the question in \eqref{eq:duplex}. Include a flag to distinguish the two cases. I can compute both possible verdicts on a tape. If both replies win, I can reveal the entire proof without changing the payoff of that row. On the remaining rows the opponent has exactly the original information.

Choose the majority witness $i$ and the winning transcript distribution independently of the check. On a pass the opponent always recovers the proof. On a failure either explanation has conditional probability $1/2$. My acceptance and the recovery probability are both
\[
              p_i+(1-p_i)/2=(1+p_i)/2\ge b(w).
\]
The bound for prediction on a member follows from \eqref{eq:trap}. On a nonmember the old reply rule ignores the proof. The predictor can also ignore the extra field. This gives the same two upper bounds as before.
\end{proof}

This construction changes the question. In the next construction I keep two distinct possibilities on \emph{every} question and make their probabilities unequal.

\pagepart
\section{How to show which proof is more likely}\label{sec:skew}

I change the classical game at $c=2/3$. Keep the majority witness, the check with pass probability $p_i$ and the same two explanations for every question. I keep the result of the check to myself. I choose the order of the tapes as follows.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Check & Position of the original & When I accept\\
\midrule
Pass & First & Always\\
Fail & First or second, fairly & Wrong guess of position\\
\bottomrule
\end{tabular}
\end{center}

Write $F_0$ and $F_1$ for the questions at the two positions. On a member they have the same law by the involution in Section~\ref{sec:completepair}. Each question $y$ specifies two distinct complete proofs $x_0(y),x_1(y)$, one per position. Consequently, for every $y$ of positive probability,
\begin{align*}
 \Prob\{X=x_0(y)\mid Y=y\}&=p_i+(1-p_i)/2,\\
 \Prob\{X=x_1(y)\mid Y=y\}&=(1-p_i)/2 .
\end{align*}
Even after seeing $y$, the opponent's best guess is that the first tape in every row was original. The opponent can name the whole proof with probability
\[
                 (1+p_i)/2\ \ge\ 2/3+4^{-j}/32 .
\]
The second explanation still has positive probability since $p_i<1$. The transcript test on a failed check still hides the order perfectly. Thus my acceptance probability against \emph{every} reply is also $(1+p_i)/2$.

On a nonmember the last-column decoder works whenever I use its answer. Acceptance is at most $p_i+2^{-m}\le1/3$. This proves the remaining inclusion in Theorem~\ref{thm:recover}. The excess in the display can decrease exponentially with the number of random bits. The proof of \eqref{eq:recover} needs a fixed excess to give a constant public gap.

\pagepart
\section{What a public proof can certify}\label{sec:public}

I can show the opponent the proof by putting it at the front of my question. That gives me a private verifier whose honest prover need never randomize. Conversely, if the honest prover can choose a single proof on every member, I can show the proof to the opponent. On a member the opponent could already deduce the proof from its distribution. On a nonmember the old reply rule still works. Thus the public row of Table~\ref{tab:public} also describes the private game with a deterministic honest prover.

\point{The order of the choices}
Write $V_x$ for the verifier with the proof fixed to $x$. The public score is
\[
                 v_{\rm pub}(V)=\max_x v(V_x).
\]
For each input the opponent can use a separate best reply rule for every proof. For quantum prediction I likewise take $\max_x\normerr(V_x)$. The predictor knows $x$ before making any calls. On a member I require a common $x$ when I ask for both scores.

\point{A pair of samplers}
For $b=0,1$ let $P_b$ be the law of the message from Section~\ref{sec:threshold} conditional on $B=b$, with the input and $x$ fixed. Write $d$ for total variation. I get the identity
\begin{equation}\label{eq:publicsd}
                 v(V_x)=1-d(P_0,P_1).
\end{equation}
On rejection the message gives away $B$. On acceptance it gives $y$ and $B\oplus a$. The latter bit is uniform and independent of $(y,a)$ conditional on acceptance. Guessing $B$ amounts to guessing $a$. A wrong guess on acceptance occurs precisely when the simulated answer passed and the guess of $a$ differed from it. For any rule guessing $a$ from $y$, flip its answer to get a reply rule in the game. Its acceptance probability is twice the guessing error, since the simulated answer was uniform. The best error for guessing $B$ is $(1-d)/2$.

Consequently a public proof at the standard bounds selects two laws at distance at most $1/3$ on a member. On a nonmember every proof gives distance at least $2/3$. Sahai and Vadhan \cite{sv} put this promise in $\SZK$ in either orientation. Thus the game is in $\eSZK$.

\pagepart
\subsection{The upper bound with a witness}\label{sec:select}

\point{All constant gaps}
For the public game at bounds $c>s$ I need to distinguish distance at most $1-c$ from distance at least $1-s$. Take rational thresholds strictly inside this interval. Hu and Liu \cite[Theorem~4.5]{hl} put this statistical difference problem in $\SZK$. I use closure under complement to put the close pairs on the yes side.

I can perform the reduction on the pair $(w,x)$. The sampler runs in time polynomial in $|w|$ since the proof has polynomial length. On a member I use a proof for which the verifier has the required score. On a nonmember the bound holds separately for every proof. This is why the promise on pairs allows the unused proofs on a member to give distances in the gap.

\point{The predictor}
With the proof fixed the predictor faces the experiment with no first message. The comparison procedure of Section~\ref{sec:compress} turns its score into a one-bit game with a constant gap. The table of comparisons depends on the gates and the requested gap alone. I use the same table for every proof and give the comparison verifier $(w,x)$ as input. I can now apply \eqref{eq:publicsd} to that verifier. This proves the same upper bound for prediction.

\point{Where the hierarchy enters}
Suppose a language belongs to $\eSZK$. Merlin first sends $x$. Arthur and Merlin then use the constant-round protocol for the statistical zero knowledge promise on $(w,x)$ \cite{sv}. On a nonmember every first message leads to a no instance. The constant-round theorem of Babai and Moran \cite{bm} gives an Arthur--Merlin protocol. In particular,
\begin{equation}\label{eq:publicchain}
           \eSZK\subseteq\AM\subseteq\PH\subseteq
               \mathsf{P}^{\PP}\subseteq\npp .
\end{equation}
For the second inclusion one can use the second level of the hierarchy. The third is Toda's theorem \cite{toda}. A counting query can be answered by a polynomial number of threshold queries by binary search.

This last containment supplies a second witness. A language with a statistical zero knowledge test after an existential choice also has an existential majority test \cite{lgm,fr}. I use both witnesses at $2/3$.

\pagepart
\subsection{Two choices the prover can make separately}\label{sec:announce}

Take $L\in\eSZK$. On a member choose a witness $x$ giving a yes instance of the promise. From \eqref{eq:publicchain} I can also choose a witness $i$ on which a strict majority of the tapes of a polynomial-time test accept. I ask for $(i,x)$. I never check that the two witnesses describe the same computation.

Let $q_i$ be the probability of acceptance on the $k$-bit majority tape. Section~\ref{sec:critical} supplies a fair-coin test with probability
\[
       p_i=q_i/2+(1-4^{-k})/12,\qquad
       \Delta=4^{-k}/16,\qquad \eta=2^{-2k-16}.
\]
On a member I can get $p_i\ge1/3+\Delta$. On a nonmember every $i$ gives $p_i\le1/3-\Delta$.

\point{How I use the other witness}
Apply statistical difference completeness, complementation and polarization \cite{sv} on $(w,x)$. I get two samplers at distance at most $\eta$ for a yes instance and at least $1-\eta$ for a no instance. With probability $p_i$ I ask a distinguished question and accept either answer. Otherwise I pick a sampler by a fair bit, send the sample, ask for the bit and accept a wrong guess.

On a member the selected pair gives
\[
       \normerr(V_{i,x})\ \ge\ v(V_{i,x})
                    \ \ge\ p_i+(1-p_i)(1-\eta)/2\ \ge\ 2/3 .
\]
On a nonmember every pair gives the lower pass probability and two far distributions. The best guess has mean error at most $\eta/2$ and error at most $\eta$ on each bit. By \eqref{eq:joint},
\[
       v(V_{i,x})\ \le\ \normerr(V_{i,x})
                    \ \le\ p_i+4096\eta\ \le\ 1/3 .
\]
The guess may depend on $x$. I have proved the middle public entry and can use the same verifier for lower completeness. Below $2/3$ the constant pass probability of Section~\ref{sec:solo} also works without the majority witness.

Above $2/3$ the test of both answers in Section~\ref{sec:abovethird} gives an $\MA$ verifier for either score. Merlin sends the public proof and Arthur estimates the frequency of tapes accepting both replies. An amplified $\MA$ verifier can ignore the reply. The two other rows of Table~\ref{tab:public} are Theorem~\ref{thm:threshold}.

\pagepart
\section{Combining two verifiers}\label{sec:factorproof}

Fix $1/3<c<1$, $0\le r\le1$ and suppose $L\in\mathcal V(c)\cap\mathcal U(c+r-1)$. The three earlier classifications already suffice to prove Theorem~\ref{thm:factor} for constants.

\begin{itemize}
\item When $c<2/3$ the private test puts $L$ in $\PS$. If $c+r<4/3$ this suffices. At equality I also have a public test exact at a third. If $c+r>4/3$ I have a public test with a constant gap. These are precisely the three constructions in Theorem~\ref{thm:turn}.
\item At $c=2/3$ the private test gives $\npp$. The skew pair of Section~\ref{sec:skew} suffices for $r\le2/3$. For $r>2/3$ I can use the constant gap of the public test to obtain the public class and reach $2/3$ with full disclosure.
\item For $c>2/3$ the private test gives $\MA$, for which I can show the entire proof by Table~\ref{tab:public}.
\end{itemize}

\point{Reading the boundary in Figure~\ref{fig:atlas}}
On the green line the acceptance gap $c-1/3$ equals the allowed guessing error $1-r$. The class is $\nppp$ for $1/3<c<2/3$. The copper segment includes $(2/3,2/3)$ and gives $\npp$. The dotted segment above it belongs to $\eSZK$. The theorem excludes $c=1/3$ and $c=1$.

\point{How close to the black point?}
The figure gives fixed targets for a language. I can also plot the acceptance $a$ and recovery $R$ of one distribution on one input. Measure both gains from the black point $(7/12,3/4)$. In case 2 of Theorem~\ref{thm:tail}, fix a sound verifier and a positive polynomial $q$. By \eqref{eq:sumroom}, eventually every winning distribution with $H<1/2$ satisfies
\begin{equation}\label{eq:atblack}
 u=a-7/12\ge0,\qquad v=R-3/4>0,\qquad u+v<\frac{1}{2q(n_i)}.
\end{equation}
Thus the points lie in a shrinking triangle just above and to the right of the black point. The edge $u=0$ is allowed. For any language in $\nppp$ satisfying case 2, a single verifier reaches the interior on every sufficiently late output, even with every proof possible after every question.


\pagepart
\subsection{Choosing the requirements after the verifier}\label{sec:independent}

The proof for constants lets me change the verifier when I change $c$ or $r$. I now choose one verifier before I know either number.

\begin{theorem}\label{thm:uniformtwo}
Let $L\in\PS$. Give me two verifiers $V$ and $U$, each with soundness $1/3$ outside $L$. I can choose a third verifier $W$ with the same soundness satisfying the following condition on every $w\in L$.

Choose any $1/3\le c\le2/3$ and $0\le r\le1$ with $c+r\le4/3$. Suppose
\[
              v(V)\ge c,\qquad v_{\rm pub}(U)\ge c+r-1 .
\]
Then one distribution on proofs for $W$ gives acceptance at least $c$ and recovery at least $r$.
\end{theorem}

I can equivalently ask of $U$ that the sum of acceptance and recovery reach $c+r$, by \eqref{eq:jointscore}. The distributions used by $V$ and $U$ can be chosen independently.

\point{An application}
Suppose I already have a verifier $V$ with acceptance at least $1/2$ throughout $L$. On some members there is a proof distribution giving acceptance $2/3$. On others there is a distribution for which acceptance and recovery add up to at least $4/3$. These sets may overlap. Use $U=V$. On any member in both sets, $W$ admits a single distribution with both acceptance and recovery at least $2/3$. I can use $c=1/2$ and $r=5/6$ on a member of the second set alone. I can keep acceptance $1/2$ throughout $L$.

\point{Input-dependent requirements}
Suppose $c(w)$ is bounded below by some constant greater than $1/3$ and all the targets lie in the range of the theorem. The private test then implies $L\in\PS$ by Table~\ref{tab:public}. It follows that \eqref{eq:factor} holds for these functions as well. Neither target function has to be computable.

\pagepart
\subsection{The two sets of inputs}\label{sec:twocovers}

Put $\lambda_i=2/3-4^{-i}/6$. This is $c_i$ in Section~\ref{sec:tapes}. For a language $A$ to cover a score $f$ on $L$ will mean
\begin{equation}\label{eq:twoindices}
       \{w\in L:f(w)>\lambda_{p(|w|)}\}\subseteq A\subseteq L
\end{equation}
for some nonnegative integer polynomial $p$. Any polynomial-time unary bound in place of $p$ gives the same condition, since I can increase the bound to a polynomial.

\begin{corollary}\label{thm:twocovers}
Suppose $1/2\le c(w)\le2/3$, $0\le r(w)\le1$ and $c(w)+r(w)\le4/3$. A single verifier can meet these bounds precisely when all three conditions hold.
\begin{enumerate}
\item $L\in\PS$.
\item Some $S\in\npp$ covers $c$ on $L$.
\item Some $T\in\nppp$ covers $c+r-2/3$ on $L$.
\end{enumerate}
\end{corollary}

The subtraction of $2/3$ just puts the two comparisons on the same scale. Membership in $S$ is required when acceptance approaches $2/3$ too closely for the finite tape bound. Membership in $T$ is required when the sum approaches $4/3$ that closely.

\point{Extracting the sets}
For $V$, use the language $S$ of inputs with a proof on which both replies accept on more than a third of the tapes. It belongs to $\npp$. Soundness excludes nonmembers. On inputs outside $S$, \eqref{eq:paircoin} gives $v(V)\le\lambda_i$ for $i$ the tape length of $V$.

For $U$ use $T=\{w:v_{\rm pub}(U)\ge1/3\}$. The double majority test places $T$ in $\nppp$. As a public score cannot equal $1/3$, soundness again excludes nonmembers. Off $T$ a tape of length $k$ gives
\[
          v_{\rm pub}(U)\le1/3-1/(3\cdot2^k).
\]
Consequently $c+r-2/3\le\lambda_{k+1}$ whenever the two bounds of Theorem~\ref{thm:uniformtwo} hold there. For necessity in the corollary use the original verifier in both roles and apply \eqref{eq:recover}.

\pagepart
\subsection{Three choices of proof}\label{sec:threechoices}

I prove the two sufficiency assertions together. In Theorem~\ref{thm:uniformtwo} take the $S$ and $T$ I just extracted. In Corollary~\ref{thm:twocovers} take the two given languages. Let $i$ and $m$ be the respective indices in \eqref{eq:twoindices}, evaluated on my input.

For $S$ take the verifier of Section~\ref{sec:skew}. For a polynomial-time unary parameter $k$ its honest strategy gives both acceptance and recovery at least $2/3+4^{-k}/32$ on members of $S$. Set
\[
       j=i+m+k+2,\qquad b=(1-4^{-(j+1)})/3 .
\]
Then $2b=\lambda_j$.

\point{First choice}
If $c>\lambda_j$ the input must be in $S$. The verifier for $S$ works since
\[
            r\le4/3-c<2/3+4^{-j}/6\le2/3+4^{-k}/32 .
\]

\point{Second choice}
Suppose $c\le\lambda_j$ and $w\in T$. Use \eqref{eq:line} for $T$ with $j+1$ digits. My available increase over $1/3$ is $b$. Since $c\le2b\le1/3+b$, I can reach $c$ and retain recovery $4/3-c$.

\point{Third choice}
Suppose $c\le\lambda_j$ and $w\notin T$. I have
\[
        c+r\le2/3+\lambda_m\le2/3+2b\le1+b.
\]
Use the polynomial-space test for $L$. In the construction of Section~\ref{sec:calibrated} replace the exact public test by one that accepts either reply with probability $b$, using a fresh string of $j+1$ digits. Use $B_{2(j+1)}$ for the private test. Soundness still holds. Indeed the public deficit $4^{-(j+1)}/3$ is at least $2\Delta_{j+1}$ in the calculation of Section~\ref{sec:allgaps}.

\pagepart
\subsection{The last choice and the common verifier}\label{sec:commonchoice}

In the last construction my acceptance probability with the first bit of the proof set to zero is $b$. With the bit set to one it is at least
\[
             b+4^{-(j+1)}b+2b/2\ge2b .
\]
Send a one with probability $(c-b)/b$, which lies in $[0,1]$. This gives
\[
            a(\mu)\ge c,\qquad R(X\mid Y)=1+b-c\ge r.
\]

\point{What the verifier knows}
You send a tag specifying a test, followed by a proof field for each test. You fill the unused fields with zeros. I identify the test in my question and run it on the corresponding proof field. I can implement the three choices as two successive binary choices, with no unused outcome. The tape and proof lengths for each test are known from the input.

On a member you fix the tag. Knowing that tag and the unused fields lets the opponent reconstruct your whole proof exactly as often as the proof in the selected test. On a nonmember of $L$ the input is outside both $S$ and $T$. The opponent can draw the three reply rules independently and use the one selected by the question. This works against all proofs, including those with arbitrary strings in the unused fields.

All three tests were specified before I used either $c$ or $r$. This proves Theorem~\ref{thm:uniformtwo} and Corollary~\ref{thm:twocovers}.

\point{Where the two counts differ}
At $c=2/3$ the set $S$ has to include every member. At $c+r=4/3$ the same is true of $T$. A single majority after an existential choice suffices to test the first event. Testing whether a public proof survives the best reply uses the second majority in \eqref{eq:nested}.

\pagepart
\section{The order of the choices}\label{sec:commitproof}

I can now prove Table~\ref{tab:commit}. Suppose the verifier and the proof distribution on a member are fixed. The acceptance and recovery probabilities are just two numbers. They meet every pair in a nonempty set $T$ exactly when they meet the two requirements
\begin{equation}\label{eq:corner}
           a(\mu)\ge \sup_{(c,r)\in T} c,\qquad
           R_\mu\ge \sup_{(c,r)\in T} r .
\end{equation}
The two suprema can come from opposite ends of the set. For example, the supremum of $c+r$ in \eqref{eq:openregion} is $4/3$. The sum of the two suprema is $5/3$.

\point{Both targets specified}
For each pair I can choose my verifier afresh. Every pair gives the first row of \eqref{eq:rate}.

\point{Only acceptance specified}
At any given $c$ I have to allow recovery arbitrarily close to $4/3-c$. By \eqref{eq:corner} I need the middle row of \eqref{eq:rate}. This holds for every admissible $c$.

\point{Only recovery specified}
At $r=2/3$ I have to reach $c=2/3$, giving the $\npp$ upper bound. Conversely take any language in $\npp$. The verifier from Theorem~\ref{thm:revealpass} has value at least $2/3$ and, by \eqref{eq:recover}, public score at least $1/3$ on members. Use it for both tests of Theorem~\ref{thm:uniformtwo}. I get one replacement verifier. For each $r$ choose one distribution per member at
\[
                     c_r=\min\{2/3,4/3-r\}.
\]
It works at every admissible $c$ with that $r$.

\point{Neither specified}
Now I need $c=2/3$ and $r=1$ together. Equation~\eqref{eq:recover} and the public classification in Sections~\ref{sec:select} and \ref{sec:announce} give $\eSZK$.

\pagepart
\subsection{One bit to the prover}\label{sec:targetbit}

If I choose the verifier first and you choose your distribution last, the replacement verifier just constructed still suffices for $\npp$. To see the converse, suppose I have one verifier for every pair in \eqref{eq:openregion}. Fix a member and set $r=0$. I can get arbitrarily close to $2/3$ in acceptance with this verifier. The game is finite on the input, so its maximum in \eqref{eq:v} is at least $2/3$. Theorem~\ref{thm:threshold} gives $\npp$. This finishes Theorem~\ref{thm:commit}.

\point{Two particular pairs}
Return to the smaller experiment in Section~\ref{sec:whenknown}. If one distribution works for both pairs I need acceptance at least $5/8$ and recovery at least $7/8$. Their sum is $3/2$. The last row of \eqref{eq:rate} gives $\eSZK$.

Suppose instead that I tell you which pair I want before you sample the proof. Take the last construction of Section~\ref{sec:threechoices} with two base-four digits. In the notation of Section~\ref{sec:commonchoice}, $b=5/16$. If you send a one as the first bit of the proof with probability $q$, I get
\[
               a(\mu)\ge b(1+q),\qquad R=1-bq .
\]
The same verifier works in both rows.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Requested $(c,r)$ & $q$ & Guaranteed $(a,R)$\\
\midrule
$(5/8,5/8)$ & $1$ & $(5/8,11/16)$\\
$(3/8,7/8)$ & $1/5$ & $(3/8,15/16)$\\
\bottomrule
\end{tabular}
\end{center}
This construction works for every language in $\PS$. Either target by itself gives the matching upper bound. My verifier sees your proof, including its first bit. I never give my program a separate bit specifying which of the two rows to check.

\pagepart
\section{One classical lookup}\label{sec:lookups}

Two lists each contain $N=2^n$ distinct labels from an alphabet of size $2N$. The sets are equal or disjoint \cite{seteq}. Both players see both lists. I want to accept disjointness. I count the worst-case number $q$ of classical lookups, including any I use to generate the question. My other computations are free.

\begin{theorem}\label{thm:spot}
At completeness $2/3$ and soundness $1/3$ the costs are as follows for $m=O((n+1)^2)$ proof bits, allowing a sufficiently large constant.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lr@{}}
\toprule
Proof & Classical lookups\\
\midrule
Private, fair on pairs & Exactly one\\
Public & $\Theta(n)$\\
Absent & $\Theta(n)$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:reveal}\par\smallskip
\small Table~\thetable. The one-lookup address is independent of the reply.
\end{center}
The private protocol uses $m<33000(n+1)^2$ bits. Every public protocol with $m\ge1$ satisfies
\[
               n\le10q+\lfloor\log_2 m\rfloor+21 .
\]
With no proof $n\le6q+8$ and $n+17$ lookups suffice.
\end{theorem}

With a quantum question one coherent lookup suffices without a proof (Section~\ref{sec:coherent}). The quantum prediction experiment charges classical lookups to prepare the message. The two lower bounds extend to $\max_x\normerr(V_x)$ for public prediction and $\normerr$ without a proof. With a shorter private proof, $m<257(n+17)(n+34)$, two lookups suffice for the game and seventeen suffice for both scores on one verifier. At $3/4$ versus $1/3$, either score requires $N<576q^2(m+1)$ even with a private proof.

Section~\ref{sec:pinpublic} proves the public bound. Theorem~\ref{thm:lists} gives the proof-free bounds and the estimate at $3/4$.

\pagepart
\subsection{Which address to check}\label{sec:singleaddress}

Fix a table of blocks of labels before seeing the lists. You tell me which block to use and where I can find each of its labels. I select one address. Most of the time I want the lookup to confirm your claim. Occasionally I check for a duplicate in the opposite list.

\point{The table}
Use the parameters
\[
  L=4n+100,\qquad k=L+n+1,\qquad \eta=2^{-(L+15)} .
\]
Let $u$ be the least power of two at least $L+18$ and $r=128u$. For each half $A$ of the alphabet write $t_i$ for the fraction of the $r$ positions of block $i$ in $A$. Section~\ref{sec:smallproof} with $\ell=L$ gives $2^{2L+17}$ blocks with
\[
  \Prob_i\{t_i\ge9/16\}\le\eta,\qquad
  \Prob_i\{t_i\le7/16\}\le\eta.
\]
Apply the estimate to the complement for the second inequality.

Include in the index an independent uniform cyclic shift of the alphabet and a second unused shift of the same length. Shift every label in a block by the first shift. For a fixed shift the inverse image of $A$ is another half, so both bounds hold. Every column now has a uniform label. The final index has $2k+17=10n+219$ bits. Each address specifies a list and a position. The proof length is
\[
       10n+219+(n+1)r<33000(n+1)^2 ,
\]
since $r<256(L+18)$.

\point{The lookup}
Put $\epsilon=2^{-(2n+60)}$ and $\delta=2^{-(n+21)}$. With probability $\epsilon$ I read a uniform entry in the list opposite the first claimed address. I require a label different from the first label of the block. Otherwise, with conditional probability $\delta$ I check the first address and with the remaining probability a uniform position in the block. I require the claimed label at the checked address.

\pagepart
\subsection{The chance of naming the submitted block}\label{sec:onetie}

You give me index $i$. I draw an independent uniform index $j$ and a fair bit $B$. I send the opponent $(i,j)$ if $B=0$ and $(j,i)$ if $B=1$. If $i=j$, I instead send the two indices obtained by setting the first bit of $i$ to zero and one, in that order.

The opponent guesses $B$. I reject if the lookup fails. If it passes, I accept either answer with independent probability
\[
                 p=\frac13+\frac1{6\cdot4^{\lceil k/2\rceil}} .
\]
Otherwise I accept a wrong guess. Section~\ref{sec:lists} implements $p$ with fair coins. I send the same kind of question in every case.

\point{On disjoint lists}
Choose $i$ uniformly and give me the unique correct address for each label. The lookup always passes. The ordered pair has the same distribution for both bits. My acceptance probability is $(1+p)/2\ge2/3$.

In addition, given the displayed pair, either index is equally likely to be yours. For $i\ne j$ this follows by switching $i,j$ and complementing $B$. The two repeats producing the same displayed pair have equal probability as well. Since the lists determine all the honest addresses, the two indices identify exactly two proofs.

\point{Counting the information}
The index appears in the proof and determines the remaining bits on a disjoint input. Hence, in bits,
\[
      H(X)=10n+219,\qquad H(X\mid Y)=1,\qquad I(X;Y)=10n+218 .
\]
The opponent learns all but one bit. Every rule for identifying the proof errs with probability at least a half.

Zero lookups are impossible. With no access to the lists, the same proof distribution and response rules give the same payoffs on a disjoint and an equal input. I finish the one-lookup proof by constructing a single randomized reply rule for each equal input.

\pagepart
\subsection{What the first address buys}\label{sec:tilt}

On equal lists let $A$ be the common set of labels. Write $b_i=1$ if the first label of block $i$ belongs to $A$ and zero otherwise. The opponent can compute
\[
                    \theta_i=\delta b_i+(1-\delta)t_i
\]
for every block before seeing the pair. Every column is uniform, so $\E_i\theta_i=1/2$. I want each $\theta_i$ to differ from this mean.

\point{A gap on every block}
If $t_i=1/2$, the first label moves $\theta_i$ by exactly $\delta/2$. Otherwise $|t_i-1/2|\ge1/(2r)$ since $rt_i$ is integral. The shift has size at most $\delta$ and $r\delta\le1/4$ by the choice of $r$. Thus
\begin{equation}\label{eq:onemargin}
                      |\theta_i-1/2|\ge\delta/2 .
\end{equation}

\point{Two bounds on the chance of passing}
Fix any proof with index $i$ and write $a$ for its probability of passing the lookup. A correct address must name a label in $A$, so
\[
                         a\le\theta_i+\epsilon .
\]
If $b_i=1$, the opposite list contains the first label exactly once. I reject with probability at least $\epsilon/N$. If $b_i=0$, then $\theta_i\le1-\delta$. In both cases
\[
                    a\le1-\min(\epsilon/N,\delta-\epsilon)
                      \le1-2^{-L}.
\]

The second bound will suffice on blocks for which the opponent can guess the bit almost perfectly. I use the first bound near the mean, where even an arbitrarily small excess over $1/3$ would spoil soundness. The point of giving the first address more weight is that squaring the gap in \eqref{eq:onemargin} still leaves room to pay for all three errors in the next calculation.

\pagepart
\subsection{The opponent's choice on equal lists}\label{sec:onerule}

Call an index high if $\theta_i>5/8$. When exactly one displayed index is high, guess it came from the proof. When both are high, choose fairly. Otherwise, on seeing $(i,j)$, guess $B=1$ with probability
\[
              D(i,j)=1/2+2\big(\max(3/8,\theta_j)-\max(3/8,\theta_i)\big).
\]
The two maxima differ by at most $1/4$. In all cases the resulting probabilities satisfy $D(i,j)+D(j,i)=1$. For a submitted $i$ the error is $e_i=\E_jD(i,j)$. A repeat still has error $1/2=D(i,i)$ because its display is independent of $B$. The acceptance probability is $a[p+(1-p)e_i]$.

\point{A high submitted index}
An error requires a high $j$, hence $t_j\ge9/16$ since $\delta\le1/16$. Thus $e_i\le\eta$ and
\[
       a[p+(1-p)e_i]\le(1-2^{-L})(1/3+2^{-L}/6+\eta)\le1/3 .
\]

\point{Every other submitted index}
For $7/16<t_j<9/16$ we have $3/8\le\theta_j\le5/8$. The formula gives $D(i,j)\le1/2+2(\theta_j-\theta_i)$. Outside that range adding four to the right suffices. Each tail has probability at most $\eta$. Averaging gives $e_i\le3/2-2\theta_i+8\eta$. Consequently
\begin{align*}
 a[p+(1-p)e_i]
 &\le\theta_i[1/3+(2/3)(3/2-2\theta_i)]+\epsilon+2^{-L}+8\eta\\
 &=1/3-(4/3)(\theta_i-1/2)^2+\epsilon+2^{-L}+8\eta\ \le\ 1/3 .
\end{align*}
I used $a,e_i\le1$, $2^{-L}\le\epsilon$, $8\eta\le2^{-L}$, $30\epsilon\le\delta^2$ and \eqref{eq:onemargin}. One rule works for every proof, completing the private part of Theorem~\ref{thm:spot}.

\pagepart
\subsection{A shorter proof with two lookups}\label{sec:spots}

The proof gives me a block of labels and tells me where each label occurs. On disjoint lists every label has exactly one address. On equal lists half the labels are missing. The opponent knows which half.

Set $\ell=n+16$ and take $u$ to be the smallest power of two at least $\ell+18$. I fix a table of $K=2^{2n+49}$ blocks, each containing $128u$ labels. I want the following property. For every set of $N$ labels, a uniform block has at least $72u$ entries in the set with probability at most $\eta=2^{-\ell-15}$. Repetitions count. I construct one such table in Section~\ref{sec:smallproof}.

\point{The proof}
The prover sends a block index $i$ and one address for every label in that block. The number of bits is
\[
         2n+49+128u(n+1)<257(n+17)(n+34).
\]

\point{The lookups}
I toss sixteen coins. On all heads I read one independent uniform entry from each list. The test passes if the two labels differ. On any other sequence I choose two independent uniform positions in the submitted block. I read the two claimed addresses and check both labels. I choose my two addresses before reading either one.

\point{The question}
Independently of the lookups, with probability
\[
              p=\frac13+\frac1{6\cdot4^{\lceil\ell/2\rceil}}
\]
I ask a distinguished question and accept either reply. Section~\ref{sec:lists} gives the fair coins for $p$. Otherwise I toss a fair bit $H$. If $H=0$ I send $i$. If $H=1$ I send a fresh uniform index. The opponent guesses $H$. I accept a wrong guess. In all cases a failed lookup test overrides the decision and I reject.

\point{Disjoint lists}
Choose $i$ uniformly and give all the right addresses. Both tests pass. The index tells the opponent nothing about $H$, so I accept with probability $p+(1-p)/2\ge2/3$.

\pagepart
\subsection{One reply rule against every proof}\label{sec:spotproof}

On equal lists let $A$ be the common set. Given an index, the opponent answers zero if at least $72u$ entries of the indicated block belong to $A$ and one otherwise. The distinguished question can be answered either way.

Fix any proof. Let $\theta$ be the fraction of claims in the proof that give the right address, meaning that a lookup at the supplied address returns the stated label. For $k$ independently checked positions the probability of passing the lookup test is
\begin{equation}\label{eq:checkprob}
     a_k=2^{-16}(1-1/N)+(1-2^{-16})\theta^k .
\end{equation}
I use $k=2$ in the game. The first term accounts for the all-heads outcome. In particular $a_k\le1-2^{-\ell}$.

\point{If the submitted block gets answer zero}
The opponent always answers correctly when $H=0$ and errs with probability at most $\eta$ when $H=1$. A stronger estimate than I need for the game is
\begin{equation}\label{eq:spot}
        a_k\,(p+4096\eta)
        \le p(1-2^{-\ell})+4096\eta
        \le \frac13-\frac{1}{6\cdot2^\ell}+\frac{1}{8\cdot2^\ell}<\frac13 .
\end{equation}
Here $p\le1/3+1/(6\cdot2^\ell)$. I use the factor $4096$ for prediction.

\point{If the submitted block gets answer one}
Every correct claim names a label in $A$, so $\theta<9/16$. Regardless of the reply the probability of accepting is at most
\[
             a_2\le 2^{-16}+(9/16)^2<1/3 .
\]
The two cases exhaust the proofs. I used the same reply rule in both, so a distribution on false claims cannot do better.

\point{Why compare the two lists at all?}
I need a little room even when every claim is correct. The comparison catches a match with probability $1/N$ on equal lists. On disjoint lists it never catches one.

\pagepart
\subsection{One table for all sets}\label{sec:smallproof}

For any $\ell\ge n$ take $u\ge\ell+18$ as above and $K=2^{2\ell+17}$. Fix a set $A$ of $N$ labels. Draw $128u$ labels independently and uniformly from the alphabet. Call the block bad for $A$ if it has at least $72u$ entries from $A$. Give each draw weight $9/8$ in $A$ and $7/8$ outside. The product has expectation one. On a bad block the product is at least
\[
                    \big[(9/8)^{72}(7/8)^{56}\big]^u\ge2^u .
\]
Thus the probability $\rho$ of a bad block is at most $2^{-u}$.

Put $L=2^\ell$ and $t=2^{17}L$, so $K=tL$. Draw $K$ blocks independently. If $B_A$ counts the bad ones then
\[
                    \E 2^{B_A}=(1+\rho)^{tL}\le2^L.
\]
Indeed $t\rho\le1/2$ and $(1+\rho)^{-t}\ge(1-\rho)^t\ge1-t\rho$. There are at most $2^{2N}\le2^{2L}$ choices of $A$. Hence I can fix a table with $\sum_A2^{B_A}\le2^{3L}$. Each $B_A$ is at most $3L$. The fraction of bad blocks is at most $3L/K<\eta$ as required.

I choose the table independently of the two input lists. The lookup model allows exhaustive search. The table is large. At $\ell=n+16$ the index takes $2n+49$ bits.

\point{Seventeen lookups for both scores}
Keep the table, the proof and the question. On the branch checking claimed addresses I now check 17 instead of two. Equation~\eqref{eq:trap} gives completeness for prediction from completeness in the game. For soundness use the rule of Section~\ref{sec:spotproof} in the predictor of \eqref{eq:joint}. A failed test reveals $B$ and contributes no error. If the rule errs with probability at most $d$ on each source of indices, the error at this submission is at most $e\,a_{17}(p+4096d)$, where $e$ is the optimal one-gate error. For answer zero use \eqref{eq:spot}. For answer one even $d=1$ gives
\[
               4097\big(2^{-16}+(9/16)^{17}\big)<1/3 .
\]
This single strategy works simultaneously on all submissions.

\pagepart
\subsection{How many coins does the prover need?}\label{sec:book}

I charge the prover for the coins used to choose the proof before I ask a question. My question can disclose information about that choice. For instance, half the time I ask for a guess in Section~\ref{sec:spots}, I send the very index the prover chose.

\begin{theorem}\label{thm:seed}
In the classical game at completeness $2/3$ and soundness $1/3$, suppose the prover can meet completeness by generating an $m$-bit proof from $r$ private fair bits, with $m\ge1$. Then
\begin{equation}\label{eq:seedbits}
              n\le10q+r+\lfloor\log_2 m\rfloor+21 .
\end{equation}
One verifier has $q=1$, $r=10n+219$ and $m<33000(n+1)^2$. Another has $q=2$, $r=2n+49$ and $m<257(n+17)(n+34)$.
\end{theorem}

\point{Put the coins in the verifier}
Have the prover announce the list of $2^r$ possible proofs in seed order. Repeated proofs stay in the list. I choose one entry with my own coins and run the old verifier. On disjoint lists the opponent already knew the distribution. On equal lists the old soundness rule works against every entry. I make just as many lookups. Apply the public bound of Theorem~\ref{thm:spot} with $m2^r$ bits to get \eqref{eq:seedbits}.

\point{What the bound counts}
For constant $q$ and $m$ bounded by a fixed polynomial in $n$, the prover must use at least $n-O(\log n)$ bits. The strategy in Section~\ref{sec:spots} draws one uniform index with $2n+49$ bits. I put no restriction on the randomness of a dishonest prover.

Theorem~\ref{thm:seed} concerns the classical game. In the prediction experiment the input to the message circuit is a fixed submission and the predictor must work for every submission. There I count how many entries the verifier reads to prepare the message.

\pagepart
\section{How much must the question tell the opponent?}\label{sec:info}

In Section~\ref{sec:onetie} you choose a proof with $10n+219$ random bits and the opponent learns $10n+218$ of them in the sense of mutual information. Suppose I try to conceal most of your proof instead. There is a cost to doing that, too.

\begin{theorem}\label{thm:info}
For a polynomial-time classical verifier at any fixed $1/3<c<1$ and $s=1/3$, require on each member $w$ a winning distribution with
\[
                        I(X;Y)=O(\log(|w|+2)).
\]
The class is exactly the public row of Table~\ref{tab:public}. The same holds if I require a winning distribution of polynomial support or one generated with logarithmically many fair coins.
\end{theorem}

I take the constant in the information bound uniformly over members. The distribution and its support can depend on the input. A deterministic choice has zero information and needs no coins. For the other direction the entropy of the proof bounds its mutual information with the question, and the log of the support size bounds the entropy.

\point{Replacing the distribution by a list}
Measure information in nats for the next calculation. Let $K\ge2$ and $M\ge1$ be integers. If $I(X;Y)\le\ln K$, I can choose a list of
\begin{equation}\label{eq:infolist}
                             (M K^M)^2
\end{equation}
proofs, allowing repeats, such that drawing uniformly from the list costs at most $5/M$ in acceptance against \emph{every} reply rule at once. The opponent can see the list. I use the idea of approximating a channel output by a random list of inputs \cite{cuff,cuffhp}. Here I need simultaneous control of two payoffs per output and a bound valid for a single use of an arbitrary finite channel.

\pagepart
\subsection{One list against all replies}\label{sec:infoevery}

Write $F(x,y)=\Prob\{Y=y\mid X=x\}$ for the question channel and $\pi_y=\E_X F(X,y)$. Call $(x,y)$ heavy if $F(x,y)>T\pi_y$, where $T>1$. Ignore outputs of probability zero. The total mass of the heavy pairs satisfies
\begin{equation}\label{eq:heavymass}
       \sum_y\E_X F(X,y)\mathbf1_{\rm heavy}
                     \le (I(X;Y)+1)/\ln T .
\end{equation}
Indeed the heavy terms in the information sum contribute at least their mass times $\ln T$. For all other terms use $a\ln(a/b)\ge-b$ and $\sum_y\pi_y=1$.

For each question and possible answer let
\[
 A_{y,b}(x)=\mathbf1_{\rm light}(x,y)
            \Prob_z\{Q(x,z)=y,\ V(x,z,b)=1\}.
\]
For a list of $l$ independent draws of $X$, let $\widehat A_{y,b}$ denote the empirical mean. Each summand lies in $[0,T\pi_y]$, so
\[
    \E\big|\widehat A_{y,b}-\E_X A_{y,b}(X)\big|
      \le T\pi_y/\sqrt l .
\]
Sum over $y$ and both bits. Fix a list with sum of absolute deviations at most $2T/\sqrt l$. Every deterministic rule selects one entry per question. The full list payoff includes the nonnegative contribution from its heavy pairs. Hence the loss for every rule, and by averaging every randomized rule, is at most
\[
                  \frac{2T}{\sqrt l}+\frac{I(X;Y)+1}{\ln T}.
\]
Put $T=K^M$ and take $l$ from \eqref{eq:infolist}. Since $\ln K\ge\ln 2\ge1/2$, the first term is $2/M$ and the second at most $3/M$. No factor here depends on the number of questions or the number of reply rules.

\pagepart
\subsection{What has to be learned and what has to stay hidden}\label{sec:bothinfo}

Choose $K$ a power of two bounded by a polynomial in the input length, large enough for Theorem~\ref{thm:info}. Choose a fixed power of two $M$ with $5/M<c-1/3$. You can give me the entire list in public. I privately select one entry and use the old verifier. The old soundness rule ignores the list and works for every entry. I have a public proof with a constant gap. Sections~\ref{sec:select} and \ref{sec:announce} restore the original bounds for $c\le2/3$. For $c>2/3$ the private upper bound already gives $\MA$. This proves Theorem~\ref{thm:info}.

\point{On a single pair of lists}
Return to the lookup problem with $c=2/3$, $s=1/3$ and $m\ge1$. Put $M=2^{4q+8}$. Section~\ref{sec:pingap} proves the same public lower bound at the smaller classical completeness $2/3-5/M$.

\begin{theorem}\label{thm:dilemma}
For any positive integer $b$ such that
\[
                    n>18q+37+\lfloor\log_2m\rfloor+2Mb
\]
there are disjoint lists on which \emph{every} winning distribution satisfies both
\[
                 I(X;Y)>b\ \text{bits},\qquad
                 R(X\mid Y)<1-5/M .
\]
\end{theorem}

Otherwise on each disjoint input choose a winning distribution violating one of the bounds. For low information take the list \eqref{eq:infolist} with $K=2^b$. For high recovery use \eqref{eq:recover} to fix one proof and repeat it to the same length. Announce the resulting list in public. Its length in bits is $m(M2^{bM})^2$. The public lower bound now contradicts the displayed hypothesis.

For constant $q$ and polynomial $m$, some disjoint input therefore forces the question to disclose a linear number of bits while leaving a constant probability of guessing the proof incorrectly.

\pagepart
\section{One question and one answer}\label{sec:standardproof}

I use $\mathsf{IP}_{C,S}(1)$ for the following version of a classical interactive proof. On input $w$ the verifier runs in polynomial time, draws an independent fair bit string $z$ and sends $Q(w,z)$ to the prover. The prover returns one bit. The verifier uses $w,z$ and that bit to decide. The prover knows $w$ and the program but sees only the question from the run. On members some reply rule makes the verifier accept with probability at least $C$. On nonmembers every rule gives probability at most $S$. A deterministic reply rule suffices since the objective is linear.

Goldreich, Vadhan and Wigderson \cite{gvw} studied what happens on either side of $S=C/2$. Below half, trying a uniform answer already leaves a constant gap. Above half, every language in statistical zero knowledge has a proof. What if I set the two probabilities to the values normally used for bounded error?

\begin{theorem}\label{thm:standardproof}
\[
                 \mathsf{IP}_{2/3,1/3}(1)=\SZK\cap\PP .
\]
\end{theorem}

\point{Counting tapes}
I try both answers on each tape. Let $u$ be the fraction of tapes on which at least one answer is accepted. If $a$ is the best acceptance probability, then $a\le u\le2a$. The first inequality allows a separate answer for every tape. For the second, a fair answer succeeds at least half the time on any tape counted in $u$. Consequently $u\ge2/3$ on members and $u\le2/3$ on nonmembers.

These inequalities meet at a number that no fair-coin experiment with a bounded number of tosses can realize. I get $u>2/3$ on members and $u<2/3$ on nonmembers. Equivalently, the probability of accepting neither answer lies strictly on the other side of $1/3$. In fact if I run the test for $u$ with probability $3/4$ and reject otherwise, the acceptance probability is $3u/4$. It exceeds a half exactly on members. This puts the language in $\PP$.

\point{Statistical distance}
The $\SZK$ upper bound at these parameters follows already from Goldreich, Vadhan and Wigderson \cite[Sec.~4]{gvw}. I give the reduction next because the same message will be used for quantum prediction.

\pagepart
\subsection{Using the margin of one tape}\label{sec:ordinary}

For $B=0,1$ make a sampler. Run the verifier with a uniform reply $a'$. If the sampled reply $a'$ would pass, emit $B$ with a tag. Otherwise emit the question and $B\oplus a'$ with a different tag. Under a uniform prior on $B$, the best probability of guessing $B$ is $(1+a)/2$. Indeed, by Section~\ref{sec:mask} the least guessing error is half the least acceptance probability for the reversed verdict, namely $(1-a)/2$. Thus the two laws have total variation $a$. This is the statistical difference reduction of \cite{gvw} in the notation of this paper. Apply Sahai and Vadhan \cite{sv} at distances $2/3$ and $1/3$.

\point{Going the other way}
Take $K\in\SZK\cap\PP$ and put $L=\overline K$. I want a game with no private proof that accepts on $L$ against a minimizing opponent. I have samplers close on $L$ and far on $K$, and a strict-majority test for $L$. For the latter I use closure of $\PP$ under complement. Let $q$ be its probability of acceptance using $k$ fair bits. A winning majority has $q\ge1/2+2^{-k}$ when $k\ge1$. I can always add an unused bit.

With probability
\[
       p=q/2+(1-4^{-k})/12
\]
I accept either answer to a distinguished question. Section~\ref{sec:critical} gives the fair-coin experiment for $p$. The remaining question is a sample drawn from one of the two samplers, chosen by a fair bit. I accept an incorrect guess of the sampler. I choose the two distributions with total variation at most $\eta=2^{-2k-16}$ on $L$ and at least $1-\eta$ on $K$.

On $L$ I have $p\ge 1/3+4^{-k}/16$. Every guess is wrong with probability at least $(1-\eta)/2$. On $K$ I have $p\le1/3-4^{-k}/16$ and a guess with error at most $\eta/2$. Hence
\[
  p+(1-p)(1-\eta)/2\ge2/3\quad(w\in L),\qquad
  p+(1-p)\eta/2\le1/3\quad(w\in K).
\]
Reverse the verdict. A prover on $K$ now wants to give a correct guess. The two thresholds are again $2/3$ and $1/3$, which proves Theorem~\ref{thm:standardproof}. Section~\ref{sec:reverse} treats other constants.

\pagepart
\section{Keeping the difference fixed}\label{sec:shiftintro}

What if I lower completeness and soundness by the same amount? On the left I lower both by $1/12$. On the right I raise both by $1/12$. I take the private game and the game with no proof. In all three columns the difference is one third.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccc@{}}
\toprule
Completeness, soundness & $(7/12,1/4)$ & \textcolor{pine}{$\boldsymbol{(2/3,1/3)}$} & $(3/4,5/12)$\\
\midrule
With a proof & $\PS$ & $\npp$ & $\MA$\\
Without a proof & $\SZK$ & $\SZK\cap\PP$ & $\BPP$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:move}\par\smallskip
\small Table~\thetable. Three placements of a gap of one third.
\end{center}

I can also run an ordinary interactive proof with just one prover. The prover sees my question and tries to give an answer I will accept. Complement the language and reverse the verdict. The resulting protocol is the second row, with bounds $(1-s,1-c)$. The middle pair is unchanged.

\point{What changed}
Consider the probability of accepting both answers on a random tape. Call it $p_x$ at proof $x$. On a member I need some $p_x\ge2c-1$, since a uniform answer is accepted with probability at most $(1+p_x)/2$. On a nonmember I need every $p_x\le s$, since the opponent cannot make me reject if both answers pass.

At the middle pair $2c-1=s$. Lower both targets by $\delta$ and the lower bound on $p_x$ falls by $2\delta$ while the upper bound falls by just $\delta$. Raise both and I have a gap I can estimate by sampling. The next theorem quantifies how much latitude I have when I make the change depend on the input.

\pagepart
\section{A gap of one third}\label{sec:motion}

Let $n=|w|$. Take a shift $z=z(w)$, independent of the verifier's tape. Put
\begin{equation}\label{eq:translate}
           c=2/3+z,\qquad s=1/3+z,\qquad t=2c-1 .
\end{equation}
I get two differences
\begin{equation}\label{eq:excess}
                      c-s=1/3,\qquad s-t=-z .
\end{equation}
If a fair reply is accepted at least a fraction $c$ of the time, both replies must pass on at least a fraction $t$ of the tapes. I will use the second difference to find out how much of that count I can afford to lose.

\begin{theorem}\label{thm:motion}
For either score and for both together, the following rules give exactly the classes in Table~\ref{tab:move}.
\begin{enumerate}
\item For constant $-1/3<z<1/3$ use the left, middle or right column according as $z<0$, $z=0$ or $z>0$.
\item If $z=-2^{-h(w)-4}$ and the nonnegative integer $h$ is computable in polynomial time in unary, use the left column.
\item If $|z|\le 2^{-h(w)-4}$ and $h$ eventually exceeds every polynomial in $n$, use the middle column. Here $z$ can be chosen separately on each word.
\end{enumerate}
\end{theorem}

The second row uses statistical zero knowledge, its intersection with unbounded-error probabilistic polynomial time, and bounded-error probabilistic polynomial time.

\point{Two shifts in the same direction}
At length ten the choices $h=n$ and $h=2^n$ subtract $2^{-14}$ and $2^{-1028}$. In both cases $s>t$. The first choice gives the left column and the second gives the middle one.

\point{Prior work}
Liu's sampler theorem \cite{liu} already gives a one-bit game for $\PS$ at a constant gap. See Section~\ref{sec:liu} for the deduction. The middle entry in the second row gives $\mathsf{IP}_{2/3,1/3}(1)=\SZK\cap\PP$ for the one-bit proof of Goldreich, Vadhan and Wigderson \cite{gvw}. I reverse the verdict and complement the language in Section~\ref{sec:reverse}.

\pagepart
\section{Precision as a choice of verifier}\label{sec:sizes}

What happens to the classes in Table~\ref{tab:move} when the bounds vary with input length? I fix the difference between completeness $c$ and soundness $s$ at one third. At input length $n$ put
\[
 f=2^{-(n+4)},\qquad d=2^{-(2^n+4)},\qquad h=\frac{1}{12(n+1)} .
\]
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lcccc@{}}
\toprule
  & $c$ & $s$ & Any fixed $k\ge4$ & \textcolor{pine}{Exact}\\
\midrule
A & $2/3-f$ & $1/3-f$ & $\PS$ & $\PS$\\
B & $2/3+d$ & $1/3+d$ & $\PS$ & $\npp$\\
C & $2/3+h$ & $1/3+h$ & $\PS$ & $\MA$\\
D & $1/3+d$ & $d$ & $\PS$ & $\NP$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:grid}\par\smallskip
\small Table~\thetable. Classes recognized with a private proof. I round $c$ down and $s$ up.
\end{center}

In row D even a thousand binary places allow an acceptance probability on nonmembers of $2^{-1000}$ once $n\ge10$. The exact bound at length ten is $2^{-1028}$. At length eleven it is $2^{-2052}$.

\point{Which difference matters?}
The fourth column gives the class for each $k$ separately. I can make a new choice of verifier every time I increase $k$. In the last column I have to choose one verifier once and for all. I give the precise quantifiers next.

\point{Three successive precisions for a constant pair}
Round $20/27$ down and $11/27$ up to four, five and six binary places. In order I get
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Places & Four & Five & Six\\
\midrule
$(c_k,s_k)$ & $(11/16,7/16)$ & $(23/32,14/32)$ & $(47/64,27/64)$\\
With a private proof & $\PS$ & $\npp$ & $\MA$\\
Without one & $\SZK$ & $\SZK\cap\PP$ & $\BPP$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $2c_k-1$ is below $s_k$, equal to it and above it, respectively. Apply Theorem~\ref{thm:rational}. Only the original pair has gap one third.

\pagepart
\section{Four choices of the bounds}\label{sec:gridintro}

I fix a row of Table~\ref{tab:grid} and a language $L$. Write
\[
 c_k(w)=2^{-k}\lfloor 2^k c(w)\rfloor,\qquad
 s_k(w)=2^{-k}\lceil 2^k s(w)\rceil .
\]
I round only the bounds. The verifier still has its full supply of random bits. Neither player is required to use probabilities on this grid.

\begin{theorem}\label{thm:grid}
With a private proof, Table~\ref{tab:grid} gives exactly the classes for the game, for prediction and for both scores on one verifier. In each row the penultimate column holds for each integer $k\ge4$ separately. The last column holds for the exact pair $(c,s)$ and also if one verifier must work for all $k\ge4$ without receiving $k$.
\end{theorem}

Here $\PS$ denotes polynomial space, $\npp$ denotes nondeterministic polynomial time with a $\PP$ oracle, $\MA$ is Merlin--Arthur and $\NP$ denotes nondeterministic polynomial time. I use existential majority for $\npp$ \cite{lgm,fr}.

\point{Where the quantifiers go}
Write $R(V,L,k)$ if the selected score or scores of verifier $V$ meet $(c_k,s_k)$ on the whole language. The two columns ask for
\[
 \text{fixed precision}\quad\forall k\ge4\ \exists V\ R(V,L,k)
 \qquad
 \text{exact}\quad\exists V\ \forall k\ge4\ R(V,L,k).
\]
For one program and one input the scores are numbers independent of $k$. Taking limits gives the exact inequalities. The converse follows by rounding. The work is to determine which languages satisfy the two statements.

\point{Beyond binary rounding}
I call $(x,y)$ a finite relaxation of $(c,s)$ if $x\le c$, $y\ge s$, both functions take finitely many values and $\sup y<\inf x$. Every such relaxation in any of the four rows gives exactly $\PS$. In particular each binary rounding qualifies. In rows A through D, respectively, I can bound the unrounded ranges apart by
\[
 3/5-1/3,\quad 2/3-2/5,\quad 2/3-5/12,\quad 1/3-1/16.
\]
Each exceeds $2\cdot2^{-4}$. The proof of the finite assertion uses a rule for combining verifiers.

\pagepart
\section{One program for a finite list of requirements}\label{sec:combineintro}

Suppose I want completeness $.8$ on some members and $.7$ on the others. I also want soundness $.4$ on some nonmembers and $.2$ on the others. For $(.8,.2)$ I have to cover only the two groups with the strongest demands. For $(.7,.4)$ I have to cover everybody. The two remaining pairs each cover three groups. What if I have a different verifier for each of these four tasks?

\begin{theorem}\label{thm:assemble}
Let $c,s$ have finite ranges in $[0,1]$ with $\max s<\min c$. Use a private proof. For $u$ in the range of $c$ and $v$ in the range of $s$ put
\[
       Y_u=\{w\in L:c(w)\ge u\},\qquad N_v=\{w\notin L:s(w)\le v\}.
\]
One verifier meets $(c,s)$ for both scores if and only if for each pair $(u,v)$ there is one verifier attaining at least $u$ everywhere on $Y_u$ and at most $v$ everywhere on $N_v$. For each pair I may use either score. I must use the same score on both sets.
\end{theorem}

The program need never compute which group an input belongs to. Even the levels can be arbitrary real numbers. Taking the same verifier for every pair proves necessity. I prove sufficiency in Section~\ref{sec:combineproof}.

\point{Arbitrary ranges}
Suppose $0\le s\le b<a\le c\le1$ with $a,b$ constant. Requiring the two-set condition for all real $u,v$ is equivalent to recognizing $L$ at every finite relaxation, allowing a different verifier for each relaxation. Indeed each relaxation only shrinks the sets for its levels. Conversely for any given $u,v$ I can choose a relaxation with at most two settings on each side,
\[
 x(w)=\begin{cases}\max(a,u)&c(w)\ge u,\\ a&\text{otherwise},\end{cases}
 \qquad
 y(w)=\begin{cases}\min(b,v)&s(w)\le v,\\ b&\text{otherwise}.\end{cases}
\]
The verifier for $(x,y)$ works for $(u,v)$ on the indicated sets. If one verifier works for every finite relaxation, take $u=c(w)$ and $v=s(w)$ for each word in turn. The same verifier meets the exact bounds.

\pagepart
\section{Removing the opponent}\label{sec:universal}

Can I check a proof without asking the opponent a question? I can run the verifier twice on the same tape and try both answers. If I accept both, it doesn't matter which answer I would have received. Does counting tapes like that give me all I need?

Here is the exact test. Let $c,s$ be any two functions on words satisfying
\begin{equation}\label{eq:allbounds}
                    0\le s(w)\le b<a\le c(w)\le1
\end{equation}
for fixed $a,b$. I choose the functions first. They need not be computable. I give neither function to the verifier, the test or the samplers.

\begin{theorem}\label{thm:allbounds}
I can meet $(c,s)$ for the game if and only if I can meet $(c,s)$ for prediction. In either case I can meet the bounds for both on one verifier. The following conditions on $L$ are necessary and sufficient.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Verifier & Class required & Polynomial-time test using fair coins\\
\midrule
With a proof & $\PS$ & Test a private proof and the input\\
Without a proof & $\SZK$ & Test the input alone\\
\bottomrule
\end{tabular}
\end{center}

Let $P(w)$ be the acceptance probability of the test, maximized over proofs if present. For one polynomial $p$ with nonnegative integer coefficients and $n=|w|$ require
\begin{align}
 w\in L&\quad\Longrightarrow\quad P>0\quad\text{and}\quad P\ge 2c-1,\label{eq:allmember}\\
 w\notin L&\quad\Longrightarrow\quad P=0\quad\text{or}\quad P+2^{-p(n)}\le s.\label{eq:alloutside}
\end{align}

Only in the row without a proof, require two polynomial-time samplers $F_0,F_1$ using fair coins on input $w$ whose output laws have total variation at most $1/2$ on members and disjoint supports wherever $P=0$.
\end{theorem}

\point{Why zero is different}
If $P>0$ on a nonmember I have $2^{-p(n)}$ to spend on making the game. If $P=0$ I might have nothing to spend. With a proof I ask for an accepting tape. Without one I use the samplers to make the answer certain on just those inputs where certainty is needed. If the test is always positive I can take identical samplers.

Section~\ref{sec:allread} gives the proof. First I use the test to explain what happens at the middle entry of Table~\ref{tab:move}.

\pagepart
\section{Which inputs have to be right?}\label{sec:wordlaw}

Theorem~\ref{thm:allbounds} asks for a test with a certain acceptance probability. Often I can say exactly which words a counting language must decide correctly instead. I compare $t=2c-1$ and $s$ with a reference probability $r$.

\point{How accurately do I have to know $r$?}
Write $n=|w|$. For some polynomial $g$ require $r,1-r\ge2^{-g(n)}$. For every polynomial $d$ I need a polynomial-time experiment on $w$, using fair coins, with acceptance probability within $2^{-d(n)}$ of $r(w)$. Whenever I use a polynomial as an exponent its coefficients are nonnegative integers. I can equivalently use a nonnegative integer function of $w$ computable in polynomial time in unary, since such a function has a polynomial upper bound.

For $r=1/3$ take $j=d(n)$ independent base-four digits. Pass if the number drawn is smaller than the number written with $j$ ones. The probability is $(1-4^{-j})/3$. This also works with $j=0$.

\begin{theorem}\label{thm:wordlaw}
Suppose constants $b<a$ satisfy $0\le s\le b<a\le c\le1$ on all inputs. Let $t\le r\le s$. Use either score, or require both. A language $L$ admits a verifier for $(c,s)$ exactly when $L$ meets the requirement below and I can choose a single language $A$ as indicated, subject to \eqref{eq:miss} and \eqref{eq:false}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Verifier & Required of $L$ & Choice of $A$\\
\midrule
With the proof & $L\in\PS$ & $A\in\npp$\\
Without the proof & $L\in\SZK$ & $A\in\PP$\\
\bottomrule
\end{tabular}
\end{center}
For one polynomial $p$ with nonnegative integer coefficients, require
\begin{align}
 w\in L\setminus A&\ \Longrightarrow\quad r(w)-t(w)\ge 2^{-p(|w|)},\label{eq:miss}\\
 w\in A\setminus L&\ \Longrightarrow\quad s(w)-r(w)\ge 2^{-p(|w|)}.\label{eq:false}
\end{align}
Neither the verifier nor the algorithm for $A$ gets $c$ or $s$.
\end{theorem}

I have to use the same $A$ at every length. Where $A$ misses a member I need room below $r$. Where $A$ includes a nonmember I need room above $r$. If neither is available then $A=L$.

\point{Crossing the reference}
The same criterion holds if I replace $t\le r\le s$ with
\begin{equation}\label{eq:inward}
  t-r\le 2^{-e(w)},\qquad r-s\le 2^{-e(w)},\qquad s\ge2^{-f(n)}
\end{equation}
for some polynomial $f$ and a nonnegative integer $e$ eventually exceeding every polynomial in $n$. I keep the other hypotheses.

\pagepart
\section{Which inputs can I choose?}\label{sec:pinning}

Suppose I have a $\PS$ computation and a set $S$ of inputs. On $S$ I want the usual bounds $2/3$ and $1/3$. On every other input I am willing to give up a twelfth on each side. I choose $S$ before I choose my verifier. No one gets an oracle for $S$.

\begin{corollary}\label{cor:agreement}
For each $S$ the following table gives necessary and sufficient conditions. In each row $L$ must belong to the indicated class and some $A$ in the last column must satisfy $A\cap S=L\cap S$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Verifier & Language $L$ & Agreement on $S$\\
\midrule
With a proof & $\PS$ & $A\in\npp$\\
Without a proof & $\SZK$ & $A\in\PP$\\
\bottomrule
\end{tabular}
\end{center}
This holds for the game, for prediction and for both on one verifier.
\end{corollary}

Apply Theorem~\ref{thm:wordlaw} with $r=1/3$. Here are the amounts available for each kind of mistake.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Input & $c$ & $s$ & Missed member, $r-(2c-1)$ & False positive, $s-r$\\
\midrule
$w\in S$ & $2/3$ & $1/3$ & 0 & 0\\
$w\notin S$ & $7/12$ & $5/12$ & $1/6$ & $1/12$\\
\bottomrule
\end{tabular}
\end{center}
On $S$ I cannot afford either mistake. Off $S$ the constant $p=4$ works since $2^{-4}\le 1/12$. The same proof lets me choose a set $Y$ for the member bound and a different set $Z$ for the nonmember bound. Then I need
\begin{equation}\label{eq:pin}
                 L\cap Y\subseteq A,\qquad A\cap Z\subseteq L.
\end{equation}

\begin{corollary}\label{cor:pin}
I get the same condition \eqref{eq:pin} if I require $9/16$ on $Y$ and $1/2$ elsewhere, with ceilings $1/8$ on $Z$ and $1/4$ elsewhere. I can even lower $9/16$ by $2^{-2^n-4}$ and raise $1/8$ by $2^{-2^n-3}$.
\end{corollary}
Use $r=1/8$. Each selected allowance is zero and each unselected allowance is $1/8$. After relaxation the selected allowances are $2^{-2^n-3}$. Agreement follows at all sufficiently large lengths, so I can correct the exceptions by a finite table. Conversely a choice of $A$ satisfying \eqref{eq:pin} already suffices for the original bounds.

\pagepart
\section{Two checks on the verifier}\label{sec:both}

I fix the prover's message and run the verifier twice on the same tape, first with answer zero and then with answer one. There are just four things I can see.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Replies accepted & Both accepted & Acceptance with a fair reply\\
\midrule
Neither & 0 & 0\\
Zero only & 0 & $1/2$\\
One only & 0 & $1/2$\\
Both & 1 & 1\\
\bottomrule
\end{tabular}
\end{center}
Write $p_x$ for the mean of the middle column over tapes, $u_x$ for the mean of the last column. Regardless of what I tell the opponent,
\begin{equation}\label{eq:trap}
 \max_x p_x\ \le\ v(V)\ \le\ \normerr(V)\ \le\ \max_x u_x\
     \le\ \frac{1+\max_x p_x}{2}.
\end{equation}
The first bound holds even against an opponent who knows the whole tape. The last is true one tape at a time. For the game alone, $v(V)\le\max_x u_x$ follows by answering with a fair bit. I prove the bounds involving $\normerr$ in Section~\ref{sec:mask}.

\point{What I mean by a randomized proof test}
Give me a private string of polynomial length. On this string and the input I run a polynomial-time test with fresh fair coins. The string is chosen before I toss the coins. Bounds $(r,s)$ mean that some string is accepted with probability at least $r$ on each member, and every string is accepted with probability at most $s$ on each nonmember. There is no opponent.

Take $P=\max_x p_x$. By \eqref{eq:trap}, $P\ge t$ on members and $P\le s$ on nonmembers. At $t=s$ these inequalities permit the same count on a member and a nonmember. To get \eqref{eq:miss} I need a strict inequality with a lower bound on the difference.

\point{The counting class}
Write $\npp$ for nondeterministic polynomial time with a $\PP$ oracle. I will use a private proof followed by a randomized polynomial-time test. On a member some proof is accepted on strictly more than half the tapes. On a nonmember no proof is.
This is existential majority, a presentation of $\npp$ \cite{lgm}. To see why one majority test suffices, guess a nondeterministic accepting path including all answers to the oracle queries. Once guessed, every query on that path is known. Checking the answers is a polynomial-time truth-table reduction to $\mathsf{PP}$, hence in $\mathsf{PP}$ \cite{fr}. Conversely one oracle call checks a majority after the witness has been guessed.


\pagepart
\section{Why the test is necessary}\label{sec:allread}

Fix one score that meets both bounds. With that same score I have completeness at least $a$ and soundness at most $b$. The space algorithm in Section~\ref{sec:space} gives $\PS$ with a proof. The one-bit reduction in Section~\ref{sec:solo} gives $\SZK$ without one.

I now use \eqref{eq:trap} to retain only $\normerr\ge c$ on members and $v\le s$ on nonmembers. These two inequalities suffice to extract the test. Equation~\eqref{eq:overlap} shows why I needed the original hypothesis for the class requirement.

I take the corrected test in Section~\ref{sec:readrule} with a proof or Section~\ref{sec:coinproof} without one. On members \eqref{eq:liftcount} gives $P\ge2c-1$. To check positivity I look for two records with the same question, one accepting zero and the other accepting one. A positive score forces such records by Theorem~\ref{thm:positive}.

\point{With a proof}
If either record accepts both replies, some proof has positive probability of passing both checks. The corrected test can choose that proof twice. Otherwise the two records give the event $E$ in Section~\ref{sec:readrule}, which also makes the test positive. Conversely an accepting trial supplies one of these two possibilities. With $k$ coins in the verifier I get $P+2^{-3k-6}\le s$ whenever a nonmember has $P>0$, by \eqref{eq:stricterror}.

\point{Without a proof}
Write $d=2^{-k}$, $\eta=d^2/16$ and $\lambda=d^4/32$. Write $p_0$ for the probability of passing both checks. The test \eqref{eq:coinproof} draws its own records and has $P>0$ exactly under the same two alternatives. On a nonmember with $P>0$, I have
\[
                            P+\lambda d^2\le s .
\]
If the sampled pair can give $E$, then $P\le p_0+\eta$ and $v\ge p_0+d/2$. Otherwise $P=p_0-p_0\lambda(1-p_0)$ with $0<p_0\le s<1$. Each factor $p_0,1-p_0$ is at least $d$.

\point{The sampler requirement}
Use the prediction message conditional on each value of $B$. On a member its variation is at most $1-4ea<1$ by Section~\ref{sec:edgehalf}. At $P=0$ there are no such records, so $v=0$ and I can decode $B$ exactly. A constant number of parity shares brings the variation down to $1/2$ and preserves disjointness. In both rows a polynomial upper bound on the exponent gives \eqref{eq:alloutside}.

\pagepart
\section{How I put the opponent back}\label{sec:allwrite}

Take a test satisfying \eqref{eq:allmember} and \eqref{eq:alloutside}. Put $D=p(n)$ and $\delta=2^{-D}$. With a proof I use Theorem~\ref{thm:bandmain} at accuracy $\delta$. I include an accepting proof and tape for the test as a separate witness. The set of inputs with such a witness is exactly $\{w:P(w)>0\}$ and contains $L$. I get $(1+P)/2$ on members and at most $P+\delta$ on nonmembers with a witness. With no witness both scores are zero.

\point{With no private proof}
Suppose the test uses $k$ coins. On failure I repeat the test once with probability $\delta/2$ on an independent tape. The probability that I pass is now
\[
                 R=P+(1-P)(\delta/2)P.
\]
I send a special symbol and accept either reply when I pass. The second try raises every probability strictly between zero and one. It leaves both endpoints fixed.

On failure I choose a fresh fair bit $H$ and send two independent samples conditional on $H$. The first is a parity encoding from $F_0,F_1$ with $m=D+k+14$ shares as in Section~\ref{sec:edgehalf}. The second is the sample from the polarized $\SZK$ construction in Section~\ref{sec:pairbuild} at accuracy $\epsilon=2^{-m}$. I accept an incorrect guess of $H$.

\point{Members}
The two laws of the first sample have variation at most $\epsilon$. The same holds for the second. Change one law at a time in the product to see that the variation of the pair is at most $2\epsilon$. Since $P>0$, I have $P\ge 2^{-k}$ and $2\epsilon\le(\delta/2)P$. Thus
\[
   \normerr\ge v\ge R+(1-R)(1-2\epsilon)/2\ge(1+P)/2\ge c .
\]

\point{Nonmembers}
If $P=0$, the first sample determines $H$ and I never pass. Both scores vanish. Otherwise use only the second sample. Its decoding error conditional on either bit is at most $\epsilon$. The prediction bound \eqref{eq:joint} gives
\[
       v\le\normerr\le R+4096\epsilon\le P+\delta\le s.
\]
This proves Theorem~\ref{thm:allbounds}. In particular I never have to decide whether $P=0$.

\pagepart
\section{Proof of the finite combination rule}\label{sec:combineproof}

The weakest pair $(\min c,\max s)$ covers the whole language. Either score at this pair puts $L$ in $\PS$. By Theorem~\ref{thm:allbounds} I only need a test with a proof satisfying \eqref{eq:allmember} and \eqref{eq:alloutside}.

I fix a completeness level $u$ and write $t=2u-1$. My test for this level has to be positive and at least $t$ on $Y_u$. Every nonmember must meet \eqref{eq:alloutside} at its own soundness level. I can then let the proof choose the level. On a member I choose $u=c(w)$. On a nonmember all the tests obey the required bound, so their maximum does too. Finitely many exponents have a common polynomial upper bound.

\point{What I get from a pair}
For each $v$ the extraction in Section~\ref{sec:allread} works on individual inputs. Applied to the verifier for $(u,v)$ it gives a test with maximum probability $P$ satisfying
\[
 w\in Y_u\ \Longrightarrow\ P>0,\quad P\ge t,\qquad
 w\in N_v\ \Longrightarrow\ P=0\ \text{or}\ P+2^{-p(n)}\le v .
\]
The test need have no guarantee elsewhere. To use any $v$ between listed levels I use the largest soundness level at most $v$. If none exists, $N_v$ is empty and I can accept.

\point{Zero and small positive levels}
At $v=0$ I ask for a proof and an accepting tape for the extracted test. I get a deterministic check with maximum one on $Y_u$ and zero on $N_0$. I require this check to pass throughout. Fix a dyadic number $\eta>0$ less than half every positive soundness level. If $t\le0$, accepting with probability $\eta$ after the check suffices.

For $t>0$ let $v_-$ be the largest element of $\{0\}\cup\operatorname{range}(s)$ strictly below $t$. The test for $(u,v_-)$ has a constant gap $t-v_-$. I can require an additional check with maximum one on $Y_u$ and at most $\eta$ on $N_{v_-}$. I give the argument next. I run the checks on separate proof fields and use fresh tapes.

\pagepart
\subsection{Keeping equality while limiting the probability elsewhere}\label{sec:combinecap}

Here is how I make the additional check. Repeating at a fixed proof with independent tapes gives errors at most $1/12$ on the two promised sets by a constant-size vote. Let $k$ be the new tape length. Take $r=2k+1$, choose $D$ with $2^{-D}\le\eta$, and set $m=r+D$. A majority of $2m$ trials gives errors at most $2^{-m}$. The proof supplies $r$ shifts of the $2mk$ random bits. I accept if any shifted tape passes. On $Y_u$ the expected number of uncovered tapes under independent uniform shifts is at most $2^{2mk-mr}<1$, so some choice covers every tape. On $N_{v_-}$ the union bound gives $r2^{-m}\le\eta$. This is the shift argument of Section~\ref{sec:perfect} on the two promised sets.

\point{What remains}
Let $b$ be the first soundness level above $t$, or $t+1$ if none exists. If $t$ is absent from the soundness levels, use a constant dyadic probability in $[t,b)$, at most one. When $t=1$ use one. Multiply by the two checks. Only equality takes more work.

Suppose $t$ is a soundness level, so $0<t<1$. Take the test for $(u,t)$ and write $p_x$ for its probability at proof $x$. On $N_t$ every $p_x$ is at most $t-\epsilon$ for some $\epsilon=2^{-p(n)}$ after increasing the exponent to ensure $\epsilon\le t$. Choose a dyadic number $r'$ strictly between $t$ and $\min(b,1)$. Take $e=2^{-q(n)}$ with $2e\le\min(\epsilon,b-r')$.

At the same $x$ I distinguish $p_x\le t$ from $p_x\ge r'$ with error at most $e$. The gap is constant. A fixed finite vote followed by $2q(n)$ repetitions suffices as above. Even for real $t$ the first vote needs only a fixed integer cutoff. If the decision is high I use a coin of probability $r'$. Otherwise I run the original test again. With $\alpha$ the probability of a high decision, I get
\[
                        \alpha r'+(1-\alpha)p_x .
\]
On $Y_u$ a suitable $x$ makes both terms of this mixture at least $t$ before weighting. On $N_t$ the result is at most $t-\epsilon+e\le t-e$. Everywhere it is at most $r'+e\le b-e$, since for $p_x>r'$ the low decision has probability at most $e$. Requiring both checks preserves the lower bound on $Y_u$ and handles all smaller levels. This proves Theorem~\ref{thm:assemble}.

\pagepart
\section{The classification at fixed bounds}\label{sec:rational}

Let $0\le s<c\le1$ be constants. The only place where I need any accuracy assumption on either number is the line $0<s=2c-1$. On that line it suffices to approximate $s$ as in Section~\ref{sec:wordlaw}.

\begin{theorem}\label{thm:rational}
Every rational $s$ and every real $c$ in this range give the following classes for the two scores, separately and together.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Bounds & With a proof & Without a proof\\
\midrule
$s=0$, $0<c\le1/2$ & $\NP$ & $\mathrm{coIP}_{1,2/3}(1)$\\
$s=0$, $1/2<c<1$ & $\NP$ & $\RP$\\
$s=0$, $c=1$ & $\NP$ & $\mathsf{P}$\\
\midrule
$0<s<c=1$ & $\MA$ & $\mathsf{coRP}$\\
$0<s<2c-1$, $c<1$ & $\MA$ & $\BPP$\\
$0<s=2c-1$ & $\npp$ & $\SZK\cap\PP$\\
$0<s<c$, $2c-1<s$ & $\PS$ & $\SZK$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The first four rows are Theorem~\ref{thm:edge}, which also gives a sampler description of the first entry without a proof. For the last three rows compare $2c-1$ with $s$ as in Section~\ref{sec:tworates}. Below $s$ take a dyadic probability strictly between $\max(0,2c-1)$ and $s$. Above $s$ test both answers. At equality take $r=s$ in Theorem~\ref{thm:wordlaw}.

\point{Why every rational works}
Write $s=A/B$, $0\le A\le B$ and $B\ge1$. Choose $k$ with $B\le2^k\le2B$. Draw a uniform integer $u$ from $0$ through $2^k-1$. If $u<B$ I stop, accepting exactly when $u<A$. Otherwise I try again. I allow $m$ attempts, rejecting if they all fail to stop. The acceptance probability is
\[
                       \frac AB\left(1-\left(1-\frac B{2^k}\right)^m\right).
\]
The error is at most $2^{-m}$. For fixed $A,B$ each row of $k$ coins uses the same finite table. I generate all $m$ rows and take the first one that stops. Thus the running time is polynomial whenever $m$ is computable in polynomial time in unary.

\pagepart
\section{Why the placements give the stated classes}\label{sec:tworates}

The constants in \eqref{eq:translate} have $s-t=-z$. I take the three signs separately.

\point{Moving down}
For any fixed $-1/3<z<0$, I have $s>0$ and $t<s$. Pick a probability $P$ strictly between $\max(0,t)$ and $s$ that I can sample with finitely many fair coins. Pick $D$ with $2^{-D}\le s-P$. This gives \eqref{eq:roomfront} without consulting the input. Theorem~\ref{thm:bandmain} and Section~\ref{sec:pairbuild} give me $\PS$ and $\SZK$, respectively. The fixed bounds give the matching upper bounds as in Section~\ref{sec:readrule}.

To see why an arbitrary real constant works, bisect the unit interval until one of the midpoints is strictly inside the desired interval. Each midpoint can be sampled with one more coin than its endpoints by choosing one endpoint at random. My final program contains just that finite experiment and the integer $D$.

\point{The middle}
Take $r=t=s=1/3$ in Theorem~\ref{thm:wordlaw}. Neither type of error is allowed on any word. Thus $A=L$, and I get $\PS\cap\npp=\npp$ with the proof and $\SZK\cap\PP$ without it. The inclusion $\npp\subseteq\PS$ follows by enumerating all proofs and for each proof counting the accepting tapes in polynomial space.

\point{Moving up}
For fixed $0<z<1/3$ I have $t>s$. Try both replies on the same tape. Equation~\eqref{eq:trap} gives an ordinary randomized proof test with constant bounds $(t,s)$. With no proof this is a randomized test of the input. Choose a rational between $s$ and $t$. Repeat with independent tapes on the same proof, accepting when the fraction of passes exceeds that rational. A constant number of repeats suffices for the usual $\MA$ and $\BPP$ bounds by Section~\ref{sec:pairconstant}.

Conversely I can reduce both errors below $\min(1-c,s)$ and ignore the reply. All the inequalities in \eqref{eq:trap} between $\max_x p_x$ and $\max_x u_x$ are then equalities. This proves the first part of Theorem~\ref{thm:motion}.

\pagepart
\subsection{Letting the shift go to zero}\label{sec:standardspeed}

For the remaining two parts of Theorem~\ref{thm:motion}, write $j=h(w)$ and $u=2^{-j}$. I retain a constant separation, since $c\ge3/5$ and $s\le2/5$ for $|z|\le u/16$.

\point{A polynomial number of tosses}
Let $z=-u/16$ and let $j$ be computable in polynomial time in unary. I can use the base-four experiment in Section~\ref{sec:wordlaw} with $j+4$ digits. I also require at least one head in $j+2$ fresh tosses. Put $v=4^{-j-4}$. The probability is
\[
                     P=\frac{1-v}{3}(1-u/4).
\]
Since $0\le v\le u/16$, I have
\[
  t=\frac13-\frac u8\ \le\ \frac13-\frac{5u}{48}
      \ \le\ P\ \le\ \frac13-\frac{u}{12}
      \ \le\ s-\frac{u}{64}.
\]
So $D=j+6$ works in \eqref{eq:roomfront}. As in the constant case this one test gives both lower bounds. The constant separation gives both upper bounds.

\point{Smaller than every inverse exponential}
Now let $h$ eventually exceed every polynomial in $n$. I allow both signs at once. For $|z|\le u/16$, take $r=1/3$. Then
\[
           |t-r|\le u/8,\qquad |s-r|\le u/16,\qquad s\ge1/4 .
\]
I can apply \eqref{eq:inward} with $e=h$ and $f=2$. Conditions \eqref{eq:miss} and \eqref{eq:false} force $A=L$ on all sufficiently long words. A majority test can change finitely many decisions without acquiring any proof bits. Conversely $A=L$ meets both conditions. I get the middle column again. This completes the proof of Theorem~\ref{thm:motion}.

\point{The difference between the calculations}
In the first calculation one probability $P$ fits between $t$ and $s$ on every input. In the second, the corrected test gives me a counting language that has to agree with $L$ except possibly on a finite set. Neither calculation assumes that the classes in different columns are distinct.

\pagepart
\section{Proof of the four classifications}\label{sec:gridproof}

I first keep the bounds exact. Rows A and B follow from Theorem~\ref{thm:motion} with shifts $-f$ and $d$, respectively. The first leaves enough room for one experiment on all inputs. The second forces a majority test with a proof to decide the language on every sufficiently long input.

\point{Row C}
Now $c=2/3+h$ and $s=1/3+h$. Take the test of Theorem~\ref{thm:allbounds}. I have
\[
             P\ge 1/3+2h\quad(w\in L),\qquad
             P\le 1/3+h\quad(w\notin L).
\]
Put $j=24(n+1)$, so $h=2/j$. I run the test on $3j^2$ independent tapes using the same proof. I accept at $j^2+9j$ successes or more. On a member a suitable proof gives mean count at least $j^2+12j$. On a nonmember every proof gives mean count at most $j^2+6j$. The variance is at most $3j^2$. Either error is at most $3j^2/(3j)^2=1/3$ by Chebyshev's inequality. This is an $\MA$ test. Conversely the shift construction in Section~\ref{sec:perfect} gives completeness one and soundness at most $1/4$ for every language in $\MA$, sufficient for both scores.

\point{Row D}
On a member the score is positive. I can give two records, each consisting of a proof and a tape, asking the same question and accepting opposite replies. If the verifier tosses $m$ coins, such records force game value at least $2^{-m-1}$. I choose either record's proof with probability half. Whatever the reply to the common question, at least one of the two indicated events accepts. The predictor's ratio is at least the game value.

On a nonmember the score is at most $2^{-(2^n+4)}$. Eventually $2^n+4>m+1$, since $m$ is polynomially bounded. Hence a nonmember of sufficient length has no such records. Checking two records and tabulating finitely many exceptions puts $L$ in $\NP$. Conversely I can check an $\NP$ proof and ignore the reply. Both scores then meet the bounds with certainty on members and zero on nonmembers.

\pagepart
\subsection{Every finite relaxation}\label{sec:gridfinite}

Choose a finite relaxation $(x,y)$ in any row. Since $\max y<\min x$, the upper bound is $\PS$. I take any $L\in\PS$ and give the other direction for both scores at once.

\point{Rows A and D}
The exact program for A suffices. In D I have $x<1/2$ and $\min y>0$. Choose a dyadic coin with constant probability strictly between zero and $\min y$. Its probability exceeds $2x-1$ everywhere and has a fixed margin below every $y$. Theorem~\ref{thm:allbounds} supplies the verifier.

\point{Rows B and C}
Fix any $u$ in the range of $x$ and $v$ in the range of $y$. In either row $v>1/3$. If $u\le2/3$ I have $2u-1\le1/3<v$. A constant dyadic probability strictly between $1/3$ and $v$ again works on the whole language, now for $(u,v)$.

If $u>2/3$, consider just the members with $x(w)\ge u$. In B I have $x(w)\le 2/3+d$, and in C I have $x(w)\le 2/3+h$. Since $d$ and $h$ tend to zero, the indicated members form a finite set. I can store the list in the verifier, accept exactly that set and ignore the opponent. I meet the two demands for $(u,v)$ even if I cannot compute $x$ or $y$.

Theorem~\ref{thm:assemble} puts the finitely many verifiers together. This proves Theorem~\ref{thm:grid}.

\point{A consequence for the two orders of choice}
Suppose every language recognized in row D at each fixed precision also admits one program for all precisions. Then $\PS\subseteq\NP$. Conversely if $\NP=\PS$, checking an $\NP$ proof supplies that program. Thus replacing $\forall k\,\exists V$ by $\exists V\,\forall k$ in row D for all languages is equivalent to $\NP=\PS$. The same argument in B gives $\npp=\PS$ and in C gives $\MA=\PS$. A language separating the two requirements in any of these rows would decide the corresponding equality in the negative.

\pagepart
\section{When can I move the bounds?}\label{sec:recentering}

Suppose I have a verifier for a language in the left column of Table~\ref{tab:move}. Can I always find a verifier for the same language in the right column? I allow myself a different program for each language. I keep the choice of score and the rule about the proof.

\begin{corollary}\label{cor:recenter}
For any fixed negative and positive shifts in Theorem~\ref{thm:motion}, each replacement is possible for every language exactly under the condition in the corresponding cell.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lll@{}}
\toprule
Replacement & With a proof & Without a proof\\
\midrule
Left to middle & $\PS=\npp$ & $\SZK\subseteq\PP$\\
Middle to right & $\npp=\MA$ & $\SZK\cap\PP=\BPP$\\
Left to right & $\PS=\MA$ & $\SZK=\BPP$\\
\bottomrule
\end{tabular}
\end{center}
The first row also applies to replacing $z=-2^{-n-4}$ by $z=-2^{-2^n-4}$.
\end{corollary}

Each question asks whether one class in Table~\ref{tab:move} is included in a second class in the same row. With the proof use
\[
                          \MA\subseteq\npp\subseteq\PS .
\]
The first inclusion follows from a majority after the witness and the second by enumeration. Without the proof an ordinary $\BPP$ test meeting the middle bounds can ignore the answer. Hence
\[
                 \BPP\subseteq\SZK\cap\PP\subseteq\SZK .
\]
In particular $\SZK\subseteq\SZK\cap\PP$ is equivalent to $\SZK\subseteq\PP$. These inclusions prove the corollary, including the last assertion by the two choices of $h$ in Theorem~\ref{thm:motion}.

\point{What a proposed construction would have to do}
Consider the concrete pair $(7/12,1/4)$. A procedure taking every such verifier to one at $(3/4,5/12)$ for the same language would imply $\PS=\MA$ with a proof. The converse in the corollary concerns the existence of a new verifier for each language. I do not infer a procedure for translating programs from a class equality.

\clearpage
\phantomsection\pdfbookmark[0]{Supplementary results and proofs}{whole-supp}
\section*{Supplementary results and proofs}
The rest of the paper supplies the constructions used above, extends the bounds and compares models of access to the quantum experiment.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Topic & Page\\
\midrule
Setting both scores & \pageref{sec:bandmain}\\
The reference and the counting language & \pageref{sec:readrule}\\
Fixed ceilings and sampled bounds & \pageref{sec:fixedfull}\\
Zero error and the one-bit proof & \pageref{sec:edge}\\
The two records with a proof & \pageref{sec:strict}\\
The half-gap classifications & \pageref{sec:scale}\\
Replacing a verifier & \pageref{sec:starts}\\
Classical and quantum witnesses & \pageref{sec:application}\\
Two separate improvements & \pageref{sec:scales}\\
Selected members and nonmembers & \pageref{sec:bothends}\\
A polynomial-space computation in one guess & \pageref{sec:transcript}\\
A proof with no private message & \pageref{sec:solo}\\
The nonmember bounds & \pageref{sec:guard}\\
The qutrit experiment & \pageref{sec:model}\\
A circuit for each verifier & \pageref{sec:mask}\\
The polynomial-space algorithm & \pageref{sec:space}\\
Revealing the proof & \pageref{sec:pinpublic}\\
One private coin and exact decisions & \pageref{sec:exact}\\
The interaction constructed from a machine & \pageref{sec:machine}\\
The Lean proof guide & \pageref{sec:formal}\\
\bottomrule
\end{tabular}
\end{center}

\point{The shortest route through the proofs}
For the classical game use the transcripts in Section~\ref{sec:transcript} and the space bound in Section~\ref{sec:space}. For both scores use the same transcripts and add the circuit in Section~\ref{sec:mask}. The two inequalities needed from that calculation are \eqref{eq:joint} and \eqref{eq:tilted}. I derive the measurements that give them in Sections~\ref{sec:model} and \ref{sec:mask}.

\pagepart
\section{Setting the probability of acceptance}\label{sec:bandmain}

I first give the construction I need for $L\in\PS$. The inputs are an algorithm for $L$ and a test of a private proof. I can make the error on nonmembers arbitrarily small on an inverse-exponential scale without losing anything on members.

\begin{theorem}\label{thm:bandmain}
Take $L\in\PS$. Let $P(w)$ be the largest acceptance probability of a polynomial-time randomized test of a private proof, and let $d(w)$ be any nonnegative integer computable in polynomial time in unary. There exists a verifier $W$ such that
\begin{align}
 w\in L&\ \Longrightarrow\
       v_w(W)=\normerr_w(W)=(1+P(w))/2,\label{eq:bandmember}\\
 w\notin L&\ \Longrightarrow\
      P(w)\le v_w(W)\le\normerr_w(W)\le P(w)+2^{-d(w)}.\label{eq:bandoutside}
\end{align}
\end{theorem}

Put $m=2d(w)+16$. I ask for both the candidate proof and $2m$ lists of transcripts of a public-coin interaction for $L$. I run the candidate test. If it accepts, I pass both replies and send a special symbol. Otherwise I ask for the hidden bit of Section~\ref{sec:repeat} and accept a wrong answer. I use fresh coins for this branch.

On a member, honest lists hide the bit perfectly. Take a maximizing proof. I get $P+(1-P)/2$. A fair reply gives the matching upper bound in \eqref{eq:trap} since I accept precisely one answer on every tape that fails the candidate test.

On a nonmember, even a perfect guess cannot lower my acceptance past $P$. One decoder has error at most $2^{-m}$ on every collection of lists by \eqref{eq:vote}. The first inequality in \eqref{eq:joint} gives a quantum score at most $P+4096\cdot2^{-m}\le P+2^{-d(w)}$. The further comparison with $1/3$ there uses an extra hypothesis. I do not need it here.

\point{Two ways I use the construction}
I can take $P=0$ and get a half on members and arbitrarily small inverse-exponential error on nonmembers. I can also require the proof to include a witness for any $\mathsf{NP}$ set $B$ containing $L$. Reject on failure. The honest prover can still attain the member bound. On nonmembers the upper bound remains valid, and both scores are zero outside $B$.

\pagepart
\subsection{The construction without a proof}\label{sec:pairbuild}

For $L\in\SZK$, take a polynomial-time test of the input alone using $k$ coins, with acceptance probability $P$. Fix any nonnegative integer $D$ computable in polynomial time in unary. Suppose $P\ge t$ on members and $P+2^{-D}\le s$ on nonmembers.\par

Put $M=k+D$, $u=2^{-M}/16$ and $\epsilon=2^{-2M-16}$. By polarization \cite{sv} I have two polynomial-time samplers with total variation at most $\epsilon$ on members and at least $1-\epsilon$ on nonmembers. I use the orientation and likelihood test in Section~\ref{sec:solo}.

Run the test of probability $P$. Give a failed test another chance by tossing a fresh coin of probability $u$. If either test passes, accept either answer. Otherwise choose one sampler with a hidden fair bit, send the sample and accept a wrong guess of the bit. I send a special symbol in the first case. The probability of the first case is
\[
                              P'=P+(1-P)u .
\]
On a member the best guess is wrong at least $(1-\epsilon)/2$ of the time, conditional on seeing a sample. Consequently
\[
   \normerr\ge v\ge P'+(1-P')\frac{1-\epsilon}{2}
          \ge \frac{1+P}{2}\ge\frac{1+t}{2}.
\]
The middle comparison uses $u\ge\epsilon$. On a nonmember the same decoder has error at most $\epsilon$ for each choice of sampler. The gate strategy in \eqref{eq:joint} gives
\[
   v\le\normerr\le P'+4096\epsilon
       \le P+2^{-D}\le s .
\]
Thus the two constructions both work with any test meeting the same two requirements, with the private proof available only in the first construction.

\pagepart
\section{Reading a counting language from a verifier}\label{sec:readrule}

Take a verifier meeting the requested bounds. By \eqref{eq:trap}, on members $\normerr\ge c$ and on nonmembers $v\le s$, whichever score was specified. The constant bounds $a,b$ give $L\in\PS$ with a proof by Section~\ref{sec:space}. Without a proof they give $L\in\SZK$ by the one-bit prover theorem \cite[Theorem~A.1]{hl}, complementation \cite{sv} and the reduction for the quantum score in Section~\ref{sec:solo}.

Now let $k$ be the number of coins in the verifier, $d=2^{-k}$ and $\eta=d^2/16$. I want a new test with maximum acceptance probability $F$ such that
\begin{equation}\label{eq:liftcount}
  F\ge\min(1,t+\rho)\quad(w\in L),\qquad F\le s\quad(w\notin L)
\end{equation}
for a known $\rho$ that is at least inverse exponential. I need a small improvement on the member side even when the count is exactly $t$.

\point{With the proof}
A record is a proof and one tape. I ask for two records. Let $E$ mean that the questions are identical and that I accept only zero on the first record and only one on the second. Let $p_x,p_y$ be the two probabilities of accepting both replies on fresh tapes under the respective proofs. Put $m=(p_x+p_y)/2$. I run a test of probability
\[
             (1-\eta)m+\eta\begin{cases}1&E,\\p_xp_y&\text{otherwise.}\end{cases}
\]
For the first branch I pick one proof at random and check both answers. In the last case I test each proof independently. Equation~\eqref{eq:strictpass} and the nonmember estimate \eqref{eq:stricterror} give \eqref{eq:liftcount} with $\rho=2^{-3k-6}$. The argument in Section~\ref{sec:bestrecords} shows why I can get away with a penalty if no two maximizing proofs give me $E$.

\point{Without the proof}
I draw the two records myself. I next show how to retain a margin even if only one ordered pair among $2^{2k}$ works.

\pagepart
\subsection{Drawing the records myself}\label{sec:coinproof}

Take out the private proof. I can no longer ask for two tapes giving me the event $E$ of Section~\ref{sec:readrule}. I can draw two tapes. 

Let $d=2^{-k}$, let $p$ be the probability that I accept both replies and let $b$ be the probability of $E$ on two independent tapes in the indicated order. Put
\[
                 \eta=d^2/16,\qquad \lambda=\eta d^2/2.
\]
I accept if both replies pass on one tape or, independently, a pair of tapes gives $E$ and a coin of probability $\eta$ succeeds. Finally, with probability $\lambda$ I require both replies to pass on one more independent tape. The two successive acceptance probabilities are
\begin{align}
       Y&=p+(1-p)\eta b,\notag\\
       F&=Y(1-\lambda(1-p)),&
       F-p&=(1-p)(\eta b-\lambda Y).\label{eq:coinproof}
\end{align}
The coins of probabilities $\eta$ and $\lambda$ just require specified numbers of zeros. In particular my program does not need $p$ or $b$.

\begin{theorem}\label{thm:coinproof}
On a given input, for $0\le r<1$ and $0<s<1$,
\begin{align*}
 \normerr(V)\ge(1+r)/2&\quad\Longrightarrow\quad F>r,\\
 v(V)\le s&\quad\Longrightarrow\quad F<s .
\end{align*}
\end{theorem}

\point{If I can draw the pair}
Then $b\ge d^2$. By \eqref{eq:coinproof}, $F\ge p+(1-p)\lambda$. On members $p\ge r$ and even $p=1$ gives $F>r$. On nonmembers $F\le p+\eta<p+d/2\le v(V)$ by \eqref{eq:extra}.

\point{If I cannot}
Then $F=p-p\lambda(1-p)$. On nonmembers $p\le s<1$. If $p>0$ I have $F<p$ and if $p=0$ I use $s>0$. On members $p=1$ gives $F=1$. For $p<1$ there is only one proof and hence only one best proof. Equation~\eqref{eq:lost} gives $p\ge r+2\eta$. The most I could have lost is $\lambda<\eta$. This proves the theorem.

The lower-bound argument also holds for $r<0$. For \eqref{eq:liftcount} take $\rho=d\lambda=2^{-5k-5}$. If $p<1$ then $1-p\ge d$. When $b>0$ I gain at least $d\lambda$ over $p$. When $b=0$ I retain at least $\eta$ above $t$ by the preceding calculation with $r=t$. At $p=1$ I keep $F=1$.

\pagepart
\subsection{How to round the reference}\label{sec:readselect}

I have a test with maximum probability $F$ satisfying \eqref{eq:liftcount}. Without a proof I take the maximum over the empty string alone. Write $\rho=2^{-d}$ and $g=g(n)$ as in Section~\ref{sec:wordlaw}. I want a probability $q$ I can generate exactly, satisfying
\begin{equation}\label{eq:roundup}
                   r\le q<1,\qquad q\le r+\rho/2 .
\end{equation}

First approximate $r$ by an experiment of probability $u$ with
\[
                  |u-r|\le 2^{-g-1}2^{-d-2}.
\]
I have $1-u\ge 2^{-g-1}$ since $1-r\ge2^{-g}$. Give the failures a second chance of probability $2^{-d-2}$, independently. I get $q=u+(1-u)2^{-d-2}$. The extra probability covers the error in $u$ and is at most $\rho/4$. This proves \eqref{eq:roundup}.

\point{One comparison}
Put $A=\{w:F(w)>q(w)\}$. Before maximizing, let the test on a proposed proof have probability $F_x$. With equal probability run that test or the complement of the experiment of probability $q$. I get $(F_x+1-q)/2$, a strict majority precisely when $F_x>q$. Thus $A\in\npp$ with the proof and $A\in\PP$ without it.

\point{A member I missed}
If $w\in L\setminus A$ then
\[
             \min(1,t+\rho)\le F\le q<1,\qquad q\le r+\rho/2 .
\]
Consequently $r-t\ge\rho/2$.

\point{A nonmember I included}
If $w\in A\setminus L$ then $r\le q<F\le s$. Say the tests for $F$ and $q$ use $i$ and $j$ coins. The maximum $F$ occurs on one proof, so $F$ is still a multiple of $2^{-i}$. The two probabilities have a common denominator $2^{i+j}$. Hence $s-r\ge F-q\ge2^{-i-j}$.

Take a single polynomial bounding $d+1$ and $i+j$. This proves \eqref{eq:miss} and \eqref{eq:false}. I used the constant gap for membership in the middle column of Theorem~\ref{thm:wordlaw}. The comparison alone works even at an exponentially small gap.

\pagepart
\section{Going back to a verifier}\label{sec:writerule}

Give me $L,A,p$ in Theorem~\ref{thm:wordlaw}. I want a new polynomial-time test, with maximum acceptance probability $P$, and an exponent $D$ computable in polynomial time in unary such that
\begin{equation}\label{eq:roomfront}
       w\in L\ \Longrightarrow\ P\ge t,\qquad
       w\notin L\ \Longrightarrow\ P+2^{-D}\le s .
\end{equation}
One issue with approximating $r$ is that the more accuracy I request, the more coins the test may need. I will fix $D$ before I ask for the approximation.

Start with a majority test for $A$. Give the test a proof in the first row, none in the second. I can make all the majorities strict as in Section~\ref{sec:frommajority}. That step takes care of a tie on a word outside $A$. Write $k$ for the resulting coin count, $b$ for the probability on a proposed proof, $l=p(n)$ and $g=g(n)$. I have
\[
 \begin{array}{ll}
 w\in A & 2b-1\ge2^{-k}\ \text{on some proof},\\
 w\notin A & 1-2b\ge2^{-k}\ \text{on every proof}.
 \end{array}
\]
This follows by writing $2b-1$ with denominator $2^k$.

\point{How accurately to approximate}
Take
\[
            \alpha=2^{-l-2},\qquad M=2(g+1)+l+2+k,
            \qquad D=M+2 .
\]
Now choose an experiment with probability $u$ within $2^{-D}$ of $r$. Both $u$ and $1-u$ are at least $2^{-g-1}$.

\point{How to use the approximation}
Run the strict majority test with probability $\alpha$ and toss a fair coin otherwise. The resulting bit has probability $b'=1/2+\alpha(b-1/2)$. Return the majority of this bit and two independent draws of the experiment for $u$. For this proof the probability is
\begin{equation}\label{eq:smallvote}
       b'(2u-u^2)+(1-b')u^2=u+\alpha u(1-u)(2b-1).
\end{equation}
Let $P$ be the maximum over proofs. I get $|P-u|\le\alpha$ and
\[
         w\in A\ \Longrightarrow\ P\ge u+2^{-M},\qquad
         w\notin A\ \Longrightarrow\ P\le u-2^{-M}.
\]
The lower bound on the size of the change uses the coins of the strict majority test. It is independent of how many coins I used to get $u$.

\pagepart
\subsection{Accounting for the error}\label{sec:inward}

Write $\lambda=2^{-D}$. The signed change in \eqref{eq:smallvote} moves the maximum by at least $4\lambda$ in the required direction for $A$. I spent at most $\lambda$ approximating $r$. For now suppose
\[
                   t\le r+\lambda,\qquad s\ge r-\lambda .
\]

\point{Correct decisions of $A$}
On a member of both languages I have $P\ge r+3\lambda\ge t$. Outside both I have $P+\lambda\le r-2\lambda\le s$. This is why I chose the precision before running the approximation.

\point{The two types of mistake}
By construction $\lambda\le\alpha$. For $w\in L\setminus A$, condition~\eqref{eq:miss} gives $t\le r-4\alpha$. Even if the test moves down by the full $\alpha$,
\[
                     P\ge r-\lambda-\alpha\ge t .
\]
For $w\in A\setminus L$, condition~\eqref{eq:false} gives $s\ge r+4\alpha$. Hence
\[
                      P+\lambda\le r+\alpha+2\lambda\le s .
\]
I have \eqref{eq:roomfront} on every word if $t\le r\le s$.

\point{The extension in \eqref{eq:inward}}
At all sufficiently long lengths, $e(w)>D$. The same proof works. On the finitely many shorter words I use a table of correct decisions for $L$. I replace the result of the test by the table entry, keeping the proof length and the coin count fixed. The new $P$ is one on these members and zero on these nonmembers. Increase $D$ by $f(n)$ so the new $2^{-D}$ is at most $s$ even at the short lengths. This proves \eqref{eq:roomfront} in full.

\point{Use of the class requirement}
With the private proof, $L\in\PS$ gives me Theorem~\ref{thm:bandmain}. On a member I obtain $(1+P)/2\ge(1+t)/2=c$. On a nonmember both scores are at most $P+2^{-D}\le s$. Without the proof I use $L\in\SZK$ and Section~\ref{sec:pairbuild} with the same two bounds. This proves Theorem~\ref{thm:wordlaw}.

\pagepart
\section{The full table at fixed completeness}\label{sec:fixedfull}

I now fix the member bound at $9/16$ and allow any constant nonmember ceiling below it.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcccc@{}}
\toprule
Ceiling $s$ & $0$ & $0<s<1/8$ & \textcolor{pine}{$\boldsymbol{s=1/8}$} & $1/8<s<9/16$\\
\midrule
With a proof & $\NP$ & $\MA$ & \textcolor{pine}{$\npp$} & $\PS$\\
Without a proof & $\RP$ & $\BPP$ & \textcolor{pine}{$\SZK\cap\PP$} & $\SZK$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:fixed}\par\smallskip
\small Table~\thetable. Every fixed ceiling. The last column also applies to $s=1/8+2^{-n-3}$.
\end{center}

To see why the eighth matters, try both answers on the same tape. If I accept a fair answer with probability at least $9/16$, I must accept both answers at least an eighth of the time. At the highlighted ceiling a member and a nonmember can give me exactly the same count.

\point{Keeping completeness fixed and changing the ceiling with length}
For $s=1/8+2^{-n-3}$ I use a test of probability $1/8$ and $D=n+3$ in \eqref{eq:roomfront}. For $s=1/8+2^{-2^n-3}$ use $r=t=1/8$ in Theorem~\ref{thm:wordlaw}. No member can be missed and every false positive has bounded length. A finite change to $A$ gives the highlighted column. In both cases $s$ is strictly above the highlighted ceiling on every input.

\point{A second way of preserving the gap}
If I subtract $2^{-h-4}$ from both $9/16$ and $1/8$, the gap stays at $7/16$. When $h$ is computable in polynomial time in unary, three zeros and at least one head on $h$ more tosses give $P=(1-2^{-h})/8=t$. I have $s-P=2^{-h-4}$. Use \eqref{eq:roomfront}. For $h$ eventually exceeding every polynomial the same argument as in Section~\ref{sec:standardspeed} works with $r=1/8$, allowing either sign.

\pagepart
\section{Where the threshold is}\label{sec:paired}

I chose $9/16$ because the eighth in Table~\ref{tab:fixed} costs just three tosses. I can use any fixed probability $0<r<1$ approximable as in Section~\ref{sec:wordlaw}. Put $c=(1+r)/2$. Replace $9/16$ by $c$ and $1/8$ by $r$ throughout the table of fixed ceilings. Every entry stays in place. In particular $s$ itself need not be a probability I can sample.

Here is the comparison when I let both numbers depend on the input. Write $\mathcal T_x(r,s)$ for languages having a polynomial-time fair-coin test of a private proof with acceptance at least $r$ on some proof on members and at most $s$ on all proofs on nonmembers. Write $\mathcal T_\emptyset(r,s)$ for the same test with no proof. Neither test has an opponent.

\begin{theorem}\label{thm:orderlaw}
Fix two polynomial-time fair-coin experiments on the input alone. Let $r$ and $s$ be their acceptance probabilities and put $c=(1+r)/2$. Assume $0<r,s<1$ and that constants $b<a$ satisfy $s(w)\le b<a\le c(w)$ on every input. Apply a row when its condition holds on every input.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & With the proof & Without the proof\\
\midrule
$s<r$ & $\mathcal T_x(r,s)$ & $\SZK\cap\mathcal T_\emptyset(r,s)$\\
$s=r$ & $\npp$ & $\SZK\cap\PP$\\
$r<s$ & $\PS$ & $\SZK$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:orderlaw}\par\smallskip
\small Table~\thetable. Classes of languages at bounds $(c,s)$ for either score or both.
\end{center}
The fixed ceilings in Table~\ref{tab:fixed} and their generalization above give the exact classes for all $0\le s<c$.
\end{theorem}

Here $\SZK$ denotes statistical zero knowledge. In the first column of results the cases $s\le r$ also allow the lower bound on $\normerr$ alone and the upper bound on $v$ alone. They need no constant separation. For $0\le s<r\le1$ only one endpoint has to be given by a program. In the last row a lower bound $s-r\ge 2^{-p(n)}$ for a polynomial $p$ suffices if I can sample $r$.

\point{What is new in the comparison}
Liu's sampler theorem \cite{liu} already gives a one-bit game for $\PS$ at a constant gap. I give the deduction in Section~\ref{sec:liu}. The issue here is which guarantees a one-bit verifier can meet and what happens to each guarantee when I delete $x$. The values in the tables specify classes directly. I use no conjectured separation.

\pagepart
\section{Putting the opponent back}\label{sec:eliminate}

The two checks give me a proof test. I have to go the other way without losing anything, even if a proof already uses up the entire nonmember allowance.

\point{One way to leave room for the transcripts}
Suppose there is a polynomial-time coin experiment with acceptance probability $u$ such that
\begin{align}
w\in L&\quad\Longrightarrow\quad
  \exists x\quad p_x\ge r\text{ and }p_x>u,\label{eq:splitwin}\\
w\notin L&\quad\Longrightarrow\quad
  \forall x\quad p_x\le s\text{ and }p_x<u.\label{eq:splitloss}
\end{align}
Here $p_x$ is the acceptance probability of the given proof test. I can compare $p_x$ with $u$ by tossing a fair coin to select the test or the complement of the experiment. Some proof gives a strict majority exactly on members, so $L\in\npp\subseteq\PS$. I have the space algorithm needed for Theorem~\ref{thm:bandmain}.

Fix $x$ and put $p=p_x$. Run the comparison once. Independently run the original test twice more on $x$. Take the majority of the three answers. The first answer is yes with probability $b=(p+1-u)/2$. The majority is yes with probability
\begin{equation}\label{eq:away}
       b(2p-p^2)+(1-b)p^2=p+p(1-p)(p-u).
\end{equation}
On members the good proof still passes with probability at least $r$. On nonmembers every positive pass probability has strictly decreased, since $p<u\le1$.

\point{What happens at zero?}
Require the prover also to supply a string and one tape on which the original test accepts. Some such record exists on every member. If none exists, I reject outright. Otherwise on a nonmember take a proof maximizing the new probability $P'$. If $P'>0$, then $P'<p_x\le s$. If $P'=0$, some original proof still has positive probability and I use this proof in the comparison $P'<p_x\le s$.

Write $k,k'$ for the two tests' coin counts. Both probabilities are multiples of $2^{-k-k'}$. In Theorem~\ref{thm:bandmain} use $P'$ for the pass test and $d=k+k'$. I get both scores at least $(1+r)/2$ on members and at most $s$ on nonmembers.

\pagepart
\subsection{Moving the comparison past an exact tie}\label{sec:pivot}

Suppose $s<r$ on every input. I only need a program for one of the two numbers. The other could be specified by an arbitrary real-valued function of the input.

Say I have the program for $r$. If I compare $p_x$ with $r$ directly in \eqref{eq:splitwin}, I can get equality. The proof test tosses $k$ coins and the program for $r$ tosses $j$. Put
\[
            \delta=2^{-k-j-1},\qquad u=r(1-\delta).
\]
The program for $u$ requires success of the program for $r$ and excludes one of $2^{k+j+1}$ fresh tapes. I have $u<r$. Every $p_x<r$ is at most $r-2\delta$, hence strictly less than $u$. This gives \eqref{eq:splitwin} and \eqref{eq:splitloss}.

If I have just the program for $s$, I use its coin count for $j$ and set
\[
                       u=1-(1-s)(1-\delta).
\]
I accept on success of the program or on one designated fresh tape. Now $u>s$ and every $p_x>s$ is strictly greater than $u$. This proves the entry with a proof in the first row of Table~\ref{tab:orderlaw}, including $s=0$ and $r=1$.

\point{On the other side}
Suppose $r<s$ on every input and I have both programs. For any $L\in\PS$ take the test that ignores the proof and chooses one program by a fair toss. Its probability is $(r+s)/2$. The member bound follows from Theorem~\ref{thm:bandmain}. If the programs use $i,j$ coins, $s-r\ge2^{-i-j}$. Choose $d=i+j+1$. On nonmembers I get at most
\[
                          (r+s)/2+2^{-d}\le s.
\]
The space algorithm uses the two fixed bounds $a,b$ of Theorem~\ref{thm:orderlaw}, so I get equality with $\PS$.

The difference $s-r$ can be much smaller than the gap between the two required game scores. With $r=1/8$ and $s=1/8+2^{-n-3}$ I get $\PS$ at every input length with a game gap of at least $5/16$.

\pagepart
\section{How do I certify that a game has positive value?}\label{sec:positive}

A record is a proof $x$ and a tape $z$. Find two records $(x_0,z_0)$ and $(x_1,z_1)$ with
\begin{equation}\label{eq:tworecords}
 Q(x_0,z_0)=Q(x_1,z_1),\qquad
 V(x_0,z_0,0)=V(x_1,z_1,1)=1 .
\end{equation}
The two proofs can differ. The records can even be identical.

\begin{theorem}\label{thm:positive}
Let $k$ be the number of fair coins. If \eqref{eq:tworecords} holds, then
\[
                   2^{-k-1}\le v(V)\le\normerr(V).
\]
Otherwise both scores are zero.
\end{theorem}

I have the prover toss a fair coin to choose which proof to send. Fix the opponent's reply rule. If it says zero on the common question, I accept on the first choice with tape $z_0$. If it says one, I accept on the second choice with tape $z_1$. Each event has probability $2^{-k-1}$. The bound survives mixing over reply rules. The quantum bound follows from \eqref{eq:trap}.

If there are no such records, answer one on any question for which some record accepts zero. Answer zero on the rest. The rule forces rejection on every record. In the quantum experiment, rejection reveals $B$. On acceptance the reply $a$ that passed must be the opposite of the rule's answer. The tag and $B\oplus a$ therefore reveal $B$ in this case too. Knowing $B$ lets the predictor recover $A$ from the auxiliary gate and read the other label bit with the first gate. Section~\ref{sec:mask} gives the strategy.

\point{Why allow different proofs?}
Let the question be constant, use no coins and accept exactly when the opponent's answer equals the first prover's bit. Each fixed proof loses to some reply. The uniform mixture wins half the time. Neither proof accepts both replies.

\point{Perfect soundness}
Call the set of words satisfying \eqref{eq:tworecords} $B_V$. I can verify membership in $B_V$ in deterministic polynomial time given the two records. If the required member score is positive on every member and the allowed nonmember score is zero, then $L=B_V\in\mathsf{NP}$. Conversely, an ordinary witness check suffices even at completeness one.


\pagepart
\section{How much can I improve every input?}\label{sec:strict}

The middle row of Table~\ref{tab:orderlaw} has ceiling $r$. At a tie I need to gain something on a member or save something on a nonmember. I can do both even when the original verifier has no useful gap.

\begin{theorem}\label{thm:strict}
Let $L\in\PS$ and let $V$ have a private proof. Assume $v_w(V)>0$ on members and $v_w(V)<1$ on nonmembers. Let $k(w)$ count the verifier's fair coins. Put $\delta_w=2^{-3k(w)-7}$. There exists one verifier $W$ with the following properties.
\begin{align}
 w\in L\quad &\Longrightarrow\quad
   v_w(W)=\normerr_w(W)\ge\max\{1/2,\min\{1,\normerr_w(V)+\delta_w\}\},
      \label{eq:inc}\\
 w\notin L\quad &\Longrightarrow\quad
    v_w(W)\le\normerr_w(W)\le\max\{0,v_w(V)-\delta_w\}.
      \label{eq:dec}
\end{align}
On nonmembers the two new scores differ by at most $\delta_w$. The same conclusion holds for $\delta_w=2^{-h(w)}$ whenever $h(w)\ge3k(w)+7$ is computable in polynomial time in unary.
\end{theorem}

The step in \eqref{eq:inc} starts from the larger of the two old scores. The step in \eqref{eq:dec} starts from the smaller one. The replacement uses the decider for $L$. I give the probability calculation next.

\point{Two kinds of records}
Fix the word and put $d=2^{-k}$, $P=\max_x p_x$, $H=(1+P)/2$ and $q=\normerr(V)$. Here $d$ is the mass of one tape. Let $E$ be the assertion about two records $(x,u)$ and $(y,z)$ that
\begin{itemize}
\item the two questions are identical,
\item on the first record I accept only zero,
\item on the second I accept only one.
\end{itemize}
The word \emph{only} distinguishes this event from \eqref{eq:tworecords}. Put $m=(p_x+p_y)/2$. By sending either proof with equal probability I already get $m$ from the tapes accepting both replies. If $E$ holds, either answer accepts one of the two specified records in addition. Thus
\begin{equation}\label{eq:extra}
                      E\quad\Longrightarrow\quad v(V)\ge m+d/2 .
\end{equation}
The tapes in the records specify events in the game. The verifier draws the actual game tape independently of the proof.

\pagepart
\subsection{What if none of the best proofs give me those records?}\label{sec:bestrecords}

Call a proof best if $p_x=P$. Let $\eta=d^2/16$. I claim that if $P<1$ and no two best proofs give $E$, even allowing the same proof twice, then
\begin{equation}\label{eq:lost}
                            q\le H-\eta .
\end{equation}
On any question answer one if some best proof and tape accept only zero. Answer zero otherwise. Since $E$ is absent among best proofs, this rule $D$ leaves each best proof with acceptance $P$. Any other proof has $p_x\le P-d$.

I use the measurement bound \eqref{eq:tilted} with $t=d/4$. Write $f(t)=1-(2t-t^2)/3$. The quantum score is at most
\[
                      \max_x\{f(t)u_x+(2t/3)v_x(D)\},
\]
where $v_x(D)$ is acceptance against $D$ for proof $x$. For a best proof the expression in braces is at most
\[
      f(t)H+(2t/3)P=H-t(1-P)/3+t^2H/3\le H-d^2/16 .
\]
I used $1-P\ge d$ and $H\le1$. On every other proof I have $0\le f(t)\le1$ and $u_x\le H-d/2$. I get at most $H-d/2+2t/3\le H-\eta$. This proves \eqref{eq:lost}.

\point{A test of the two proposed records}
Ask for the two records in one private message. Toss two independent $k$-bit tapes and check both replies on each proof with its own fresh tape. With probability $1-\eta$ pick one of the two checks uniformly and use its outcome. With probability $\eta$ accept if $E$ holds on the proposed records or if both fresh checks pass. The acceptance probability of this test is
\begin{equation}\label{eq:corrected}
                 R=(1-\eta)m+\eta
                    \begin{cases}
                       1 & E,\\
                       p_xp_y & \text{otherwise}.
                    \end{cases}
\end{equation}
I use $2k+4$ coins for the event of probability $\eta$, one for the choice and $2k$ for the fresh tapes. I can check $E$ by running the original verifier on the records. I never have to identify a best proof.

\pagepart
\subsection{What the new test buys}\label{sec:buy}

Write $R_*$ for the maximum of \eqref{eq:corrected} over proposed records and $\rho=\eta d/4=2^{-3k-6}$. Then
\begin{align}
 R_*&\ge\min\{1,2q-1+\rho\},\label{eq:strictpass}\\
 0<v(V)<1&\quad\Longrightarrow\quad R_*+\rho\le v(V).
       \label{eq:stricterror}
\end{align}

For the first inequality, if $P=1$ use the same best proof twice. If two best proofs give $E$ and $P<1$, they give $R=P+\eta(1-P)\ge P+\eta d$. Use $q\le H$. Otherwise \eqref{eq:lost} holds, and using a best proof twice gives $R\ge P-\eta\ge2q-1+\rho$.

For the second inequality fix the records. When $E$ holds, \eqref{eq:extra} gives $v(V)-R\ge d/2-\eta\ge\rho$. If $E$ fails and $m=0$, the test never accepts. Theorem~\ref{thm:positive} gives $v(V)\ge d/2$. In the remaining case $d/2\le m\le1-d$ since neither proof accepts both replies on every tape. Now $p_xp_y\le m^2$ and $m(1-m)\ge d/4$, so
\[
        v(V)-R\ge m-R\ge \eta m(1-m)\ge\rho .
\]
If $v(V)=0$ then $R_*=0$. Both $p_x$ and $p_y$ vanish and $E$ is impossible.

\point{The replacement}
Use \eqref{eq:corrected} to set the chance of passing in the transcript test of Section~\ref{sec:bandmain}. I use only the additive estimate in \eqref{eq:bandoutside}. The pass probability may exceed $1/3$. Allow additive error at most $\delta_w\le\rho/2$. Require the message also to witness \eqref{eq:tworecords} for $V$. On members this gives the common score $(1+R_*)/2$. On nonmembers with positive value both scores lie in $[R_*,R_*+\delta_w]$. On all remaining nonmembers both vanish. Equations \eqref{eq:strictpass} and \eqref{eq:stricterror} give Theorem~\ref{thm:strict}.

The argument at positive value is local to one word. In particular \eqref{eq:strictpass} and \eqref{eq:stricterror} hold without a promise about any language. I will use them to resolve the tie at any prescribed probability strictly between zero and one.


\pagepart
\section{The ceiling halfway to one}\label{sec:midpoint}

Consider an independent experiment $C$ that takes $w$, runs in polynomial time on fair coins and returns a bit. Put $s(w)=\Prob\{C(w)=1\}$. I use $s$ to specify a new pair of bounds directly. There is no starting verifier in the next theorem.

\begin{theorem}\label{thm:threeway}
Assume $0<s(w)<1$ on every word. The languages admitting a verifier with bounds
\begin{equation}\label{eq:midpoint}
              \left(\frac{1+s(w)}2,\ s(w)\right)
\end{equation}
are exactly $\npp$. I get the same class for either score, for both together and even for the weaker requirement of quantum score on members and game value on nonmembers.
\end{theorem}

For $s$ close to one the gap in \eqref{eq:midpoint} can be exponentially small. For $s=1/4$ I get $(5/8,1/4)$. For $s=1/2$ I get $(3/4,1/2)$. The reference experiment runs on members and nonmembers alike.

\point{From a verifier to a majority}
Take the weaker requirement. In the notation of Section~\ref{sec:strict}, on members $2q-1\ge s(w)$. Since $s(w)<1$, \eqref{eq:strictpass} gives $R_*>s(w)$. On nonmembers $v(V)\le s(w)$, so $R_*\le s(w)$ by \eqref{eq:stricterror} and the zero case.

Guess the two records. Toss a fair coin to select either the test \eqref{eq:corrected} or the complement of $C$. The chance of accepting is
\[
                            \frac{R+1-s(w)}2 .
\]
Some guess gives a strict majority exactly on members. The characterization by existential majority in Section~\ref{sec:both} gives the upper bound.

\point{Where the tie went}
At soundness $1/4$ I could have $P=1/4$ and $q=5/8$ on a member. Equation~\eqref{eq:lost} forces two best proofs with $E$. On those records the test in \eqref{eq:corrected} adds $3\eta/4$ to $P$. If the same two best proofs gave $E$ on a nonmember with $P=1/4$, the game value would exceed $1/4$ by \eqref{eq:extra}.

\pagepart
\subsection{From a majority to any sampled ceiling}\label{sec:frommajority}

Take an existential majority test for $L\in\npp$. I can ensure that some witness gives acceptance strictly above a half on members and every witness gives acceptance strictly below a half on nonmembers. Use \eqref{eq:pass} first and then the conversion $(1+3p)/4$ following \eqref{eq:major}. This takes care of a majority test with an exact tie on a nonmember.

Fix a word, write $s=s(w)$ and let $b$ be the acceptance probability of this modified test on the proposed witness. Draw two independent outputs of $C$ on fresh tapes. If the witness test accepts I pass when at least one of the two outputs is one. If the witness test rejects I pass only when both are one. Thus
\begin{align*}
                 p &= b(2s-s^2)+(1-b)s^2\\
                   &= s+s(1-s)(2b-1).
\end{align*}
This is the majority of the two reference bits and the witness test bit. On members some proof gives $p>s$. On nonmembers every proof gives $p<s$.

Let $u$ count the coins in this last pass test and let $j$ count the coins used by $C$. Whenever $p<s$, writing the two probabilities with common denominator $2^{u+j}$ gives $p+2^{-u-j}\le s$. Use a transcript error of at most $2^{-u-j}$. The transcript is available since $\npp\subseteq\PS$. I get both scores at least $(1+s)/2$ on members and at most $s$ on nonmembers. This proves Theorem~\ref{thm:threeway}.

\point{The middle row}
Take $s=r$ in Table~\ref{tab:orderlaw}. At $r=1/8$ I get the $\npp$ entry in Section~\ref{sec:fixedfull}. If instead the reference accepts on every tape but one out of $2^n$ for $n\ge1$ and accepts half the time on the empty word, the difference between the two required scores is $2^{-n-1}$ on nonempty words. The same proof gives $\npp$ at both scales.

\pagepart
\subsection{Arbitrary member and nonmember bounds at once}\label{sec:anypair}

Let $t(w)\in[1/2,1]$ and $s(w)\in[0,1/3]$. Here neither function needs to be computable. Write $\mathcal M(t,s)$ for the languages for which some verifier has quantum score at least $t(w)$ on members and game value at most $s(w)$ on nonmembers. Write $\mathcal J(t,s)$ for the languages for which one verifier satisfies both bounds under both scores.

\begin{corollary}\label{cor:anypair}
The class defined by either fixed score equals
\begin{equation}\label{eq:allpair}
                  \mathcal J(t,s)=\PS\cap\mathcal M(t,s).
\end{equation}
Each language in this class admits one verifier meeting both bounds under both scores with $t(w)$ increased and $s(w)$ decreased by $2^{-p(|w|)}$, clipped at one and zero, for some polynomial $p$.
\end{corollary}

Every fixed score gives the baseline and hence membership in $\PS$. The inequality $v\le\normerr$ gives membership in $\mathcal M(t,s)$. Conversely take a verifier for the mixed requirements and the decider for $L\in\PS$. Positivity of the member score implies positivity of the game value by Theorem~\ref{thm:positive}. Apply Theorem~\ref{thm:strict} and take a polynomial upper bound on $3k(w)+7$. This gives the joint guarantees and the stated improvement. The example in \eqref{eq:overlap} shows why I retain the intersection in \eqref{eq:allpair}.

\point{An original verifier that misses members}
Suppose all I know is $v_w(V)\le1/3$ outside $L$. I want \eqref{eq:inc} and \eqref{eq:dec}, including the lower bound of one half on every member. This is possible precisely when $L\in\PS$ and some $B\in\mathsf{NP}$ satisfies
\[
                L\subseteq B\subseteq L\cup B_V.
\]
Recall $B_V$ from Section~\ref{sec:positive}. For necessity take $B=B_W$. The new scores give the baseline and on a nonmember with $v_w(V)=0$ the replacement must have value zero. For sufficiency use a witness for $B$ in place of the two records for $V$ at the end of Section~\ref{sec:buy}. Equation~\eqref{eq:strictpass} works even on a member with both original scores zero. On every nonmember in $B$ I have strictly positive original value. Everywhere outside $B$ the new scores vanish.


\pagepart
\section{One test in addition to a class membership}\label{sec:pairform}

Suppose $r$ and $s$ change order arbitrarily. Keep $0\le r<1$ and $0<s<1$ with $s$ given by a polynomial-time fair-coin experiment. Keep the constants $b<a$ of Theorem~\ref{thm:orderlaw}. I do not need a program for $r$.

\begin{theorem}\label{thm:pairform}
In each row below require membership in the indicated class and one polynomial-time randomized test. Write $P$ for its largest acceptance probability over proofs in the first row and its ordinary acceptance probability in the second.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Game & Class & Test\\
\midrule
With a proof & $\PS$ & Test of a private proof\\
Without a proof & $\SZK$ & Test of the input alone\\
\bottomrule
\end{tabular}
\end{center}
These conditions characterize recognition at $((1+r)/2,s)$ under either score or both if the test satisfies
\begin{equation}\label{eq:pairform}
 w\in L\ \Longrightarrow\ P(w)>r(w),\qquad
 w\notin L\ \Longrightarrow\ P(w)<s(w).
\end{equation}
\end{theorem}

\point{Why both conditions are necessary}
With a proof I use the space bound of Section~\ref{sec:space}. Without a proof I use the upper bound for a one-bit prover \cite[Theorem~A.1]{hl}, closure of $\SZK$ under complement \cite{sv} and the reduction of quantum error to a one-bit game in Section~\ref{sec:solo}. All three arguments can use the fixed bounds $a,b$. The strict test with a proof is \eqref{eq:corrected} by \eqref{eq:strictpass} and \eqref{eq:stricterror}, with $P=0$ if $v=0$. Without a proof use Theorem~\ref{thm:coinproof}.

\point{Using the two conditions}
Suppose the test uses $k$ fair coins and the experiment for $s$ uses $j$. Take $D=k+j$. On nonmembers $P+2^{-D}\le s$. With a proof Theorem~\ref{thm:bandmain} already gives me everything I need. Without a proof use Section~\ref{sec:pairbuild}.

\point{The last column of Table~\ref{tab:orderlaw}}
For $s<r$ I can turn weak bounds on a coin test of probability $f$ into strict ones. Use $u=(r+s)/2$ in \eqref{eq:away}. The new probability $f+f(1-f)(f-u)$ is greater than $r$ for $f\ge r$ and less than $s$ for $f\le s$, including $f=1,0$. At $s=r$, comparing against the reference gives a majority. The reverse transformation of Section~\ref{sec:frommajority} adds no proof bits. For $r<s$ the test of probability $(r+s)/2$ works for every language. These are precisely the three entries.

\pagepart
\section{Every fixed ceiling}\label{sec:pairconstant}

Take $0<r<1$ approximable as in Section~\ref{sec:wordlaw}. Use $c=(1+r)/2$. Here $s$ can be any real constant in $[0,c)$.

\point{Zero}
With a private proof use the two records in Theorem~\ref{thm:positive}. Without a proof, testing whether both answers pass gives probability at least $r$ on a member and zero on a nonmember by \eqref{eq:trap}. Repeating a constant number of times and accepting on any success gives $\RP$. Conversely, the same repetition on an $\RP$ test gives completeness at least $c$ and preserves zero soundness. I ignore the answer.

\point{Strictly between zero and $r$}
Testing both answers gives bounds $(r,s)$. A constant number of independent runs with the same proof and a cutoff between the two expected counts gives the usual bounded-error test for $\MA$. Without the proof this gives $\BPP$. In the reverse direction I reduce both errors below $\min(1-c,s)$ and ignore the answer. Ignoring the answer makes the two scores equal to the largest test probability, as follows from \eqref{eq:trap}. In choosing where to cut the count I can use a fixed rational strictly between the two means.

\point{Exactly $r$}
Use Theorem~\ref{thm:wordlaw} with $t=r=s$. The only possible counting language is $A=L$.

\point{Strictly between $r$ and $c$}
Choose a constant dyadic $P$ strictly between $r$ and $s$. Take $D$ with $2^{-D}\le s-P$. For $\PS$ use Theorem~\ref{thm:bandmain}. For $\SZK$ use Section~\ref{sec:pairbuild}, which needs only $P\ge r$ on members and $P+2^{-D}\le s$ on nonmembers. The upper bounds follow from the fixed gap. This proves Table~\ref{tab:fixed} and Theorem~\ref{thm:orderlaw}.

For a sampled $r$ I can use $P=r$ and let $D$ depend on the input if $s-r\ge 2^{-D}$, I can compute $D$ in polynomial time in unary and I keep the constant separation. In the example in Table~\ref{tab:fixed} $D=n+3$, $c=9/16$ and $s=1/8+2^{-D}\le1/4$. Even on the empty input the gap is at least $5/16$.

\pagepart
\section{When one error has to vanish}\label{sec:edge}

I left out the two ends of the interval in Theorem~\ref{thm:motion}. At the left end I cannot accept a nonmember at all. At the right end I have to accept every member with certainty. At either end the rules for the two scores still agree on the class.

\begin{theorem}\label{thm:edge}
For $0\le s<c\le1$ with $s=0$ or $c=1$ I get the following table. Each entry holds for either score and for both together.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcccc@{}}
\toprule
Member bound & $0<c\le1/2$ & $1/2<c<1$ & $c=1$ & $c=1$\\
Ceiling & $s=0$ & $s=0$ & $s=0$ & $0<s<1$\\
\midrule
With a proof & $\NP$ & $\NP$ & $\NP$ & $\MA$\\
Without a proof & $\mathrm{coIP}_{1,2/3}(1)$ & $\RP$ & $\mathsf{P}$ & $\mathsf{coRP}$\\
\bottomrule
\end{tabular}
\end{center}
Here $\mathrm{coIP}_{1,2/3}(1)$ consists of complements of languages with a one-bit interactive proof of completeness one and soundness $2/3$. The verifier sends one question. Equivalently, I can produce two polynomial-time samplers with
\begin{equation}\label{eq:onesided}
\begin{aligned}
 w\in L&\ \Longrightarrow\quad \operatorname{TV}(F_0,F_1)\le 1/2,\\
 w\notin L&\ \Longrightarrow\quad F_0,F_1\text{ have disjoint supports}.
\end{aligned}
\end{equation}
Each sampler gets $w$ and uses fair coins. The bound $1/2$ on variation can be replaced by any constant strictly between zero and one.
\end{theorem}

\point{Three immediate cases}
With $s=0$ and a proof I can ask for the two accepting records of Section~\ref{sec:positive}. For $1/2<c<1$ without a proof the test of both answers in Section~\ref{sec:pairconstant} gives $\RP$. At $(1,0)$ the same test gives either one or zero with certainty, so I run it on the all-zero tape. A deterministic decision procedure gives the converse.

\point{Completeness one}
Testing both replies preserves the bounds $(1,s)$ by \eqref{eq:trap}. On members some proof works on every tape. With a proof this gives $\MA$ for $0<s<1$, using perfect completeness in the converse direction \cite{zf,fgmsz}. I give the construction in Section~\ref{sec:payment}. Without a proof this is $\mathsf{coRP}$. In both cases accepting only if every repeat succeeds reduces soundness to any desired positive constant. I use fresh tapes and keep the proof fixed. I can then ignore the answer.

\pagepart
\subsection{How I get to exactly one half}\label{sec:edgehalf}

For $s=0$ without a proof, \eqref{eq:trap} stops giving a positive test probability once $c\le1/2$. Here is why the first column of Theorem~\ref{thm:edge} includes equality.

\point{Getting the samplers}
Use the message in \eqref{eq:mask} conditional on $B=0$ or $B=1$. If $v=0$ I can decode $B$ perfectly by \eqref{eq:exactmask}. Thus the supports are disjoint. If $\normerr\ge c>0$, use the estimate in Section~\ref{sec:encode} that a guess of $B$ with error $d$ gives parity error at most $d/2$. The best guess on a fair bit has error $(1-\operatorname{TV})/2$, so
\[
                  ec\le E_2\le (1-\operatorname{TV})/4 .
\]
Here $e=E_1>0$ is fixed. Hence the variation is bounded away from one. I used only the easier of the two requirements on each side, $v=0$ and $\normerr\ge c$.

\point{Making the variation small}
To encode a bit $b$, draw $m$ independent fair bits $a_i$. Send independent samples from $F_{a_i}$ and the check bit $b\oplus a_1\oplus\cdots\oplus a_m$. Each output has a length prefix. Disjointness persists since I can recover every $a_i$ in that case. The new variation is at most the old variation to the power $m$.

For the last assertion, combine a pair $F$ of variation $u$ with a second pair $G$ of variation $v'$ by sending samples from $F_a,G_{a\oplus b}$ with $a$ fair. The difference of the two joint laws is $(F_0-F_1)\otimes(G_0-G_1)/2$. Half its $\ell_1$ norm is $uv'$. Iterate, starting with the visible check bit. This is the parity step of polarization \cite{sv}.

\point{Paying for the remaining variation}
First use a constant number of shares to get \eqref{eq:onesided}. Let each resulting sampler use $k$ coins, padding the shorter tape. Run both once independently. If the outputs agree, send a special symbol and accept either reply. Call the probability of this event $P$. On a member the supports overlap, so $P\ge2^{-2k}$. On a nonmember $P=0$.

Otherwise pick a fresh fair bit and send its encoding with $2k+1$ shares. Accept a wrong guess of this bit. On members I have
\[
        \normerr\ge v\ge P+(1-P)(1-2^{-2k-1})/2
                     \ge 1/2+2^{-2k-2}.
\]
On nonmembers exact decoding gives $v=0$ and $\normerr=0$ by \eqref{eq:exactmask} and Section~\ref{sec:encode}. In particular I get $(1/3,0)$. Reversing that game's decision gives exactly the one-bit proof for the complement in Theorem~\ref{thm:edge}. This proves both descriptions of the first column.

\pagepart
\subsection{The one-bit proof at half the completeness}\label{sec:reverse}

Give me a verifier for a language $K$ which asks one question and gets a bit from a prover who wants me to accept. I use $C$ for completeness and $S$ for soundness in this paragraph. Suppose $0<S<C<1$ are constants. What happens at $S=C/2$?

\begin{corollary}\label{cor:reverse}
For the language $K$ in this one-bit interactive proof I get
\[
  \mathsf{IP}_{C,S}(1)=
  \begin{cases}
    \BPP & S<C/2,\\
    \SZK\cap\PP & S=C/2,\\
    \SZK & S>C/2.
  \end{cases}
\]
At equality I require $1-C$ to be approximable as in Section~\ref{sec:wordlaw}. The example $C=2/3$, $S=1/3$ meets this requirement.
\end{corollary}

Reverse the verdict. The prover becomes the opponent in my game with the empty proof, and the language becomes $\overline K$. The minimum acceptance probability in this game is one minus the maximum acceptance probability in the interactive proof. Consequently
\[
      c=1-S,\qquad s=1-C,\qquad (2c-1)-s=C-2S .
\]
When $C>2S$ the test of both answers has a positive constant gap. When $C<2S$ a dyadic probability lies strictly between $\max(0,2c-1)$ and $s$. Apply the construction of Section~\ref{sec:pairbuild} and the upper bound of Section~\ref{sec:solo}. For $C=2S$ use Theorem~\ref{thm:wordlaw} with $r=s$. This gives the three entries for $\overline K$. All three classes are closed under complement \cite{sv,fr}.

\point{The comparison in the literature}
Goldreich, Vadhan and Wigderson \cite[Theorem~3.1, Theorem~4.6 and Proposition~4.7]{gvw} give the bounded-error result below $C/2$ and the $\SZK$ inclusion into the proof class above $C/2$. They prove equality with $\SZK$ there for $C^2>S$. Hu and Liu \cite[Theorem~A.1]{hl} supply the $\SZK$ upper bound throughout the constant-gap range. The middle line uses an additional majority test in both directions. A member can win that majority by one tape.

\point{At $C=1$}
For $1/2\le S<1$ Theorem~\ref{thm:edge} gives exactly the same class as at $S=2/3$, including $S=1/2$. At $0<S<1/2$ the class is $\mathsf{coRP}$. At $S=0$ it is $\mathsf{P}$.

\pagepart
\section{When the order changes with the input}\label{sec:plaindecision}

There is no reason for two probability functions to stay in the same order. I can choose $r$ arbitrarily in $[0,1]$ and $s$ arbitrarily in $[0,1/3]$. Write $P(w)$ for the maximum acceptance probability of a randomized proof test on $w$.

\begin{theorem}\label{thm:plain}
A language admits a verifier with bounds $((1+r)/2,s)$ exactly when it belongs to $\PS$ and some randomized proof test satisfies
\begin{align}
 w\in L&\quad\Longrightarrow\quad P(w)\ge\min(1,r(w)+\delta),\notag\\
 w\notin L&\quad\Longrightarrow\quad P(w)\le\max(0,s(w)-\delta)
 \label{eq:plain}
\end{align}
for some $\delta=2^{-p(|w|)}$ with $p$ a polynomial. The result holds for either score or both together. If $s$ is the probability of a polynomial-time fair-coin experiment, the following simpler test is equivalent in the presence of the space condition.
\begin{align}
 w\in L&\quad\Longrightarrow\quad P(w)>0\text{ and }P(w)\ge r(w),\notag\\
 w\notin L&\quad\Longrightarrow\quad P(w)=0\text{ or }P(w)<s(w).
 \label{eq:plainstrict}
\end{align}
\end{theorem}

For necessity use the space bound and the corrected test \eqref{eq:corrected}. By \eqref{eq:strictpass} and \eqref{eq:stricterror} I can take a polynomial upper bound on the exponent in the correction. If the original game has value zero, the corrected test has probability zero. This proves \eqref{eq:plain}, which implies \eqref{eq:plainstrict}.

For sufficiency require one accepting proof and tape as in Section~\ref{sec:eliminate}. Under \eqref{eq:plain} use $d=p(|w|)$ in Theorem~\ref{thm:bandmain}. On nonmembers with any accepting tape I have $P>0$ and hence $P+\delta\le s$. On the remaining nonmembers I reject. Under \eqref{eq:plainstrict}, use $d=k+j$ where the test and the program for $s$ toss $k$ and $j$ coins. A positive $P<s$ buys at least $2^{-k-j}$.

So I can state the general criterion entirely in terms of one ordinary proof test and one space decider. In the first two rows of Table~\ref{tab:orderlaw}, the tests already give a strict comparison with a sampled reference as in Sections~\ref{sec:eliminate} and \ref{sec:midpoint}.

\pagepart
\section{Moving a gap of one half}\label{sec:scale}

I now let the program specifying the bounds depend on the language. Only the rule for choosing $r$ will change. A constant is the simplest rule. A polynomial can specify how many heads I need in a row. A program can toss its own coins on the input.

\begin{theorem}\label{thm:scale}
Use a member threshold of $(1+r)/2$. In each row choose the rule for $r$ once per language. Put $n=|w|$ and require $0<r(w)\le1/8$ on all inputs. The columns specify the nonmember ceiling.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Rule for $r$ & $0$ & \color{pine}$\boldsymbol{r/2}$ & $r$ & $2r$\\
\midrule
$1/8$ & $\NP$ & \textcolor{pine}{$\MA$} & $\npp$ & $\PS$\\
$2^{-p(n)}$ & $\NP$ & \textcolor{pine}{$\SBP$} & $\npp$ & $\PS$\\
$\Prob\{C(w)=1\}$ & $\NP$ & \textcolor{pine}{$\PostBPP$} & $\npp$ & $\PS$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:scale}\par\smallskip
\small Table~\thetable. The gap is $1/2$ in the highlighted column and at least $5/16$ throughout.
\end{center}
Here $p$ is a polynomial with nonnegative integer coefficients and $C$ runs in polynomial time on fair coins, independently of the players. The entries hold for $v$, for $\normerr$ and for one verifier meeting both requirements. In the columns $0,r,2r$ each individual $C$ satisfying the bounds suffices.
\end{theorem}

\point{What the cap is for}
I used $1/8$ so that all four columns fit in the same table with a constant gap. The highlighted column has no need of this cap. Its second row still gives $\SBP$ with any nonnegative integer polynomial exponent. Its last row still gives $\PostBPP$ when I can choose a reference program for each language. I allow that program to have probability zero on some inputs.

In that column I can also take only the quantum score on members and the classical score on nonmembers. The lower bounds use a single verifier for both.

\pagepart
\subsection{A test with room to spare}\label{sec:half}

Let $r=\Pr\{C(w)=1\}$, with $0<r\le1$ on every word. If $C$ uses $j$ coins I have $r\ge2^{-j}$ since at least one tape accepts. Keep the member threshold at $(1+r)/2$ throughout this section.

\point{How much room does the transcript need?}
Suppose I have a randomized polynomial-time test of a private proof. Write $P$ for its largest acceptance probability. The following bounds suffice for the highlighted column of Table~\ref{tab:scale}.
\begin{equation}\label{eq:sparegap}
                       P\ge r\quad(w\in L),\qquad
                       P\le r/4\quad(w\notin L).
\end{equation}
First I need a space algorithm to get the transcripts. I could enumerate the proofs and tapes. Equivalently, I can compare the proof test with an independent experiment of probability $r/4$ by tossing a fair coin to select the proof test or the complement of the experiment. Some proof gives a strict majority exactly on members. Hence $L\in\npp\subseteq\PS$.

Use $d=j+2$ in Theorem~\ref{thm:bandmain}. I get the required member threshold. On nonmembers both scores are at most
\[
                         r/4+2^{-j-2}\le r/2 .
\]
I will use \eqref{eq:sparegap} for each of the three rows.

\point{When the threshold is a number}
For $r=1/8$ the two checks of Section~\ref{sec:both} give a randomized proof test with bounds $1/8$ and $1/16$. Repetition gives $\MA$. Conversely, for $L\in\MA$ use amplification of the private proof test to get bounds $1/8$ and $1/32$ or better. These are exactly the bounds in \eqref{eq:sparegap}. In each amplification I reuse the same proof on independent tapes and compare the observed fraction with a point strictly between the original bounds.

\point{Why the last column gives polynomial space}
Take any $L\in\PS$. Use $C$ itself as the proof test, ignoring the proof. Taking $d=j$ gives $(1+r)/2$ on members and at most $r+2^{-j}\le2r$ on nonmembers. Conversely $(1+r)/2\ge1/2$ and $2r\le1/4$, so the original space bound applies to either score.

\pagepart
\subsection{When I give you a polynomial}\label{sec:small}

For $\SBP$ I have a randomized polynomial-time algorithm with no proof. For some polynomial $p$ with nonnegative integer coefficients its acceptance probability is at least $a=2^{-p(n)}$ on members and at most $a/2$ on nonmembers \cite{bgm,kretschmer}. The algorithm may reject almost all the time even on members. The padding below also allows any polynomial-time computable nonnegative integer exponent bounded by a polynomial.

\point{Removing the proof}
Let $r=2^{-p(n)}$ in the game. Suppose the prover sends $m=m(w)$ bits. Draw a string of length $m$ uniformly. Run the two checks on this same string on $m+k$ independent tapes. Accept if every tape passes. Let $f(w)$ be the probability of acceptance. Put
\begin{equation}\label{eq:guessproof}
                   b=2^{-m}r^{m+k}.
\end{equation}
On members I guess a good string with probability at least $2^{-m}$. On nonmembers every string has pass probability at most $r/2$. Consequently
\begin{equation}\label{eq:guessed}
       f(w)\ge b\quad(w\in L),\qquad
       f(w)\le (r/2)^{m+k}=2^{-k}b\quad(w\notin L).
\end{equation}
This calculation also works for the input-dependent $r$ in the last row of the table.

Set $k=1$. The exponent $e(w)=m+p(n)(m+1)$ in $b=2^{-e(w)}$ can depend on the word. Take a polynomial $q(n)$ bounding $e(w)$ and require another $q(n)-e(w)$ fair coins to be zero. This scales both bounds by $2^{e(w)-q(n)}$, so the new reference is $2^{-q(n)}$ as required for $\SBP$.

\point{Going back to the game}
Given the $\SBP$ algorithm with reference $a$, run it twice independently and require both successes and three fresh zeros. Use $r=a^2/8$. The pass probability is at least $a^2/8$ on members and at most $a^2/32$ on nonmembers. Equation~\eqref{eq:sparegap} gives both scores. Here the exponent for the game is $2p(n)+3$.

\pagepart
\subsection{When I give you a program}\label{sec:post}

A $\PostBPP$ algorithm tosses fair coins and writes two bits, a decision and a flag \cite{bjs}. On each input the flag must be set with positive probability. Conditional on a set flag the decision must be correct with probability at least $2/3$.

\point{From a game to two bits}
Take $k=2$ in \eqref{eq:guessproof}. To generate an event with probability $b/2$, require $m+1$ zeros and $m+2$ independent successes of $C$. No estimate of $r$ enters the program.

Toss a fair coin for the decision. If it says yes, set the flag on success of the guessed proof test of probability $f$. If it says no, set the flag on the event of probability $b/2$. The flag probability is $(f+b/2)/2>0$. The conditional probability of yes is
\[
                 \frac{f}{f+b/2}.
\]
It is at least $2/3$ on members and at most $1/3$ on nonmembers by \eqref{eq:guessed}. I can discard the proof even if the original game met only the quantum lower bound and the classical upper bound.

\point{From two bits to a game}
Write $h$ for the probability of a set flag and $u$ for the probability of a set flag with a yes decision. On members $u\ge2h/3$ and on nonmembers $u\le h/3$. Choose
\[
                r=h^4/8,\qquad P=u^4.
\]
For $C$, require four set flags in four independent trials and three fresh zeros. For the pass test, require four set flags with four yes decisions. I have $0<r\le1/8$. On members $P\ge16h^4/81\ge r$. On nonmembers $P\le h^4/81\le r/4$. By \eqref{eq:sparegap} this proves the last entry in the highlighted column.

I chose one reference program per language. It comes from the flag of the particular computation deciding that language. The proof works without knowing the probability of seeing a set flag.

\pagepart
\subsection{References with zero probability}\label{sec:zeroref}

A program might never return one on a particular input. With $s=r/2$ and $r=0$, a member still needs a score of at least $1/2$. The count of tapes passing both checks need only be zero. I use the corrected test instead.

For any reference program with $0\le r\le1$, the corrected test on a game meeting the half-gap bounds has maximum probability $P$ satisfying
\[
  P\ge\min(1,r+\delta)\quad(w\in L),\qquad
  P\le r/2\quad(w\notin L)
\]
for some $\delta=2^{-p(n)}$. This follows directly from \eqref{eq:strictpass}, \eqref{eq:stricterror} and the zero case. In particular I only needed quantum completeness and classical soundness. The proof does not require $r/2\le1/3$.

Define a new experiment that accepts on success of the old one or on $p(n)$ fresh zeros. Its probability is
\[
                r'=1-(1-r)(1-\delta).
\]
This number is positive and $r\le r'\le\min(1,r+\delta)$. Thus the corrected proof test has bounds $(r',r'/2)$. Now I can guess the proof and use the flag in Section~\ref{sec:post}. The denominator is positive even where the original program never succeeded. In the converse direction the program constructed from the flag already has probability at most $1/8$ and strictly greater than zero.

\point{What has to be fixed?}
If I prescribe the zero program on every input, I get $(1/2,0)$ and hence $\NP$ by Theorem~\ref{thm:positive}. If I prescribe the program accepting on three zeros, I get $\MA$. Allowing the choice of program per language gives $\PostBPP$. None of these three statements requires a separation of the classes.

For the other three columns of Table~\ref{tab:scale}, apply Theorem~\ref{thm:positive} at zero, Theorem~\ref{thm:threeway} at $r$ and Section~\ref{sec:half} at $2r$. The smallest gap is $9/16-1/4=5/16$. This completes Theorem~\ref{thm:scale}.

\pagepart
\subsection{Moving the same gap without the proof}\label{sec:halfsolo}

I return to the highlighted column of Table~\ref{tab:scale}. Keep the cap $0<r\le1/8$. Take out the proof.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Rule for $r$ & With the proof & Without the proof\\
\midrule
$1/8$ & $\MA$ & $\BPP$\\
$2^{-p(n)}$ & $\SBP$ & $\SZK\cap\SBP$\\
$\Prob\{C(w)=1\}$ & $\PostBPP$ & $\SZK\cap\PostBPP$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:halfsolo}\par\smallskip
\small Table~\thetable. The bounds are $((1+r)/2,r/2)$ throughout.
\end{center}

The first row is Table~\ref{tab:fixed}. For the other rows use the first row of Table~\ref{tab:orderlaw} for each individual program. I have to establish which languages admit a coin test with bounds $(r,r/2)$ for a choice of $r$. The statistical zero knowledge condition is independent of the choice.

\point{A specified length rule}
The upper bound is the definition of $\SBP$ in Section~\ref{sec:small}. In the other direction I can multiply both the reference and the test probability by $1/8$ by requiring three additional zeros. This adds three to the exponent and enforces the cap.

\point{A program}
I have the $\PostBPP$ upper bound even with a proof. For the converse, write $g$ for the probability of setting the flag and $h$ for the probability of setting it and deciding yes. Use
\[
                     r=g^2/8,\qquad f=h^2/2 .
\]
These probabilities need only two independent runs and fair coins. On members $h\ge2g/3$ implies $f\ge2g^2/9\ge r$. On nonmembers $h\le g/3$ implies $f\le g^2/18\le r/2$. The probability $g$ is positive on every input.

For either of the last two rules the ceilings $r$ and $2r$ give $\SZK\cap\PP$ and $\SZK$ respectively without a proof. In the latter case use $D$ equal to the number of coins in the program for $r$. Then $r\ge 2^{-D}$, so Section~\ref{sec:pairbuild} applies even if I have no program for $2r$.

\pagepart
\section{One verifier for many comparisons}\label{sec:starts}

Give me two verifiers for the same language. Each accepts a member with probability at least $1/2$ under optimal play. Each accepts a nonmember with probability at most $1/3$. I want to get the first guarantee up to $5/8$.

Suppose the verifiers accept a particular nonmember with probabilities $1/100$ and $1/4$. You let me add a quarter on this word provided I stay at or below a third. I can go to $26/100$ with one verifier and $1/3$ with the other. If I give you the same replacement for both, I have to stay at or below $26/100$.

Now give me every verifier for the language meeting the original bounds. Among them is one that rejects this particular word with certainty. There is one for each nonmember. What can I do with a single replacement?

\begin{theorem}\label{thm:square}
Fix $F=v$ or $F=\normerr$. Let $L\in\PS$. A starting verifier $V$ has bounds $(1/2,1/3)$ for $L$. A replacement $W$ must have bounds $(5/8,1/3)$ for $L$. Write $F_w$ for the score at $w$. Require
\begin{equation}\label{eq:changebound}
                 F_w(W)\le F_w(V)+a\qquad(w\notin L).
\end{equation}
The languages admitting replacements are exactly those in the table.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Increase allowed & $\forall V\ \exists W$ & $\exists W\ \forall V$\\
\midrule
$a=1/4$ & $\PS$ & $\npp$\\
$a=0$ & $\MA$ & $\mathsf{NP}$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:square}\par\smallskip
\small Table~\thetable. In both columns $W$ is one verifier for all inputs.
\end{center}
I get the same table if I require both scores to meet the bounds and compare the larger new score with the smaller old one in \eqref{eq:changebound}.
\end{theorem}

\pagepart
\subsection{The two columns}\label{sec:common}

In the first column I can wait to see what your verifier does. In the second I have to meet every comparison with the same verifier. Both statements concern existence for a fixed language. I can use an algorithm for that language in constructing $W$. The players can choose their strategies separately on each input.

\point{One replacement}
Take any $w\notin L$. Start with any verifier for $L$ meeting the original bounds. There is one since $L\in\PS$ by the characterization in Section~\ref{sec:bandmain}. Change the program to reject on $w$. This preserves both bounds and gives score zero on $w$ in either experiment. A common $W$ must therefore have score at most $a$ on $w$.

The same argument works at every nonmember. Conversely all scores are nonnegative, so a ceiling $a$ suffices. In fact for any function $0\le a(w)\le1/3$, the right column asks exactly for a verifier with bounds $(5/8,a(w))$. I never have to decide whether $w$ is a nonmember in order to run $W$.

At zero I get $\mathsf{NP}$ by the two records in Theorem~\ref{thm:positive}. At a quarter I get $\npp$ by taking $s=1/4$ in Theorem~\ref{thm:threeway}. The left column follows from Theorem~\ref{thm:price} below.

\begin{corollary}\label{cor:exchange}
At an allowance of $1/4$ one replacement suffices whenever separate replacements exist if and only if $\PS=\npp$. With no increase allowed, the corresponding condition is $\MA=\mathsf{NP}$.
\end{corollary}
Each right entry is contained in the entry to its left. The reverse inclusion in either row says exactly that I can exchange the two quantifiers.

\point{What happens between the rows?}
At every fixed allowance strictly between zero and a quarter I get $\MA$ with separate replacements. The interesting case for separate replacements is an allowance approaching a quarter. Table~\ref{tab:orders} shows what happens if I have to choose the allowance before I receive the verifier.

\pagepart
\subsection{Where the quarter comes from}\label{sec:prices}

Say I have a way of hiding a fair bit on every member. On nonmembers the opponent can recover the bit with probability close to one. I ask for the bit and accept a wrong answer. On a member I get a half. Now on a quarter of my tapes I accept either answer. This gives
\[
                       \frac14+\frac34\cdot\frac12=\frac58 .
\]
On a nonmember I have to pay the quarter plus whatever probability of error remains in decoding the bit.

If you gave me a ceiling of a quarter, I have already used up the entire allowance. If you let me add a quarter to the old value, I can pay for the decoding error out of the old value. I need to know how small a positive value can be. I also have to get rid of the decoding error altogether on every word with value zero.

\begin{theorem}\label{thm:price}
In the first column of Table~\ref{tab:square}, use the following conditions in place of \eqref{eq:changebound}.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Additional condition for all $w\notin L$ & Languages\\
\midrule
$F_w(W)\le F_w(V)+1/4$ & $\PS$\\
$F_w(W)\le F_w(V)+a$, fixed $0\le a<1/4$ & $\MA$\\
$F_w(W)\le1/4$ & $\npp$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:price}\par\smallskip
\small Table~\thetable. Every row still has the ceiling $1/3$.
\end{center}
These equalities also hold if I require both scores throughout. In each row I can insist that a zero score on any nonmember stay zero.
\end{theorem}

\begin{corollary}\label{cor:price}
Fix any $0\le a<1/4$. Reducing the allowance from $1/4$ to $a$ for all languages in $\PS$ is equivalent to $\PS=\MA$. In the $\MA$ case I can do the following for any polynomial $p$ with nonnegative integer coefficients. On members I get both scores equal to one. On each nonmember the new quantum score is at most $2^{-p(|w|)}$ times the old game value.
\end{corollary}

For the third row, Theorem~\ref{thm:threeway} applied with $s=1/4$ gives exactly $\npp$. To preserve the starting verifier's zeros as well, require the two records in \eqref{eq:tworecords} for $V$ before running the new verifier.

\pagepart
\subsection{How much can I save?}\label{sec:orders}

Instead of the whole quarter, let me add
\begin{equation}\label{eq:rebate}
                  a_p(n)=\frac14-2^{-p(n)-2}
\end{equation}
on each nonmember of length $n$. Here $p$ is a polynomial with nonnegative integer coefficients. I include $p=0$, in which case I cannot increase the score at all.

\begin{theorem}\label{thm:order}
Take the starting and replacement bounds in Theorem~\ref{thm:square}. Use $a_p(|w|)$ for $a$ in \eqref{eq:changebound}. With either score I obtain
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Choice of polynomial & Order & Languages\\
\midrule
One per verifier & $\forall V\,\exists p\,\exists W$ & $\PS$\\
One per language & $\exists p\,\forall V\,\exists W$ & $\npp$\\
One constant per language & $\exists c\in\mathbb N\,\forall V\,\exists W$, $p=c$ & $\MA$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:orders}\par\smallskip
\small Table~\thetable. I fix the language before all the displayed choices.
\end{center}
The first two rows hold simultaneously for both scores with the comparison in Theorem~\ref{thm:square}. In the first row I can take any polynomial upper bound on the original verifier's coin count. In the last row any one choice of $c$ gives $\MA$ even if fixed in advance.
\end{theorem}

Suppose I have already chosen $p$ for my language. You can now give me a verifier that accepts nonmembers with probability at most $2^{-p(n)-2}$. Your verifier cancels my entire saving in \eqref{eq:rebate}. I have to meet an absolute ceiling of a quarter. This explains why the middle entry agrees with the upper right corner of Table~\ref{tab:square}.

I can also fix the allowance $1/4-2^{-2^n-2}$ in advance for every language and every verifier and still get all of $\PS$. I prove this together with Theorem~\ref{thm:order} in Section~\ref{sec:rates}.

\pagepart
\section{Which verifier gets chosen first?}\label{sec:finite}

Take either score and fix a language $L\in\PS$. I write $W\sim V$ if $W$ is a replacement for $V$. In particular, $W$ meets the new bounds and satisfies \eqref{eq:changebound} on \emph{every} nonmember. I allow the increase $a(w)$ to depend on the input. The quantifiers below are over whole programs. A replacement runs on the input $w$ with its own proof, coins and opponent. It receives no description of $V$ at run time.

\begin{theorem}\label{thm:family}
If each starting verifier has a replacement, then every finite set of starting verifiers has one replacement that works for all of them. If a finite list of replacements covers every starting verifier, one entry on that list works for every starting verifier.
\end{theorem}

\point{Two starting verifiers}
Let $V_1,V_2$ use $k_1,k_2$ coins at $w$. First I construct another starting verifier $U$. In Theorem~\ref{thm:bandmain} take $P=0$ and $d=k_1+k_2+2$. Add a check of the two records \eqref{eq:tworecords} for $V_1$ and another such check for $V_2$. Every member has both pairs. For each nonmember I get
\[
                 \normerr_w(U)\le \min\{v_w(V_1),v_w(V_2)\}.
\]
In fact if either pair is missing I get zero. Otherwise Theorem~\ref{thm:positive} gives $v_w(V_i)\ge2^{-k_i-1}$ for each $i$. In both cases I stay below one third. Apply this construction repeatedly for any finite set. Any replacement for the last $U$ works against all the starting verifiers in the set.

\point{A finite list of replacements}
Suppose every entry fails somewhere. For each entry choose a starting verifier that defeats it. Combine these finitely many starting verifiers into $U$ as above. An entry that worked for $U$ would work for its own counterexample. This contradiction proves the second assertion.

Thus in Table~\ref{tab:square} I can give you a finite collection to meet in the left column and let you select from a finite list in the right column. There is no size bound in either statement.

\pagepart
\subsection{Drawing a replacement at random}\label{sec:draw}

Before I give you a starting verifier $V$, you choose a distribution over programs. A draw selects the entire program $W$. To count as a success the selected program has to work on all inputs. I use $\Pr_W$ only for this draw. The coins of each verifier have already been accounted for in its score.

\begin{theorem}\label{thm:chance}
For any such distribution,
\begin{equation}\label{eq:chance}
      \inf_V\Pr_W\{W\sim V\}
        =\Pr_W\{\text{for every starting verifier } V,\ W\sim V\}.
\end{equation}
For any fixed $0<p\le1$, the languages in $\PS$ for which a distribution can make the left side at least $p$ are exactly the languages in the right column of Table~\ref{tab:square} at the corresponding allowance.
\end{theorem}

Every program on the right works for each $V$, giving one inequality. To get the other I count failures. Take any finite set of programs that each fail against at least one starting verifier. Choose one counterexample for each and combine them as in Section~\ref{sec:finite}. This gives a single $U$ against which the entire finite set fails.

Programs have finite descriptions. The probability of drawing a program that fails somewhere is the supremum of the masses of finite subsets of such programs. I have just shown that the supremum over starting verifiers of the probability of failure is at least this large. It cannot be larger since failure against a particular verifier implies failure somewhere. Taking complements proves \eqref{eq:chance}.

For example, suppose each starting verifier has probability at least $1/100$ of being covered by a random draw. At least $1/100$ of the mass must then be on programs that meet the bounds against all starting verifiers simultaneously. Pick any such program of positive mass. Conversely, if you have one common replacement, you can put probability one on it.

The equality is independent of whether the distribution is efficiently samplable. The assumption doing the work is that the distribution is fixed before I choose $V$.

\pagepart
\section{How to pay for the guess}\label{sec:payment}

I prove the first two rows of Table~\ref{tab:price} here. I use the count of both replies and the two records in \eqref{eq:tworecords}. In the proof let $k=k(w)$ be the number of coins used by the original verifier $V$ at $w$.

\point{An allowance of a quarter}
Give me a polynomial-space decider for $L$. In the construction of Section~\ref{sec:bandmain} use a pass probability of exactly $1/4$. Choose the number of transcripts so the additive error is at most $2^{-k-4}$. Before adding a witness I now have
\begin{align*}
     v_w(W)=\normerr_w(W)&=5/8 &&(w\in L),\\
     v_w(W)\le\normerr_w(W)&\le1/4+2^{-k-4} &&(w\notin L).
\end{align*}
For a general pass probability $p_x$ on a fixed witness, the nonmember bound I use here is $p_x+4096\cdot2^{-m}$ from Section~\ref{sec:bandmain}. I can make the last term at most $2^{-d}$ simply by using $m=2d+16$. This choice works for every nonnegative integer $d$ computable in polynomial time in unary.

Now require the private message to include two records for $V$ satisfying \eqref{eq:tworecords}. As in Section~\ref{sec:bothends}, reject on a failed check. Every member has the records since its original score is positive. On a nonmember without the records I get zero. On a nonmember with the records,
\[
    2^{-k-4}\le2^{-k-1}\le v_w(V),\qquad
    1/4+2^{-k-4}\le5/16<1/3 .
\]
This proves the first row even if I take the larger new score and compare it with the smaller old score.

\point{Any smaller allowance}
Fix $0\le a<1/4$. Choose a positive constant $b<1/4-a$ with $b\le1/3$. I can arrange for a starting verifier with both scores at least a half on members and at most $b$ on nonmembers by Theorem~\ref{thm:tolerance}. Use all words for $B$ and choose a sufficiently large constant for $p$.

By hypothesis I can replace this verifier. The new verifier has a score at least $5/8$ on each member and a score at most $b+a<1/4$ on each nonmember. Testing both replies gives a private proof with a constant gap by \eqref{eq:trap}. Thus $L\in\MA$.

\pagepart
\subsection{Perfect completeness with a relative error bound}\label{sec:perfect}

Assume $L\in\MA$. Given a starting verifier $V$, I want to reduce the error on each nonmember by a factor of $2^{p(|w|)}$. Put $d=p(|w|)+k(w)+1$. I use the perfect completeness theorem for Merlin--Arthur proofs \cite{fgmsz}. I give the parameters since I will use the resulting error relative to $V$.

Start with an $\MA$ verifier with both errors at most $1/12$. Let $j$ be its coin count. Put $r=2j+1$ and $b=r+d$. Use the vote in Section~\ref{sec:middle} on $2b$ copies. It takes $K=2bj$ coins and has both errors at most $2^{-b}$. I need just one proof for this vote.

\point{Covering the tapes}
I have the prover send the proof and $r$ shifts $u_i\in\bit^K$. Draw $z\in\bit^K$ uniformly. Run the vote on each $z\oplus u_i$ and accept if any vote accepts.

On a member take a good proof. Let $D$ be the tapes on which the vote fails. A list of shifts fails to cover all tapes if some $z$ has $z\oplus u_i\in D$ for every $i$. The number of bad lists is at most $2^K |D|^r$. To specify a bad list I can give $z$ and the $r$ elements of $D$, with repetitions allowed. Dividing by the number of lists gives at most $2^{K-br}<1$ since $br=K+b$. Some list covers all tapes. This is Lautemann's argument \cite{lautemann}. For another Lean development of perfect completeness and the covering argument see \cite{csperfect}.

On a nonmember each shifted tape is uniform. A union bound gives error at most $r2^{-b}\le2^{-d}$. I can ignore the opponent entirely.

\point{Relative to the old game}
Add the two records for $V$ to this private message. The test preserves perfect completeness. On a nonmember without the records I get zero. On every other nonmember the higher new score is at most
\[
          2^{-d}=2^{-p(|w|)}\,2^{-k(w)-1}
                    \le2^{-p(|w|)}v_w(V).
\]
This proves Corollary~\ref{cor:price} and completes the second row. I can require a factor of one by taking $p=0$.


\pagepart
\section{When I have to name the saving}\label{sec:rates}

\point{One polynomial per verifier}
Suppose $V$ uses $k=k(w)$ coins. Use the same replacement as in Section~\ref{sec:payment}. It scores zero on nonmembers without the two records. For every other nonmember, any $p$ with $p(|w|)\ge k$ gives
\[
    \normerr_w(W)\le\frac14+2^{-k-4}
       \le\frac14-2^{-p(|w|)-2}+2^{-k-1}
       \le a_p(|w|)+v_w(V).
\]
The original verifier runs in polynomial time. I can therefore choose one $p$ for all words. I could even use $k(w)$ itself for the exponent $p(|w|)$ in the bound.

\point{One polynomial per language}
Suppose instead that I have already chosen $p$. Theorem~\ref{thm:tolerance} supplies a starting verifier with both scores at most $2^{-p(|w|)-2}$ on every nonmember. Any replacement must therefore meet the absolute ceiling $1/4$. Apply Theorem~\ref{thm:threeway} to obtain $L\in\npp$.

Conversely, take the test in Section~\ref{sec:frommajority} with $s=1/4$. Let $P(w)$ be its largest pass probability and $u(w)$ its coin count. For some polynomial $p$ bounding $u$,
\[
   w\in L\ \Longrightarrow\ P(w)>1/4,\qquad
   w\notin L\ \Longrightarrow\ P(w)\le1/4-2^{-p(|w|)-2}.
\]
I used the common denominator $2^{u(w)+2}$ for the second inequality. This test is independent of $V$. Use the transcript construction with this pass test and additive error $2^{-k-4}$. Require the two records for $V$. The same calculation as above gives both scores at least $5/8$ on members and the required comparison on every nonmember.

\point{One constant per language}
For any constant $p=c$ the allowance in \eqref{eq:rebate} is nonnegative and strictly smaller than $1/4$. Theorem~\ref{thm:price} applies. This proves Theorem~\ref{thm:order}.

\pagepart
\subsection{The exact test for a variable allowance}\label{sec:ratecriterion}

Let $a(w)\in[0,1/4]$ be arbitrary, even noncomputable. The verifier need never evaluate $a(w)$. The following criterion explains why a sufficiently small saving costs nothing even when I name it in advance.

\begin{theorem}\label{thm:limits}
Let $L\in\PS$. In the first column of Table~\ref{tab:square} use $a(w)$ in \eqref{eq:changebound}. Replacements exist precisely when the following holds. For every nonnegative integer $d(w)$ computable in polynomial time in unary, there exists a polynomial-time randomized test of a private proof whose maximum acceptance probability $P(w)$ satisfies
\begin{equation}\label{eq:limits}
       P(w)\ge1/4\quad(w\in L),\qquad
       P(w)\le a(w)+2^{-d(w)}\quad(w\notin L).
\end{equation}
The same criterion works for both scores together.
\end{theorem}

\point{Necessity}
Start with nonmember scores at most $2^{-d(w)-2}$ by Theorem~\ref{thm:tolerance}. Take the replacement. Its score on a nonmember is at most $a(w)+2^{-d(w)-2}$. Use its corrected test \eqref{eq:corrected} as the test of the private proof. The lower bound follows from \eqref{eq:strictpass} at $5/8$. The upper bound follows from \eqref{eq:stricterror} and the zero case.

\point{Sufficiency}
Given $V$, choose $d(w)=k(w)+5$ and use \eqref{eq:limits} to set the pass probability. Allow the transcript an additional $2^{-d(w)}$ of error. Require the two records for $V$. On members I get at least $5/8$. On nonmembers with the records I get at most
\[
          a(w)+2^{-k(w)-4}\le\min\{1/3,a(w)+v_w(V)\}.
\]
On nonmembers without them I get zero. This proves both directions.

\point{One saving for all languages}
Set $a(w)=1/4-2^{-2^n-2}$, where $n=|w|$. Fix $d$. For all sufficiently long inputs $2^n>d(w)$, so the test that passes exactly a quarter of the time meets \eqref{eq:limits}. On the finitely many remaining inputs use a table of the correct answers. I can put this table into the program since $d$ is fixed before I choose the test.

\pagepart
\section{Classical and quantum witnesses}\label{sec:application}

There are two different quantum experiments behind the class comparisons. In the first I use qutrits to measure the usefulness of a second gate. In the second I ask how much freedom to give a prover preparing a witness.

\point{A verifier with a very small gap}
A polynomial-time quantum verifier can ask for a polynomial-size quantum witness. If the gap between completeness and soundness can be inverse exponential, the language class is $\mathsf{PreciseQMA}=\PS$ by Fefferman and Lin \cite[Corollary~3]{preqma}. Restrict the witness to a classical string under the corresponding precise verification convention. The resulting class is $\mathsf{PreciseQCMA}=\npp$ \cite[Sec.~2]{preqcma}. I use these identities for decision languages.

Consequently, the following assertions are equivalent.
\begin{enumerate}
\item Every language with a precise quantum verification procedure admits one with a classical witness.
\item In the first row of Table~\ref{tab:square} I can always give you the same replacement for all starting verifiers.
\item For every language in $\PS$ there is a distribution on replacements that works against each starting verifier with probability at least $1/100$ at an allowance of a quarter.
\item In Table~\ref{tab:orders} I can always name one polynomial for the language before you give me a starting verifier.
\end{enumerate}
By the two published identities the first assertion says $\PS=\npp$. Corollary~\ref{cor:exchange}, Theorem~\ref{thm:chance} and Theorem~\ref{thm:order} give the other three equivalences. In the first assertion the verification procedure may change along with the witness.

\point{An experiment with a constant gap}
Each game in these tables keeps a constant gap. Its private message is classical. I vary the comparison required on every nonmember. In the parity experiment I apply the comparison to the difference of two error ratios, one for each verifier. Measuring the same class of languages with the two scores does not require the scores on a given verifier to agree.

\pagepart
\section{Two separate improvements}\label{sec:scales}

First let me change the verifier freely. I can raise the lower bound, lower the upper bound, or do both. I write a pair in the order (completeness, soundness). The first four cases I need are
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Soundness & Completeness $1/2$ & Completeness $5/8$\\
\midrule
$1/3$ & $\PS$ & $\PS$\\
$1/8$ & $\PS$ & $\MA$\\
\bottomrule
\end{tabular}
\end{center}
The two improvements preserve $\PS$ separately. I get $\MA$ if I ask one verifier to give me both. I can make either improvement larger as a function of the length.

\begin{theorem}\label{thm:nine}
For $n=|w|$ put $i=n+1$ and $j=2^n$. For integers $r\ge0$ put
\begin{equation}\label{eq:precision}
               c_r=\frac23-\frac{4^{-r}}6,\qquad s_r=\frac{2^{-r}}4 .
\end{equation}
Each entry is the class of languages recognized with the indicated bounds. I get the same table for $v$, for $\normerr$ and for one verifier meeting both bounds under both scores.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & \multicolumn{3}{c}{Completeness}\\
\cmidrule(l){2-4}
Soundness & $1/2$ & $c_i$ & $c_j$\\
\midrule
$1/3$ & $\PS$ & $\PS$ & $\npp$\\
$s_i$ & $\PS$ & $\MA$ & $\MA$\\
$s_j$ & $\mathsf{NP}$ & $\mathsf{NP}$ & $\mathsf{NP}$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:nine}\par\smallskip
\small Table~\thetable. The gap in every entry is at least $1/6$.
\end{center}
\end{theorem}

The four constant cases follow by relaxing the corresponding entries for $c_i$ and $s_i$, together with the upper bound of Theorem~\ref{thm:middle}. I use the same table for one verifier giving both scores. In particular the two easy-looking changes can always be combined if and only if $\PS=\MA$.

\point{What I use from earlier work}
Liu's sampler theorem \cite{liu} already implies the one-bit game for $\PS$ at the starting bounds. Section~\ref{sec:liu} gives the deduction. I build the question directly from transcripts so I can control its error on every submission and use those same transcripts in the gate experiment.

\pagepart
\subsection{Two improvements and one verifier}\label{sec:axes}

In Table~\ref{tab:nine} I fix one program for a language. I have to use it at every length. I can change the program when I move to a different cell. The verifier need never calculate $2^n$ or write down the bound it achieves. For example, to get the entire bottom row for a language in $\mathsf{NP}$ I check the witness and ignore the opponent. I get completeness one and soundness zero.

\begin{corollary}\label{cor:joint}
The following statements are equivalent.
\begin{enumerate}
\item $\PS=\MA$.
\item Whenever a language has a verifier for $(c_i,1/3)$ and a verifier for $(1/2,s_i)$, it has a verifier for $(c_i,s_i)$.
\end{enumerate}
The equivalence holds under any of the three interpretations of the table.
\end{corollary}

I take the intersection of the two classes in the premise. Each is $\PS$. The conclusion is membership in $\MA$. The reverse inclusion $\MA\subseteq\PS$ follows by reading left from the middle cell.

\point{Four other questions}
A move in the following table is possible for every language in the starting cell if and only if the equality in the last column holds.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Start & Finish & Equality\\
\midrule
$(c_i,1/3)$ & $(c_j,1/3)$ & $\PS=\npp$\\
$(1/2,s_i)$ & $(1/2,s_j)$ & $\PS=\mathsf{NP}$\\
$(c_j,1/3)$ & $(c_j,s_i)$ & $\npp=\MA$\\
$(c_i,s_i)$ & $(c_i,s_j)$ & $\MA=\mathsf{NP}$\\
\bottomrule
\end{tabular}
\end{center}
For each move the finishing class is already contained in the starting class. A stronger guarantee implies a weaker one. In the second row I can even substitute zero for $s_j$. Section~\ref{sec:positive} gives the reason.

\point{How I prove the table}
I use two facts about a single run of the verifier. I can count the tapes on which both replies work. I can also look for two records that give the opponent the same question. The count gives me the first row. The records give me the last. The distinction between testing one reply and testing both explains the middle row.


\pagepart
\subsection{Fixed completeness at soundness one third}

Write $\game(c)$ and $\pred(c)$ for the two language classes with completeness $c$ and soundness $1/3$, using $v$ and $\normerr$ respectively. I can suppress the first message by setting $|x|=0$. In that case I still toss coins and I still send a question.

\begin{theorem}\label{thm:threshold}
For each fixed $1/3<c<1$ the classes $\game(c)$ and $\pred(c)$ coincide. The table gives the class for each choice of first message. For every language in the indicated class one verifier suffices for both scores.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
First message & $1/3<c<2/3$ & $c=2/3$ & $2/3<c<1$\\
\midrule
Polynomially many bits & $\PS$ & $\npp$ & $\MA$\\
None & $\SZK$ & $\SZK\cap\PP$ & $\BPP$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:cases}\label{eq:three}\par\smallskip
\small Table~\thetable. Soundness $1/3$ throughout. The opponent returns one bit.
\end{center}
With two reply bits and the private first message the game gives $\PS$ at $2/3$.
\end{theorem}

\begin{corollary}\label{cor:amp}
Let $1/3<c<2/3$. In either experiment, every language meeting $c$ can meet $2/3$ if and only if $\PS=\npp$ with a first message, or $\SZK\subseteq\PP$ without one. Raising $2/3$ to any fixed $c'\in(2/3,1)$ for all languages is equivalent to $\npp=\MA$ or $\SZK\cap\PP=\BPP$, respectively.
\end{corollary}

Reading across either private or empty row gives nested classes. Every verifier meeting the higher target meets the lower one. The corollary follows even if I allow a completely different verifier for each new target.

\pagepart
\subsection{At or above two thirds}\label{sec:abovethird}

Take the test of both replies in Section~\ref{sec:both}. Suppose the verifier has completeness $c$ at soundness $1/3$. On members some $p_x$ is at least $2c-1$. On nonmembers all $p_x$ are at most $1/3$. If $c>2/3$ these are separated by a constant. Merlin sends $x$ and Arthur tests the middle column. Repeating the test independently on that one $x$ gives the usual $\MA$ parameters. In the other direction amplify an $\MA$ verifier to the desired parameters and ignore the opponent. Each tape accepts either both answers or neither. All the numbers in \eqref{eq:trap} up to and including $\max_x u_x$ are then equal.

Without a first message the same argument gives $\BPP$ above two thirds.

At $c=2/3$ the endpoints meet. But no $p_x$ is $1/3$. Every tape has probability $2^{-k}$ for some common $k$. I have proved
\begin{equation}\label{eq:major}
          w\in L\quad\Longleftrightarrow\quad
   \exists x\quad \Pr_z\{V(x,z,0)=V(x,z,1)=1\}>1/3
\end{equation}
for either experiment under the stated promise. If the value lies strictly between the thresholds the count need not decide whether it reaches $2/3$. On two extra fair bits accept immediately on $00$ and otherwise test both answers. The acceptance probability $(1+3p_x)/4$ exceeds $1/2$ exactly when $p_x>1/3$.

I can use the existential majority characterization in Section~\ref{sec:both}.

\pagepart
\section{Choosing the members and the nonmembers}\label{sec:bothends}

Suppose you want better guarantees on a particular collection of inputs. You can give me an arbitrary set $S$ of members of $L$ and an arbitrary set $T$ of nonmembers. You need never give me an algorithm for either set. The verifier gets just the word $w$.

\begin{theorem}\label{thm:twoends}
Require at least $2/3$ on $S$ and at least $1/2$ on $L\setminus S$. Require zero on $T$ and at most $1/3$ on the remaining nonmembers. One verifier exists if and only if $L\in\PS$ and there are languages $A\in\npp$, $B\in\mathsf{NP}$ with
\begin{equation}\label{eq:twoends}
                    S\subseteq A\subseteq L\subseteq B\subseteq T^c .
\end{equation}
I can replace $2/3$ by $c_{2^n}$, zero by $s_{2^n}$, or both. The criterion holds for either score and for both scores together.
\end{theorem}

For the exact targets take $A$ from the right side of \eqref{eq:major} and $B=B_V$ from Theorem~\ref{thm:positive}. The baseline bounds give $L\in\PS$ by Theorem~\ref{thm:threshold}. For the approximate targets I only have to correct finitely many words in these two languages, as I show in Sections~\ref{sec:tapes} and~\ref{sec:guard}.

\point{A second witness}
Suppose I have a verifier meeting the member targets and the bound of $1/3$ on every nonmember. Ask for a witness of membership in $B$ in addition to the private proof. Ask the same question as before. If the witness fails, reject regardless of the answer.

On $B$ the prover can always include a valid witness. An invalid one cannot improve acceptance. It cannot increase the quantum error either. The predictor can play as before on acceptance and use the perfect strategy on rejection. A failed witness only replaces a possible error by a correct answer. Outside $B$ I now get zero for both scores.

This proves sufficiency once I construct the verifier for the member targets. Theorem~\ref{thm:profile} does that with the language $A$.


\pagepart
\section{How close to two thirds?}\label{sec:tapes}

I use $c_r$ from \eqref{eq:precision}. The first three terms are $1/2$, $5/8$ and $21/32$.
For each member of $L$ specify a real number $t(w)\in[1/2,2/3]$. I want one verifier with score at least $t(w)$ on every member and at most $1/3$ on every nonmember. The specification may assign different numbers to words of the same length. It need not be computable. I give the verifier just $w$.

\begin{theorem}\label{thm:profile}
Choose a row of the table.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
First message & Class of $L$ & Class of $A$\\
\midrule
Polynomially many bits & $\PS$ & $\npp$\\
None & $\SZK$ & $\PP$\\
\bottomrule
\end{tabular}
\end{center}
In either experiment the specification is attainable if and only if $L$ belongs to the indicated class and there exist a polynomial $p$ and a language $A$ in the last column satisfying
\begin{equation}\label{eq:cover}
       \{w\in L:t(w)>c_{p(|w|)}\}\ \subseteq\ A\ \subseteq\ L .
\end{equation}
The polynomial takes nonnegative integer values. One verifier then meets the specification in both experiments.
\end{theorem}

Take any $S\subseteq L$. Ask for $2/3$ on $S$ and $1/2$ on the remaining members. The set on the left in \eqref{eq:cover} is exactly $S$ for \emph{every} $p$. The whole question is whether I can put a language of the indicated class between $S$ and $L$. The test for $A$ can accept more members than you asked for. It has to exclude every nonmember. Taking $S=L$ forces $A=L$.

\point{An example}
Tell me to reach two thirds on members whose first bit is one. Let $R$ be the set of words starting with one. In the first row I need $L\in\PS$ and $L\cap R\in\npp$. If I have $A$ I can intersect it with $R$ to get $L\cap R$. Conversely I can take $A=L\cap R$. The second row gives the same test with $\SZK$ and $\PP$. Specifying the members one at a time would lose the issue. I could just put any finite list in my program.

\pagepart
\subsection{What changes with the sixth coin}

Suppose the verifier has $k$ fair coins and no submission $x$ passes the counting test in \eqref{eq:major}. Then \eqref{eq:trap} gives
\begin{equation}\label{eq:paircoin}
       v(V)\ \le\ \normerr(V)\ \le\
       \frac12+\frac{\lfloor 2^k/3\rfloor}{2^{k+1}}
       =c_{\lfloor k/2\rfloor}.
\end{equation}
The remainder of $2^k$ on division by three is one for even $k$ and two for odd $k$. That is why adding a coin to an even number of coins leaves the bound unchanged.

To attain it use a one-bit submission $x$. Send the same question on every tape. Accept both answers on $\lfloor 2^k/3\rfloor$ tapes. On every other tape accept if $a=x$. The first prover can make $x$ uniform and the opponent can make $a$ uniform. The two bounds agree. By \eqref{eq:trap} both experiments attain \eqref{eq:paircoin}. This example attains the numerical bound at one input. It makes no claim about a language on nonmembers.

\begin{center}
\begin{tabular}{@{}rcccccc@{}}
\toprule
Verifier coins $k$ & 0 or 1 & 2 or 3 & 4 or 5 & 6 or 7 & 8 or 9 & 10 or 11\\
\midrule
With one private bit & $1/2$ & $5/8$ & $21/32$ & $85/128$ & $341/512$ & $1365/2048$\\
\bottomrule
\end{tabular}
\end{center}

Consequently a verifier attaining $c_r$ needs at least $2r$ coins unless some submission passes the count.

\point{What the coin count gives me}
Let $A$ be the set of words for which some submission passes the count in \eqref{eq:major}. If there is no first message I test the empty string. This puts $A$ in the last column of Theorem~\ref{thm:profile}. On nonmembers the count cannot pass. Choose a single polynomial $p$ bounding the number of coins on every input. On any member outside $A$,
\[
             t(w)\le c_{\lfloor k/2\rfloor}\le c_{p(|w|)} .
\]
Also $L$ belongs to the middle column by the $1/2$ bound of Theorem~\ref{thm:threshold}. This proves necessity in Theorem~\ref{thm:profile}.

At $k=4$ I can mark at most five out of sixteen tapes for both replies. The other eleven can accept one each. I get $5/16+11/32=21/32$. At five coins the counts are ten and twenty-two. The fraction is unchanged. At six coins I can mark twenty-one tapes and get $85/128$.

\pagepart
\subsection{What I lose without a private bit}\label{sec:missing}

Take two coins. I have four tapes. I can accept both answers on just one tape if the count in \eqref{eq:major} is to fail. On each of the other three tapes I can accept a single answer. With a private bit I can split those three tapes evenly in expectation. Without the bit one answer has to get fewer tapes.

\begin{theorem}\label{thm:bit}
Fix one input and $k$ fair coins. Require $p_x\le1/3$ for every private submission, including the empty one when the prover is absent. Put
\[
 N=2^k,\quad U=\frac{N+\lfloor N/3\rfloor}{2N},\quad
 M=\frac{\lfloor 2N/3\rfloor}{N},\quad D=U-M .
\]
With one private bit both scores have maximum $U$. Without a private proof the maximum of $v$ is $M$. The maximum $Q$ of $\normerr$ satisfies
\begin{equation}\label{eq:missing}
                \frac{D^2}{3U}\le U-Q\le \frac{21D^2}{20U}.
\end{equation}
One verifier attains $M$ and $Q$ together. For odd $k$, $D=0$. For even $k$, $D=1/(2N)$. For either score the minimum number of verifier coins needed to attain $c_r$ is $2r$ with a private bit and $2r+1$ without it.
\end{theorem}

With two fair coins and one private bit both maxima are $5/8$. Without the bit the game value falls to $1/2$, while $479/800\le Q\le37/60$. The larger the prediction-error ratio, the less error the auxiliary gate removes.

For any positive even $k$ the prediction score recovers more than half the difference $U-M$. As $k$ increases through even values the classical loss is proportional to $2^{-k}$ and the quantum loss to $4^{-k}$. I give the exact expression for $Q$ and prove the theorem in Section~\ref{sec:missingproof}.

\pagepart
\subsection{Two targets that never reach the threshold}

\begin{theorem}\label{thm:precision}
Let $r(w)$ be any nonnegative integer and require completeness $c_{r(w)}$ on each member. If a polynomial in the length of $w$ bounds $r(w)$, the classes with and without a first message are $\PS$ and $\SZK$. If $r(w)$ eventually exceeds every polynomial in the length of $w$, the classes are $\npp$ and $\SZK\cap\PP$. Each statement holds for both scores.
\end{theorem}

Here is the deduction from Theorem~\ref{thm:profile}. With a polynomial bound I can take that bound as $p$ and take $A=\varnothing$. In the second case $c_{r(w)}>c_{p(|w|)}$ on every sufficiently long word. Thus $A$ and $L$ agree except on finitely many words. I can add the missing members to $A$ by a finite lookup. Conversely, when $L$ itself belongs to both required classes I can take $A=L$. A majority test with a guessed proof can be evaluated in polynomial space, by enumeration.

\point{What would amplification prove?}
A target $c_n$ specifies a gap of $4^{-n}/6$ from two thirds. The target $c_{2^n}$ specifies a gap of $4^{-2^n}/6$. Neither target reaches two thirds. Theorem~\ref{thm:precision} gives
\[
\begin{array}{ll}
 \text{With a proof} &
  \text{amplification from }c_n\text{ to }c_{2^n}\ \Longleftrightarrow\ \PS=\npp,\\[2pt]
 \text{Without a proof} &
  \text{amplification from }c_n\text{ to }c_{2^n}\ \Longleftrightarrow\ \SZK\subseteq\PP .
\end{array}
\]
Amplification means that every language at the first target admits a verifier at the second, with the same reply length and the same soundness. There is no requirement to transform the first verifier effectively. Starting at $1/2$ and going all the way to $2/3$ gives the same equivalences.

\point{What if the extra precision is needed only on $S$?}
Fix any $S\subseteq L$. Require at least $1/2$ on every member. Suppose I can attain $c_{2^n}$ on $S$. For every sufficiently long word in $S$ I have $2^n>p(n)$ for the polynomial in Theorem~\ref{thm:profile}. Thus $A$ contains every such word. I can add the finitely many missing members of $S$ to $A$ without admitting a nonmember. The new test for $A$ lets a replacement verifier attain $2/3$ on all of $S$. This holds in either row of the theorem. I never needed a membership test for $S$. The same proof works for any exponent eventually exceeding every polynomial.

\point{Which coins count?}
The $k$ coins belong to the verifier. Both players can randomize privately. In the prediction problem I draw a reply and a hidden bit to form the message, then a gate label and a parity mask. The draws in this fixed experiment leave the count $k$ unchanged.

I next show how to keep the guarantees of a verifier I already have.

\pagepart
\section{Which scores can I raise?}\label{sec:upgrade}

Call a verifier $V$ for $L$ correct if, for one fixed choice of $v$ or $\normerr$, the score is at least $1/2$ on every member and at most $1/3$ on every nonmember. Both scores can be evaluated on the same input. I write $v_w(V)$ and $\normerr_w(V)$ when the input matters.

\begin{theorem}\label{thm:upgrade}
Let $V$ be correct for $L$ and allow a polynomial-length private proof. For any polynomial $d$ with nonnegative integer values there exists a verifier $W$ such that
\begin{align}
 w\in L &\ \Longrightarrow\
 v_w(W)=\normerr_w(W)\ \ge\ \max\{v_w(V),\normerr_w(V)\},\label{eq:replace}\\
 w\notin L &\ \Longrightarrow\
 v_w(W)\le\normerr_w(W)\le\min\{1/3,v_w(W)+2^{-d(|w|)}\}.\label{eq:replaceout}
\end{align}
Given any $S\subseteq L$, a verifier satisfying both inequalities and scoring at least $2/3$ throughout $S$ exists if and only if
\begin{equation}\label{eq:set}
                 S\subseteq A\subseteq L
                 \quad\text{for some }A\in\npp .
\end{equation}
More generally, let $t(w)\in[1/2,1]$ be specified for each member. If any verifier can meet those lower bounds under one fixed score with soundness $1/3$, I can meet them under both scores while retaining \eqref{eq:replace} and \eqref{eq:replaceout}.
\end{theorem}

I choose a new verifier for each attainable specification. Once I have chosen the verifier I have to use it on every input. The construction can increase the length of the private proof, the question and the coin tape. The opponent still returns one bit. This is an existence theorem about polynomial-time verifiers. I use a polynomial-space decider for $L$ in the construction.

\point{Why I keep the better score}
Suppose the game already accepts a member with probability $3/4$ and I ask for $2/3$ on a set containing that member. The replacement has to get at least $3/4$ on that word under both scores. By \eqref{eq:trap} some private proof must already work for both replies on at least half the tapes. I can run that test without finding the proof myself.

For necessity in \eqref{eq:set}, apply Theorem~\ref{thm:profile} to the score $v$ of $W$. I give the construction of $W$ in Section~\ref{sec:matching}.

\pagepart
\subsection{How much do I need to know about the original verifier?}\label{sec:oneupgrade}

Suppose you give me your verifier and tell me only that its game value is at most a third outside $L$. You can give me a verifier that rejects every member. Or you can give me one that recognizes some members with certainty and misses the rest. I want one new verifier which keeps every high score you got.

\begin{theorem}\label{thm:oneupgrade}
Fix $L$ and $V$ with $v_w(V)\le1/3$ for every $w\notin L$. Put $n=|w|$ and fix any polynomial $d$ with nonnegative integer coefficients. With a private proof the following replacement $W$ exists if and only if $L\in\PS$. Without a proof in either verifier the condition is $L\in\SZK$.

On each member I require
\begin{align}
 v_w(W)&\ge\max\{1/2,\normerr_w(V)\}\ge v_w(V),\label{eq:memberwise}\\
 \normerr_w(V)\ge c_{2^n}
   &\quad\Longrightarrow\quad
              \normerr_w(W)\ge v_w(W)>2/3.\label{eq:overshoot}
\end{align}
On each nonmember I require
\begin{equation}\label{eq:falsepositive}
             \normerr_w(W)\le\min\{1/3,v_w(V)+2^{-d(n)}\}.
\end{equation}
With a private proof the two new scores must agree on members. In both versions their difference must be at most $2^{-d(n)}$ on every input.
\end{theorem}

For example, I can insist that the false positive probability increase by at most $2^{-n^2}$ on any nonmember. The absolute bound of a third still applies. On members the conclusion in \eqref{eq:overshoot} is a strict inequality at each qualifying word. The surplus need not be bounded below by a positive constant.

I can use any exponent eventually exceeding every polynomial in place of $2^n$. The construction in Section~\ref{sec:oneconstruction} never has to decide which words satisfy the premise of \eqref{eq:overshoot}.

\pagepart
\section{What if I use just one bound from each experiment?}\label{sec:split}

I now leave out the assumption that $L\in\PS$. I take the lower bound $c$ on members from the prediction experiment and the upper bound $1/3$ on nonmembers from the game. Could the very same word satisfy both bounds?

I can ignore the input and the first message, ask a constant question and toss twelve coins. I accept zero on all $4,096$ tapes and one on the first $1,365$. In Appendix~\ref{sec:certificate} I prove
\begin{equation}\label{eq:overlap}
        v=1365/4096<1/3<1/2<0.50008\le\normerr .
\end{equation}
At $c=1/2$ I could satisfy the two requirements for any language whatsoever. The same two scores would occur on every word. I could draw no conclusion about membership.

\begin{theorem}\label{thm:split}
There is a least $c=\tau$ at which the requirements
\begin{equation}\label{eq:split}
 w\in L\ \Longrightarrow\ \normerr_w(V)\ge c,\qquad
 w\notin L\ \Longrightarrow\ v_w(V)\le1/3
\end{equation}
exclude a single input satisfying both numerical inequalities. It satisfies
\[
                        0.50008\le\tau\le 11/18.
\]
With a private proof the languages satisfying \eqref{eq:split} are
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Target & Languages\\
\midrule
$c<\tau$ & All languages, with the same verifier for each fixed $c$\\
$\tau\le c<2/3$ & $\PS$\\
$c=2/3$ & $\npp$\\
$2/3<c<1$ & $\MA$\\
\bottomrule
\end{tabular}
\end{center}
With a private proof, for any specification $t(w)\in[\tau,1]$ on members, replace $c$ in \eqref{eq:split} by $t(w)$. If one verifier satisfies the two requirements, some verifier satisfies \emph{both} bounds under \emph{each} score.
\end{theorem}

I define $\tau$ by one experiment with the four target gates in Section~\ref{sec:envelope}. A fixed positive gap above $\tau$ is enough to apply an ordinary game algorithm. At $\tau$ the gap I can prove for the game depends on the number of coins. It can be exponentially small. Section~\ref{sec:pack} gives a polynomial-space algorithm for that case too.

\pagepart
\subsection{Two sets of demanding inputs}\label{sec:two}

Put
\[
       a_r=\tau-4^{-r}/6,\qquad c_r=2/3-4^{-r}/6.
\]
For each member I can ask separately for any number up to two thirds. Write $n=|w|$.

\begin{theorem}\label{thm:two}
Let $t(w)\in[0,2/3]$ on $L$. With a private proof, one verifier meets \eqref{eq:split} at $c=t(w)$ if and only if there are two languages
\[
       A\in\npp,\qquad D\in\PS,\qquad A\subseteq D\subseteq L
\]
and one polynomial $p$ with nonnegative integer coefficients such that
\begin{align}
       \{w\in L:t(w)>c_{p(n)}\}&\subseteq A ,\label{eq:inner}\\
       \{w\in L:t(w)>a_{p(n)}\}&\subseteq D .\label{eq:outer}
\end{align}
\end{theorem}

Take any two sets $S\subseteq T\subseteq L$. Ask for $2/3$ on $S$, $\tau$ on $T\setminus S$ and $1/2$ elsewhere. The answer is yes exactly when
\[
                 S\subseteq A\subseteq D\subseteq L,\qquad T\subseteq D
\]
for languages in the two indicated classes. The demands on $S$ and $T$ force the two inclusions in \eqref{eq:inner} and \eqref{eq:outer}. Conversely a sufficiently large constant $p$ makes $c_p\ge\tau$ and $a_p\ge1/2$. I can make both inequalities strict.

There is no computability condition on $S,T$ or $L$. The program has access to none of them. For instance, let $L$ be an undecidable set. Every finite list of requests for $\tau$ on members can be met with the $1/2$ guarantee on all of $L$. Request $\tau$ on every member and I would have to take $D=L$.

\point{The two costs}
The proof of \eqref{eq:inner} is the count in Section~\ref{sec:both}. The proof of \eqref{eq:outer} has to decide which questions a randomized opponent can answer well enough. The number of questions can be exponential. I use a separate variable for each possible reply to each question.

\pagepart
\subsection{The same change of precision twice}\label{sec:four}

Here is one way to see both thresholds in the same experiment. Keep one private proof. Use the quantum lower bound on members and the game upper bound on nonmembers throughout. I choose the target by subtracting either $4^{-(n+1)}/6$ or $4^{-2^n}/6$ from a fixed number. I make exactly the same change at $\tau$ and at two thirds.
\begin{corollary}\label{cor:four}
Under \eqref{eq:split}, the possible languages are as follows.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Limit $b$ & $t=b-4^{-(n+1)}/6$ & $t=b-4^{-2^n}/6$\\
\midrule
$\tau$ & Every language & $\PS$\\
$2/3$ & $\PS$ & $\npp$\\
\bottomrule
\end{tabular}
\refstepcounter{table}\label{tab:four}\par\smallskip
\small Table~\thetable. Prediction on members, acceptance on nonmembers. One private proof.
\end{center}
\end{corollary}
At the lower limit, on the left, I can take $A=D=\varnothing$ and $p(n)=n+1$ in Theorem~\ref{thm:two}. One verifier can meet the two numerical requirements on every input. It supplies no information about membership.

On the right $2^n>p(n)$ for every sufficiently large $n$. Every sufficiently long member now has to belong to $D$. Adding the finitely many remaining members preserves polynomial space. Conversely if $L\in\PS$ I can meet $\tau$ itself. This proves the first row. More generally I can substitute any polynomially bounded exponent on the left of this row and any exponent eventually exceeding every polynomial on the right.

For the second row even the smallest of the requested values is $5/8>\tau$. By Theorem~\ref{thm:split} I can use both scores on both types of input. Theorem~\ref{thm:precision} gives the stated classes.

\point{Why equality matters}
In the first row I can guarantee that the two columns differ, since there are undecidable languages. In the second row they differ if and only if $\PS\ne\npp$. The first statement is about when the two scores can give opposite verdicts. It gives no separation of complexity classes of decidable languages.


\pagepart
\subsection{How many languages fit one verifier?}\label{sec:howmany}

This time specify $t(w)$ on \emph{all} words. Keep $V$ fixed. Call a word ambiguous if I can use the word as a member or as a nonmember in \eqref{eq:split}. Put
\[
  D_V=\{w:\normerr_w(V)\ge t(w),\ v_w(V)\le1/3\}.
\]
If $V$ works for any language at all, the possible languages are exactly
\begin{equation}\label{eq:family}
      \{w:v_w(V)>1/3\}\ \cup\ R,\qquad R\subseteq D_V .
\end{equation}
A word in the first set cannot be a nonmember. A word in neither the first set nor $D_V$ cannot be a member. Each choice on $D_V$ is independent of the rest. Thus $k$ ambiguous words give exactly $2^k$ languages.

\begin{theorem}\label{thm:finite}
Take $1/2\le t(w)\le 2/3$. The following conditions are equivalent.
\begin{enumerate}
\item For every polynomial $p$ with nonnegative integer coefficients the set
\begin{equation}\label{eq:loosetarget}
         F_p=\{w:t(w)\le\tau-4^{-p(|w|)}/6\}
\end{equation}
is finite.
\item Each verifier works for only finitely many languages under \eqref{eq:split} at $c=t(w)$.
\item Every language which meets these bounds belongs to $\PS$.
\item For every language and verifier meeting these bounds I can make the replacement in Theorem~\ref{thm:oneupgrade} with a private proof.
\end{enumerate}
If the first condition fails, one verifier with no private proof and a constant question works for every subset of an infinite set.
\end{theorem}

For example, request $5/8$ everywhere except on $0^n$, where you will take $1/2$. Just one exception per length is enough to let me assign the membership of every unary word arbitrarily. If I request $5/8$ on all but finitely many unary words as well, every language I get is in $\PS$. Both schedules have a simple description.

\pagepart
\subsection{Counting the exceptions}\label{sec:exceptions}

\point{Finitely many choices}
Let $k(w)$ be the number of coins. Section~\ref{sec:pack} shows that
\[
        w\in D_V\quad\Longrightarrow\quad
              t(w)<\tau-\frac1{3000\cdot2^{k(w)}}.
\]
In fact a reply rule giving the upper bound $1/3$ on every proof also gives \eqref{eq:allow}. I can take $p$ to be any polynomial bounding $k(w)+5$. Then $D_V\subseteq F_p$. By \eqref{eq:family} the first condition implies the second. This part uses no algorithm for solving a linear program.

\point{One verifier for every subset}
Suppose $F_p$ is infinite. On $w$ let $j=p(|w|)+7$. I ask the empty question and accept zero on every tape. I accept one with probability
\[
                 d_j=(1-4^{-j})/3 .
\]
I can do that with $2j$ fair coins since $4^j-1$ is divisible by three. By Theorem~\ref{thm:envelope} the two scores are $d_j$ and $\Phi(d_j)$. By \eqref{eq:slope},
\[
                  \Phi(d_j)\ge \tau-4^{-p(|w|)}/6 .
\]
Thus the game value is below a third everywhere and the prediction score meets every request in $F_p$. I can take \emph{any} subset of $F_p$ for $L$. There are uncountably many such subsets and only countably many polynomial-space programs. Both the second and third conditions fail.

\point{One rule for both scores}
Under the first condition take $D$ and $p$ from Theorem~\ref{thm:two}. Every member outside $D$ lies in $F_p$. Adding finitely many words to $D$ keeps the language in $\PS$. This proves the third condition. Theorem~\ref{thm:oneupgrade} identifies it with the fourth.

In particular, for every schedule satisfying the first condition, using one score on members and another on nonmembers gives exactly the languages I can recognize under both scores simultaneously. If the condition fails, even the language classes have different cardinalities.

\pagepart
\section{What the question tells the opponent}\label{sec:blank}

I now require $Q(x,z)=y_w$ for every string $x$ and every tape $z$ on input $w$. The opponent already knows $w$. I could send the empty string instead. The opponent still returns a bit. In the prediction experiment I use the very same $y_w$ in the packet on acceptance. The verdict and the masked bit can still tell the predictor something.

Keep the classical soundness bound $v\le 1/3$ on nonmembers. I want to know how much freedom I have to prescribe the prediction score on members.

\begin{theorem}\label{thm:blank}
For a question fixed by the input, the languages satisfying \eqref{eq:split} are
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
First message & $c<\tau$ & $c=\tau$ & $\tau<c<1$\\
\midrule
Polynomially many bits & All languages & $\npp$ & $\MA$\\
None & All languages & $\PP$ & $\BPP$\\
\bottomrule
\end{tabular}
\end{center}
For an arbitrary assignment of targets $b(w)\le\tau$ on members, use the middle class in the row as the class of $A$. The exact condition is that for one such $A$ and one polynomial $p$,
\begin{equation}\label{eq:blank}
       \{w\in L:b(w)>a_{p(|w|)}\}\subseteq A\subseteq L .
\end{equation}
In this statement there is no restriction on the class of $L$.
\end{theorem}

For example, with a private proof I get $\PS$ at $\tau$ if I can send any question. With the question fixed by the input I get $\npp$. To keep all languages at this same threshold after dropping the question I would need $\PS=\npp$. The equality would suffice. In fact it would let me drop the question for \emph{every} assignment $b(w)\le\tau$. To see this, take $D$ from Theorem~\ref{thm:two} as the language in \eqref{eq:blank}.

The proof of Theorem~\ref{thm:blank} is in Section~\ref{sec:twoanswers}. I allow all four patterns of accepted replies on a tape. I will be able to get the entire table by accepting zero on every tape and deciding only whether to accept one.

\pagepart
\subsection{The same precision on each input}\label{sec:sameprecision}

Let me start with a language $L\in\PS$. For each $w\in L$ specify how much less than two thirds you will accept. Call that number $\epsilon(w)$. I have to answer the whole list with one verifier. I can use the same list when I try to attain $\tau$ with a question fixed by the input.

\begin{theorem}\label{thm:shortfall}
Use a private proof for $L\in\PS$, or no proof for $L\in\SZK$. Give each member a tolerance $0\le\epsilon(w)\le1/6$. The following requirements on a polynomial-time verifier are equivalent as existence statements.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Question & Members & Nonmembers\\
\midrule
Arbitrary & $v\ge 2/3-\epsilon(w)$ & $v\le1/3$\\
Arbitrary & $\normerr\ge 2/3-\epsilon(w)$ & $\normerr\le1/3$\\
Fixed by $w$ & $\normerr\ge \tau-\epsilon(w)$ & $v\le1/3$\\
\bottomrule
\end{tabular}
\end{center}
One verifier can satisfy the first two rows together. The third row may use a different verifier.
\end{theorem}

Indeed, for each integer $r\ge0$,
\[
   2/3-\epsilon(w)>c_r
   \quad\Longleftrightarrow\quad
   \epsilon(w)<4^{-r}/6
   \quad\Longleftrightarrow\quad
   \tau-\epsilon(w)>a_r .
\]
So I am asking for the same language $A$ and the same polynomial in \eqref{eq:cover} and \eqref{eq:blank}. This proves the theorem.

\point{A request on a prescribed set}
Take $\epsilon=0$ on $S$ and $1/6$ elsewhere. I can reach $\tau$ on $S$ and guarantee $\tau-1/6$ elsewhere in $L$ with the question fixed by $w$ exactly when I can reach $2/3$ on $S$ and guarantee $1/2$ throughout $L$ with unrestricted questions. I can even replace zero by $4^{-2^{|w|}}/6$ on $S$ without affecting the answer.

If I start with a language outside the stated class of $L$, the third row alone can tell me very little. Give me a fixed positive tolerance on every member. I can meet the last row even on an undecidable language. That is why I specify the class of $L$ before comparing the three rows.

\pagepart
\section{A polynomial-space computation in one guess}\label{sec:transcript}

I start the construction for Theorem~\ref{thm:profile} with a verifier for $L\in\PS$ at completeness one half. I ask the first prover to send me the transcript of an interaction. I ask the opponent to tell whether a random move in that transcript was copied out of the record or drawn afresh. I accept a wrong guess.

To turn a polynomial-space computation into this game I use an interactive proof with $k$ public random moves \cite{shamir,vadhan}. On members the prover can make the verifier accept for \emph{every} sequence of moves. On nonmembers no strategy succeeds with probability greater than $1/2$. Appendix~\ref{sec:machine} constructs the interaction from the machine, including padding to a power of two for $k$.

\subsection{A guarantee for each bit and every list}\label{sec:uniform}

Start with one list $x$ of $s=192k^2$ transcripts, each giving both sides of the interaction. I choose one uniform bit $b$ for the list. I run the original verifier on each record. For a malformed or rejecting record I insert a special symbol disclosing $b$. For an accepting record I select a position $j$ uniformly from $1,\ldots,k$. With $h_j$ the conversation preceding challenge $j$ and $r_j$ the recorded challenge, insert
\[
 \begin{array}{cll}
 b=0 &(j,h_j,r_j) & \text{copy the recorded move},\\
 b=1 &(j,h_j,R_j) & \text{draw a fresh move of the same length}.
 \end{array}
\]
I leave out the next prover response. It could give away a change. In the expanded question of \eqref{eq:duplex} the added tapes contain only verifier moves. I draw positions and fresh strings independently across rows and concatenate all the results into one message $F_b(x)$. I can generate that message in polynomial time. I prove the following two properties.
\begin{align}
 w\in L &\ \Longrightarrow\
  \exists\mu\quad F_0(X)\overset{\mathrm{law}}=F_1(X),\qquad X\sim\mu ,
  \label{eq:hide}\\
 w\notin L &\ \Longrightarrow\
  \exists D\ \forall b,x\qquad \Prob\{D(F_b(x))\ne b\}\le 1/12 .
  \label{eq:read}
\end{align}
To obtain \eqref{eq:hide} take independent honest runs of the interactive proof. Given the history, an honest verifier's next move is distributed just like a fresh move. All rows pass. Conditioning on successful runs might have biased the recorded challenges if completeness had been less than perfect.

\subsection{How the competing prover finds the bias}

Suppose $w\notin L$. At history $h$ let $V(h)$ be the largest probability of acceptance still attainable in the original proof. At a prover move the value is the maximum over all replies. Writing down any one reply cannot raise the value. Thus on \emph{each} accepting transcript the verifier's moves alone account for a total increase of at least one half,
\begin{equation}\label{eq:tel}
 \sum_{j=1}^k\big(V(h_jr_j)-V(h_j)\big)
     \ge V(\mathrm{end})-V(\varnothing)\ge 1/2 .
\end{equation}
A fresh challenge satisfies $\E_{R_j}V(h_j R_j)=V(h_j)$ at every history.

\pagepart
Assign the score $V(hr)-V(h)$ to a displayed triple $(j,h,r)$. Score an explicit disclosure of $b=0$ as $1$ and of $b=1$ as $0$. For every fixed list the expected score per row is at least $1/(2k)$ on copying and zero on resampling. The competing prover can calculate $V$. I have only to send the question.

The competing prover guesses zero if the mean score is at least $1/(4k)$. Each score lies in $[-1,1]$. Conditional on the list and the bit the scores are independent, so their mean has variance at most $1/s$. A wrong guess requires a deviation of at least $1/(4k)$. Chebyshev's inequality bounds the probability by $16k^2/s=1/12$. This proves \eqref{eq:read}. The argument allows the first prover to correlate the rows arbitrarily or to repeat a single row throughout.

\subsection{One bit of reply at any precision}\label{sec:repeat}

I now ask the first prover for $t$ lists and use one hidden bit in all $t$ tests. Send all the observations in one message. On members, independent honest lists still hide the bit perfectly. On nonmembers, the competing prover can compute $t$ guesses but send me only the majority bit. Fix the $t$ lists and $b$. Each guess uses only its own question, and I sample those questions independently. If $K$ is the number of mistakes, then
\begin{equation}\label{eq:vote}
  \Prob\{K\ge t/2\}\le \E[4^K]/2^t
       \le \big((1+3/12)/2\big)^t=(5/8)^t .
\end{equation}
Thus $2m$ lists suffice for error at most $2^{-m}$, still with one bit of reply. The first message and my question grow with $m$. I can take $m$ polynomial in the input length.

\subsection{Two guesses in one reply}\label{sec:equality}

In \eqref{eq:hide} every guess is right half the time. In \eqref{eq:read} the same decoder works for both bit values and every first message. Averaging over the bit proves a $1/2$ versus $1/12$ guarantee with one reply bit. Gutoski and Wu \cite[Sec.~1.3.1]{gwu} allow this choice of parameters. They require at least an inverse-polynomial gap.

If I want the usual $2/3$ versus $1/3$ thresholds I can ask for two lists in the first message and run the test twice with independent hidden bits. I concatenate both questions, get back \emph{two} guesses and accept if either is wrong. On members two independent honest lists leave both hidden bits uniform given the entire question. The chance that both guesses are right is $1/4$, even for a joint rule. On nonmembers the probability of either error is at most $1/12+1/12$ by \eqref{eq:read}. Acceptance is therefore $3/4$ versus at most $1/6$. This version still takes three messages.

Feige and Kilian \cite{fk} gave a short game for $\PS$ in which the verifier questions both provers. Gutoski and Wu \cite[Sec.~1.3.2]{gwu} asked whether $\PS$ is contained in $\DIP(1,2)$. The two numbers count messages with the prover and the opponent, in that order. The first prover receives no question. A quantum verifier can measure every incoming message in a fixed basis and send classical replies. Combining the game above with the published quantum containment \cite[Theorem~2]{gwu} gives
\begin{equation}\label{eq:classes}
   \PS\subseteq\DIP(1,2)\subseteq\DQIP(1,2)\subseteq\PS .
\end{equation}
There is also a short way to obtain the first inclusion from a recent result on quantum interactive proofs.

\pagepart
\subsection{What follows from Liu's sampler theorem}\label{sec:liu}

Liu \cite[Definition~3.1 and Corollary~3.3]{liu} proves a hardness theorem for a classical sampler in the course of proving that two messages suffice for quantum interactive proofs. The sampler theorem already implies the inclusion $\PS\subseteq\DIP(1,2)$ with a single bit of reply. Here is the deduction.

I fix a constant $0<\delta<1$. A polynomial-size randomized circuit $S$ takes a string $x$ as input. Write $S\mu$ for the law of the output when $x$ has distribution $\mu$ and $U$ for the uniform law on outputs. Liu's reduction gives the promise
\begin{align*}
 w\in L&\ \Longrightarrow\ \exists\mu\quad S\mu=U,\\
 w\notin L&\ \Longrightarrow\ \forall\mu\quad
                    \mathrm{TV}(S\mu,U)\ge\delta .
\end{align*}
The first prover supplies $x$. I flip a fair coin and show the opponent a draw either from $S(x)$ or from $U$. I ask which one it was and accept a wrong answer.

Given a distribution $\mu$, the best rule guesses the more likely source at each output. Its error is half the sum of the smaller masses. Finite minimax therefore gives the value
\begin{equation}\label{eq:liu}
 \frac12\max_\mu\sum_y\min\{(S\mu)(y),U(y)\}
   =\frac{1-\min_\mu\mathrm{TV}(S\mu,U)}2.
\end{equation}
Here $\mathrm{TV}$ is half the sum of the absolute differences of the masses. A single randomized rule attains the upper bound for \emph{every} submission. If Liu's promise applied only to individual strings, a mixture could hide the coin and this step would fail.

Taking $\delta=11/12$ gives acceptance $1/2$ on members and at most $1/24$ on nonmembers. Conditional on either coin value the latter bound is at most $1/12$, since each value has probability $1/2$. The vote in \eqref{eq:vote} now applies with fresh independent randomization of the rule. The transcript proof in Sections~\ref{sec:uniform} and \ref{sec:repeat} constructs the two sources directly and gives an explicit scoring rule.

\point{Who knows the input?}
Both players know the public word $w$. The verifier keeps $x$ and the random tape private. The opponent only gets the question. In a one-turn quantum refereed game \cite{ghosh} the two players send states for a joint measurement. In the one-bit games of \cite{ahp} the provers all want acceptance. Here the second player wants rejection and the first player's private message affects the question.

The coin test gets to one half. I can use the other algorithm to decide how often to accept without asking for the guess.

\pagepart
\section{How to reach the threshold}\label{sec:critical}

On some tapes I accept both replies. When I do, I send the opponent a special symbol $\bot$. On every other tape I ask the opponent to guess the hidden bit in Section~\ref{sec:repeat} and accept a wrong answer. Call the first event a pass. The first message commits the prover to the full set of transcripts before I decide whether to pass.

If a fixed witness gives pass probability $p$, honest transcripts on a member guarantee acceptance
\begin{equation}\label{eq:halfway}
                       p+(1-p)/2=(1+p)/2.
\end{equation}
On a nonmember the decoder from \eqref{eq:vote} limits acceptance to $p+(1-p)2^{-m}$ for that witness, whatever transcripts accompany it. The decoder works for all witnesses. The pass uses fresh randomness.

\subsection{Approaching two thirds}

Write $d_j=(1-4^{-j})/3$. Draw $j$ independent base-four digits. Pass if the resulting number is smaller than the number written with $j$ ones. This makes $p=d_j$. Substitution in \eqref{eq:halfway} gives $(1+d_j)/2=c_j$ exactly. For any fixed $c<2/3$ choose a constant $j$ large enough that $c_j\ge c$. If $r$ is polynomially bounded I can take $j$ to be a polynomial upper bound. In each case the difference $1/3-d_j=4^{-j}/3$ pays for the error of the transcript test.

\subsection{Attaining two thirds}

Now let $T(w,i,z)$ be a polynomial-time test on a polynomial-length witness $i$ and a uniform $k$-bit string $z$. Write $q_i=\Pr_z\{T(w,i,z)=1\}$. I want to recognize the language with some $q_i>1/2$. I can decide that language in polynomial space by enumerating the witnesses and, for each, counting the accepting and rejecting tapes. Use this decider in the transcript test for the \emph{whole language}. A submission consists of a candidate $i$ and transcripts.

With probability $1/2$ I run $T$ and pass on acceptance. With probability $1/4$ I run the digit comparison with $j=k$. Whenever neither procedure gives a pass I ask for the guess. Thus
\begin{equation}\label{eq:pass}
  p_i=\frac{q_i}{2}+\frac{1-4^{-k}}{12},\qquad
  p_i-\frac13=\frac{q_i-1/2}{2}-\frac{4^{-k}}{12}.
\end{equation}
If $q_i>1/2$, then $q_i\ge1/2+2^{-k-1}$, even for $k=0$. Hence $p_i\ge1/3+4^{-k}/16$. If $q_i\le1/2$, then $p_i\le1/3-4^{-k}/16$. I have room on both sides, even when the majority is decided by one tape.

In either construction let $j$ be the number of digits, take $m=2j+16$ and use $2m$ lists. The allowance for error is
\begin{equation}\label{eq:slack}
                 4096\cdot2^{-m}=4^{-j}/16.
\end{equation}
This is more than enough for the classical test. I will use the same allowance for the two gates. All the lengths and the verifier's work are polynomial in $|w|$.


\pagepart
\section{What I can do without a first message}\label{sec:solo}

For the second row of Table~\ref{tab:cases} I delete $x$. All I have left is a question followed by a one-bit answer. Reverse my decision and I have the familiar interactive proof with a laconic prover for the complement of the language. The completeness of that proof is $2/3$ and the soundness is $1-c$. Goldreich, Vadhan and Wigderson \cite[Sec.~3]{gvw} studied how these two numbers affect the class. Theorem~A.1 of Hu and Liu \cite{hl} puts this proof in $\SZK$ for every constant gap. Statistical zero knowledge is closed under complement \cite{sv}. At $c=2/3$ the count in \eqref{eq:major} has no existential quantifier, giving the additional upper bound $\PP$ for both scores.

\point{Why the intersection suffices}
Take a language in $\SZK\cap\PP$. I have two algorithms for it. The first accepts on more than half of its $2^k$ tapes on a member and on at most half otherwise. Call its acceptance probability $q$. The second gives me two samplers. I choose one of them with a fair bit $H$ and send you the sample.

By the statistical difference characterization and polarization of Sahai and Vadhan \cite{sv} I can arrange that the two laws have total variation at most $\eta$ on members and at least $1-\eta$ on nonmembers, for $\eta=2^{-2k-16}$. Apply the characterization to the complement to get this orientation. On a member every guess of $H$ has error at least $(1-\eta)/2$. On a nonmember a likelihood test has mean error at most $\eta/2$, hence error at most $\eta$ conditional on either bit.

I use the majority test to choose how often to accept both replies. Section~\ref{sec:critical} constructs the following pass probability using fair coins,
\[
                p=q/2+(1-4^{-k})/12,\qquad \Delta=4^{-k}/16.
\]
I pass on a separate symbol. Otherwise I ask you to guess $H$ and accept a wrong answer. On members $p\ge 1/3+\Delta$. On nonmembers $p\le1/3-\Delta$. The error estimates for the two scores give
\[
\begin{aligned}
 w\in L&\quad\Longrightarrow\quad
  \normerr\ge v\ge p+(1-p)(1-\eta)/2\ge2/3,\\
 w\notin L&\quad\Longrightarrow\quad
  v\le\normerr\le p+4096\eta\le1/3 .
\end{aligned}
\]
The upper estimate is \eqref{eq:joint}. I can use the same $k$ even when the majority is decided by one vote.

For $c<2/3$ take any language in $\SZK$. Omit the majority test and pass with probability $(1-4^{-j})/3$ for a sufficiently large constant $j$. Use $\eta=2^{-2j-16}$. The lower bound tends to $2/3$ and the upper bound stays below $1/3$. The construction above two thirds is in Section~\ref{sec:abovethird}.

\pagepart
\subsection{Compressing the prediction problem to a one-bit answer}\label{sec:compress}

I still owe the $\SZK$ upper bound for prediction when $x$ is empty. The problem is that you can choose an entire measurement after seeing my message. I will get the same decision, with a smaller constant gap, by asking for a single bit.

At a message $y$ write $t=\Pr(B=1\mid y)$, where $B$ is the bit in the gate experiment. A strategy has two error rates $\ell_0,\ell_1$ conditional on $B$. The set of available pairs is independent of $y$. Each message can use its own strategy. For the moment suppose I knew $t$. The least conditional error is
\[
                  f(t)=\inf_\ell\{(1-t)\ell_0+t\ell_1\}.
\]
Thus $f$ is concave and $1$-Lipschitz. Also $f(0)=f(1)=0$ since knowing $B$ lets you recover the name of the gate. With no private input the optimal error is $\E_y f(t)$. There are only finitely many messages for each input.

Use any constants $0\le b<a\le1$ with $\normerr\ge a$ on members and $\normerr\le b$ on nonmembers. Write $e>0$ for the one-gate error. Fix a power of two $M>4/[e(a-b)]$. Round each of the two errors down to a multiple of $1/M$. There are only finitely many occupied squares, so I can give the verifier the rounded pairs as a constant table. For each $i=0,\ldots,M$ choose a pair $d_i$ minimizing rounded risk at $i/M$. Write $\ell_\beta(d_i)$ for coordinate $\beta$ of the pair and $R_i(t)$ for its rounded risk at $t$.

I draw $i$ uniformly from $0,\ldots,M-1$ and send $y,i$. On receiving bit $j$ I charge one with probability
\begin{equation}\label{eq:tent}
   \frac{1+\mathbf1_{\{i=0\}}\ell_B(d_0)+\ell_B(d_{i+j})-\ell_B(d_i)}4.
\end{equation}
This probability is dyadic and belongs to $[0,1]$. I never calculate $t$.

To see why the test works, compare $R_i$ and $R_{i+1}$. At $i/M$ the former is at most the latter. At $(i+1)/M$ the order reverses. By linearity, for fixed $t$ the differences $R_{i+1}(t)-R_i(t)$ are nonpositive up to one index and nonnegative thereafter. You can minimize the charge by answering one for a prefix and zero for the rest. The sum over that prefix telescopes. The minimum mean charge at $y$ is
\[
               \frac{M+\min_{0\le j\le M}R_j(t)}{4M}.
\]
Rounding reduces risk by at most $1/M$. At a grid point just to the left the excess at $t$ is at most $2/M$ by the two Lipschitz bounds. On nonmembers I allow $1/M$ more to choose a strategy within $1/M$ of the infimum. Thus the minimum mean charge over the whole experiment satisfies
\[
  w\in L\ \Rightarrow\ \text{charge}\ge\frac{M+ea-1/M}{4M},\qquad
  w\notin L\ \Rightarrow\ \text{charge}\le\frac{M+eb+3/M}{4M}.
\]
The first bound exceeds the second by $(e(a-b)-4/M)/(4M)>0$. Accepting when no charge is made gives a one-bit proof for the complement. I apply Hu and Liu's theorem with two rational bounds strictly inside this gap. This meets their computability requirement.

Bouland et al.\ \cite{bch} give an oracle relative to which $\SZK$ is not contained in $\PP$. The polarized construction below $2/3$ and the fair-coin count at $2/3$ both work with oracle gates.


\pagepart
\section{How to meet all the targets}\label{sec:prescribed}

I have a language $L$, a language $A\subseteq L$ and a polynomial $p$ satisfying \eqref{eq:cover}. Let $d=p(|w|)$. I need one piece of code that works on three kinds of inputs.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Input & What I can use & What suffices\\
\midrule
$w\in A$ & A strict majority and hiding & At least $2/3$\\
$w\in L\setminus A$ & Hiding & At least $c_d$\\
$w\notin L$ & No strict majority and a decoder & At most $1/3$\\
\bottomrule
\end{tabular}
\end{center}
The verifier never determines which row to use. I use $L$ to make the question and $A$ to set the chance of asking it.

\point{With a proof}
Take the transcript test for $L$ and the majority test for $A$. Give the prover one more bit. It lets the prover elect to have me toss a fair coin in place of testing the proposed witness for $A$. Give the majority test $d$ dummy coins and the coin for the extra option. Write $k$ for the resulting number of coins and $q$ for the acceptance probability of the selected test. Use \eqref{eq:pass} with $k$ digits and take $m=2k+16$.

On $A$ the prover can arrange $q>1/2$ and hide the transcript bit. This gives at least $2/3$. On $L\setminus A$ the prover can arrange $q=1/2$ and still hide the bit. The probability of accepting is then at least
\[
     \frac{1+1/4+(1-4^{-k})/12}{2}
       =\frac23-\frac{4^{-k}}{24}=c_{k+1}\ge c_d .
\]
The game lower bound applies to the prediction score by \eqref{eq:trap}. On a nonmember every choice gives $q\le1/2$. The probability of accepting both replies is at most $1/3-4^{-k}/16$. The decoder for $L$ works whatever the choice. Equations~\eqref{eq:slack} and \eqref{eq:joint} give both upper bounds.

\point{Why take the extra coin?}
The witness the prover sends on a member outside $A$ could lose on every tape. I can afford to lose an exponentially small amount from two thirds. I cannot afford to lose a quarter. The option of taking a fair coin gives the prover a tie on every input.

\pagepart
\subsection{Getting the tie without the prover}\label{sec:thin}

When there is no private proof I have a $\PP$ test for $A$. I might be able to make the acceptance probability exactly $1/2$ on a particular input by ignoring the test. I need to retain the sign of every strict majority.

Let $q_0$ be the probability that the test accepts. Toss $2d+2$ coins. Run the test if they all come up heads. Otherwise use the outcome of a fresh coin. My new acceptance probability is
\begin{equation}\label{eq:thin}
             q=\frac12+4^{-d-1}\left(q_0-\frac12\right).
\end{equation}
It exceeds a half exactly when $q_0$ does. For every input, including those on which the test always rejects, $q\ge1/2-4^{-d}/8$.

Use \eqref{eq:pass} again. Let $k$ include the original tape and all the new coins. Use the samplers for $L$ from Section~\ref{sec:solo} with $\eta=2^{-2k-16}$. Call the probability of accepting both replies $a$. On a member,
\[
       2\normerr\ge2v\ge 1+a-\eta
          =1+\frac q2+\frac{1-4^{-k}}{12}-\eta .
\]
If the member is in $A$, the strict majority gives $a\ge1/3+4^{-k}/16$. This pays for $\eta$ and gives the required $2/3$. On the remaining members use $k\ge d$ and \eqref{eq:thin} to get
\[
       2v\ge \frac43-4^{-d}
          \left(\frac1{16}+\frac1{12}+\frac1{65536}\right)
       \ge\frac43-\frac{4^{-d}}3=2c_d .
\]
On nonmembers $q\le1/2$ and the decoder gives $v\le\normerr\le a+4096\eta\le1/3$.

I have proved sufficiency in Theorem~\ref{thm:profile} subject to the two comparisons with the prediction error in \eqref{eq:trap} and \eqref{eq:joint}. No algorithm for $t$ has entered either construction. The program uses a polynomial upper bound and tests for the two languages. I still have to preserve the scores of a given verifier.

\pagepart
\section{Matching both scores}\label{sec:matching}

I use the same counting test for requests above two thirds. In this range it matters how much more than a third of the tapes accept both replies.

\begin{theorem}\label{thm:all}
Fix $t(w)\in[1/2,1]$ on the members. A verifier with a private proof can meet all the targets under either score at soundness $1/3$ if and only if $L\in\PS$ and there is a polynomial-time Boolean test $T(w,i,z)$ such that, writing $P(w)=\max_i\Prob_z\{T(w,i,z)=1\}$,
\begin{equation}\label{eq:arbitrary}
 w\in L\ \Longrightarrow\ P(w)\ge2t(w)-1,\qquad
 w\notin L\ \Longrightarrow\ P(w)\le1/3 .
\end{equation}
The proof $i$ and the fair coin string $z$ have polynomial-time computable polynomial lengths. Without a private proof replace $\PS$ by $\SZK$ and take $i$ empty. In each case one verifier suffices for both scores.
\end{theorem}

For necessity take $T$ to be the test of both replies in Section~\ref{sec:both}. The bounds follow from \eqref{eq:trap}. The $1/2$ guarantee gives the class of $L$.

\point{With a proof}
Use $T$ to decide whether to pass in Section~\ref{sec:critical}. Suppose the test uses $k$ coins. Ask for the transcripts for $L$ with $m=2(k+d(n))+16$, where $n=|w|$. Write $W$ for this verifier. On members I get
\begin{equation}\label{eq:equal}
                         v_w(W)=\normerr_w(W)=(1+P(w))/2 .
\end{equation}
The prover uses a maximizing $i$ and honest transcripts. Equation~\eqref{eq:halfway} gives the lower bound. A fair reply gives the same upper bound by \eqref{eq:trap}.

On nonmembers $P(w)\le1/3-2^{-k}/3$ since $3$ does not divide $2^k$. Even if I always make the right guess as opponent, I cannot lower acceptance past $P(w)$. Thus
\[
        P(w)\le v_w(W)\le\normerr_w(W)\le P(w)+4096\cdot2^{-m}.
\]
The last term added to $P(w)$ is at most $2^{-k}/3$ and at most $2^{-d(n)}$. This gives \eqref{eq:replaceout}.

\pagepart
\subsection{Keeping the better answer on each member}

I want to start with a verifier $V$ and meet a new set of requirements without giving up any of the scores I already have on members. Suppose $V'$ meets those requirements. The proof can select either the test of both replies for $V$ or the test for $V'$. I can read fixed-length fields for both tests on one proof and include both random strings on one tape. I use the field and the random string the selection calls for.

If the two maxima in \eqref{eq:arbitrary} are $P(w)$ and $P'(w)$, the new maximum is exactly
\[
                       \max\{P(w),P'(w)\}.
\]
Both terms are at most $1/3$ on every nonmember, irrespective of which score certified each verifier. On every member \eqref{eq:equal} gives one score at least as large as \emph{all four} scores of the old verifiers. In particular it meets the new requirements. I can use $V'=V$ if I only want the agreement. For the request on $S$ I apply Theorem~\ref{thm:profile} to get $V'$ whenever \eqref{eq:set} holds. This proves Theorem~\ref{thm:upgrade}.

\point{Without a proof}
I prove the remaining direction of Theorem~\ref{thm:all}. I have no selector. Let $P=P(w)$ in \eqref{eq:arbitrary}. I accept both answers with probability
\[
        P'=P+(1-P)2^{-k-4}.
\]
I do this by taking $k+4$ extra coins and passing unconditionally if they all land heads. Otherwise I use the given test. On all other tapes use the samplers of Section~\ref{sec:solo} with $\eta=2^{-2k-16}$. On members
\[
      \normerr\ge v\ge P'+(1-P')(1-\eta)/2\ge(1+P)/2.
\]
The last inequality follows from $2^{-k-4}\ge\eta$. On nonmembers
$\normerr\le P'+4096\eta\le1/3$ by the same $2^{-k}/3$ margin. This completes the proof. To bring the scores within $2^{-d(n)}$ on every word, pad the test by $d(n)$ dummy coins before computing $P'$ and $\eta$. Now $P'-P+4096\eta\le 2^{-d(n)}$. On members both scores are between $(1+P)/2$ and $(1+P')/2$. On nonmembers they lie between $P$ and $P'+4096\eta$. Starting with the test of both replies therefore preserves both member guarantees up to and including one.

\point{When I ask for one}
At $t=1$ the test of both replies already has perfect completeness. I can drop the question and the reply. This gives $\MA$ with a proof by the perfect completeness theorem \cite{zf}, and $\mathsf{coRP}$ without one. In the latter case every member is accepted with certainty and each nonmember with probability at most $1/3$.

\pagepart
\subsection{Keeping the false positive bound as well}\label{sec:oneconstruction}

For necessity in Theorem~\ref{thm:oneupgrade} I use just the game played by $W$. Equations \eqref{eq:memberwise} and \eqref{eq:falsepositive} give completeness $1/2$ and soundness $1/3$, which imply membership in the indicated class.

For sufficiency take $T$ to be the test that both answers pass in $V$. Write $k(w)$ for the number of coins in this test, $P(w)$ for its maximum acceptance over strings. Put $r(w)=2^{|w|}$ or take any exponent eventually larger than every polynomial.

First consider a word with $k(w)<r(w)$. If $P(w)\le1/3$, \eqref{eq:paircoin} gives
\[
                   \normerr_w(V)\le c_{\lfloor k(w)/2\rfloor}<c_{r(w)} .
\]
Thus the premise of \eqref{eq:overshoot} implies $P(w)>1/3$ on these members. The verifier never evaluates this condition.

Choose $n_0$ so $k(w)<r(w)$ at every length $n\ge n_0$. For lengths below $n_0$ I put the finite list of members in my program and have the test accept exactly those words. I use the same number of proof and coin bits and ignore them on these lengths. Call the new acceptance probability $P_*(w)$. Now
\begin{align*}
 w\in L&\quad\Longrightarrow\quad
             (1+P_*(w))/2\ge\normerr_w(V),\\
 w\in L,\quad\normerr_w(V)\ge c_{r(w)}
       &\quad\Longrightarrow\quad P_*(w)>1/3,\\
 w\notin L&\quad\Longrightarrow\quad
             P_*(w)\le P(w)\le v_w(V)\le1/3 .
\end{align*}
All three assertions follow from \eqref{eq:trap} and the choice on the short words.

Apply the construction for Theorem~\ref{thm:all} with this test. With a private proof I obtain $(1+P_*(w))/2$ on every member. Without a proof the lower bound is the same and the scores differ by at most $2^{-d(n)}$. On nonmembers both constructions put the scores in
\[
             [P_*(w),\,\min\{1/3,P_*(w)+2^{-d(n)}\}] .
\]
Since $P_*(w)\ge0$, the new game value on every member is at least a half. This proves all the claims with one $W$. The construction uses a decider for $L$ or its pair of samplers together with a finite table. It does not require a test for the set of members satisfying the premise of \eqref{eq:overshoot}.

\pagepart
\section{How close to zero?}\label{sec:guard}

Give me an allowed error $s(w)\in[0,1/3]$ on each nonmember. I ask whether I can find a language $B\in\mathsf{NP}$ containing $L$ and a polynomial $p$ with nonnegative integer coefficients such that
\begin{equation}\label{eq:tolerance}
                  w\in B\setminus L\quad\Longrightarrow\quad
                  2^{-p(|w|)}\le s(w).
\end{equation}
I only need an allowance for error on the extra words that got into $B$.

\begin{theorem}\label{thm:tolerance}
At completeness $1/2$ the specification $s$ is attainable if and only if $L\in\PS$ and \eqref{eq:tolerance} holds for some $B,p$ as above. The same criterion works for either score and for one verifier meeting both.
\end{theorem}

For necessity take $B=B_V$ and take $p(n)$ large enough to cover the number of coins plus one. Theorem~\ref{thm:positive} proves \eqref{eq:tolerance}. The language is in $\PS$ by the baseline bounds.

For sufficiency take the test $T$ in Section~\ref{sec:matching} to reject unconditionally. Then $P(w)=0$. For the transcript test use $d(n)=p(n)$. On every member both scores are $1/2$. On every nonmember both are at most $2^{-p(n)}$. Ask for a witness for $B$ as in Section~\ref{sec:bothends}. This brings both scores down to zero outside $B$. On $B\setminus L$ I have the allowance in \eqref{eq:tolerance}.

\point{The last row of Table~\ref{tab:nine}}
If $s(w)=s_{2^n}$, no sufficiently long word can belong to $B\setminus L$. In fact $2^n+2>p(n)$ eventually. I get $L\in\mathsf{NP}$ by removing finitely many words from $B$. This argument works at any strictly positive completeness, even one depending on the word. I need just the two records for necessity. A witness check gives the converse.

Now require the small bound only on $T\subseteq L^c$. The same calculation makes $B\cap T$ finite. Remove those words from $B$ to get \eqref{eq:twoends}. This finishes the soundness part of Theorem~\ref{thm:twoends}. The argument still works with any exponent eventually exceeding every polynomial.

\pagepart
\subsection{What happens when I do both?}\label{sec:middle}

\begin{theorem}\label{thm:middle}
Prescribe any $t(w)\in[5/8,2/3]$ on members and $s(w)\in[0,1/8]$ on nonmembers. These bounds are attainable if and only if $L\in\MA$ and there exist $B,p$ as in \eqref{eq:tolerance}. Again I can use either score or require both.
\end{theorem}

For necessity, the test that accepts if both replies pass has acceptance at least $2(5/8)-1=1/4$ for some proof on each member by \eqref{eq:trap}. It has acceptance at most $1/8$ for every proof on a nonmember. This is a constant gap for $\MA$. In general the same argument gives the $\MA$ upper bound with any constant member bound $a$ and nonmember bound $b$ satisfying $2a-1>b$. The certificate in Theorem~\ref{thm:positive} still gives \eqref{eq:tolerance}.

\point{One proof and many tapes}
Starting with $L\in\MA$, first reduce both errors to at most $1/12$ by constant repetition. For $d=p(n)+2$ run the test $2d$ times using the same proof and independent tapes. Take a majority with ties accepted. To bound the error give a wrong answer weight $2$ and a correct answer weight $1/2$. On a member use a good proof. On a nonmember use any proof. The expected weight on each run is at most $5/8$. A wrong majority has product of weights at least one, so its probability is at most
\[
                   (5/8)^{2d}\le 2^{-d}.
\]
I get at least $3/4$ on members and at most $2^{-p(n)}$ on nonmembers. Ignore the opponent and ask for the witness for $B$. Equations \eqref{eq:trap} and \eqref{eq:tolerance} give both required bounds.

\point{Finishing the table}
Theorem~\ref{thm:profile} gives the first row, using $n+1$ and $2^n$ as the two exponents. For the middle row take $B$ to be all words and $p(n)=n+3$. Theorem~\ref{thm:tolerance} gives the first cell. Theorem~\ref{thm:middle} gives the next two since $c_1=5/8$ and $s_1=1/8$. This proves Theorem~\ref{thm:nine}.


\pagepart
\section{A quantum cost for the same decision}\label{sec:model}

I next derive the prediction score in Section~\ref{sec:threshold}. To see how much information a classical message can supply to the predictor, I first let any randomized circuit generate the message. In Section~\ref{sec:mask} I use the particular circuit that encodes a verifier. Write $B$ for a fresh fair bit and $x$ for the submission I receive before I draw it. Let
\[
                         Y=C_B(x,Z).
\]
Here $Z$ is a private uniform string independent of $B$. The circuit is public. I keep $x,B,Z$ to myself. I use the same distribution of $Y$ given $x$ in both experiments.

\subsection{Guess the bit}

In the associated guessing game the first prover sends $x$ without getting a question. The second sees $Y$ and guesses $B$. I accept if the guess is wrong. I use the same information rules as in \eqref{eq:v} \cite{gw,gwu}. The second prover can guarantee error
\begin{equation}\label{eq:d}
 d(C)=\min_D\max_x\Prob\{D(C_B(x,Z))\ne B\}.
\end{equation}
Write $\beta(C)=1-2d(C)$ for the guessing bias. Perfect hiding means that a single law $\mu$ on submissions gives
\begin{equation}\label{eq:hideC}
 C_0(X,Z)\overset{\rm law}=C_1(X,Z),\qquad X\sim\mu\quad\text{independent of }B,Z.
\end{equation}
By finite minimax this is equivalent to $\beta=0$. Against a fixed mixture on submissions the second prover can take the likelier bit at each $y$. The guess then beats chance if and only if the two laws differ.

\subsection{Predict a parity}

I draw two more fair bits $G=(A,L_0)$ independently of one another and the game. Put $K=A\oplus B$. You get $Y$ and black-box access to rotations of a qutrit specified in \eqref{eq:rotation}. I compare two budgets.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Calls to $U_G$ & Calls to $U_{0K}$\\
\midrule
Target alone & 2 & 0\\
Target and auxiliary & 2 & 2\\
\bottomrule
\end{tabular}
\end{center}
The target is $U_G$ and the auxiliary gate is $U_{0K}$, whichever you call first. The rotations stay fixed. You can skip calls, interleave them, choose the next address classically using earlier outcomes and keep arbitrary finite quantum memory. Calls cannot be transferred. After your last call I draw and announce a uniform two-bit mask $R$. You may then measure. The four masks $00,10,01,11$ ask for $0,A,L_0,A\oplus L_0$, respectively.

Let $e$ be the least error with the first gate alone. With both gates the optimal error and fractional reduction are
\begin{equation}\label{eq:E}
 E(C)=\inf_S\max_x\Prob\{S\text{ answers incorrectly at }x\},\qquad
 \gamma(C)=1-E(C)/e .
\end{equation}
You choose $S$, including its dependence on the message, before I supply $x$. I know your strategy but I never see any private random choices you make. You never see $x$. I take the mean at fixed $x$ over all the random choices, including the mask and measurement outcomes. Then I take the largest mean.
\pagepart
\section{What the guess is worth}\label{sec:results}

If I show you $Y=x\oplus B$ for a secret input bit $x$, then $Y$ is a fair bit for each $x$. I can conceal $B$ from you by choosing $x$ uniformly. If I change one wire and give you $Y=B$, you still see a fair bit for each $x$. Now you can always name the toss. In the second experiment you can also predict every parity.

\begin{theorem}\label{thm:exact}
For every circuit $C$, with the two budgets above,
\begin{equation}\label{eq:bounds}
   \frac{\beta(C)^2}{3}\le\gamma(C)\le\beta(C),
   \qquad E(C)\le d(C)/2.
\end{equation}
In particular, the second gate is useful if and only if no distribution on submissions hides the toss.
\end{theorem}

The extra gate just gives you $K$. The message alone and $K$ alone are each independent of $G$. How much can you do with both? The first gate already gives the right answer about $99.99225\%$ of the time. In Section~\ref{sec:identity} I show how to improve on that performance with an arbitrarily small advantage over chance.

\begin{theorem}\label{thm:main}
For every language $L\in\PS$ there is a polynomial-time map from $w$ to a single message circuit $C$ satisfying both columns below.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Guessing the toss & Predicting the parity\\
\midrule
$w\in L$ & $d(C)=1/2$ & $E(C)=e$\\
$w\notin L$ & $d(C)\le1/12$ & Some strategy attains error $\le e/100$ for all $x$\\
\bottomrule
\end{tabular}
\end{center}
A single polynomial-space algorithm decides either column under its promise. Both problems are $\PS$-complete. Separately, fix a positive integer precision $m$ given in unary. I can build a guessing circuit in time polynomial in $|w|+m$ with perfect hiding on members and error at most $2^{-m}$ on nonmembers, conditional on either value of $B$ and any submission. The circuit uses $2m$ lists. The reply is still one bit.
\end{theorem}

I use polynomial-time many-one reductions unless specified otherwise.

\begin{theorem}\label{thm:cost}
Given $C$, deciding $\gamma=0$ is $\EX$-complete even if $Z$ is one bit used only when $B=1$. With no private random bits the exact problem is $\PS$-complete. For each restriction the complementary question $\gamma>0$ is complete for the same class.
\end{theorem}

Theorem~\ref{thm:width} gives an unconditional cost of taking that private coin away if the size of the improvement has to be preserved.


\pagepart
\section{Predicting a parity before and after the calls}\label{sec:protocol}

I can ask for one bit of the name of a gate before you call it, or I can wait until afterward. The difference between these two experiments supplies the baseline for Theorem~\ref{thm:exact}.

\subsection{A question chosen in advance}

Use the qutrit rotations of \cite[Theorems S11 and S12]{mingus}. For $h=00,01,10,11$ let $D_h$ have diagonal signs $(+++),(+--),(-+-),(--+)$, respectively. Set
\begin{equation}\label{eq:rotation}
 U_h=D_h U D_h,\qquad U=\frac{1}{489}
 \begin{pmatrix}425&-136&200\\200&425&-136\\-136&200&425\end{pmatrix}.
\end{equation}
For a given mask $r\in \mathcal G=\{00,01,10,11\}$ prepare $\sum_{i=0}^2\sqrt{w_i}\ket i\ket i$ and make both calls on the first register. For labels $h,h'$ the inner product of the two output states is
\[
       \sum_i w_i\big((U_h^2)^{\mathsf T} U_{h'}^2\big)_{ii}.
\]
Since $D_hD_{h'}=D_{h+h'}$ the diagonal depends only on the bitwise difference $h+h'$. For $r\ne00$ require zero inner product for both differences that change $r\cdot h$ modulo two. These two equations and $\sum_i w_i=1$ give the following numerators, with denominator $26\,537\,357\,869\,568$.

\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$r$ & Numerator of $w_0$ & Numerator of $w_1$ & Numerator of $w_2$\\
\midrule
$01$ & $8\,206\,236\,810\,409$ & $7\,751\,226\,403\,534$ & $10\,579\,894\,655\,625$\\
$10$ & $7\,751\,226\,403\,534$ & $10\,579\,894\,655\,625$ & $8\,206\,236\,810\,409$\\
$11$ & $10\,579\,894\,655\,625$ & $8\,206\,236\,810\,409$ & $7\,751\,226\,403\,534$\\
\bottomrule
\end{tabular}
\end{center}

Project onto the span of the outputs for $r\cdot h=0$. The outputs for $r\cdot h=1$ are orthogonal to that span. For the empty mask answer zero. Thus mask $01$ reads $K$ from $U_{0K}$ and $L_0$ from $U_G$ with certainty. You could also answer any parity of all the original labels with certainty if you knew the mask before the queries.

\pagepart
\subsection{A question chosen after all the calls}\label{sec:late}

Put
\begin{equation}\label{eq:p}
 a=\frac{425}{489},\quad b_0=2a^2-1,\quad c=\sqrt{(1-b_0^2)/3},
 \qquad p=\frac{(b_0+3c)^2}{4}.
\end{equation}
The optimal probability of identifying the original list is $p^n$ \cite[Theorem~S12]{mingus}. For $n$ independent uniform labels and a uniform mask on their $2n$ bits I obtain optimal success and error
\begin{equation}\label{eq:base}
       q_n=\frac{1+p^n}{2},\qquad e_n=\frac{1-p^n}{2}.
\end{equation}

For one gate $e=e_1=(1-p)/2$.

To attain $q_n$, estimate every label before learning the mask. For each gate use the state $\ket\Phi=3^{-1/2}\sum_i\ket i\ket i$, query the first register twice with $2\ket\Phi\langle\Phi|-\mathrm{SWAP}$ between calls, and apply the orthonormal measurement in Theorem S12 of \cite{mingus}. Answer from the resulting list $\widehat g$. For any estimate made before seeing $r$,
\begin{equation}\label{eq:pair}
        \Prob\{r\cdot\widehat g\ne r\cdot g\}=\tfrac12\Prob\{\widehat g\ne g\}.
\end{equation}
When the lists disagree, toggle the first mask bit where the lists differ. This pairs each right answer with a wrong one. Appendix~\ref{sec:bound} proves that retaining the state and choosing a measurement after receiving the mask still cannot beat $q_n$.

\subsection{What waiting costs}

With one gate the error $e$ is small but strictly positive. You can store the entire state until I ask my question. You can use a different measurement for each of the four masks. You still do as well by measuring for the name first and answering from your estimate. This conclusion uses the common normalization of the four possible tests. A separate optimum for each mask would give zero error.

\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Time of announcement & Best probability of a correct answer\\
\midrule
Before querying $U_G$ & $1$\\
After querying $U_G$ & $(1+p)/2$\\
After querying $n$ independent gates & $(1+p^n)/2$\\
\bottomrule
\end{tabular}
\end{center}

\point{The message in the first experiment}
Fix any submission $x$. When I draw $G$ independently of the game, conditioning on $Y=y$ leaves the name $G$ uniform. The success of the strategy selected at $y$ is at most $(1+p)/2$. Averaging over $y$ gives the same bound at each $x$. Ignoring $Y$ and using the original measurement attains it everywhere.


\pagepart
\section{From a parity measurement back to a guess}\label{sec:encode}

Suppose you have a strategy for using the second gate. I can get a rule for guessing $B$ out of your strategy without using either gate in the guessing game.

First I can give you $K$ outright. You could have learned $K$ by using your two calls to $U_{0K}$ as in Section~\ref{sec:protocol}. Once you know $K$, you can also reproduce any experiment that calls the second gate. Apply the known rotation yourself, including on an entangled input, at the point on each branch where the experiment makes the call. I can therefore regard a strategy as a choice of experiment on the first gate for each pair $(Y,K)$, allowing mixtures of such choices.

\subsection{The cost of being wrong on both branches}

Fix the strategy. Let $\ell_b(y)$ be its error if I supply $y$, draw $G$ uniformly and set $K=A\oplus b$. I can do this for either $b$ even if $y$ would never occur on that branch. Now hold $y$ fixed and draw $b$ fairly. The extra bit $K$ is independent of $G$. Thus
\begin{equation}\label{eq:loss}
                  \ell_0(y)+\ell_1(y)\ge 2e>0 .
\end{equation}

Given $y$, guess one with probability
\[
                       \frac{\ell_0(y)}{\ell_0(y)+\ell_1(y)} .
\]
On either branch the probability of a wrong guess is $\ell_b(y)/(\ell_0(y)+\ell_1(y))$. By \eqref{eq:loss} it is at most $\ell_b(y)/(2e)$. The same rule works at every $x$. Averaging and then taking the worst input gives $2ed(C)\le E(C)$, or $\gamma\le\beta$. In particular, a strategy removing $99\%$ of the errors yields a guess with error at most $1/200$.

\subsection{When the guess is already good}

Go in the other direction. Read $K$ from the second gate and $L_0$ from the first. Use $D$ from \eqref{eq:d} to form
\[
                       \widehat G=(K\oplus D(Y),L_0).
\]
A false guess of $B$ gives a wrong label, and only a false guess does. The label estimate precedes the choice of the mask. By \eqref{eq:pair} the parity error at each $x$ is half the probability of a wrong guess. This proves $E(C)\le d(C)/2$.

When the guess is only slightly better than chance this last strategy does much worse than ignoring $K$. You can use that same guess to decide how to measure the state.

\pagepart
\section{How far to turn the measurement}\label{sec:identity}

Given the message, let $f(y)$ be any real estimate of $T=2B-1$. A guess of one has positive sign. I use the estimate to turn the four directions of the identification measurement in pairs. The following inequality holds for one physical strategy simultaneously at every submission $x$,
\begin{equation}\label{eq:square}
  \frac{e-\Prob\{\text{wrong parity}\mid x\}}{e}
       \ \ge\ \frac13\E\big[1-(T-f(Y))^2\mid x\big] .
\end{equation}
The zero estimate gives the original measurement. An estimate with smaller squared error than zero at every $x$ makes the second gate useful.

\subsection{The two rotations of the measurement basis}

After the initial two calls described in Section~\ref{sec:late}, the state for each label has amplitude $u=(b_0+3c)/2$ along its own identifying direction and $v=(b_0-c)/2$ along each of the other three \cite[Theorem~S12]{mingus}. Thus $u^2=p$, $u^2+3v^2=1$, $u>v>0$ and $e=3v^2/2$.

Read $K$ first. In each pair of labels with the same low bit, let $d_+$ be the identifying direction for the label with $A=1\oplus K$, and $d_-$ the other direction. I use
\[
     \frac{d_++t d_-}{\sqrt{1+t^2}},\quad
     \frac{d_--t d_+}{\sqrt{1+t^2}},\qquad t=\frac vu f(y).
\]
The two pairs are orthogonal. This is a single allowed measurement. If $B=1$ the right direction has squared amplitude $(u+t v)^2/(1+t^2)$. For $B=0$ replace $t$ by $-t$.

Put $z=T f(y)$ and $s=vz/u$. Answer from the estimated label. The fractional reduction of parity error conditional on $b,y$ is at least
\begin{align}
 \frac{(u+s v)^2/(1+s^2)-u^2}{3v^2}
 &=\frac{2z-z^2}{3}+\frac{s^2(1-z)^2}{3(1+s^2)}
 \ \ge\ \frac{1-(T-f(y))^2}{3}. \label{eq:tilt}
\end{align}
This gives \eqref{eq:square}. If the estimate is randomized I can average over the same randomization.

Use a guess $D$ attaining \eqref{eq:d}. Set $f(Y)=\beta(2D(Y)-1)$. At every input $\E[T(2D(Y)-1)\mid x]\ge\beta$. Consequently the expected improvement in squared error is at least $2\beta^2-\beta^2=\beta^2$. This gives the remaining inequality in Theorem~\ref{thm:exact}.\hfill$\square$


\pagepart
\section{A circuit for each verifier}\label{sec:mask}

Run the verifier on $x,z$ to get the question $y$. Draw a candidate reply $a$ and a hidden bit $B$ independently and fairly. Give the predictor just the following message, with a tag to distinguish the cases.
\begin{equation}\label{eq:mask}
   C_{V,B}(x,z,a)=
   \begin{cases}
     (\mathrm{accept},y,B\oplus a)&V(x,z,a)=1,\\
     (\mathrm{reject},B)&V(x,z,a)=0 .
   \end{cases}
\end{equation}
Then run the two-gate experiment of Section~\ref{sec:model}. Define $\normerr(V)=E(C_V)/e$.

\point{Why sample the opponent's reply?}
Suppose you have a rule $D$ for the original game. Given $(\mathrm{accept},y,u)$, guess $B$ by $u\oplus(1-D(y))$. On rejection read $B$ directly. You make a mistake exactly when I happened to draw $a=D(y)$ and the verifier accepted that reply. Thus the probability of a mistake is half the acceptance probability against your rule.

Conversely, given any guessing rule $H$ on the messages in \eqref{eq:mask}, draw a private uniform $u$ and answer the original question $y$ with
\[
                     1-\big(H(\mathrm{accept},y,u)\oplus u\big).
\]
For fixed $x,z$ the pair $(a,B\oplus a)$ is uniform. The chance of error of $H$ on the accepting branch, counting the probability of that branch, is half the acceptance probability against this new rule. Errors on rejection can only increase the total. Both conversions allow randomized rules and work simultaneously for every $x$. Consequently
\begin{equation}\label{eq:exactmask}
                   2d(C_V)=v(V).
\end{equation}

\point{Why divide by the one-gate error?}
By \eqref{eq:loss}, $E(C_V)\ge 2e\,d(C_V)=e\,v(V)$. In the other direction, on rejection you learn $B$ and can read $G$ exactly. On acceptance you can ignore the message and use the optimal first-gate measurement. At submission $x$ the resulting error is $e\,u_x$. This proves \eqref{eq:trap}, with the same normalizing constant for every verifier.

\point{The boundary construction}
In Section~\ref{sec:critical} the transcript bit is a different bit, say $H_0$. When I pass, the tag is $\mathrm{accept}$ and $y=\bot$. Use the first gate alone. When I ask the transcript question and accept, $a=1-H_0$. Recover $B$ from $B\oplus a$ using the decoder's guess of $H_0$. On rejection $B$ is already given. Once you have an estimate of $B$, read $K,L_0$ and answer from the estimated name.

On a nonmember, conditional on entering the transcript test, the chance that I accept is $1/2$ for each question and each $H_0$. Conditional on a wrong estimate of the name, a uniform parity is wrong half the time. Hence the error at each submitted witness and list is at most
\begin{equation}\label{eq:joint}
     p_i e+(1-p_i)\,2^{-m}/4\ \le\
     e\big(p_i+4096\cdot 2^{-m}\big)\ \le\ e/3 .
\end{equation}
Here $e>1/13{,}000$ and I used \eqref{eq:slack}. Use $d_j$ for $p_i$ below the threshold. On a member $\normerr(V)\ge v(V)\ge c$. This proves the lower bounds for prediction and explains why the construction used $2j+16$ even for the classical game.

\pagepart
\subsection{When do the scores agree?}\label{sec:scores}

In one direction I can say exactly when a fair answer is optimal. Write $U=\max_x u_x$, $v=v(V)$ and $q=\normerr(V)$. For any $t\ge0$ and randomized reply rule $D$, write $v_x(D)$ for its acceptance probability at $x$. Then
\begin{equation}\label{eq:tilted}
 q\le\max_x\left\{\left(1-\frac{2t-t^2}3\right)u_x+
                              \frac{2t}3v_x(D)\right\}.
\end{equation}

On rejection read $B$ and answer perfectly. On acceptance use the guess of $B$ obtained from $D$ in Section~\ref{sec:mask}. Give the guess a signed weight $+t$ or $-t$ according to whether it is one or zero. By \eqref{eq:tilt} the error in units of $e$ is at most $1-(2t-t^2)/3$ when the guess is right. A wrong guess adds at most $4t/3$ to this bound. I accept the candidate with probability $u_x$ and accept a candidate giving a wrong guess with probability $v_x(D)/2$. This proves \eqref{eq:tilted}.

Use a minimizing rule in \eqref{eq:v}. The coefficients in \eqref{eq:tilted} are nonnegative. If $U>0$ substitute $t=(U-v)/U$ to obtain
\begin{equation}\label{eq:curve}
                       (U-v)^2\le 3U(U-q).
\end{equation}
So $q=U$ if and only if $v=U$. For $U=0$ all three scores vanish.

\point{A strict inequality on one fair coin}
I ask a constant question. I accept zero. I accept one only on heads. There is no private submission. Answering one gives $v=1/2$ and a fair reply gives $U=3/4$. In this case
\begin{equation}\label{eq:different}
                     \frac{13}{20}\le q\le \frac{13}{18}.
\end{equation}
The upper bound is \eqref{eq:curve}. To see the lower bound, put $T=2B-1$. On rejection you learn $T$, and on acceptance the two possible candidate replies have probabilities $2/3$ and $1/3$. The signed posterior mean of $T$ thus has magnitude one with probability $1/4$ and $1/3$ with probability $3/4$. Its mean square is $1/3$. Appendix~\ref{sec:stability} bounds the fractional improvement $1-q$ by $21/20$ times this mean square. This proves \eqref{eq:different}.

In particular I would make a mistake if I tried to prove the classification for the gates simply by saying that I had kept the value of the game. On nonmembers I need the error estimate for the particular verifier I construct.


\pagepart
\section{The largest prediction error at a given game value}\label{sec:envelope}

In \eqref{eq:curve} I knew two numbers, the value against the best reply and the value against a fair reply. Suppose I know only the first. What is the best possible bound?

Give the predictor a bit $J$ and the two calls to the target. After the calls ask for a uniform parity of the label $G=(A,L_0)$. Write $u$ for a pair of strategies, one to use for each $J$. Let $\ell_i(u)$ be the mean error if $J=A\oplus i$, averaging over the uniform label, the mask and the internal randomness. The same pair of strategies must be used in the two averages. Define
\begin{equation}\label{eq:Phi}
       \Phi(s)=\inf_u\frac{\ell_0(u)+s\ell_1(u)}{2e},
       \qquad \tau=\Phi(1/3).
\end{equation}
This definition contains no verifier, no input size and no asymptotic limit over numbers of gates. For the extra bit I used the exact replacement of the auxiliary gate in Section~\ref{sec:encode}.

\begin{theorem}\label{thm:envelope}
Every one-bit verifier satisfies
\[
                    v(V)\le\normerr(V)\le\Phi(v(V)).
\]
For every $s=m/2^k$ in $[0,1]$, the upper bound is attained with $k$ fair coins, no private proof and a constant question. Accept zero always and one on exactly $m$ tapes.
\end{theorem}

Fix a randomized reply rule $D$ for the opponent. Let $v_x(D)$ be its acceptance probability on proof $x$. Write $\bar D$ for its complement, with both rules using the same random seed. On rejection I know $B$ and can predict perfectly. On acceptance I use $D$ to guess $B$ as in Section~\ref{sec:mask}, and set $J=K\oplus\widehat B$. Thus $J=A$ when my guess is right. At fixed $x$, acceptance with a correct guess has probability $v_x(\bar D)/2$ and acceptance with a wrong guess has probability $v_x(D)/2$. Neither event depends on $G$. For every $u$,
\begin{equation}\label{eq:risk}
  2e\normerr(V)\le\max_x
           \{\ell_0(u)v_x(\bar D)+\ell_1(u)v_x(D)\}.
\end{equation}
Use an optimal $D$ and $v_x(\bar D)\le1$ to get the upper bound.

\pagepart
\subsection{Why the constant question is the worst case}

For the verifier in Theorem~\ref{thm:envelope}, answering one gives value $s$. On acceptance the predictor observes the masked reply $d=B\oplus a$. Fix its value. For a fair $B$, the observation $d$ is independent of the label and the sampled reply $a$. The extra bit supplies $K$, so the predictor has
\[
                   K\oplus d=A\oplus a .
\]
Any strategy on this branch is described by some $u$, possibly depending on $d$. The joint probabilities of acceptance and reply zero or one are $1/2$ and $s/2$, respectively. Thus each choice of $u$ contributes at least $e\Phi(s)$ to the unconditional error when weighted by these probabilities. Averaging over $d$ gives the bound. This proves Theorem~\ref{thm:envelope}. The verifier attains the bound on the infimum whether or not an optimizing strategy exists.

\point{Locating the threshold}
For $0\le s\le s'\le1$ every term in \eqref{eq:Phi} increases by between zero and $(s'-s)/(2e)$. Since $e>1/13{,}000$,
\begin{equation}\label{eq:slope}
          0\le\Phi(s')-\Phi(s)\le 6500(s'-s).
\end{equation}
The twelve-coin calculation in \eqref{eq:overlap} gives $\tau\ge0.50008$. For the constant question with $s<1/3$, take $t=1/2$ in \eqref{eq:tilted}. Since $U=(1+s)/2\le2/3$,
\[
                  \Phi(s)\le \tfrac34\cdot\tfrac23+\tfrac13\cdot\tfrac13
                           =11/18 .
\]
Let dyadic $s$ increase to $1/3$.

For every $c<\tau$ the same sequence eventually gives $\Phi(s)\ge c$ with $s<1/3$. Hence one constant verifier can satisfy \eqref{eq:split} for every language. For $c>\tau$, take a constant $b>1/3$ sufficiently close to $1/3$ that $\Phi(b)<c$. Every member must then have game value greater than $b$. This gives a fixed gap and puts the language in $\PS$. Without a private proof the same argument gives $\SZK$. One can use the fixed-score constructions of Theorem~\ref{thm:all} by counting the tapes that accept both answers.

At $c=\tau$ this argument loses the gap. I next use the fact that a verifier cannot accept both replies on exactly a third of its tapes.

\pagepart
\section{Both scores at a fixed coin budget}\label{sec:missingproof}

I return to Theorem~\ref{thm:bit}. There is no private string. I can count the tapes that accept zero and the tapes that accept one, even if the verifier asks many different questions. Let $l$ and $h$ be those two counts divided by $N$, in increasing order. With $F=\lfloor N/3\rfloor$,
\[
               l+h\le 1+F/N=2U,\qquad l\le M.
\]
The second inequality follows because $Nl$ is an integer and $U<2/3$. Answering with the less frequently accepted bit gives $v\le M$. Set $H=2U-M$. Then the exact quantum maximum is
\begin{equation}\label{eq:optimum}
                        Q=H\Phi(M/H).
\end{equation}

\point{Upper bound}
Take any plan $u$ in \eqref{eq:Phi}. Interchanging the two strategies indexed by $J$ if necessary makes $\ell_0\le\ell_1$ and can only reduce $\ell_0+(M/H)\ell_1$. Apply \eqref{eq:risk} with the constant reply giving $l$. I get
\[
     2e\normerr\le\ell_0 h+\ell_1 l
           \le 2U\ell_0+(\ell_1-\ell_0)M=H\ell_0+M\ell_1 .
\]
Take the infimum.

\point{One verifier attains both maxima}
Ask a constant question. Accept zero on the first $NH$ tapes and one on the last $NM$. Both numbers are integers and their sum is $N+F$. Exactly $F$ tapes accept both replies. Neither pure reply does better for the opponent than answering one, so $v=M$.

I can ignore rejection in lower bounding the error. On acceptance I repeat the argument for Theorem~\ref{thm:envelope}. For either value of the masked bit, the two weights in the error calculation are now $H/2$ and $M/2$. Every conditional plan costs at least $eH\Phi(M/H)$. This proves \eqref{eq:optimum}, including equality for this verifier.

\pagepart
\subsection{Why losing one tape enters quadratically}\label{sec:squareloss}

On the accepting tapes put $z=(H-M)/(H+M)=D/U$. If I know the masked bit but have not yet tried to read a gate, the conditional bias of $B$ has magnitude $z$. I accept a fair reply with probability $U$. Applying \eqref{eq:support} to the two signs of the bias, or just expanding the losses in \eqref{eq:optimum}, gives
\[
 \frac{(1+z)\ell_0+(1-z)\ell_1}{2e}
          \ \ge\ 1-\frac{21}{20}z^2.
\]
For this inequality I apply the bound on the branch where I accepted. Rejection need contribute no error. Multiply by $U$ and take the infimum to get $Q\ge U-21D^2/(20U)$. In the other direction use $t=z$ and reply one in \eqref{eq:tilted}. Then
\[
            Q\le \left(1-\frac{2z-z^2}{3}\right)U+
                    \frac{2z}{3}M=U-\frac{D^2}{3U}.
\]
This proves \eqref{eq:missing}.

\point{Parity}
For $k=2r+1$ the number $N$ has remainder two on division by three. Thus $H=M=U=c_r$ and both scores attain $c_r$. For $k=2r$ the remainder is one. Now $U=c_r$ and $H-M=1/N$. Neither score can reach $c_r$ without a private bit. For fewer than $2r$ coins use \eqref{eq:paircoin}. This proves the minimum coin counts. For $k=0$ the scores without a proof are zero since $M=0$ and $\Phi(0)=0$.

For $k=2$ I have $U=5/8$ and $M=1/2$. Substituting $D=1/8$ in~\eqref{eq:missing} gives $5/8-21/800\le Q\le5/8-1/120$. For every even $k\ge2$, $U\ge5/8$ and $D\le1/8$, so $D/U\le1/5$ and $21D^2/(20U)<D/2$. So more than half the classical loss is recovered in the quantum score. The two losses still refer to the maxima of different objectives. The prediction score measures the error left to the predictor.

\pagepart
\section{Deciding membership at the threshold}\label{sec:pack}

I want to recognize a set of words which includes every word with $\normerr\ge\tau$ and excludes every word with $v\le1/3$. I can do a little better than that. If the verifier uses $k$ coins put
\[
         N=2^k,\qquad \delta=\frac1{3N},\qquad b_x=1/3-p_x .
\]
I can include every word with $\normerr\ge\tau-\delta/1000$. I never have to compute $\tau$.

If any $p_x>1/3$ I include the word immediately. Otherwise $b_x\ge\delta$ for every $x$, since $Np_x$ is an integer and $3$ does not divide $N$.

\point{Two costs for the predictor}
Take $u$ in \eqref{eq:Phi} such that
\[
          \frac{\ell_0+\ell_1/3}{2e}<\tau+\delta/2000 .
\]
A fair choice between $J=A$ and $J=1-A$ gives no information about the gate. Thus $\ell_0+\ell_1\ge2e$. Appendix~\ref{sec:second} gives $32\ell_0+\ell_1\ge 3.84 e$. Since $\tau\le11/18$, I have $3\ell_0+\ell_1<3.673e$. The three inequalities imply
\begin{equation}\label{eq:leverage}
                     e/200\le\ell_0\le\ell_1\le4e .
\end{equation}
For example, subtracting the last bound on $3\ell_0+\ell_1$ from $3.84e$ gives a lower bound of $0.167e$ on $29\ell_0$.

\point{An allowance for each proof}
Suppose one randomized reply rule $R$ achieves
\begin{equation}\label{eq:allow}
           v_x(R)\le 1/3+b_x/2000\qquad\text{for every }x .
\end{equation}
The two opposite answers are both accepted on a fraction $p_x$ of the tapes, so $v_x(\bar R)+v_x(R)\le1+p_x$. In \eqref{eq:risk} the cost at $x$ is at most
\begin{align*}
 \ell_0(1+p_x)+(\ell_1-\ell_0)(1/3+b_x/2000)
 &=\ell_0+\ell_1/3-b_x\big(\ell_0-(\ell_1-\ell_0)/2000\big)\\
 &\le \ell_0+\ell_1/3-3\delta e/1000 .
\end{align*}
Divide by $2e$. I get $\normerr<\tau-\delta/1000$. This rules out an overlap at the threshold, even if the game is exponentially close to $1/3$.

\pagepart
\subsection{A linear program with a fixed relative tolerance}\label{sec:lp}

Let $m_{xyb}$ be the number of tapes on which the verifier asks $y$ on proof $x$ and accepts \emph{only} reply $b$. For each question $y$ and bit $b$ introduce a nonnegative variable $h_{yb}$. I ask for
\begin{align}
        h_{y0}+h_{y1}&\ge1 &&\text{for each }y,\label{eq:coverlp}\\
        \sum_{y,b}m_{xyb}h_{yb}&\le N b_x &&\text{for each }x.\label{eq:packlp}
\end{align}
For $v\le1/3$ an optimal opponent gives a feasible solution by taking $h_{yb}=\Pr\{R(y)=b\}$. The acceptance probability is exactly
\[
              p_x+\frac1N\sum_{y,b}m_{xyb}h_{yb}.
\]
Conversely suppose I can satisfy \eqref{eq:coverlp} and increase the right side of \eqref{eq:packlp} by a factor of $1+1/2000$. Divide each pair by its sum. This can only decrease the left sides of the packing inequalities. Answer each question with these probabilities. I have just obtained \eqref{eq:allow}. Consequently even this relaxation is infeasible if $\normerr\ge\tau-\delta/1000$.

Use Young's parallel approximation algorithm for mixed packing and covering \cite{young,ito}. At the stated tolerance it either reports infeasibility or returns a solution satisfying the covering constraints and the relaxed packing constraints. In the intermediate case I can use either answer. I include the word on a report of infeasibility.

\point{Space}
There are at most exponentially many rows and columns. I can index the questions by the bit strings up to the verifier's output length bound, giving unused questions zero coefficients in \eqref{eq:packlp}. I compute an entry by going through the tapes with a counter. Multiplying \eqref{eq:packlp} by three makes all numbers integers with $O(k+1)$ bits. The parallel time is polynomial in the logarithms of the dimensions and the bit length at this fixed tolerance. Simulate the uniform parallel computation in polynomial space as in \cite[Sec.~3]{ito}, recomputing entries when needed. Only the decision is needed. I do not store the array of probabilities.

This defines a language $D\in\PS$ containing every word with some $p_x>1/3$ or $\normerr\ge\tau-\delta/1000$, and no word with $v\le1/3$.

\pagepart
\subsection{Proof of Theorems~\ref{thm:split} and \ref{thm:two}}\label{sec:nested}

First require $t(w)\ge\tau$ on every member. The language $D$ I have just constructed must be $L$. Use both replies on the same tape to define the test $T$ in Theorem~\ref{thm:all}. On members \eqref{eq:trap} gives $\max_x p_x\ge 2t(w)-1$ from the quantum score. On nonmembers it gives $\max_x p_x\le1/3$ from the game. Theorem~\ref{thm:all} now gives a single replacement verifier meeting the bounds in both experiments. For fixed targets the table in Theorem~\ref{thm:threshold} applies. Section~\ref{sec:envelope} already gives the case $c<\tau$.

\point{Necessity for arbitrary requests}
Take $A$ to be the set on which some $p_x>1/3$. By \eqref{eq:major} and the majority test following it, $A\in\npp$. By construction $A\subseteq D\subseteq L$. On members outside $A$,
\[
      t(w)\le (1+\max_x p_x)/2\le 2/3-\delta/2\le c_k .
\]
On members outside $D$ I have
\[
       t(w)<\tau-\delta/1000\le a_{k+5}.
\]
One polynomial majorizing $k+5$ works in both \eqref{eq:inner} and \eqref{eq:outer}.

\point{Sufficiency}
Given $A,D,p$, apply Theorem~\ref{thm:profile} to $D$ with lower bounds $\max\{1/2,t(w)\}$ on $D$. I add a bit to the private proof. The bit selects either this verifier or the constant question in Theorem~\ref{thm:envelope}. I tell the opponent which. For the latter branch put $r=p(n)$ and $j=r+7$. Accept zero always and accept one with probability
\[
              \lambda=(1-4^{-j})/3 .
\]
I use $2j$ coins to accept one on the first $(4^j-1)/3$ tapes. Pad both branches to common lengths.

On $D$ the first branch suffices since $\normerr\ge v$. On $L\setminus D$ the prover can insist on the second branch, so \eqref{eq:slope} gives
\[
              \normerr\ge\Phi(\lambda)\ge \tau-6500\cdot4^{-j}/3
                        \ge a_r\ge t(w).
\]
Off $L$ the opponent can minimize separately on each branch. Both game values are at most $1/3$. This proves sufficiency without testing which members are in $D$.


\pagepart
\section{Testing both answers to a fixed question}\label{sec:twoanswers}

I prove Theorem~\ref{thm:blank}. The question is now the same on every tape and for every private string on the input. Write $r_i(x)$ for the probability of accepting reply $i$ on string $x$. The opponent chooses a probability of answering zero. No other choice is needed.

The estimate following \eqref{eq:allow} gives a useful implication without any linear programming. If the verifier uses $k$ coins put $\delta=1/(3\cdot2^k)$ as before. Then
\begin{equation}\label{eq:smalledge}
       \normerr\ge\tau-\delta/1000
       \quad\Longrightarrow\quad
       v>1/3+\delta/2000 .
\end{equation}
Indeed if some $p_x>1/3$, it is at least $1/3+\delta$. Otherwise each $b_x\ge\delta$, so a reply strategy attaining $1/3+\delta/2000$ or less against every $x$ would satisfy \eqref{eq:allow}.

I want a majority test that accepts the input on the left of \eqref{eq:smalledge} and rejects every input with $v\le1/3$. I use
\[
                  j=k+14,\qquad d=2^{-j}.
\]
Then $2d<\delta/2000$. If instead I ask for a fixed $c>\tau$, I can take $j$ constant. By continuity choose $b>1/3$ with $\Phi(b)<c$. Theorem~\ref{thm:envelope} gives $v>b$ when $\normerr\ge c$. Choose $2d<b-1/3$.

\point{Two strings suffice}
Suppose $v>h$ where $h=1/3+2d$. If one string beats $h$ against both bits, take that string twice. Otherwise consider the strings for which $r_0(x)>h\ge r_1(x)$. The set is nonempty since the opponent could always answer zero. Choose $x$ with the smallest crossing probability
\[
                    p=\frac{h-r_1(x)}{r_0(x)-r_1(x)}.
\]
At probability $p$ of answering zero some string $y$ beats $h$. By minimality of $p$, I have $r_0(y)\le h<r_1(y)$. Mix $x$ and $y$, putting mass
\[
          \frac{r_1(y)-r_0(y)}
            {r_0(x)-r_1(x)+r_1(y)-r_0(y)}
\]
on $x$. The two pure replies now give equal acceptance. Against the mixture of replies at $p$, the contribution from $x$ has mean $h$ and the one from $y$ has mean greater than $h$. So both pure replies give acceptance greater than $h$.

\pagepart
\subsection{Checking a proposed mixture}\label{sec:mixcheck}

Round the mass on $x$ down to a $j$-bit binary fraction, using $1-d$ for one. This costs at most $d$ against either reply. The witness consists of two strings, that fraction and two more fractions which I specify below. For each bit $i$ write $P_i$ for the acceptance probability using the rounded mixture. On a word satisfying the left side of \eqref{eq:smalledge} some witness gives
\[
                       P_0,P_1>1/3+d .
\]
On a word with $v\le1/3$, every proposed mixture has some $P_i\le1/3$. Otherwise the prover could use the proposed mixture against the fixed question and win with probability greater than a third.

\point{One majority}
I use a coin with bias $a_i=(3P_i-1)/2$. Here bias means twice the probability of heads minus one. I return heads on $00$ and otherwise run the test for reply $i$. For the last part of the witness ask for two $(j+2)$-bit binary fractions $u_0,u_1$ in $[0,1)$. Construct a coin of bias
\begin{equation}\label{eq:mixturesquare}
       F=\frac{d^2}{32}
         -\frac{(u_0a_0-d)^2+(u_1a_1-d)^2}{16}.
\end{equation}
To multiply a bias by $u_i$ I use the coin with probability $u_i$ and a fair coin otherwise. To multiply two biases I check whether two independent outcomes agree. To negate a bias I flip the outcome.

For instance, mix the coin of bias $u_i a_i$ equally with one of bias $-d$. Compare two independent copies and flip the result. I get bias $-(u_i a_i-d)^2/4$. Choose $i$ fairly. With probability one half use this last experiment and otherwise compare two independent coins of bias $d/4$. This gives \eqref{eq:mixturesquare}. All auxiliary probabilities use polynomially many fair bits.

When both $a_i\ge d$, round $d/a_i$ down to the available grid, using $1-d/4$ for one. The two residuals have magnitude at most $d/4$ and $F\ge d^2/64$. If either $a_i\le0$, its square alone gives $F\le-d^2/32$ for every witness. Thus I have one existential majority test. With constant $j$ I have a constant gap and hence an $\MA$ test.

\pagepart
\subsection{When nobody proposes the two fractions}\label{sec:nomix}

With no private proof there is one string, the empty string. I can set $P_i=r_i(\varnothing)$. Now $v=\min(P_0,P_1)$, and I have a second piece of information. On the inputs I have to include,
\[
           (P_0+P_1)/2\ \ge\ \normerr\ \ge\ 7/15 .
\]
The first inequality is \eqref{eq:trap}. The second holds even at $\tau-\delta/1000$ by the lower bound on $\tau$. Thus $a_0+a_1\ge2/5$. Each $a_i\ge3d$ since $v>1/3+2d$.

If I simply multiplied the two biases, two negative numbers would pass my test. I can pay for that case with the probability of a string of tails. Put $m=8j$ and use bias
\begin{equation}\label{eq:nohint}
       F_0=\frac12\left(2^{-m}a_0a_1-
                    \left(\frac{2-a_0-a_1}{4}\right)^m\right).
\end{equation}
The base in the second term is the probability of tails when I choose $i$ fairly and toss the coin of bias $a_i$. I repeat independently $m$ times. To get a bias equal to the probability of the event I return heads on the event and use a fair coin otherwise. I compare independent coins to get the product in the first term. A fair choice and a flip give the subtraction in \eqref{eq:nohint}.

When $v\le1/3$ at least one bias is nonpositive. If the product is nonpositive I am done. If both biases are negative the base of the power is at least $1/2$ and $a_0a_1\le1$. Again $F_0\le0$.

On the inputs to be included the base is at most $2/5$. I use
\[
        (2/5)^{8j}\le 2^{-8j}d^2,\qquad a_0a_1\ge9d^2
\]
to get $F_0\ge4\cdot2^{-8j}d^2$. This proves the $\PP$ upper bound and, for fixed $j$, the $\BPP$ upper bound. No guess of a probability was needed.

\pagepart
\subsection{A verifier that always accepts zero}\label{sec:zero}

The two majority tests give the necessity of \eqref{eq:blank}. Let $A$ be the language of the appropriate test. It contains every word with $\normerr\ge\tau-\delta/1000$ and no word with $v\le1/3$. In particular $A\subseteq L$. Take $p$ to majorize $k+5$ at every length. On members outside $A$,
\[
                b(w)<\tau-\delta/1000\le a_{k+5}\le a_{p(|w|)} .
\]

Conversely, take a majority test for the proposed $A$. When there is a private proof let $q_0$ be the probability of acceptance on a particular proof $x$. Otherwise there is just one $q_0$. I want to distinguish $q_0>1/2$ from $q_0\le1/2$, keeping the prediction score close to $\tau$ even when $q_0=0$.

Use \eqref{eq:thin} with $d'=p(|w|)+7$ in place of $d$ and then \eqref{eq:pass}. If the diluted test uses $K$ fair bits, the two probabilities are
\[
 q_x=\frac12+4^{-d'-1}(q_0-1/2),\qquad
 s_x=\frac{q_x}{2}+\frac{1-4^{-K}}{12}.
\]
I ask the fixed question, accept zero always and accept one with probability $s_x$. Then $s_x>1/3$ exactly when $q_0>1/2$. Also, $K\ge d'$ and $q_x\ge1/2-4^{-d'}/8$ give
\[
                  s_x\ge (1-4^{-d'})/3 .
\]
Here $v=\max_x s_x$. By Theorem~\ref{thm:envelope} the score is $\Phi(\max_x s_x)$. Indeed I have the upper bound from the game value, and the prover can insist on a maximizing $x$ to get the matching lower bound.

On $A$ I get at least $\Phi(1/3)=\tau$. On the remaining members \eqref{eq:slope} gives at least $a_{p(|w|)}$, as in Section~\ref{sec:nested}. Off $L$ every proof has $s_x\le1/3$. This proves sufficiency.

For $c<\tau$ choose a constant $p$ with $a_p\ge c$. For $c=\tau$ the condition forces $A=L$. For fixed $\tau<c<1$ amplify an $\MA$ or $\BPP$ test to completeness $c$ and soundness $1/3$ and use it to decide whether to accept one. The score is at least the game value. This finishes the proof of Theorem~\ref{thm:blank}.

\pagepart
\section{Putting a polynomial-space computation into four calls}\label{sec:return}

Take the verifier of Section~\ref{sec:transcript}. I fix $w$ in the description of the circuit. The private input consists of $40$ lists. One bit $B$ selects between copying and resampling for every row of every list. I output all the observations I would have sent to the second prover. This is $Y$. I make no change to either gate.

\begin{center}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lp{.36\linewidth}p{.36\linewidth}@{}}
\toprule
 & $w\in L$ & $w\notin L$\\
\midrule
Lists & Honest independent runs hide $B$. & Every submission allows the same rule to recover $B$ with error at most $2^{-20}$.\\[4pt]
Two gates & $(Y,K)$ is independent of $G$ under the honest mixture. & Use $K$ and the guess of $B$ for $A$. Read $L_0$ from the first gate.\\[4pt]
Best error & $E(C)=e$ & $E(C)\le 2^{-21}<e/100$\\
\bottomrule
\end{tabular}
\end{center}

On members I use \eqref{eq:hide} independently across the lists. On nonmembers I apply \eqref{eq:vote} conditional on the full submission and $B$. For the last inequality use $e>1/13{,}000$ from \eqref{eq:p} and \eqref{eq:base}. This proves hardness for both columns in Theorem~\ref{thm:main} with the very same map. It also proves hardness for any decision procedure that chooses its own answers between the thresholds.

\point{What the input describes}
The circuit is the input to the decision problem. A prediction strategy is allowed unlimited computing time. In particular, finding the value of an interactive proof at a history is the second prover's job and can take substantial time. Four calls suffice to use the strategy once it has been chosen. The reduction does not give a four-query algorithm that decides every language in $\PS$.

\point{What the percentage measures}
The smallest error before adding the second gate is about $77.5$ mistakes per million trials. Removing $99\%$ of that error leaves at most $0.775$ mistakes per million. On the nonmember instances above I obtain a stronger bound of less than one mistake per two million trials. The mask distribution is unchanged.

\point{Where the size goes}
The number of lists is a constant. The number and width of the rows of each list grow with the original computation. So do the classical message and the circuit describing its distribution. Appendix~\ref{sec:format} specifies the circuit encoding.


\pagepart
\section{What a polynomial-space algorithm has to remember}\label{sec:menu}

I have allowed you unlimited memory for predicting the parity. How can I decide what you can do with it? Fix a message. Whatever you do next has two error probabilities, $\ell_0$ and $\ell_1$. I get them by running your strategy with $B$ fixed to zero or one and averaging over the label, the mask and the internal randomness. They include your use of both gates. You do not get to see $B$.

The set of possible pairs is the same for every message, verifier and input. Only the pair you choose can vary from one message to the next. One can randomize over whole tables of choices since only one entry is used.

\point{Rounding down}
Write $s<c$ for the two bounds on the \emph{unscaled} error, between zero and one. For Theorem~\ref{thm:threshold} this means taking $s=e/3$ and using $e$ times the required completeness in place of $c$. Fix $H=2^h$ with $H(c-s)>3$. Set $u=\lfloor Hs\rfloor+1$. Then
\begin{equation}\label{eq:mesh}
                  Hs<u,\qquad u+2\le Hc .
\end{equation}
Keep the integer pair $(\lfloor H\ell_0\rfloor,\lfloor H\ell_1\rfloor)$ for every occupied square of the grid. Include an endpoint equal to $H$ when the error is one. Each entry has at least one actual strategy. Choose one. Give the entries fixed-length binary names, repeating an entry for any unused names.

I ask the opponent for a name. Given the actual bit $b$ I accept on exactly $\lfloor H\ell_b\rfloor$ of $H$ fresh tapes. No gate is needed to implement this test. The entire finite table of integer pairs is a constant for the fixed experiment and gap.

\point{Which errors survive?}
On a nonmember the infimum over physical strategies is at most $s$. Pick a strategy with worst-case error strictly below $u/H$. Rounding down gives a reply rule with acceptance at most $u/H$ on every submission.

On a member, replace the entries of any randomized reply rule by their chosen representatives. The physical strategy has mean error at least $c$ on some submission. Rounding down lost at most $1/H$ there. On that submission the rule gives acceptance at least $(u+1)/H$. Both arguments commute with taking mixtures.

This works for arbitrary real thresholds with a fixed positive gap. The table is fixed before the input is given. The algorithm need only look up its entries. For the classical game I can use the two replies themselves. Their local costs are the two Boolean acceptance flags computed on the tape.

\pagepart
\section{Deciding the game with integer weights}\label{sec:space}

It would take exponential space to write down an answer for each possible question. I compute an answer only when I need it. I use the reweighting idea of \cite{gwu}. The same algorithm handles both the original answers and the finite table in Section~\ref{sec:menu}.

Let $m$ be the submission length, $r$ the number of verifier coins before the last $h$ coins and $a$ the number of reply bits. In this section $D=2^r$. For a deterministic reply rule $B$ write $A_B(x)$ for the number of accepting tapes at $x$, between zero and $HD$.

Start every submission with weight $W_0(x)=1$. Given the weights at round $t$, choose the reply rule $B_t$ minimizing $\sum_x W_t(x)A_B(x)$. To answer a particular question $y$, try the possible replies in order. For each one, sum $W_t(x)$ once for every accepting pair of submission and tape that produces $y$. Use the first reply with the smallest sum. Questions can be treated separately since every tape produces just one question.

Set $M=32768H^2$ and $T=(M+H)^2(m+1)$. Update by
\begin{equation}\label{eq:update}
        W_{t+1}(x)=W_t(x)\big(MD+A_{B_t}(x)\big).
\end{equation}
After $T$ rounds I accept precisely when
\begin{equation}\label{eq:cut}
               \sum_x W_T(x)>2^m\big((M+u)D\big)^T.
\end{equation}

On a nonmember some randomized rule has expected count at most $uD$ on every submission. The minimizing rule does at least as well on the weighted sum. Thus the total weight grows by a factor of at most $(M+u)D$ per round and the algorithm rejects.

On a member consider the legal randomized rule that picks one of $B_0,\ldots,B_{T-1}$ uniformly. There is a single $x$ on which this rule has expected count at least $(u+1)D$. Appendix~\ref{sec:integer} shows that $W_T(x)$ alone exceeds the right side of \eqref{eq:cut}. The algorithm accepts.

Every time I need a previous weight I can compute it again. Asking for the weight at round $t+1$ only leads to requests at round $t$ or earlier. Both the number of bits per integer and the depth of the computation grow at most polynomially. This gives the upper bounds below two thirds, including every $c_r\ge1/2$ by using the fixed lower bound $1/2$.

For either column of Theorem~\ref{thm:main} I can run just the classical test. Perfect hiding gives $d=1/2$. The second row gives $d\le1/12$ in the classical column or $d\le1/200$ by \eqref{eq:loss} in the quantum column. This proves the two promises with one decider.\hfill$\square$

\pagepart
\section{Disjoint lists and equal lists}\label{sec:lists}

For the rest of this section I use classical lookups and classical questions. I take the set equality promise \cite{seteq} with the disjoint lists as members. Each list contains $N=2^n$ distinct labels from the same alphabet of size $2N$. The entire table is public to both players. The verifier can read a label at a specified address for the cost of one lookup. In the prediction experiment the predictor also knows the table. I count the lookups used to generate the message. The number of calls to the qutrit gates stays fixed.

\begin{theorem}\label{thm:lists}
At soundness $1/3$, without a first message, the minimum worst-case number $q$ of classical lookups in either experiment is
\[
\begin{array}{c|ccc}
c & 1/3<c<2/3 & c=2/3 & 2/3<c\le1\\
\hline
q & \Theta(1) & \Theta(\log N) & \Theta(\sqrt N).
\end{array}
\]
Here $c$ is fixed. At $2/3$ the bounds are $n\le6q+8$ and $q\le n+17$. For every positive integer $h$, any verifier achieving completeness at least $2/3+1/(2h)$ in either experiment, with $m$ bits of first message and at most $q$ adaptive lookups, satisfies
\begin{equation}\label{eq:lookup}
                 N<16q^2h^2(m+1).
\end{equation}
The upper bounds use the same nonadaptive tests for both experiments.
\end{theorem}

For $h=6$ the required completeness is $3/4$. At $n=64$ and $m=1024$ I get
\[
             q>\frac{2^{32}}{24\sqrt{1025}}=5{,}589{,}676.665\ldots .
\]
I charge for the question and the decision. I allow unlimited computation between lookups.

\point{The question}
To hit $2/3$ I draw a fair bit and show you $r=n+15$ independent labels. If the bit is zero I sample from the table, using uniform addresses with replacement. Otherwise I sample uniformly from the alphabet. I ask you to guess the bit. On disjoint lists the table contains every label once. You have no information about the bit.

On equal lists you can recognize a label missing from the table. Guess one if you see any missing label and zero otherwise. You never err on the first source. On the second source the probability of a mistake is $2^{-r}$.

\point{The other two lookups}
I draw a random address in each list. If the two entries differ, I pass with probability
\[
    p=\frac13+\frac1{6\cdot4^{\lceil n/2\rceil}} .
\]
On a pass I send a separate symbol and accept either answer. Otherwise I use the question just described and accept a wrong guess. The two lookups and the pass coins are independent of the guess. To generate the probability $p$, take $j=\lceil n/2\rceil$ independent base-four digits. With probability one half check that the resulting integer is at least the one written with $j$ ones. This gives $(1-(1-4^{-j})/3)/2=p$ using only fair coins.

\pagepart
\subsection{Why the two extra lookups are enough}

On disjoint lists I accept with probability $(1+p)/2\ge2/3+1/(24N)$. On equal lists I pass with probability $p(1-1/N)$. Since $p\le 1/3+1/(6N)$,
\begin{equation}\label{eq:listbudget}
             p(1-1/N)+4096\cdot2^{-r}
        \le \frac13-\frac1{6N}+\frac1{8N}<\frac13 .
\end{equation}
In the game I could replace 4096 by one. The larger factor covers the quantum error in \eqref{eq:joint}. The lower bound on that error on members is \eqref{eq:trap}. This proves the middle upper bound.

\subsection{What survives a change of the lists}

I prove a bound for any verifier. The relevant classical test accepts if both replies are accepted. This puts the problem in the setting of Merlin--Arthur proofs of proximity \cite{glr}. The permutation testing bounds in \cite{st} allow quantum queries and a quantum proof. Here the lookups are classical and the negative instances have the particular form of two equal sets. I give the counting argument for that promise.

Draw a uniform permutation $\pi$ of the $2N$ labels onto the addresses. Call the resulting table $P$. Independently draw a uniform matching $\sigma$ of the right addresses to the left addresses. Make a second table $F$ by giving each right address the label of its left partner. The two lists of $F$ agree up to order.

Let $A$ be an event decided by a deterministic computation reading at most $k\le N/2$ addresses. I claim that
\begin{equation}\label{eq:transfer}
   \Pr[A(F)]\ \ge\ (1-2k/N)^k \Pr[A(P)].
\end{equation}
I need a multiplicative bound because the event I will use can be very rare.

Fix an accepting execution on $P$. Write $L$ and $R$ for the addresses read on each side. Expose the partners of the addresses in $R$ in turn. At most $k$ left addresses belong to $L$, and there are at least $N/2$ choices at each step. Thus with probability at least $(1-2k/N)^k$ no exposed partner is in $L$.

Fix such a matching. In $\pi$ interchange the labels at every inspected right address and its left partner. Now copy left to right. Every address read during the original execution has the same label as before. The computation therefore follows precisely the same path, even if later addresses depend on earlier answers. The map on permutations is injective for this matching. Rerun the computation on the copied table to recover the inspected addresses, then undo the indicated interchanges in the modified permutation. Counting over permutations and matchings proves \eqref{eq:transfer}.

\pagepart
\subsection{How a long first message enters the bound}

Let $a_x$ be the probability that both replies pass for first message $x$ on a fixed table. Write $a_x(P)$ or $a_x(F)$ when I vary the table. If the completeness is $c$ and the soundness is $1/3$, \eqref{eq:trap} implies
\[
   \forall P\quad\max_x a_x(P)\ge 2c-1,\qquad
   \forall F\quad\max_x a_x(F)\le 1/3 .
\]
These are also the implications for the quantum experiment. Both tests can be run from the start on the same tape with at most $2q$ lookups in all.

Hold $x$ fixed and require both replies to be accepted on each of $t$ independent tapes. Conditional on a table the probability is $a_x^t$. With the tapes fixed, \eqref{eq:transfer} applies to this event with $k=2qt$, provided $2k\le N$. Average over the tapes, then sum over the possible first messages. On the permutation side retain just the largest term on each table. On the copied side there are at most $2^m$ terms. This gives
\begin{equation}\label{eq:moment}
         (1-2k/N)^k (2c-1)^t\ \le\ 2^m(1/3)^t .
\end{equation}
The prover can choose a different message on each permutation. Requiring a message that worked for every permutation would have made the lower bound much easier.

Set $t=h(m+1)$. Suppose for a contradiction that $16q^2h^2(m+1)\le N$. Then $2k\le N$ and Bernoulli's inequality gives
\[
 (1-2k/N)^{2q}\ \ge\ 1-\frac{8q^2t}{N}\ \ge\ 1-\frac{1}{2h}.
\]
If $c\ge 2/3+1/(2h)$, this implies
\[
  (1-2k/N)^{2q}\,3(2c-1)
       \ \ge\ (1-1/(2h))(1+3/h)
       \ \ge\ 1+1/h .
\]
Taking the $t$th power gives at least $2^{m+1}$ on the right, since $(1+1/h)^h\ge2$. Equation~\eqref{eq:moment} permits at most $2^m$. This proves \eqref{eq:lookup}.

\point{The two easier upper bounds}
Below $2/3$ I can omit the match test. Use the construction in Section~\ref{sec:solo} with $2j+16$ labels and $j$ fixed. No test can succeed with zero lookups. In that case the verifier is identical on the two tables and each player is optimizing over the same set of strategies.

Above $2/3$ I can get to one. Read $k=2^{\lceil n/2\rceil}$ distinct left entries and $2k$ independent random right entries with replacement. Accept either reply if and only if there is no match. On equal lists the acceptance probability is $(1-k/N)^{2k}\le(1+k/N)^{-2k}\le1/3$ by Bernoulli's inequality. The two scores agree and $3k\le\sqrt{18N}$.

\pagepart
\subsection{Why two thirds costs logarithmically many lookups}\label{sec:logcost}

I now have to rule out a constant number of lookups at $2/3$. The two bounds on $a_x$ in the previous proof coincide. I have no difference left to amplify.

There is no first message. Write $p(P)$ for the probability of accepting both replies on the disjoint table $P$. For a deterministic reply rule $d$ write $r(P,d)$ for the probability of accepting $d$ on a tape that accepts just one reply. The total is $p(P)+r(P,d)$. I claim that for every such $d$,
\begin{equation}\label{eq:residual}
                 16r(P,d)\ \ge\ 23-57p(P).
\end{equation}
The classical bound $p+r\ge2/3$ suffices when $p\ge1/3$, as it must be. For either experiment the measurement in \eqref{eq:tilted} at $t=1/4$ gives
\[
           \frac23\le\frac{41}{48}\frac{1+p(P)}2+
                     \frac16\big(p(P)+r(P,d)\big).
\]
This is \eqref{eq:residual}. On an equal table $F$ choose a deterministic rule $D_F$ with $p(F)+r(F,D_F)\le1/3$. This follows from $v\le\normerr$ and the absence of a first message. A mixture of rules cannot do better than the best rule.

\point{Keeping two computations intact}
Fix $P$. Match the two sides uniformly at random. For each pair flip an independent fair coin to select the label to use at both addresses. Call the result $F$. Averaging over $P$ gives the same distribution of $F$ as before. Conditional on the matching and the coins I am just interchanging labels at some of the pairs before I copy left to right.

For each verifier tape $z$ on $P$, run the computation for both possible replies. Write $A_z$ for the event that all the addresses read in either run keep their labels in $F$. Then the question and both decisions are preserved. A pair of tapes $z,z'$ uses at most $4q$ addresses. Suppose $64q^2\le N$. The matching avoids pairing any two of these addresses with probability at least
\[
        (1-8q/N)^{4q}\ge1-32q^2/N\ge1/2.
\]
This is the exposure calculation in the proof of \eqref{eq:transfer}. When the matching avoids those pairs, at most $4q$ independent coins have to come up the right way. Hence
\begin{equation}\label{eq:twotapes}
                \Pr(A_z\cap A_{z'}\mid P)\ \ge\
                \alpha,\qquad \alpha=2^{-4q}/2 .
\end{equation}

\pagepart
\subsection{One answer for every occurrence of the question}

I get to pick $d$ on $P$. I want $d$ to agree with $D_F$ reasonably often when the computation stays intact. I cannot choose a new answer for each tape. I have to give you the same answer whenever you ask the same question.

Fix a question $y$. There is a bit $d(y)$ such that for \emph{every} tape $z$ giving $y$,
\begin{equation}\label{eq:select}
      \Pr\big(A_z\ \text{and}\ D_F(y)=d(y)\mid P\big)\ge\alpha/2.
\end{equation}
Try zero. If zero fails, take a tape $z$ witnessing the failure. For any other tape $z'$ giving $y$, both tapes survive with probability at least $\alpha$. Less than $\alpha/2$ of that probability can go to zero. So one works for $z'$, including $z'=z$. This proves \eqref{eq:select} and defines one rule $d$.

Every tape counted in $r(P,d)$ still counts in $r(F,D_F)$ on the event in \eqref{eq:select}. Average first over the tapes and then over the random copying procedure. This gives
\[
       \frac{\alpha}{2} r(P,d)
         \le \E[r(F,D_F)\mid P]\le\frac13-\E[p(F)\mid P].
\]
Let $L=\E p(P)$ and $R=\E p(F)$. By \eqref{eq:residual},
\begin{equation}\label{eq:leftover}
           \frac{\alpha}{32}(23-57L)\le1/3-R .
\end{equation}
On the other hand $L\ge1/3$ and \eqref{eq:transfer} with $k=2q$ gives
\[
              1/3\ge R\ge(1-8q^2/N)L\ge 7L/8 .
\]
Consequently $L\le8/21$ and $23-57L\ge1$. Substitution in \eqref{eq:leftover} gives
\[
          \frac{2^{-4q}}{64}\le \frac13-R\le \frac{8q^2}{3N}.
\]
It follows that $N\le256q^2 2^{4q}$. That bound holds immediately if $N<64q^2$. Finally $q\le2^q$, so $n\le6q+8$.\hfill$\square$

The last argument uses the one-bit restriction twice. I can run the verifier on both replies at a cost of $2q$. And when zero fails to meet the requirement in \eqref{eq:select}, I know which answer to use.


\pagepart
\section{The cost of showing the proof}\label{sec:pinpublic}

I now allow a different public proof for each disjoint table. I will need most of the argument of Section~\ref{sec:logcost} on just the tables that use one particular proof. Those tables can be exceedingly rare. I also need the classical bound at completeness $2/3-5/2^{4q+8}$ for Theorem~\ref{thm:dilemma}.

\point{Fixing a proof}
Take a uniform disjoint table $P$. Some proof works on at least a fraction $2^{-m}$ of the permutations. Fix that proof. Write $U$ for the event that the selected verifier meets completeness on $P$. The verifier meets soundness on every equal table.

Set $M=2^{4q+8}$ and $\epsilon=1/M$. I can specify labels at a set $R$ of at most $2q(m+1)M$ addresses so that the following are true. Write $A$ for agreement with the specification and $\delta=\Pr[U\mid A]$.
\begin{enumerate}
\item $\delta>0$.
\item Any consistent specification at at most $|R|+2q$ addresses gives $U$ conditional probability at most $(1+\epsilon)\delta$.
\end{enumerate}
Start with no entries specified. Whenever the second condition fails, take the better specification. I can change all the entries each time. The size grows by at most $2q$ and the probability increases by a factor exceeding $1+1/M$. Since $(1+1/M)^M\ge2$, I cannot do this $(m+1)M$ times.

\point{What a short test can tell}
Write $\E_A$ and $\E_{A,U}$ for the two conditional expectations. For any Boolean test $T$ reading at most $2q$ entries,
\begin{equation}\label{eq:pinclose}
                |\E_{A,U}T(P)-\E_A T(P)|\le\epsilon .
\end{equation}
Partition the permutations in $A$ by the transcript of the test. A permutation agreeing on the inspected entries follows the very same execution, including the choice of addresses. Each part is therefore an agreement event at at most $|R|+2q$ entries. On each part the fraction in $U$ is at most $(1+\epsilon)\delta$. Sum over the accepting parts and divide by $\delta$. Apply the same argument to rejection for the other direction. I can average over any independent random tape.

\pagepart
\subsection{Matching around the specified entries}\label{sec:pinmatch}

Suppose for a contradiction that
\begin{equation}\label{eq:pinlarge}
                  N\ge4M(4q+1)(|R|+4q+1).
\end{equation}
Choose a uniform matching subject to never pairing two entries of $R$. Such matchings exist since $2|R|<N$. Copy from every specified entry to its partner. In other pairs flip an independent fair coin to choose the direction. Write $F_R(P)$ for the resulting equal table.

\point{The extra addresses}
Let $S$ contain at most $t\le4q$ new addresses. For this conditional matching,
\begin{equation}\label{eq:pinescape}
 \Pr\{\text{no pair inside }R\cup S\}\ge
         \left(1-\frac{2(|R|+t)}N\right)^{2t}\ge1-1/M .
\end{equation}
To see this, suppose I already avoid matches from a right set $J$ to a left set $L$, each of size at most $|R|+t$. For a new right address expose the partners of $J$ first. Its partner is uniform among the $N-|J|$ remaining choices, at most $|L|$ of which are forbidden. Apply this to the extra right addresses. Invert the matching and apply it to the extra left addresses. I impose at most $2t$ new conditions and $N-|J|\ge N/2$ throughout. Bernoulli's inequality gives the last bound.

\point{A test on the copied table}
Use the injection proving \eqref{eq:transfer} on the joint test of $A$ and $T$, with $t=2q$. For each accepting permutation only the entries in $R$ and the transcript of $T$ matter. Equation~\eqref{eq:pinescape} gives the fraction of matchings on which the injection works. The interchanges at inspected addresses depend on the transcript. For these I use only injectivity on surviving executions. I now change the copying directions. For a fixed matching and directions, interchanging the labels of every pair that copies from right to left is a fixed permutation. Hence the copied table has the same law as when I copy left to right from a fresh uniform permutation. With the specified directions $A(F_R(P))=A(P)$. Dividing by $\Pr[A(P)]$ gives
\begin{equation}\label{eq:pinloss}
         \E_A[T(P)-T(F_R(P))]\le1/M .
\end{equation}
With the copying choices fixed each lookup on $F_R(P)$ uses one lookup on $P$. Thus \eqref{eq:pinclose} applies to each test. Taking $T$ to test whether both replies pass on a fixed tape and averaging over tapes gives
\begin{equation}\label{eq:pinupper}
                 \E_{A,U}[p(P)-p(F_R(P))]\le3\epsilon .
\end{equation}

\pagepart
\subsection{A loss on every disjoint table that uses the proof}\label{sec:pingap}

Fix $P$ in $U$. I want to preserve the executions for both replies on two verifier tapes $z,z'$. Let $S$ contain the at most $4q$ entries those four executions read.

The matching avoids pairing any two entries of $R\cup S$ with probability at least $1/2$ by \eqref{eq:pinlarge} and \eqref{eq:pinescape} with $t=4q$. When the matching avoids these pairs the prescribed directions preserve every entry of $S$ that also belongs to $R$. At most $4q$ fair coins remain to be specified. In particular, the probability of preserving the two tapes is at least $\alpha=2^{-4q}/2$, just as in \eqref{eq:twotapes}. There is no factor of $2^{-|R|}$.

For each equal table $F$ take the rule $D_F$ from Section~\ref{sec:logcost}. The argument giving \eqref{eq:select} produces a single rule $d$ on $P$. Use \eqref{eq:residual} for this $d$. With the expectation over just the copying procedure, I obtain
\[
 \frac{\alpha}{32}(23-57p(P))
   \le\frac{\alpha}{2}r(P,d)
   \le\frac13-\E p(F_R(P)).
\]
On disjoint tables in $U$ I have $p(P)\ge1/3$. Every equal table has $p(F)\le1/3$. Therefore
\begin{equation}\label{eq:pinlower}
                    p(P)-\E p(F_R(P))\ge\alpha/32 .
\end{equation}
Indeed if $23-57p(P)\ge1$ the preceding display gives the claim. Otherwise $p(P)>22/57$ and $22/57-1/3>1/32$.

Finally $\alpha/32=2^{-4q-6}=4\epsilon$. Averaging \eqref{eq:pinlower} on $A\cap U$ contradicts \eqref{eq:pinupper}. The use of the same conditional distribution in both calculations is what allows me to fix a proof chosen after seeing the table.

\point{A lower completeness in the classical game}
Keep $s=1/3$ and take $c=2/3-5/M$. On $U$ every rule gives acceptance at least $c$. Thus $p=p(P)\ge2c-1$ and $r(P,d)\ge c-p$. The same copying estimate gives
\[
 p-\E p(F_R(P))\ge p-1/3+(\alpha/2)(c-p)
 \ge-10/M+(\alpha/2)(1-c)\ge\alpha/32 ,
\]
using $\alpha=128/M$. This proves \eqref{eq:pinlower} with the smaller completeness as well.

\pagepart
\subsection{An explicit tradeoff}\label{sec:pinlimit}

Since \eqref{eq:pinlarge} fails and $|R|\le2q(m+1)M$, I have
\begin{align}
 N&< 4M(4q+1)\big(2q(m+1)M+4q+1\big)\notag\\
  &\le 2^{10q+21}(m+1) .\label{eq:publiccost}
\end{align}
For the second line use $4q+1\le M=2^{4q+8}$ and $q<2^q$. Then $4q+1\le4\cdot 2^q$ and $2q(m+1)M+4q+1\le2\cdot 2^q(m+1)M$. For $m\ge1$ I have $m+1\le2^{1+\lfloor\log_2 m\rfloor}$. Since $N=2^n$, the strict inequality gives
\[
                   n\le10q+\lfloor\log_2 m\rfloor+21 .
\]
This proves the public bound in Theorem~\ref{thm:spot}.

\point{What the prover's coins pay for}
Suppose the messages have length $1\le m\le n^d$ for some fixed $d>0$. A verifier using $q$ lookups and an honest prover using $r$ fair bits satisfy
\[
                    10q+r\ge n-d\log_2 n-21 .
\]
There is no restriction on the amount of computation the prover performs before using those bits. The string the opponent sees in the public version may depend on the entire input. Giving me more time between lookups cannot change the estimate.

If I permit the prover to use no coins, showing the opponent the proof makes no difference. For each input the distribution puts mass one on the selected string. At the other extreme I can let the prover use $2n+49$ coins, make two lookups and send just an index or the distinguished question. With $10n+219$ coins I need only one lookup (Section~\ref{sec:singleaddress}).

\pagepart
\section{One lookup in superposition}\label{sec:coherent}

I leave out the first message. I change two things. I let the verifier read the table in superposition and I let the verifier send a quantum question. You know the table. You can make any measurement on the question. You still have to give me one classical bit. I will separate the effects of the two changes in Section~\ref{sec:measured}.

\begin{theorem}\label{thm:coherent}
For the same lists the minimum number of coherent lookups is one for $1/3<c\le2/3$ and $\Theta(N^{1/3})$ for fixed $2/3<c\le1$. With one lookup I get completeness at least $2/3+1/(24N)$ and soundness at most $1/3-1/(12N^2)$.
\end{theorem}

The ordinary set equality problem takes $\Theta(N^{1/3})$ quantum queries \cite{zhandry}. Ben-David and Kothari \cite{bdk} point out its low quantum statistical zero knowledge query complexity. Here I have a particular acceptance pair to meet, only fair coins to work with and one bit of reply.

\point{What I send you}
Put $M=2N$ and write $f(s,i)$ for the label at position $i$ in list $s$. Take a fair bit $b$. Starting with a uniform superposition of addresses, put a minus sign on the second list if $b=1$. Make one lookup into a blank label register. The state is
\begin{equation}\label{eq:onequery}
 \ket{\psi_b}=\frac1{\sqrt{M}}\sum_{s=0}^1\sum_{i=1}^N
                  (-1)^{bs}\ket{s,i}\ket{f(s,i)}.
\end{equation}
I send you the address register and accept a wrong guess of $b$. To see what you get, imagine measuring the label without telling you the result.

On disjoint lists the label identifies a single address. Your density matrix is $I/M$ for either bit. On equal lists each label identifies a pair $(0,i),(1,j)$. Conditional on that label I send you
\[
             \frac{\ket{0,i}+(-1)^b\ket{1,j}}{\sqrt2}.
\]
You know the pairing from the table. In each two-dimensional subspace measure in the sum and difference basis. You always get the bit right. Taking the direct sum over all pairs gives a binary measurement on the entire address space.

\point{Why I need another test}
So far my probabilities of acceptance are $1/2$ and zero. I could accept outright a third of the time and ask the question otherwise. But I cannot generate a probability of exactly $1/3$ using a bounded number of fair coins. Rounding down costs me completeness. Rounding up costs me soundness.

\pagepart
\subsection{How to round up without a second lookup}

I use the same $p$ as in the classical construction. With probability $1-p$ I ask the question in \eqref{eq:onequery}. With probability $p$ I prepare $\ket{\psi_0}$ instead. I send a fixed question and ignore the reply. Each branch uses just one lookup.

Write $\ket{u}$ for the uniform vector in either register and $P=\ket{u}\langle u\rvert$. In the second branch I reject on the outcome
\[
                             P\otimes(I-P).
\]
For $M$ a power of two these are Hadamard measurements followed by a check for an all-zero string on the first register and any other string on the second. The amplitude on label $\ell$ after projecting the address onto $\ket{u}$ is the number of times I see $\ell$ in the table divided by $M$. Removing the uniform component subtracts $1/M$ from every amplitude. My probability of rejection in that branch is therefore
\begin{equation}\label{eq:surplus}
      \sum_{\ell=1}^M\left(\frac{|f^{-1}(\ell)|-1}{M}\right)^2
       =\begin{cases}
         0&\text{disjoint},\\
         1/M&\text{equal}.
       \end{cases}
\end{equation}
On equal lists half the labels occur twice and half never occur.

Thus on disjoint lists every answer strategy gives $(1+p)/2\ge2/3+1/(24N)$. On equal lists your measurement of the sign gives
\[
     p\left(1-\frac1{2N}\right)
     \le\left(\frac13+\frac1{6N}\right)\left(1-\frac1{2N}\right)
     =\frac13-\frac1{12N^2}.
\]
With zero queries the same set of response strategies is available on every table and the value cannot depend on the lists.

\point{Above two thirds}
Suppose $c>2/3$. I can answer my own question with a fair bit. On disjoint lists I accept with probability at least $c$. On equal lists consider your best binary measurement and the measurement with the outcomes interchanged. Choosing fairly between them gives the same statistics as my fair bit, even if I kept part of an entangled state. One measurement gives at most $1/3$ and the other at most one. My acceptance probability is at most $2/3$. A constant number of repetitions distinguishes the lists with bounded error. Apply \cite[Theorem~4.1]{zhandry}. Conversely the search for a matching pair described there has no false matches and costs $O(N^{1/3})$ queries. I can verify a match by reading both entries, ignore the reply and accept when no match is found.\hfill$\square$


\pagepart
\section{What if I have to measure the address?}\label{sec:measured}

I allow a quantum question of any finite size and as much quantum memory as I want. I charge only for lookups. At two thirds the measured construction can send $n+15$ labels. The coherent construction can send $n+1$ address qubits. Both can include a branch flag. My one restriction is that the address register is measured in the computational basis at every lookup. The result specifies which list and which position to read. I can read before asking the question, after receiving your answer or both. I can decide which entry to read next on the basis of a measurement. There is no first message.

\begin{theorem}\label{thm:measured}
Let $N=2^n$. At soundness $1/3$ and fixed completeness $c$ the minimum worst-case number of lookups to certify disjointness is as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Access to the table & $1/3<c<2/3$ & $c=2/3$ & $2/3<c\le1$\\
\midrule
Measure every address & $\Theta(1)$ & $\Theta(\log N)$ & $\Theta(\sqrt N)$\\
Allow superposition & $1$ & $1$ & $\Theta(\sqrt[3]N)$\\
\bottomrule
\end{tabular}
\end{center}
The question can be quantum in both rows. The answer is one classical bit. For $q$ measured lookups and any $\delta\ge0$ with $c\ge2/3-\delta$,
\begin{equation}\label{eq:measurebounds}
      2^{-12q}\le 48\delta+96q^2/N,\qquad
      (c-2/3)N\le 2q^2.
\end{equation}
\end{theorem}

All the algorithms have been given. I need the two lower bounds. The first one also tells me what happens on the way up to two thirds. At $c\ge2/3-2^{-d}$ it gives $\min(n,d)\le14q+8$. Multiply by $2^{\min(n,d)}$, use $q\le2^q$ and bound $48+96q^2$ by $2^{8+2q}$. At $c=2/3$ and $n=64$, four lookups would require $2^{16}\le96\cdot4^2$.

\point{The problem with the classical proof}
In Section~\ref{sec:logcost} I could make a table of what you would answer whenever I asked you a particular question. With a quantum register I cannot take for granted that I can even tell two different questions apart.

Here is what I do instead. I divide the possible computations according to which addresses I read. I want to change the lists while keeping a good fraction of those computations intact. To get a lower bound I will need to do this for two independently chosen sets of computations at once.

\pagepart
\subsection{Two matrices tell me how often you can make me reject}

Fix the table. A binary measurement on your question register has effects $E,I-E$, where $0\le E\le I$. I use the outcome zero for $E$. There are positive semidefinite matrices $A,B$ such that my rejection probability is
\begin{equation}\label{eq:reply}
             r(E)=\Tr(AE)+\Tr(B(I-E)).
\end{equation}
To get $A$, insist on reply zero and add up the contributions from the rejecting computations. Use reply one for $B$. I need more than the existence of these two matrices. Each is a sum of positive matrices indexed by sets of at most $q$ addresses. The summand at $S$ depends only on the entries at $S$.

\point{Derivation}
Record each measurement outcome, the addresses read and the labels obtained. A computation with an incorrect recorded label gets zero amplitude. Before sending the question write the unnormalized joint state for history $z$ as $\sum_{ij}(U_z)_{ij}\ket i\ket j$, with the question index first. Pad the registers as necessary. Include any purification in the private register.

For fixed $z$ and reply $a$, let $K_w$ be the operation on the private register for a continuation $w$, including the decision. I can refine the record to give one Kraus operator per continuation. Put $C_w=K_w^{\mathsf T}$, so $\sum_w C_w C_w^\dagger=I$. Your operation on the question for reply $a$ can be written as a matrix $D_a$ by stacking its Kraus operators. Thus $D_0^\dagger D_0=E$ and $D_1^\dagger D_1=I-E$. Conversely take the two positive square roots. If $M=U_z C_w$ the probability of this history and reply is
\[
              \|D_a M\|_F^2=\Tr(MM^\dagger D_a^\dagger D_a).
\]
Add $MM^\dagger$ to the matrix for reply $a$ if I reject. Combine terms that read the same set. Once I have fixed a complete record the addresses are fixed too. Changing unread entries leaves the whole product unchanged. The measured addresses are crucial here. Two histories with different addresses contribute separate probabilities.

\point{The ordinary bound}
Put $T=\Tr(A+B)$. Since $r(E)+r(I-E)=T$, on disjoint lists $T\le2(1-c)$, and on equal lists $T\ge2/3$. Let $L,R$ denote the respective uniform means of $T$. The accepting histories for the two fixed replies have total weight $2-T$. Apply \eqref{eq:transfer} to each nonnegative weight and add. For $4q\le N$ this gives
\begin{equation}\label{eq:ord}
        2-R\ge(1-2q/N)^q(2-L),\qquad
        R\le L+4q^2/N .
\end{equation}
This proves the second bound in \eqref{eq:measurebounds}. At the threshold the two bounds on $T$ meet. I need a different argument.

\pagepart
\subsection{Keeping two samples of the computation}\label{sec:twosamples}

Take a disjoint table $P$. From the $2N$ addresses choose a uniform subset $H$ of size $\lfloor N/2\rfloor$. Write $A=\sum_S A_S$ for the decomposition just obtained. I keep $A_S$ if $S\subseteq H$. When $4q\le N$ the probability $p_S$ of doing so is at least $\beta=8^{-q}$ for every $|S|\le q$. At each of at most $q$ draws without replacement the conditional probability of success is at least
\[
       \frac{\lfloor N/2\rfloor-q+1}{2N}\ge\frac18 .
\]
Set $X=\sum_{S\subseteq H,\ |S|\le q}(\beta/p_S) A_S$. In particular
\[
              0\le X\le A,\qquad \E X=\beta A .
\]
Independently choose another such set $H'$ and get $Y$ from $B$ in exactly the same way.

I can keep all of $H\cup H'$ while making the lists equal. The union has at most $N$ addresses. Match every retained address on the right to a distinct unretained address on the left. Complete the matching without pairing any two retained addresses. Copy the retained label across each pair. Where neither address is retained, copy the left label to the right.

Call the new table $F$ and its two rejection matrices $C,D$. I have
\begin{equation}\label{eq:subsamples}
                         X\le C,\qquad Y\le D.
\end{equation}
Every term I kept occurs unchanged in the new sum. I can drop the coefficient $\beta/p_S\le1$ in making this comparison because all terms are positive semidefinite.

\point{Getting the right distribution of equal lists}
I use a uniform random renumbering of the right addresses before drawing the two sets. I do the matching with those numbers and undo the renumbering afterwards. For fixed renumbering the two samples remain independent and uniform. For fixed samples in the new numbering the final matching is uniform. Given the matching and the directions of copying, the $N$ retained labels are a uniform injection since $P$ was a uniform permutation independent of these choices. Thus the mean of $\Tr(C+D)$ is $R$.

\point{Why two samples?}
I need a product whose expectation I can compute before choosing a measurement on $F$. I know $\E X$ and $\E Y$. The expectation of their product factors. There is no reason for the square roots of the random matrices to have this property. I use a fixed factor from each of $A,B$.

\pagepart
\subsection{The overlap that survives a change of lists}

For positive semidefinite $A,B$,
\begin{equation}\label{eq:sqrtbound}
         \min_E r(E)\le\Tr(\sqrt A\sqrt B).
\end{equation}
Indeed put $P_+$ on the nonnegative eigenspaces of $\sqrt A-\sqrt B$ and $P_-=I-P_+$. The trace of $P_+(\sqrt A-\sqrt B)\sqrt B$ is nonnegative since the first two factors have positive product. The trace of $P_-(\sqrt B-\sqrt A)\sqrt A$ is likewise nonnegative. Add and take real parts to get \eqref{eq:sqrtbound} with $E=P_-$. On disjoint lists the left side is at least $T-(1-c)$ by interchanging the outcomes.

Use the inverse of each square root on its support, zero on the kernel. Put
\[
 U=X A^{-1/2},\qquad W=Y B^{-1/2}.
\]
Since $X\le A$, $A^{-1/2}X A^{-1/2}\le I$. Hence $X^{1/2}A^{-1}X^{1/2}\le I$ by taking the product in the other order. It follows that $UU^\dagger\le X\le C$. Likewise $WW^\dagger\le D$. Independence gives
\begin{equation}\label{eq:product}
        \E[\operatorname{Re}\Tr(UW^\dagger)\mid P]=
        \beta^2\Tr(\sqrt A\sqrt B)\ge\beta^2(T-(1-c)).
\end{equation}

On $F$, reverse a measurement attaining rejection at least $2/3$. Write $E$ for its reversed zero effect. Then $\Tr(CE)+\Tr(D(I-E))\le\Tr(C+D)-2/3$. For any $a>0$, expanding the nonnegative squared norms of $E^{1/2}(aU-W)$ and $(I-E)^{1/2}(aW-U)$ gives
\[
   2a\operatorname{Re}\Tr(UW^\dagger)
       \le a^2\big(\Tr(C+D)-2/3\big)+2 .
\]
The terms without $a$ sum to at most $\Tr(C+D)\le2$. This inequality holds for the measurement selected separately on each new table. Take expectations and use \eqref{eq:product} to obtain
\[
                2a\beta^2(L-(1-c))\le a^2(R-2/3)+2 .
\]

Put $d=4q^2/N$. Equation~\eqref{eq:ord} gives $L-(1-c)\ge1/3-(2\delta+d)$ and $R-2/3\le2\delta+d$. Set $a=8/\beta^2$, multiply by $\beta^4$ and use $\beta\le1$. I get $(10/3)\beta^4\le80(2\delta+d)$. This is the first bound in \eqref{eq:measurebounds}. If $4q>N$ both bounds hold directly since $q\ge1$ and $c\le1$.\hfill$\square$

\pagepart
\subsection{Approaching two thirds a bit at a time}\label{sec:smallmargin}

Set $c=2/3-2^{-d}$ with integer $d\ge2$. Suppose first that $d\le n$. I can achieve this completeness with $d+17$ lookups or fewer. Take $j=\lceil d/2\rceil$ and accept both replies with probability $(1-4^{-j})/3$. Otherwise use the question about $2j+16$ random labels from Section~\ref{sec:lists}. On disjoint lists I accept with probability
\[
                    \frac23-\frac{4^{-j}}6\ge c .
\]
On equal lists the cost of a mistaken guess is at most $2^{-(2j+16)}$. I have $4^{-j}/3$ to pay for it. When $d>n$ I can switch to the $n+17$ construction at the threshold. Together with Theorem~\ref{thm:measured} this gives
\[
             q=\Theta(1+\min\{d,n\})
\]
for measured access, even with a quantum question. At least one query is necessary since $c>1/3$. One coherent lookup still works for every $d$.

\point{Why the lists do not separate $\SZK$ from $\PP$}
For a majority test I only need the acceptance probability to be on the correct side of a half. I can do this with two measured lookups and no question at all.

Fix position $j$ in the right list. Draw a uniform position $i$ in the left list and flip a fair coin. On heads accept if the entries differ. On tails accept if $i=j$ and a second fair coin comes up heads. The acceptance probabilities are
\begin{equation}\label{eq:twoPP}
   \Pr(\mathrm{accept})=
   \begin{cases}
     1/2+1/(4N)&\text{disjoint},\\
     1/2-1/(4N)&\text{equal}.
   \end{cases}
\end{equation}
On equal lists exactly one $i$ gives a match. This accounts for the whole difference. The calculation also applies when the lists are specified by polynomial-size circuits. The majority test on those circuits decides the promise in $\PP$.

The general amplification question is about every language in $\SZK$. A black-box argument for a positive answer would have to contend with the oracle in \cite{bch}. The negative answer would require a language outside $\PP$. The lists give a lower bound for a specified acceptance pair and a particularly simple example of the importance of that pair.


\pagepart
\section{One private coin}\label{sec:exact}

I now drop the promise about how many mistakes you can avoid. I ask whether the second gate leaves the error unchanged. By Theorem~\ref{thm:exact} the error is unchanged if and only if some distribution $\mu$ satisfies \eqref{eq:hideC}. For a general circuit, write out the following linear program,
\begin{equation}\label{eq:lp}
 \sum_x\mu_x=1,\qquad \mu_x\ge0,\qquad
 \sum_x\mu_x\big(\Prob_Z\{C_0(x,Z)=y\}-\Prob_Z\{C_1(x,Z)=y\}\big)=0
       \quad(\text{all }y).
\end{equation}
The number of rows and columns is at most exponential. Multiply by $2^{|Z|}$ to use integers. I can compute all coefficients by enumeration in exponential time. Polynomial time in the size of this linear program suffices \cite{kh}. I use a simpler test to see why even one private coin can make the exact problem hard.

\subsection{The table of possibilities}\label{sec:rows}

Give each submission $x$ a row $(s(x),t_0(x),t_1(x))$. The three entries are possible messages. Call $s(x)$ the origin. If $B=0$ display the origin. If $B=1$ flip one private coin and display the corresponding successor $t_0(x)$ or $t_1(x)$. Repeating the successor gives a deterministic row. Think of $\mu_x$ as a flow out of $s(x)$, half to each successor. Equation~\eqref{eq:lp} says that the probability flowing out of each vertex equals the probability flowing in.

\begin{theorem}\label{thm:trap}
A distribution over submissions can hide $B$ if and only if there is a nonempty set $S$ of origins such that for every $u\in S$ at least one row starting at $u$ has both successors in $S$.
\end{theorem}

If a distribution hides the bit, take the support of the displayed origin. A row of positive mass cannot send a successor outside this support. For the converse, choose one such row per origin in $S$. A stationary distribution of the resulting finite Markov chain gives the hiding distribution on rows. Equivalently, if no mixture hides the bit, strict separation of zero from the convex hull of the row differences gives numbers $h(y)$ satisfying
\begin{equation}\label{eq:strict}
             h(s(x))>\tfrac12\big(h(t_0(x))+h(t_1(x))\big)\qquad(\text{all }x).
\end{equation}
A minimizer of $h$ on $S$ makes this impossible. This is the argument used in Lean.\hfill$\square$

To decide the condition, start with all origins. Delete an origin if every row there has a successor outside the current set. Stop when nothing changes. A qualifying set survives every deletion. Whatever is left qualifies if it is nonempty.

\pagepart
\subsection{Which player gets to choose?}\label{sec:alt}

Take a finite binary alternating computation. At an existential configuration I need one accepting successor. At a universal configuration I need both. Assume for now that every configuration halts. Turn the computation into a table as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Origin & Number of rows & Successors\\
\midrule
Existential $v$ & 2 & $(v_0,v_0)$ and $(v_1,v_1)$\\
Universal $v$ & 1 & $(v_0,v_1)$\\
Accept & 1 & $(\mathrm{start},\mathrm{start})$\\
Reject & 1 & $(\bot,\bot)$\\
\bottomrule
\end{tabular}
\end{center}
The symbol $\bot$ is never an origin. I return to the start on acceptance because I want to rule out an unrelated accepting part of the table.

If the start accepts, the accepting configurations form a qualifying set. Conversely, start at any vertex of such a set and follow a row that stays inside. Before a reset, termination forces a leaf. Only accepting leaves can stay inside, so the set contains the start. Induction on the terminating computation shows that each vertex in the set accepts.

A polynomial-space alternating machine has configurations of polynomial width. I can include a decreasing binary clock with more ticks than there are unclocked configurations. A reachable repetition on one branch of a machine halting on all branches would allow an infinite branch. I can therefore reject on expiry without changing the decision, and reject every malformed configuration immediately. Now all configurations halt. The submission is a configuration with one additional choice bit. A polynomial-size circuit writes the corresponding row, duplicating it when no choice is needed.

By the alternating-space characterization of $\EX$ \cite[Corollary~3.6]{cks}, this proves $\EX$-hardness with one private coin. Together with \eqref{eq:lp} it gives completeness. With no private coin Theorem~\ref{thm:trap} asks exactly for a directed cycle. A nondeterministic polynomial-space machine stores a starting message, the current message and a counter. It guesses one row at a time and checks for a return within the size of the alphabet. Savitch's theorem \cite{savitch} gives the deterministic space bound. For hardness use the clocked configurations of a deterministic polynomial-space decider. Both successors in every row now agree. Closure under complement gives the other orientation of each problem. This proves Theorem~\ref{thm:cost}.\hfill$\square$

It follows unconditionally from the deterministic time hierarchy \cite{time} that no polynomial-time algorithm detects every strict improvement in the one-coin problem. Whether eliminating the coin can preserve just the answer in polynomial time is precisely the question $\PS=\EX$.


\pagepart
\section{What the description buys}\label{sec:range}

I keep the rotations, the timing of the mask and the meaning of a submission fixed. In the table below a yes instance has $\gamma=0$. The last line has a promise. The other four ask for an exact answer.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Description of the messages & Private bits besides $B$ & Complete for\\
\midrule
Explicit rows & 0 & $\mathsf{NL}$\\
Explicit rows & 1 on the successor branch & $\mathsf P$\\
Circuit & 0 & $\PS$\\
Circuit & 1 on the successor branch & $\EX$\\
Circuit, $\gamma=0$ or $\gamma\ge .99$ & at most 6 on either branch & $\mathsf{NP}$\\
\bottomrule
\end{tabular}
\end{center}

\point{Writing the rows out}
With equal successors the cycle test takes nondeterministic logarithmic space. Given an instance of directed reachability \cite{reach}, copy the graph into successive layers up to the number of vertices. Edges advance one layer. Add a return edge to the initial source from every copy of the target, including the first. A cycle exists precisely when the target is reachable. With a private coin the deletion test takes polynomial time. Apply the table in Section~\ref{sec:alt} to a monotone circuit with specified inputs \cite[Theorem~6.2.2]{greenlaw}. OR gives the first two rows at an existential vertex, AND gives a universal vertex, and the input values select the leaves. Take the output gate as the start. Both explicit reductions use logarithmic work space.

\point{Keeping the promise}
Put $M=2^{|Z|}$. A certificate consists of submissions $x_0,x_1,x_2$ and tapes giving the two equalities
\begin{equation}\label{eq:twohits}
 C_1(x_0,z_0)=C_0(x_1,z_1),\qquad C_1(x_1,z'_1)=C_0(x_2,z_2).
\end{equation}
A hiding mixture supplies both equalities. Start at any supported submission. Every output on branch one has positive probability on branch zero, so I can choose the next submission in the support. Repeat once.

Conversely, at each match the two conditional probabilities of guessing wrong sum to one. The middle submission uses opposite branches in the two matches. Counting the three submissions with multiplicity gives $3(2M)d(C)\ge2$. If $\gamma\ge .99$, Theorem~\ref{thm:exact} gives $d\le1/200$, impossible when $M\le64$. The certificate takes polynomial time to check. For hardness use a Boolean formula on $x$. Send zero if $x$ satisfies it and $B$ otherwise. A satisfying assignment hides the bit, and in its absence the display always discloses the bit.

Seven bits already defeat this particular certificate. Send a blank on one tape out of $128$, and $B$ otherwise. Both matches can use the blank. The parity error is exactly $e/128$, since the blank leaves the original task and every other display allows a perfect answer.


\pagepart
\subsection{Quantifier blocks and the length of a message}\label{sec:clock}

There are two other ways I can specify exactly the same type of rows.

\point{Specify the order of the choices}
Give a Boolean circuit on $m$ input bits and a prefix of quantifiers, one per bit. An origin is a partial assignment in prefix order. At the next bit use the existential or universal row of Section~\ref{sec:alt}. At a full assignment evaluate the circuit, returning to the empty assignment on one and sending the display to $\bot$ on zero. Every descent to a leaf takes at most $m$ steps. Induction from the leaves gives
\[
       \gamma=0\quad\Longleftrightarrow\quad
                 Q_1 x_1\cdots Q_m x_m\ C(x_1,\ldots,x_m)=1 .
\]
The input here is the prefix and the circuit. One need never list the partial assignments. For exactly $j\ge1$ nonempty alternating blocks with fixed $j$, the problem is $\Sigma_j^{\mathsf P}$-complete starting with $\exists$, and $\Pi_j^{\mathsf P}$-complete starting with $\forall$ \cite{levels}. Each inclusion follows by evaluating the same quantified predicate. Hardness uses the predicate itself as the leaf circuit. These are the levels whose union is the polynomial hierarchy. Allowing an unbounded number of blocks in the input gives quantified Boolean formula evaluation and $\PS$-completeness.

\point{Specify the length in binary}
Ordinary circuits name their output wires explicitly. To let a short description produce a much longer message, give me a deterministic program, an instance string and positive binary integers $s,T$. The submission and the output each have $s$ bits. The program has $T$ steps to compute the output from the instance, $x$ and $B$. An invalid or unfinished computation gives $0^s$. There is no private coin in this version.

The exact question for this description is $\mathsf{EXPSPACE}$-complete. For the upper bound, guess a directed cycle of length at most $2^s$ as before. The machine needs $O(s)$ bits for the names and counter, and space polynomial in the input length and $T$ to simulate one step of the walk. Both $s$ and $T$ are at most exponential in the description length. Savitch's theorem keeps the deterministic simulation in exponential space.

For hardness take a decider using $S=2^{p(|w|)}$ cells. Encode one configuration and a countdown in $s=O(S+|w|)$ bits. The number of configurations is at most $2^{O(S+|w|)}$, so the countdown fits. Reject malformed names, decrement on each ordinary transition, reset on acceptance and move to the dead display on rejection or expiry. As before, reserve one tag bit in the display for the dead symbol and ignore an input bit to accommodate the tag. A fixed program can implement the row in time polynomial in $S+|w|$. I can write $s$ and a sufficient bound $T$ in binary in polynomial time. There is a cycle precisely when the decider accepts $w$.

The ordinary circuit and the clocked program use the same rotations. The change in the last construction is the number of classical bits a description of a given length can address.


\pagepart
\section{The least useful observation}\label{sec:least}

Fix the number $n\ge1$ of distinct origins. Allow any number of submissions. Among the tables where the second gate helps at all, how little can it help?

Number the origins $0,\ldots,n-1$ and allow one additional display $n$. Consider the following two experiments. The submission is $i$. The observer sees just one number.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $B=0$ & $B=1$\\
\midrule
Path & $i$ & $i+1$\\
Reset counter & $i$ & $i+1$ or $0$ with equal probabilities\\
\bottomrule
\end{tabular}
\end{center}
In either experiment the largest member of a nonempty set of origins has a successor outside the set. Neither can hide $B$.

\begin{theorem}\label{thm:universal}
Among deterministic tables with $n$ origins that cannot hide $B$, the path gives the least improvement. Among the tables of Section~\ref{sec:rows} with $n$ origins that cannot hide $B$, the reset counter gives the least improvement. In either comparison one fixed relabelling of the displayed message transfers every decision rule that beats all constant decisions in the reference experiment, for every loss on the two hidden states.
\end{theorem}

Here a decision can include a randomized experiment on the gates. It has two expected losses, one for each value of $B$, with all the remaining randomness averaged out. A constant decision uses the same experiment at every displayed message. The risk is the largest expected loss over submissions. This is a comparison with an unknown common input to both branches, as in the maxmin comparison of experiments in \cite{wang}.

\subsection{The relabelling}

Use \eqref{eq:strict}. Give a message $y$ rank $r(y)$ equal to the number of distinct origins $u$ with $h(u)>h(y)$. Ranks belong to $\{0,\ldots,n\}$ and an origin never has rank $n$. In every row at least one successor has strictly higher rank than the origin. In a deterministic row both do.

Let $a_i,b_i$ be the losses on the two branches when the reference decision rule sees $i$. Let $c$ be twice a guaranteed risk. If $a_i+b_i\le c$ for some $i$, always taking decision $i$ suffices. Otherwise $a_i+b_i>c$ for each $i$. For a path the bound $a_i+b_{i+1}\le c$ forces $b_{i+1}<b_i$. For the counter,
\[
         a_i+(b_{i+1}+b_0)/2\le c<a_i+b_i .
\]
Starting at $i=0$, induction gives $b_{i+1}<b_i\le b_0$. I now apply the reference decision for $r(y)$ on seeing $y$. On branch zero the loss is unchanged from the reference row at that rank. On branch one the higher rank does at least as well as the next rank and the other does at least as well as zero. This proves the theorem for every attainable guarantee and hence for the optimum.\hfill$\square$

\pagepart
\subsection{The exact bias of each experiment}\label{sec:bias}

Suppose $f(y)$ is the probability of guessing zero on seeing $y$. The largest guaranteed bias is the largest $\beta$ for which some $f$ valued in $[0,1]$ satisfies
\begin{equation}\label{eq:drift}
  f(s(x))-\tfrac12\big(f(t_0(x))+f(t_1(x))\big)\ge\beta\qquad(\text{all }x).
\end{equation}
This follows by adding the two conditional probabilities of a correct answer and subtracting one.

On the path $f(i)-f(i+1)\ge\beta$. Sum from $0$ to $n-1$ to get $n\beta\le1$. The choice $f(i)=1-i/n$ attains equality.

On the counter put $D_i=f(0)-f(i)$. The same test reads
\[
             D_0=0,\qquad D_{i+1}\ge2(D_i+\beta).
\]
Consequently $1\ge D_n\ge2(2^n-1)\beta$. Taking $f(i)=1-(2^i-1)/(2^n-1)$ attains equality. By Theorem~\ref{thm:universal} the least positive biases are therefore
\begin{equation}\label{eq:minima}
        \beta_{\rm path}=\frac1n,\qquad
        \beta_{\rm reset}=\frac1{2(2^n-1)} .
\end{equation}

With four origins the bias is $1/4$ on the path and $1/30$ on the counter. On the path I always advance. On the counter one fair bit decides whether I advance or return to zero. Both biases concern a single display.

\point{The size of the quantum gain}
Theorem~\ref{thm:exact} bounds the quantum gain on the counter between $\beta_{\rm reset}^2/3$ and $\beta_{\rm reset}$. These bounds differ by an exponential factor. I can narrow that difference to a constant factor by letting the measurement angle depend on the displayed number.


\pagepart
\subsection{The quantum gain of a reset counter}\label{sec:resolution}

Write $\gamma_n$ for the fractional reduction of error on the counter with $n$ origins. For $n\ge1$,
\begin{equation}\label{eq:scale}
             \frac{2^{-n}}{36}\ \le\ \gamma_n\
             \le\ \frac1{2(2^n-1)}\ \le\ 2^{-n}.
\end{equation}
The upper bound follows from \eqref{eq:bounds} and \eqref{eq:minima}. For the lower bound put $\tau=2^{-n}$ and on display $i$ report the real estimate
\[
              f(i)=F(2^i\tau),\qquad F(z)=(z+z^2-\tau)/6 .
\]
Fix a submission $i$ and put $z=2^i\tau$. Branch zero gives $F(z)$. Branch one gives $F(2z)$ or $F(\tau)$. Twice the expected saving in squared error relative to the zero estimate is
\[
 -2F(z)-F(z)^2+F(2z)-\tfrac12 F(2z)^2
                   +F(\tau)-\tfrac12 F(\tau)^2 .
\]
The last two terms together are nonnegative. For $\tau\le z\le1/2$ we have $0\le F(z)\le2z/6$, $0\le F(2z)\le4z/6$ and $F(2z)-2F(z)=(2z^2+\tau)/6$. Substitution gives at least $\tau/6$ for the display above. Dividing by two and applying \eqref{eq:square} proves the lower bound.

\begin{theorem}\label{thm:width}
Suppose a deterministic table with $m$ distinct origins gives gain $\gamma'>0$ and $\gamma'\le K\gamma_n$. Then
\begin{equation}\label{eq:debit}
                    3K m^2\ge 2(2^n-1).
\end{equation}
Thus even matching the quantum gain within a fixed multiplicative factor can require exponentially more output bits.
\end{theorem}

Indeed $\gamma'\ge 1/(3m^2)$ by \eqref{eq:bounds} and \eqref{eq:minima}. Combine this with the middle bound of \eqref{eq:scale}. With $w$ output bits we have $m\le2^w$, so $w\ge (n-\log_2(3K))/2$. A counter with $n=2^{k+1}$ uses $k+2$ output bits and a binary incrementer. For $K=1$ inequality \eqref{eq:debit} requires $w\ge2^k$.\hfill$\square$

\point{Sixty-four possible starts}
I can give you the reset display with seven bits. Matching its fractional error reduction without the extra coin takes at least $3{,}506{,}826{,}113$ possible origins, requiring at least $32$ output bits. These are counts of possible displays and bits per display. For the sole purpose of getting a larger gain you could just send $B$.


\pagepart
\section{What the opponent can determine}\label{sec:discussion}

I asked how much I can save below half a bit. For any language in $\nppp$ I can use the saving in \eqref{eq:savebits}. For MajMajSAT I can choose the verifier once and get a strict saving on every member. By Theorem~\ref{thm:allcount} an inverse-polynomial saving on MajMajSAT gives one to every language in $\CH$. If even one language lacks the saving, I can choose a sequence of MajMajSAT members before you specify any competing verifier. Theorem~\ref{thm:shape} tells me what the opponent sees on this sequence. Under the acceptance and entropy bounds the joint law of proof and question approaches a law in which half the question probability determines the proof and the remaining half leaves a fair pair. To guarantee an inverse-polynomial saving it is necessary and sufficient to find a polynomial number of distributions covering the whole interval in \eqref{eq:listpair}.

I can tell the opponent which entry you chose without improving any decision about your proof or my coin tosses once the opponent has my question. I do this by letting the question reveal the single bit whose probability you varied. The rest of the experiment given that bit is the same for the entire list.

The price of this construction is at most one extra bit to index the list. Theorem~\ref{thm:intervalcount} gives the exact number of intervals for the guarantees I used. I do not know whether any extra entries are necessary if I can redesign the verifier.

At the recovery threshold, changing the probability of just one bit in your proof buys a strict improvement on every member. At three quarters I can also give you the improvement by showing the opponent your proof on one extra tape. That use of precision goes in the other direction as well. An inverse-polynomial gain would let Arthur and Merlin check a second-level counting problem by estimating one statistical distance. A fixed gain would give me the public verifier.

In Table~\ref{tab:scale} the column with gap one half has the same two tests on every tape. What I have to do with the count depends on how you give me the threshold. A fixed number allows repetition. A small power of two gives me a rare event with a known scale. A reference program gives me a second rare event, so I can compare the two by conditioning on one or the other occurring in a fair choice of experiments.

Two different choices of replacement give the same class. I can ask for one replacement that works for every verifier at an allowance of a quarter. Or I can ask for a separate replacement for each verifier but name one polynomial saving in advance. Either way I get $\npp$. The first choice makes me meet an absolute ceiling. The second lets you choose a starting verifier with so little error that I have to meet the same ceiling.

One constant saving puts me in $\MA$. In that case I can get perfect completeness and reduce each old error by any prescribed exponential factor. Making the same replacement work for every verifier with no increase at all puts me in $\mathsf{NP}$.

With one bit of reply I can give every language in $\PS$ either of the two improvements in Table~\ref{tab:nine}. When I ask for both I can dispense with the opponent entirely. Testing both answers gives the ordinary randomized verification of a private proof. Whether that test suffices for every language in $\PS$ is exactly the question in Corollary~\ref{cor:joint}.

When I use a different score for each bound I can count the languages themselves. Just one ambiguous input per length gives uncountably many choices for the same verifier.

In \eqref{eq:smalledge} I can force a gap above a third, but the gap can be exponentially small. When the opponent gets no information beyond the input, I can check two proposed strings with one majority. If I suppress the strings too, I can check the signs of two biases by tossing a coin until I see heads or use up my allotted flips.

So the same majority test can settle two different requests. I can put the selected members at two thirds in an ordinary game. Or I can put them at $\tau$ in the comparison experiment without asking an informative question. Theorem~\ref{thm:shortfall} lets me specify how close to come on all other members as well.

\point{The exact tie}
A count of the tapes on which I accept both replies gets me to the same quarter on members and nonmembers. The correction in \eqref{eq:corrected} asks for the two records to resolve this tie. Two records, with only one of the two answers checked on each tape, also tell me whether a nonmember has any chance at all. I use the first test to meet a ceiling and the second to keep a zero.

\pagepart
\subsection{Which part is quantum?}
Theorem~\ref{thm:bit} gives a finite example. The best classical and quantum scores require exactly the same number of verifier coins to reach $c_r$. For $r\ge1$, one coin short and with no private proof, the scores differ. The two losses even have different orders of magnitude.

If I gave you the mask before you made a call, you could use the first gate to answer with certainty. A complete description of $B$ would buy you nothing. Once I delay the mask, the first gate has a positive minimum error. At that point even an arbitrarily weak prediction of $B$ is useful in deciding how to measure the state. This distinction would be lost by treating the queries as access to two classical bits of the first label.

The parity query bound in \cite{parity} concerns a question specified in advance. In discrimination with post-measurement information \cite{bww}, information arrives after a measurement. Here you may wait for the mask before measuring. The last call determines the deadline. The bound in Appendix~\ref{sec:bound} permits a different final measurement for each mask.

Distinguishing mixed-state quantum circuits is $\QIP$-complete \cite{rw} and $\QIP=\PS$ \cite{jj}. Here the instance is a classical circuit. In Qubit-as-a-Function \cite{qaf} I considered coherent selection of an operation. I require a classical choice of qutrit gate at each call. The coherent address in Section~\ref{sec:coherent} selects a list entry. In \cite[Sec.~7]{imitate} I distinguished predicting a bit from checking a proposed calculation. In the short game the prediction is itself the check.

\point{Preserving the answer or preserving the gain}
A polynomial-time translation taking one-coin circuits to deterministic circuits and preserving just the zero test exists if and only if $\PS=\EX$. The two implications follow from completeness. With the rows written out, a logspace translation of the same kind exists if and only if $\mathsf{NL}=\mathsf P$. Neither conclusion follows from the width bound. That bound rules out even a translation with unlimited computation time and polynomial output width if I insist on keeping the size of the gain within a fixed factor.

\appendix
\pagepart
\section{From a machine to the recorded interaction}\label{sec:machine}

I give the public-coin proof used in Section~\ref{sec:transcript}. This specifies which moves the first prover can write down and what I have to do to check a row.

\subsection{Doubling the computation time}

For a machine on input $w$ let $s$ be a polynomial bound on the depth of any of its fixed number of stacks, using the machine model in PaperLib \cite{paperlib}. Align the tops of the stacks and include an empty column at the bottom. The resulting array has $s+1$ columns from a finite alphabet $A$ that includes the control information. To update a column I need its previous value, its two neighbors and the previous top column. The halted configurations are fixed points.

There are at most $2^H$ configurations, where $H=(|A|+1)(s+1)$. A halting deterministic computation cannot repeat a configuration before halting. The top column at time $2^H$ therefore determines the answer.

Give each column one indicator per symbol. Let $u=(s+1)|A|$, let $X$ be the indicator vector and let $f_i(X)$ be the next value of indicator $i$. Each local pattern that produces a one contributes a monomial in at most four indicators. The sum of the monomials agrees with the update on valid encodings.

For a pair of weights $Y_i(0),Y_i(1)$ at each coordinate set $e(Z)_i=(1-Z_i,Z_i)$. Define
\begin{align*}
 K_0(X,Y)&=\prod_{i=1}^u\big((1-f_i(X))Y_i(0)+f_i(X)Y_i(1)\big),\\
 K_{j+1}(X,Y)&=\sum_{Z\in\bit^u} K_j(X,e(Z))K_j(Z,Y).
\end{align*}
For valid $X$ the polynomial $K_0(X,e(Z))$ tests whether $Z$ is the next encoding. In the second line only the actual midpoint can contribute. By induction $K_j(X,Y)$ multiplies the weights selected by the encoding after $2^j$ steps. Initialize $X$ with $w$ and take every weight equal to one except for $Y_i(1)=0$ on rejecting top-column indicators. The claim is $K_H(X,Y)=1$.

\subsection{Reducing one claim per level}

The endpoint variables $X$ occur only in the left factor and $Y$ only in the right. Induction bounds the respective degrees by $4u$ and $u$. Use $D_0=10u$ for all univariate degrees below.

At a sum over $Z$ the prover gives one univariate polynomial for each successive variable, summing out the as yet unassigned Boolean variables. I check the degree and verify that the values at zero and one add to the current claim. I substitute a new public random point and use the reported value there as the next claim.

After $u$ substitutions I have a claim about a product of two values of $K_j$. Ask for the restriction of $K_j$ to the line through the arguments $(X,e(Z))$ and $(Z,Y)$. Require the product of the endpoint values to equal the claimed product. Substituting one fresh point on that line gives one claim for the next level. I can evaluate $K_0$ directly.

\pagepart
\subsection{The field and the coin budget}

There are $M_0=H(u+1)$ challenges. Let $B$ be the smallest power of two strictly greater than $2M_0D_0$. Find a prime $\ell$ between $B$ and $2B$ by trial division, using Bertrand's postulate. The integer $B$ is polynomially bounded. Work in the field of order $\ell$ and draw challenges uniformly from $\{0,\ldots,B-1\}$.

Correct reports pass all checks for every challenge sequence. To pass a local equality on a false claim the prover must supply an incorrect polynomial. Conditional on all earlier moves the difference from the correct polynomial has at most $D_0$ roots. A false claim must become true at some random substitution in order to pass the final check. Its chance of doing so is at most $M_0D_0/B<1/2$. Pad by prepending ignored rounds until $k$ is a power of two. All fields can now be fixed in width, and a uniformly random position takes a fixed number of fair bits.

\subsection{Reading a circuit from the input tape}\label{sec:format}

I encode $C$ as a pair of Boolean circuit lists, one for each bit value. The lengths of the first message and random tape are given in unary. A length prefix delimits each circuit. The interpreter evaluates the gates in order and returns one bit per data output. Both lists use the same input and output widths. I can pad the shorter of $x$ and $Y$ with unused input bits or constant output bits until the two have equal length. These changes preserve both errors.

The generated code contains one block of input wires per list of transcripts. The sampler selects positions and generates fresh challenges from disjoint tape fields. After serializing the input and output records, the compiler fixes $w$ and leaves the submission and the random tape as inputs. It treats unused randomness positions as constants and discards two framing outputs. The construction writes only polynomially many symbols in $|w|+m$. In the other direction the polynomial-space algorithm only has to run these ordinary Boolean circuits for specified input and tape strings.


\pagepart
\section{A common bound for all the late measurements}\label{sec:bound}

I prove \eqref{eq:base} by bounding the bias $2\Prob\{\text{correct}\}-1$ by $p^n$. The key is to allocate a single normalization bound among all the questions that might be asked.

\subsection{The state just before the mask}

Write $\chi_j(h)=(-1)^{j\cdot h}$ for $j,h\in \mathcal G$, use $\ket V=\sum_i V\ket i\otimes\ket i$ and put $P(v)=vv^\dagger$. The two open calls to label $h$ contribute $Q_h=P(u_h)$ with $u_h=\ket{U_h}\otimes\ket{U_h}$. The Choi vectors in this convention are unnormalized. I absorb the transpose into the test operator \cite{gut,mingus}.

Write $\sigma\in\{+1,-1\}$ for the reported sign. For mask $r$ the probability of the report has the form
\[
             \Tr\left(E_{r,\sigma}\bigotimes_{i=1}^n Q_{g_i}\right),
             \qquad E_{r,\sigma}\succeq0 .
\]
To see the common constraint on these operators, make any unused calls on spare registers. Hold a branch of the earlier classical outcomes fixed. Contraction with the open ports gives a linear map $W$ to the state before the mask. Let $P_{r,+}$ and $P_{r,-}$ be the final two effects on that branch. Then
\[
           W^\dagger P_{r,+}W+W^\dagger P_{r,-}W=W^\dagger W.
\]
Summing over branches shows that $H=E_{r,+}+E_{r,-}$ is the same for every $r$. This is where the order of learning the mask enters.

Replace each pair of calls by a deterministic two-turn process $M_i$, which may remember the first call when it handles the second. Trace preservation at every call and the completeness relation for each intermediate measurement give
\begin{equation}\label{eq:norm}
              \Tr\left(H\bigotimes_i M_i\right)=1 .
\end{equation}
The trace includes all the private process memories along a branch. Summing over a measurement removes its Kraus operators by $\sum_j K_j^\dagger K_j=I$. Repeating the trace calculation back to the first preparation leaves the trace of the initial state. The calculation allows calls at different addresses to be interleaved.

\subsection{Splitting the one-gate certificate}

Use Fourier components indexed by the four possible masks,
\[
   v_j=\tfrac14\sum_h\chi_j(h)u_h,\qquad P_j=P(v_j),\qquad
   A_r=\tfrac14\sum_h\chi_r(h)Q_h=\sum_j v_jv_{j+r}^\dagger .
\]
The final equality is character orthogonality. Choose positive $d_j$ with $\sum_j d_j^{-1}=1$ and set
\[
             B_r=\sum_j\frac{d_j}{d_{j+r}}P_j,\qquad
             F=\sum_rB_r=\sum_j d_jP_j .
\]
For $r=00$ we have $B_r=A_r\succeq0$. For any other $r$, group $j$ and $j+r$. The contribution of that pair to $B_r\pm A_r$ is
\[
     P\left(\sqrt{d_j/d_{j+r}}\,v_j
              \ \pm\sqrt{d_{j+r}/d_j}\,v_{j+r}\right).
\]
Thus $B_r\succeq\pm A_r$ for every choice of the weights.

To bound $F$ I use the deterministic two-turn process $M$ in the proof of Theorem S12 of \cite{mingus}. With $a,b_0,c$ as in \eqref{eq:p}, write
\[
 R=b_0+3c,\qquad t=b_0-c,\qquad \lambda=1/t-1/R .
\]
We have $0<t<R$, $\lambda>0$ and $R^2=4p$. Put $z_0=\ket I\otimes\ket I$, $x_h=\ket{U_h}\otimes\ket I$ and $y_h=\ket I\otimes\ket{U_h^\dagger}$. The certificate reads
\[
 4p\lambda M=(R-t)P(z_0)+t^{-1}\sum_h P(u_h-tz_0)
                    +\sum_h P(x_h+y_h-2az_0).
\]
Use $\sum_h u_h=4v_0$ and $\sum_h Q_h=4\sum_jP_j$ and complete the square in $z_0$,
\begin{align*}
 4p\lambda M
  &=\lambda\left(\frac{4R}{R+3t}P_0+
                  \frac{4R}{R-t}\sum_{j\ne0}P_j\right)\\
  &\quad+(R+3t)P\left(z_0-\frac{4v_0}{R+3t}\right)
                   +\sum_h P(x_h+y_h-2az_0).
\end{align*}
Choose $d_0=4R/(R+3t)$ and $d_j=4R/(R-t)$ for $j\ne0$. The reciprocals sum to one. The first line is precisely $\lambda F$. Dropping the two positive terms and dividing by $\lambda$ proves $F\preceq4pM$.

\subsection{Multiplying the bounds}

For each mask, $(B_r+A_r)/2$ and $(B_r-A_r)/2$ are positive, with sum $B_r$ and difference $A_r$. Expand the products of these sums and differences. Every term in the sum is positive and each appears with a sign in the difference. Consequently $\bigotimes_i B_{r_i}\succeq\pm\bigotimes_i A_{r_i}$. The bias is bounded by
\begin{align*}
 2\Prob\{\mathrm{correct}\}-1
    &=4^{-n}\sum_r\Tr\left((E_{r,+}-E_{r,-})\bigotimes_i A_{r_i}\right)\\
    &\le 4^{-n}\sum_r\Tr\left(H\bigotimes_i B_{r_i}\right)\\
    &=4^{-n}\Tr(H F^{\otimes n})\le p^n\Tr(HM^{\otimes n})=p^n .
\end{align*}
The last equality is \eqref{eq:norm}. Equation~\eqref{eq:pair} attains the resulting upper bound on success.

The normalization on two-turn processes is essential. Normalizing only on products of independent single-call channels admits more general testers \cite{bmq}. In that model the tester in Theorem S11 of \cite{mingus} identifies a gate perfectly. Using a copy per address would make every late parity exact before any extra gates are supplied.


\pagepart
\section{Twelve coins suffice for opposite verdicts}\label{sec:certificate}

I prove \eqref{eq:overlap} here. There is no first message, the question is constant, reply zero always wins acceptance and reply one wins on $1,365$ of the $4,096$ tapes. Thus $v=\lambda=1365/4096$. I need a lower bound on $\normerr$ strong enough to put it on the other side of a half.

\point{The distribution on the four gates}
On rejection the predictor can answer perfectly. On acceptance I give away $B\oplus a$. I also give away the bit $K$ the auxiliary gate supplies. Their sum modulo two is $A\oplus a$, where $A$ is the high bit of the target label. Conditional on acceptance, the two possible replies have probabilities $1/(1+\lambda)$ and $\lambda/(1+\lambda)$. For each observed pair of bits, list the two more likely labels first. Within each pair list the low bit zero before one. This orders the labels as $0,1,2,3$ or $2,3,0,1$.

Let $M=40\,960\,000$, $N=13\,650\,000=\lambda M$. In this order write $J_{ri}$ for the probability of a wrong answer to mask $r$ on label $i$, with $i$ now a position in the order. It suffices to prove, for each test chosen on the accepting branch,
\begin{equation}\label{eq:certgoal}
        \sum_{r,i} W_i J_{ri}\ge16M e\cdot 0.50008,
          \qquad W=(M,M,N,N).
\end{equation}
I have included the probability $(1+\lambda)/2$ of acceptance. It cancels the factor $1+\lambda$ in the posterior. The other factors are a half for the low bit and a quarter for the mask. Division by $16M$ therefore gives the contribution to the error averaged over the observed pair. The inequality survives randomization.

\point{One matrix before I ask for the parity}
Use Appendix~\ref{sec:bound}, with the $u_i$ in the order just given. Put $G_{ij}=\operatorname{Re}\langle u_i,H u_j\rangle$. Its diagonal is one. I claim
\[
                       \sum_{i,j}G_{ij}\ge16b_0^2 .
\]
Indeed, $h_j=\langle v_j,Hv_j\rangle$ in the original Fourier order satisfies $\sum_j h_j=1$ and $\sum_j d_jh_j\le4p$. Here $d_0=R/b_0<R/c=d_1=d_2=d_3$, in the notation of Appendix~\ref{sec:bound}. Substituting $h_0=b_0^2$ gives equality since $1-b_0^2=3c^2$. Hence $h_0\ge b_0^2$. The sum of the entries of $G$ is $16h_0$ in either order.

\pagepart
\subsection{Three integer matrices}\label{sec:dualmat}

For each nonzero mask split $G$ into two positive semidefinite matrices $G_r^0+G_r^1$ using the two effects of the final measurement. Label the answers so position zero has correct answer zero. The correct bit patterns across positions are then $0101$, $0011$ and $0110$ for $r=1,2,3$, in either ordering. Let $D_r^b$ be diagonal with entry $W_i$ at each position where answer $b$ is wrong and zero elsewhere.

Use the following two matrices and obtain $Y_3$ from $Y_1$ by exchanging the last two rows and the last two columns.
\[
\small
 Y_1=\begin{pmatrix}
 -2093&146937&-2086&146146\\
 146937&-2093&146146&-2086\\
 -2086&146146&-2082&145887\\
 146146&-2086&145887&-2082
 \end{pmatrix},\qquad
 Y_2=\begin{pmatrix}
 -3153&-3150&146664&146664\\
 -3150&-3153&146664&146664\\
 146664&146664&-1052&-1050\\
 146664&146664&-1050&-1052
 \end{pmatrix}.
\]
Each $D_r^b-Y_r$ is positive definite. For mask one I can exchange the two answers by swapping the first two positions and the last two positions simultaneously. This leaves $Y_1$ invariant. Mask three uses the permutation just described. The following leading principal minors therefore suffice.
\begin{center}
\small
\begin{tabular}{@{}crrr@{}}
\toprule
Order & $D_1^0-Y_1$ & $D_2^0-Y_2$ & $D_2^1-Y_2$\\
\midrule
1 & 2093 & 3153 & 40963153\\
2 & 64143178680 & 18909 & 1677979893778909\\
3 & 190740023488 & 129065768892 & 3108576033118892\\
4 & 1548007168203720 & 322822083199932 & 5722384557359932\\
\bottomrule
\end{tabular}
\end{center}

Write $\langle X,Y\rangle=\Tr(X^{\mathsf T}Y)$. Use nonnegativity for the empty mask. For the other three use $\sum_b G_r^b=G$. Every off-diagonal entry of $\sum_rY_r$ is $290724$ and the diagonal entries sum to $-25110$. Consequently
\[
\begin{aligned}
 \sum_{r,i} W_i J_{ri}
 &\ge\sum_{r=1}^3\sum_b\langle D_r^b,G_r^b\rangle\\
 &\ge\langle Y_1+Y_2+Y_3,G\rangle\\
 &\ge290724(16b_0^2-4)-25110>25391.32.
\end{aligned}
\]
From \eqref{eq:p}, $c\ge0.4963678736$ by squaring, so $e\le0.000077475$. Hence $16M e\cdot0.50008<25391.07$. This proves \eqref{eq:certgoal}. I used numerical optimization to find the matrices. The check uses only rational inequalities.

\pagepart
\subsection{The cost of making one error small}\label{sec:second}

In Section~\ref{sec:pack} I need a lower bound on one of the two errors in \eqref{eq:Phi} when the other is already small. For every pair $u$ I claim
\begin{equation}\label{eq:costly}
     32\ell_0(u)+\ell_1(u)\ge64 e\cdot 3/50 .
\end{equation}
I use the same four labels and the same three nonzero masks. Fix $J$ and put the labels with $A=J$ first. In the calculation in Section~\ref{sec:dualmat}, replace the two weights by $M=16\,000\,000$ and $N=500\,000=M/32$. Use
\[
\small
Y_1=\begin{pmatrix}
 -100&7014&-99&6921\\
 7014&-100&6921&-99\\
 -99&6921&-100&6919\\
 6921&-99&6919&-100
\end{pmatrix},\qquad
Y_2=\begin{pmatrix}
 -198&-196&7010&7010\\
 -196&-198&7010&7010\\
 7010&7010&-8&-6\\
 7010&7010&-6&-8
\end{pmatrix}.
\]
As before, exchange the two last positions in $Y_1$ to get $Y_3$. Here are the leading principal minors.
\begin{center}
\small
\begin{tabular}{@{}crrr@{}}
\toprule
Order & $D_1^0-Y_1$ & $D_2^0-Y_2$ & $D_2^1-Y_2$\\
\midrule
1 & 100 & 198 & 16000198\\
2 & 1550813804 & 788 & 256006336000788\\
3 & 3086067212 & 197445904 & 475567291445904\\
4 & 11376989935612 & 445117780464 & 878243821780464\\
\bottomrule
\end{tabular}
\end{center}
All off-diagonal entries of the sum are $13832$. The first two diagonal entries are $-398$ and the other two are $-208$. For the experiment chosen at each $J$ the same trace calculation gives
\[
 \sum_{r,i} W_i J_{ri}\ge13832(16b_0^2-4)-1212
       >1190.74>16 M e\cdot 3/50.
\]
Here $J_{ri}$ is the error probability in Appendix~\ref{sec:certificate}. For the last comparison I used $e\le0.000077475$.

Sum over the two possible values of $J$. Each of the four labels occurs once in the first pair and once in the last. There are four masks per label. The sum on the left becomes $16M\ell_0+16N\ell_1$. Divide by $16N$ to get \eqref{eq:costly}. The two strategies can be randomized independently. The inequality holds for each choice and hence for the average.


\pagepart
\section{What I lose by favoring one bit}\label{sec:stability}

I give the estimate used in \eqref{eq:different}. For each fixed distribution of the submission let $m(Y)=\E[2B-1\mid Y]$. I claim that every two-gate strategy has mean error at least
\begin{equation}\label{eq:posterior}
                e\big(1-(21/20)\E[m(Y)^2]\big).
\end{equation}
It suffices to give you $K$ outright. Conditional on $Y$ the bit $K$ is fair. Conditional also on $K$, the bias of the high bit of $G$ is $m(Y)$ or $-m(Y)$, according to the value of $K$. The low bit is still fair.

Fix a two-call test in Appendix~\ref{sec:bound} for one target. Write $s_g$ for its success at $g$, averaged over the four masks. Put
\[
    D=1-e-\tfrac14\sum_g s_g,\qquad
    C=\tfrac14\sum_g\chi_2(g)s_g .
\]
Here $2$ denotes the mask $10$. Favoring one value of the high bit by bias $z$ changes the success by $zC$. I prove
\begin{equation}\label{eq:support}
                     zC\le D+(21/20)e z^2\qquad (|z|\le1).
\end{equation}
Applying this separately to each pair $(Y,K)$ proves \eqref{eq:posterior}.

\point{How much slack is in the uniform bound?}
Use $d_i,v_i,H,E_{r,\pm}$ of Appendix~\ref{sec:bound}. Take real parts of the matrix elements in the four directions $v_i$. Write them as $H_{ij}$ for $H$ and $D^r_{ij}$ for $E_{r,+}-E_{r,-}$. The four identities $\langle u_g,H u_g\rangle=1$ give
\[
        \sum_i H_{ii}=1,\qquad H_{02}+H_{13}=0 .
\]
For $k=j+r$ and $b=d_k/d_j$ put
\[
       L_{rj}=b^{-1}H_{jj}+bH_{kk}-2D^r_{jk},\qquad
       R_{rij}=D^r_{ij}-bH_{ik}.
\]
We have $R_{rij}^2\le b L_{rj}$. Indeed Cauchy--Schwarz on the direct sum of the two positive forms for the outcomes bounds the square by
$H_{ii}(H_{jj}+b^2H_{kk}-2bD^r_{jk})$. Use the vectors $(v_i,v_i)$ and $(v_j-bv_k,-v_j-bv_k)$ in that sum. Since $H_{ii}\le1$, this proves the assertion and $L_{rj}\ge0$.

Summing and using the one-gate bound gives
\[
  \sum_{r,j}L_{rj}
     =2\sum_j d_jH_{jj}-2\sum_{r,j}D^r_{j,j+r}
     \le 8p-2(4p-8D)=16D .
\]
I used the expression for bias from Appendix~\ref{sec:bound} in the second term.

\pagepart
\subsection{A bound for one diagonal entry}

Set $w=d_1/d_0$, so $0<w\le21/20$ by the weights in Appendix~\ref{sec:bound}. Take
\[
             a=R_{103},\qquad b'=R_{130},\qquad f=R_{200}.
\]
The three pairs $(1,\{0,1\})$, $(1,\{2,3\})$ and $(2,\{0,2\})$ are distinct. Since $L_{rj}=L_{r,j+r}$, the preceding bound gives $a^2+(b')^2+f^2\le(21/20)8D$. Symmetry and $H_{13}=-H_{02}$ give
\[
            b'-a=(1+w)H_{02},\qquad D^2_{00}=f+wH_{02}.
\]
Here the superscript on $D^2_{00}$ is the mask. By Cauchy--Schwarz,
\[
 (D^2_{00})^2\le\left(1+2\left(\frac{w}{1+w}\right)^2\right)
                    (a^2+(b')^2+f^2)\le13D .
\]

\point{Perturbing the input to the error form}
Let $J_{rg}(v)$ be the quadratic form of the effect giving a wrong answer to mask $r$ at label $g$. Put $\delta=1-d_0/d_1$. Rescale each Fourier direction by $d_i/d_1$, changing $u_g$ into $u_g-\delta v_0$. Character orthogonality as in Appendix~\ref{sec:bound} gives
\[
  \sum_{r,g}J_{rg}(u_g-\delta v_0)
     =\sum_{r,j}\frac{d_jd_{j+r}}{d_1^2}L_{rj}\le16D .
\]
For $|t|\le1$ put $s=t\chi_2(g)$. Expanding the nonnegative quantity
$(1-s)J_{rg}(u_g-(1+s)\delta v_0)$ gives
\[
 (1-t^2)\big(J_{rg}(u_g)-J_{rg}(u_g-\delta v_0)-s\delta^2J_{rg}(v_0)\big)
      \le (1-s)J_{rg}(u_g).
\]
Sum over $r,g$. The sum of $J_{rg}(u_g)$ is $16(e+D)$ and the signed sum is $-16C$. In the signed sum at $v_0$ only mask $2$ contributes, giving $-2D^2_{00}$. Consequently
\begin{equation}\label{eq:relaxed}
      -tC\le D+et^2-(1-t^2)tA,\qquad A=\delta^2D^2_{00}/8 .
\end{equation}
With $u,v$ the two amplitudes in Section~\ref{sec:identity}, $\delta=4v/(u+3v)$, $e=3v^2/2$ and $u+3v\ge1$. Thus $\delta^2\le11e$. Using $e\le1/12500$ I get
\[
            A^2\le(11e)^2\,13D/64\le eD/500 .
\]

\pagepart
\subsection{Why the dependence is quadratic}

In \eqref{eq:relaxed} I can now pay for the last term out of the uniform deficit and the squared bias. In fact
\[
   \left|(1-t^2)tA\right|
   \le |t|\sqrt{eD/500}
   \le D/40+et^2/50 .
\]
Take $t=-(41/40)z$ when $|z|\le40/41$. This gives
\[
       zC\le D+\frac{51}{50}\frac{41}{40}ez^2
              \le D+\frac{21}{20}ez^2.
\]
When $40/41<|z|\le1$, use $t=\pm1$ in \eqref{eq:relaxed} to obtain $|C|\le D+e$. Since $|z|\le(21/20)z^2$ in this range, the same bound follows. This proves \eqref{eq:support}.\hfill$\square$

\point{What this says about guessing}
With a fixed law on submissions, guessing the bit has optimal bias $\E|m(Y)|$. Predicting a parity gives a fractional reduction of error between $\E[m(Y)^2]/3$ and $21\E[m(Y)^2]/20$. For the lower bound use the posterior mean itself in \eqref{eq:tilt}. These expressions measure different properties of the information in a message.

For example let $B$ be fair. In one experiment I show you $B$ one percent of the time. Otherwise I show you a blank. In another I always give you a bit and make it right $50.5\%$ of the time, with the same error rate for each input bit. In both experiments your best chance of naming $B$ is $50.5\%$.

In the first experiment I reduce the optimal parity error by exactly one percent. On the blank the auxiliary bit is independent of the target label. In the second I reduce the error by at most
\[
               (21/20)(1/100)^2=0.000105 ,
\]
or $0.0105\%$. The first reduction is more than 95 times the second. For a general bias $r$ use a disclosure probability $r$ in the first experiment and an accuracy $(1+r)/2$ in the second. The ratio of reductions is at least $20/(21r)$ for $r>0$. These examples specify probability laws. Dyadic choices of $r$ give the same conclusion with fair-coin circuits.

For the count in \eqref{eq:different} the posterior has two magnitudes. I have to use the mean of the squares, including the messages which disclose $B$ exactly. Squaring the mean magnitude would give a different number.


\pagepart
\section{Why one submission outweighs all the others}\label{sec:integer}

Fix the submission $x$ from Section~\ref{sec:space}. Write $b_t=A_{B_t}(x)/D$, so that $0\le b_t\le H$ and the average is at least $u+1$. I use $\eta=1/(M+H)^2$. For every $t$,
\begin{align*}
 (M+b_t)(M+H-b_t)
  &= M(M+H)+b_t(H-b_t)\\
  &\ge M(M+H)\\
  &\ge (1+\eta)(M+u)(M+H-u-1).
\end{align*}
For the last step the difference between $M(M+H)$ and $(M+u)(M+H-u-1)$ is $M-uH+u^2+u\ge1$. Multiplication of the second product by $\eta$ contributes at most one. Here $0\le u\le H-1$.

The arithmetic--geometric mean inequality gives
\[
             \prod_{t<T}(M+H-b_t)\le(M+H-u-1)^T .
\]
On multiplying and cancelling the positive factors I get
\[
           W_T(x)\ge (1+\eta)^T\big((M+u)D\big)^T.
\]
By Bernoulli's inequality $(1+\eta)^{(M+H)^2}\ge2$. Thus the leading factor is at least $2^{m+1}$, strictly greater than $2^m$.

\subsection{The space used by the comparison}

I compute the two sides of \eqref{eq:cut} by traversing a binary expression tree. In a sum I enumerate the bits of one index at a time. To decide whether a particular reply is selected I count the rivals with smaller total weight or with equal total weight and earlier name. The reply contributes if this count is zero and the verifier accepts. This implements exactly the tie convention of Section~\ref{sec:space}.

With $R=r+h$, bounds on height and on the bit lengths of node descriptions and answers are
\begin{align*}
 H_* &=(m+2R+2a+3)T+m+T+1,\\
 B_* &=64+12(m+r+h+a+T)+(r+2h+16)T .
\end{align*}
The two traversals of $R$ bits are for the original tape and for finding an accepting occurrence of the same question. The two traversals of $a$ bits are for the reply and its rivals. One update multiplies by at most $(M+H)2^r\le 2^{r+2h+16}$. A total over messages and tapes adds at most $m+R$ bits. Questions can always be recomputed from their indices. The depth-first traversal takes at most $(3B_*+3)(H_*+1)$ bits of state in addition to the workspace for a single step. Generation of a node and arithmetic on the stored integers take polynomial time. PaperLib's bounded loop theorem gives the required space bound.

\pagepart
\section{Equivalent succinct games}\label{sec:matrix}

Here is a polynomial-time equivalence with the succinct games studied by Fortnow, Impagliazzo, Kabanets and Umans \cite{fiku}. It supplies a second check on the exact decision.

\subsection{From circuits to games}

A succinct Boolean game has bit strings for rows and columns and a circuit $A$ for the entry at any pair of strings. The row player wants a one. Write $H(A)$ for the condition that one distribution on rows wins at least half the time against every column. Padding the shorter action with unused bits lets me use the same width for both players. I use signed rewards $+1$ for a win and $-1$ for a loss. The threshold on the expected reward is then zero.

I can reduce the question $E(C)=e$ to $H(A)$. The row player names a submission $x$. The column player names a message $y$ and a bit $t$. Have both players append masks of length $1+|Z|$. Their bitwise exclusive or supplies $b,z$. I give the row player a win when
\[
             [C_b(x,z)=y]=[b=t].
\]
Either player can force $(b,z)$ to be fresh and uniform by randomizing the player's own mask independently. For fixed $x,y,t$, the expected signed reward under a uniform mask is
\[
              \Prob_Z\{C_t(x,Z)=y\}-\Prob_Z\{C_{1-t}(x,Z)=y\}.
\]
A hiding distribution on $x$ and a uniform mask make this expectation zero for every column. Conversely, against a winning row mixture fix $y,t$ and randomize the column mask. The two choices of $t$ force opposite inequalities on the same marginal distribution of $x$. Consequently that distribution hides the toss. Theorem~\ref{thm:exact} proves the reduction.

\point{Exponential time suffices}
Write out every entry of the matrix. With $a$ action bits per player the following linear feasibility problem has $2^a$ variables and $2^a$ payoff inequalities,
\begin{equation}\label{eq:matrixlp}
     p_i\ge0,\qquad\sum_i p_i=1,\qquad
     \sum_i p_i(2A(i,j)-1)\ge0\quad\text{for every }j .
\end{equation}
The matrix has at most exponentially many entries in the length of the description and its coefficients are small integers. Rational linear feasibility takes polynomial time in this explicit size \cite{kh}. Thus the exact test takes deterministic exponential time. The argument never enumerates quantum strategies.

\pagepart
\subsection{Turning a winning mixture into perfect hiding}\label{sec:surplus}

Here is the reverse map. Start with an arbitrary $A$ with $N$ columns. For each row $i$ allow a first message of type zero. For each column $j$ allow a first message of type one. The circuit uses the following two rules.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
First message & Choice of column & Output\\
\midrule
$(0,i)$ & Uniform $j$ & $(j,B)$ if $A(i,j)=1$, otherwise $(j,1-B)$\\
$(1,j)$ & Specified $j$ & $(j,1-B)$\\
\bottomrule
\end{tabular}
\end{center}
A uniform column is just a string of fresh bits. The circuit needs one evaluation of $A$. The row player of the succinct game and the first prover of the hiding game can both randomize.

Let $p$ solve \eqref{eq:matrixlp}. Write $v_j=\sum_i p_i(2A(i,j)-1)$. Give $(0,i)$ weight $p_i$ and $(1,j)$ weight $v_j/N$, then normalize. Before normalization the excess of messages $(j,B)$ over $(j,1-B)$ from the first row of the table is $v_j/N$. The second row cancels precisely that excess. The output law is independent of $B$.

Conversely, suppose weights $u_i$ on the first type and $h_j$ on the second sum to one and hide $B$. Equality of the two probabilities of the particular output $(j,0)$ forces
\[
                    \sum_i u_i(2A(i,j)-1)=N h_j\ge0.
\]
The $u_i$ cannot all vanish because then every $h_j$ would vanish too. Normalize the $u_i$ to obtain a solution of \eqref{eq:matrixlp}. Thus the exact value test and $H(A)$ reduce to each other in polynomial time.


\clearpage
\pagepart
\section{The statements checked in Lean}\label{sec:formal}
\begingroup\raggedright

For the first page start with \code{Cut.Nested.Bits.summary} and \code{Cut.Nested.Obstruction.one\_sequence}. Section~\ref{sec:bitsguide} gives the exact names of the statements for half a bit. For Theorem~\ref{thm:turn} start with \code{Cut.Nested.Line.classification}. I give the parameters, dependencies and both reductions in Section~\ref{sec:nestedguide}.

For the first row of Table~\ref{tab:cases} use \code{Cut.trichotomy}. The third equality requires a common verifier. The endpoint in Lean is existential majority, identified with $\npp$ by \cite{lgm,fr}. For $\MA$ see \code{Cut.Amplify.adjust} and \code{Cut.above\_two\_thirds}.

For Theorem~\ref{thm:profile} see \code{Cut.Resolution.arbitrary} and \code{Cut.Unassisted.arbitrarySolo}. For a prescribed set see \code{sets} and \code{setsSolo} in \code{Cut.Resolution}. For a target strictly below the endpoint on $S$ see \code{prescribed\_exact} and \code{prescribed\_solo}. The same namespace contains \code{requires} and \code{sufficient} for the coin count. The \code{Cut.Amplify} theorems \code{to\_threshold}, \code{past\_threshold} and \code{below\_threshold} give the amplification criteria with a proof.

For the direct space bound see \code{Rival.separates}. For the game see \code{Rival.Binary.upper}. The corresponding theorem for the gates, \code{Rival.Prediction.upper}, includes the finite table, encoding and error inequalities in Section~\ref{sec:menu}. For \eqref{eq:exactmask} see \code{Cut.Referee.transform}.

In \code{Signal.UniformTest}, \code{correspondence} proves \eqref{eq:liu} in threshold form for an arbitrary reference law. Use \code{per\_source} for the conditional error. The sampler hardness premise is Liu's \cite{liu}.

For Theorem~\ref{thm:main}, \code{Signal.complete} gives one decider and one reduction for both circuit promises. The reduction uses transcripts. In \code{Signal.twoPay} the mask refers only to the target.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Theorem~\ref{thm:main}, both promises & \code{Signal.complete}\\
Circuit for all $2m$ lists & \code{Signal.compile\_gap}\\
Hiding and decoding for either bit & \code{Bridge.pspace\_samplers}\\
One guess at any precision & \code{Clock.one\_reply\_precision}\\
Two guesses in one reply & \code{Bridge.pspace\_short\_classical}\\
\midrule
Theorem~\ref{thm:exact}, equality & \code{Signal.no\_gain}, \code{Signal.same\_endpoint}\\
Replace the second gate by its bit & \code{Signal.exact\_access}\\
From a guess to a measurement & \code{Signal.transfer}, \code{Signal.upper}\\
From a measurement to a guess & \code{Signal.lower}, \code{Signal.improved}\\
Four directions in pairs & \code{Bias.player}, \code{Bias.reward\_bound}\\
Timing and optimal success & \code{first\_question}, \code{original\_best}\\
\midrule
Specialized guessing comparison & \code{Clock.GW.correct}\\
Traversal for the guessing game & \code{Clock.GW.in\_space}\\
Specialized guessing bound & \code{Clock.GW.upper}\\
Longer lists, output in gates & \code{Clock.main}, \code{Clock.shared\_questions}\\
\bottomrule
\end{tabular}
\end{center}

I omit the prefix \code{Papers.pspace\_quantum\_prediction}. Apart from \code{Bridge} the declarations lie under \code{LateParity.Physical}. The definitions \code{Signal.reaches} and \code{Signal.decodes} state error bounds by quantifying over strategies. In particular \code{Signal.improves} asks for a strategy attaining the threshold, and \code{Signal.unchanged} asserts the baseline is the greatest attainable guarantee. The implications in both directions of \eqref{eq:bounds} hold for individual guarantees before taking the infimum.

I used PaperLib \cite{paperlib} for the machine model, polynomial-time computations, space-bounded loops and composition. I adapted the qutrit results from \cite{mingus}. The general inclusion $\DQIP(1,2)\subseteq\PS$ used in \eqref{eq:classes} is the published theorem of Gutoski and Wu \cite{gwu}.

\par\endgroup
\pagepart
\subsection{Checking the half-bit result}\label{sec:bitsguide}

Import \code{Papers.pspace\_quantum\_prediction.HalfBitRange}. Under the paper namespace open \code{LateParity.Physical.Cut.Nested.Bits}. Start with \code{summary}.

\point{The price of disclosure}
In \code{exactPrice} I compare the two sides of \eqref{eq:bitprice} at every real target. Theorem \code{exact\_price} proves that equality holds universally precisely for coefficients at least $1/2$. Use \code{quarter\_loss} for the entropy and both scores in \code{coinGame}.

\point{Theorem~\ref{thm:half}}
The results \code{above\_half}, \code{half\_bit} and \code{strict\_result} have no statistical distance hypothesis. In \code{below\_half}, \code{constantGap} is the cited theorem for public proofs. See \code{classification} for variable acceptance, \code{unchanged} for the one-or-two condition and \code{restricted\_iff} for the strict version.

\point{Entropy and error}
In \code{NestedBitsValue}, \code{conditional} is \eqref{eq:condH}. Use \code{canonical} for existence of a posterior and \code{determine} for uniqueness on questions of positive probability. Use \code{cap\_iff} to change posteriors, \code{error} for one probability vector, \code{guess} for \eqref{eq:equivocation}, \code{sharp} for the least error on fair pairs and \code{ambiguity} for \eqref{eq:fairchance}.

\point{Theorem~\ref{thm:saving}}
Use \code{to\_public} to obtain a public proof. In \code{Nested.Margin}, use \code{optimum} and \code{convert} for \eqref{eq:bestbias}. The lemma \code{sharp} gives the least possible surplus on $k$ coins. Theorems \code{staircase} and \code{strict\_quantized} give \eqref{eq:savebits}. Use \code{exponential\_iff} for the class and \code{fixed\_floor} for both bounds on the same laws in \eqref{eq:squeeze}. Return to \code{Nested.Bits}. Use \code{much} for inverse-polynomial savings, \code{lists\_iff} for lists under entropy and \code{Choices.efficient} in the parent namespace for recovery. The proof \code{saving\_collapse} takes the inputs in Section~\ref{sec:counttower}.

\point{Changing verifiers}
For the one-bit example in Section~\ref{sec:saving} import \code{HalfBitExample} and open \code{LateParity.Physical.Cut.Nested.Fixed}. Use \code{two\_scores} for the two replies, \code{unique} for the only winning law, and \code{half} and \code{guessing} for its entropy and recovery. Theorem \code{change} gives both verifiers for any polynomial-time decision procedure.
The joint statement, including the loss on disclosure, is \code{Atlas.black\_point} in \code{AtlasThreshold}. Use \code{attained} for existence and \code{Skew.converse} in \code{AtlasConverse} for a constant question with recovery $3/4$ and entropy above $4/5$.

\pagepart
\subsection{Checking the common sequence}\label{sec:seqguide}

Import \code{Papers.pspace\_quantum\_prediction.RecoveryShapeWindow}.

Under the paper namespace open \code{LateParity.Physical.Cut.Nested.Obstruction}.

\point{The order of the quantifiers}
In \code{common} the sequence is an argument. The verifier, polynomial and starting index are quantified inside the predicate in that order. Use \code{explicit\_iff} to check soundness and the uniform saving on members separately. For the entropy part of Theorem~\ref{thm:tail} use \code{realAlternative} and \code{realLower}. The lemma \code{majorant} covers even polynomials with real coefficients. The predicate \code{achieves} fixes the verifier and a law for each member, keeping soundness and acceptance. The theorem \code{strict\_iff} identifies the languages with such a choice.

\point{The proof}
Use \code{merge} for combining tests, \code{patch} for a finite table and \code{escape} for arbitrarily long members outside a finite union. Use \code{countBits} for the finite machine descriptions, \code{sameSet} for the invariance under coding and \code{sequence} for the common choice of inputs. The statement \code{lower} allows any acceptance guarantee. The lemma \code{resists.margin} specializes to $7/12$.

\point{The complete problem}
The theorem \code{one\_sequence} gives the strict entropy bounds before applying \code{Nested.Margin.fixed\_floor} in \eqref{eq:squeeze} for a nested majority test whose language is complete for the second counting level. It takes completeness, the public-coin estimation inclusion, $\AM\subseteq\PH$ and the inclusion from Toda's theorem as hypotheses. Section~\ref{sec:normal} gives the identification with MajMajSAT. The alternative itself uses none of those hypotheses.

\point{Both bounds at once}
Use \code{together} for the alternative. For the conditional application use \code{joint\_complete}. The lemma \code{paired\_bound} gives one index in \eqref{eq:tail} for all winning distributions and guessing rules. Use \code{paired\_strict} for the two strict bounds on each member. The definition \code{bestSaving} includes zero. See \code{empty\_zero} for the empty case and \code{decay} for \eqref{eq:decay}.

\point{From MajMajSAT to the hierarchy}
For Theorem~\ref{thm:allcount} use \code{test\_one} for the equivalence, \code{propagate} for the class identities, and \code{either\_all\_or\_common} for the two exclusive alternatives. They use the same external hypotheses as the application above. The lemma \code{all\_three} takes membership in $\CH$ as an argument. For real sentences the membership comes from \cite[Theorem~1.1]{oaReal}. For the last paragraph of Section~\ref{sec:tail} use \code{strict\_tail} and \code{below\_decay}.

\point{Finding the words}
Use this import for the results below.
\begin{center}\code{import Papers.pspace\_quantum\_prediction.CommonScanTapes}\end{center}
 In \code{Nested.Scan} the executable function \code{outputAt} takes the membership test and the length. The theorem \code{local\_choice} shows which answers it uses. See \code{exists\_program} and \code{readable} for the two translations between finite programs and the PaperLib machine model. Use \code{Test.passes\_iff} and \code{Test.safe\_iff} for the two integer comparisons, \code{faithful\_index} for coverage, \code{exceptions} for the index bound and \code{sparse\_iff} for the sequence. The statements \code{thin}, \code{proper} and \code{no\_infinite\_part} concern the selected set. The application \code{complete\_iff} takes the same hierarchy hypotheses and a Boolean test deciding the complete language. Use \code{decoder} for optimization after seeing the proof law, \code{simultaneous} for the joint bound and \code{every} for its specialization to any winning distribution. Use \code{threshold} for the strict gains on each member and the collapse implied by a uniform saving. Under noncollapse the same theorem gives one sequence, a verifier attaining both strict gains and a computable starting index for each finite list of descriptions. See \code{optimal}, \code{recoverable} and \code{maximum} for the optimal probability. For Corollary~\ref{cor:after} use \code{varying}. See \code{dominates} and \code{adaptive} for the subsequence independent of the polynomial. The effective version uses \code{price}, \code{menu}, \code{retained\_range} and \code{choose\_after}. Use \code{threshold\_order} for the two index conventions and \code{length\_choices} for the length example. For Corollary~\ref{cor:seek} use \code{seek}, \code{local\_search}, \code{encodable\_request} and \code{procedure}. Use \code{after\_code} and \code{cutoff} for the starting index. The theorem \code{conclusion} collects the two gains, the sequence and the search under the hierarchy hypotheses. See \code{reserve} for the two joint bounds and \code{averaged} and \code{quarter} for disclosure with the original distribution. For a randomized reply chosen after disclosure use \code{informed\_gain}. See \code{strict\_margins} and \code{all\_margins} for \eqref{eq:margins}. Use \code{attained\_on} for the same verifier and proof distributions at every requested precision. Use \code{any\_verifier} for the uniform saving by an arbitrary sound verifier and \code{finite\_choice} for a fixed finite list. See \code{fairRow} and \code{need\_randomness} for the two proofs with a common question in Section~\ref{sec:rules}. For \eqref{eq:actualcost} see \code{known\_min}, \code{priced}, \code{below\_public} and \code{losses}. See \code{public\_ceiling}, \code{all\_costs} and \code{at\_point} for \eqref{eq:sumroom} and the triangle in \eqref{eq:atblack}. The theorem \code{interior} supplies the single verifier with positive gains and full support. Use \code{emitted\_ceiling} and \code{every\_output} for the cutoff on a finite or infinite set of outputs. For \eqref{eq:tapecost} use \code{at\_third}, \code{line\_gap}, \code{line\_count} and \code{half\_hits}. Use \code{many\_tapes} for an arbitrary polynomial bound and \code{Nested.ShortTape.coin\_limit} for convergence of the ratio to infinity.

\point{Logarithmic lengths}
For Theorem~\ref{thm:shorttapes} import
\begin{center}\code{Papers.pspace\_quantum\_prediction.ShortTapeRectangle}\end{center}
Open \code{LateParity.Physical.Cut.Nested.ShortTape} under the paper namespace.
The predicates \code{few} and \code{short} bound the numbers of coin strings and proofs by polynomials. See \code{count\_eq}, \code{plan\_min} and \code{check\_iff} for the public score. The checks \code{public\_np} and \code{small\_check} use PaperLib's \code{InNP} and \code{InP}. The equalities are \code{line\_class}, \code{entropy\_class}, \code{line\_p} and \code{entropy\_p}. See \code{half\_class} and \code{half\_p} at half a bit. The strict forms are \code{strict\_np} and \code{strict\_p}. The equivalence for shortening the proof is \code{compression\_iff}.

\point{The two ends of the empty-proof edge}
In \code{Nested.ShortTape}, \code{ignore\_iff} replaces a verifier insensitive to its reply by a single polynomial-time test. Use \code{third\_majority} for the one-vote comparison. In \code{twoVotes} the outer proof has length zero. The conversions \code{third\_upper} and \code{empty\_cut} give \code{third\_double}. The theorem \code{endpoints} combines both comparisons with \code{Canonical.perfect\_solo} at acceptance one. The class names use the vote conventions in Section~\ref{sec:normal}.

\point{All recovery levels}
For Theorem~\ref{thm:rectangle} open \code{Nested.ShortTape.Weights}.
The lemma \code{nonmember} compares a minimum to the common randomized reply. The bounds \code{history.high} and \code{history.low} meet in \code{decision}. The code for \eqref{eq:weightstep} uses \code{respond\_min}, \code{exact\_update} and \code{valid}. The theorem \code{compute} gives the running time with the intermediate tape bound. See \code{polynomial} for the variable gap, \code{rectangle} for every recovery target and \code{all\_budgets} for conditional entropy.

\point{Exponential input length}
For Theorem~\ref{thm:padatlas} import \code{Papers.pspace\_quantum\_prediction.AtlasScale} and open \code{Atlas} under the paper namespace. The pair of equalities at one point is \code{common\_parameter}. Theorems \code{short\_scale} and \code{open\_scale} give their full ranges. The definitions \code{expTime} and \code{expSpace} use PaperLib's \code{InDTIME} and \code{InDSPACE}. Follow \code{expanded\_time} and \code{expanded\_space} to \code{pad\_time} for the doublings, \code{unpad\_pad} for exact recovery and \code{safe} and \code{unpad\_time} for arbitrary words. In \code{Turing.Atlas}, \code{time\_comp} and \code{space\_comp} adapt PaperLib's machine proofs to bound the second computation at the actual intermediate length.

\point{One pass over the proof}
Import \code{Papers.pspace\_quantum\_prediction.AtlasLogspace}. The definition \code{Atlas.NL} uses local nondeterministic transitions. Under \code{Atlas.ReadOnce.Machine}, \code{path\_iff} relates those transitions to a supplied word. The machine \code{two} has two sets of heads and one extra bit. The invariant \code{pair\_run} compares the emitted questions. The reduction \code{clash\_iff} lets \code{Atlas.ReadOnce.upper} reuse \code{Conflict.vanish} and \code{Conflict.witness}. See \code{lower} for the reverse simulation, \code{classify} for any condition admitting point masses, and \code{region}, \code{budget} and \code{half} for the atlas.

\pagepart
\subsection{Checking the distribution of proofs and questions}\label{sec:shapeguide}

Import \code{Papers.pspace\_quantum\_prediction.FixedOddsWindow}. Under the paper namespace open \code{LateParity.Physical.Cut.Nested.Shape}.

\point{Both improvements on one input}
For these statements replace the final \code{Shape} in the namespace by \code{Support}. The result \code{reserve} splits the public surplus between the two margins in \eqref{eq:room}. Use \code{has\_room} for the verifier and \code{both\_positive} for strictness. Theorems \code{joint\_sequence}, \code{exposed} and \code{sum\_bound} give \eqref{eq:sumroom}.

\point{Every proof remains possible}
In the same namespace, \code{wide\_iff} proves Theorem~\ref{thm:full} for any polynomial-time length function, and \code{at\_length} specializes to $b(n)=n$. Use \code{list\_size} for the number of candidates and \code{distinguish} for the difference between prefixes. The lemma \code{bit\_bound} applies the proof from \cite{oaEntropy}, included under Apache 2.0 in \code{OpenAIEntropy} with its original proof body. The entropy calculation is in \code{mix\_cost}, the probability bound in \code{mask\_floor} and the common exponent in \code{certify}.

\point{A guess after every question}
In \code{Nested.Each} use \code{simultaneous} for the four strict bounds in Theorem~\ref{thm:each}. The theorems \code{above} and \code{below\_one} give the fixed margins. Use \code{to\_majority} and \code{collapse} for MajMajSAT with the premises of Section~\ref{sec:seqguide}.

In \code{Nested.Col} the first tag survives the encoding by \code{compile\_mark}. Use \code{convert\_law} for \eqref{eq:odds} and \code{choose\_bias} for the whole interval. Theorems \code{dyadic\_iff}, \code{flexible\_iff} and \code{equivalences} allow the frequency to vary.

\point{Half the questions}
In \code{Nested.Odds} use \code{entropy\_formula} and \code{accuracy\_formula} for \eqref{eq:exactodds}. Use \code{interior\_loss} for the two applications of Rolle's theorem and \code{saved\_exact} and \code{sharp\_savings} for \eqref{eq:oddssharp}. Use \code{fading\_iff} and \code{tight\_window} for $P(n)\ge n+2$ and the length bound. Use \code{lower} and \code{middle} for a single specified bias and \code{power} and \code{polynomial\_iff} for the two choices throughout the interval.

\point{The constant}
Use \code{project} for \eqref{eq:sharpbound}. You supply a most likely proof and obtain a second index. Coincident indices give the point mass. The lemmas \code{tv\_single} and \code{tv\_pair} compute the distances. Theorem \code{sharp\_for\_three} optimizes the coefficient even when either index can be chosen for the pair on three outcomes. Use \code{exact\_shape} for equality and \code{average\_bound} for the average over questions.

\point{The comparison}
In \code{actual} the question is the first coordinate. The predicate \code{ideal} requires a valid joint law with exactly half the question mass on distinct pairs. Use \code{ideal\_value} for optimal guessing and \code{saving\_lower} for \eqref{eq:tvtest}. Lemma \code{near} controls the original question probabilities. Lemmas \code{shift} and \code{round\_joint} account for changing them.

\point{The price of an extra correct guess}
Use \code{couple} for \eqref{eq:couple}, \code{costs} for the average and \code{tight\_radius} for \eqref{eq:sharpradius}. The theorem \code{worst\_case} gives both bounds at prescribed saving. The namespace \code{Six} contains the game, its proof distribution and the two missing contributions in \code{losses}. Theorems \code{optimum} and \code{one\_point} give Theorem~\ref{thm:radius} and its $76\%$ example.

\point{The quantifiers}
Use \code{pattern\_iff} for Theorem~\ref{thm:shape}, \code{all\_limits} for the common sequence and \code{pattern\_complete} for the hierarchy version, with the external premises in Section~\ref{sec:seqguide}. The result \code{cutoff\_depends} exhibits a complete verifier that makes an exception at any given index. Use \code{best\_exact} for the strict verifier's advantage, \code{paired\_window} for both distance bounds on the same joint laws and \code{on\_members} for actual guessing accuracy on that tail.

\pagepart
\subsection{A common pair for an entire list}\label{sec:commoncheck}

Import \code{Papers.pspace\_quantum\_prediction.HalfBitMain}. All names on this page are under \code{LateParity.Physical.Cut.Nested} in the paper namespace.

\point{The comparison on the first page}
The definition \code{atRate} uses recovery error $1-r$. The theorem \code{through\_three\_quarters} gives the first two cases with no hypotheses. In \code{above\_three\_quarters} the argument \code{constantGap} is the statistical distance result specified in Section~\ref{sec:select}. Both statements give the unrestricted and the one-or-two versions.

\point{Theorem~\ref{thm:oneextra}}
Use \code{oneMoreBit}. It takes the original encoding, a finite list on every member and soundness on every nonmember. Its replacement precedes the input and the list length. Unfold \code{Choices.pairs} and then \code{Choices.Shared}. There is a \emph{single} pair of functions on questions, before the universal quantifier on the list index.

\point{The random tape}
In \code{Choices.reweight} the mass at a question factors into a weight and the mass for one fixed flag. The field \code{Shared.posterior} states equality of the two conditional laws by cross multiplication. This formulation puts no restriction on a conditional probability given a null event. Use \code{Shared.guess} and \code{Shared.reply} for the two optimal rules. For a loss on any finite action set \code{Shared.hidden} chooses one rule before the prior over indices and the competing rules. It compares their expected losses.

\point{Counting the intervals}
In \code{Choices} use \code{earned} for \eqref{eq:bothbranches} and \code{offer\_intervals} for the family. The result for a cover of size $m$ is \code{exact\_count}. For \eqref{eq:loglist} use \code{logarithmic}. The sharper bound before rounding up to $2m$ is \code{simultaneous}. In the parent namespace the example is \code{five} and the class table is \code{lists}. For a single entry use \code{Choices.one\_entry}.

\pagepart
\subsection{Distribution lists and advance information}\label{sec:choiceguide}

Import \code{Papers.pspace\_quantum\_prediction.HalfBitMain}. The results below are in \code{LateParity.Physical.Cut.Nested} under the paper namespace.

\point{Theorem~\ref{thm:menuprice}}
Use \code{price} for \eqref{eq:price}. The statement fixes a game and concludes with one proof against every deterministic reply. In \code{Choices.serves}, the list precedes the quantifier on $d$. In \code{Choices.overlap}, two grid points select the same index. Use \code{Line.identity} to read the resulting lower bound as a public score. Section~\ref{sec:commoncheck} gives the sharper converse used here. The earlier bound using equally spaced intervals is \code{Choices.public\_lower}.

\point{Theorem~\ref{thm:distributionlists}}
Use \code{Choices.classes}. In \code{Choices.efficient} the middle row is \code{Line.observable}. The equality with public scores follows by applying \code{Line.identity} at each input. Polynomial bounds in the code are polynomial-time unary functions. Any fixed integer polynomial upper bound on length can be used by repeating entries. In \code{Choices.many} I use $2^{k+2}$ slots, padding the list when necessary. The theorem \code{Choices.collapse} takes the distance protocol, class inclusions and completeness statement described in Section~\ref{sec:counttower} as hypotheses.

\point{Theorem~\ref{thm:commit}}
Use \code{Commit.four}. The two inputs are the constant-gap statistical distance result and the containment in \eqref{eq:publicchain}. The two suprema in \eqref{eq:corner} are \code{Commit.Corner}. See \code{Commit.box} for the equivalence. The last assertion uses \code{Commit.after}. For the two-pair experiment use \code{targetBit}. The existence of one verifier for the two rows is unconditional.

\point{Theorem~\ref{thm:revealpass}}
Use \code{Reveal.simultaneous}. The definition \code{Reveal.coupled} binds the distribution before the recovery and acceptance requirements. The two properties on each question come from \code{Reveal.fair} and \code{Reveal.recover}.

\pagepart
\subsection{Following the recovery threshold}\label{sec:nestedguide}

Work in \code{LateParity.Physical.Cut}. In \code{Duplex.Recovery.languages} the last argument is the permitted \emph{error} $1-r$. The last argument of \code{Nested.Line.answer} is the recovery probability $r$. The comparison between the prover's two requirements uses the same distribution in both.

\point{The three cases}
In \code{Duplex.Recovery}, \code{upper} gives \eqref{eq:recover} and \code{Quarter.half} gives $B_j$. The finite mixture is \code{Quarter.mix}. Its exact acceptance is \code{Quarter.row} and its recovery error is \code{Quarter.risk}. The lower bound on the distance from one third is used in \code{Quarter.surplus}. See \code{Quarter.exact\_test} for the first reduction, which retains a polynomial-space hypothesis.

In \code{Nested.Profile} use \code{rates}, \code{uniform}, \code{below} and \code{above} for the two open intervals. The high side uses the explicit premise \code{Disclose.constantGap} of Section~\ref{sec:select}. The exact middle theorem \code{Nested.three\_quarters} has no such premise.

\point{All completeness targets}
In \code{Nested.Line}, \code{classification} is Theorem~\ref{thm:turn}. Use \code{row} and \code{risk} for the calculation in \eqref{eq:line}, \code{preserve} for the conditional proof distribution, \code{uniform} for the polynomial-time implementation and \code{sound} for the opponent's common strategy. Theorems \code{many} and \code{strictly} quantify over the targets after choosing the verifier. Use \code{center} for the equality case alone.

\point{Counting}
In \code{Nested}, \code{Poll.language} is \eqref{eq:nested}. The class name is the cited normal form \cite{kw}. Start with \code{bias\_prob} and \code{upper} for the reply selection. For the converse use \code{core\_rate}, \code{best}, \code{Pack.encode} and \code{convert\_cut}. The two reductions meet in \code{double\_majority}. The theorem \code{nested\_space} provides the space procedure, so \code{disclosure} compares the game directly with public tests exact at a third.

\pagepart
\subsection{The size of the improvement}\label{sec:countguide}

Continue in \code{Cut.Nested}. In \code{Profile.Pair}, \code{fairOrKnown} replaces the sampled proof by a fair choice between two functions of the question without changing the expectation of any test of question and proof. Equal outputs give one possible proof. Use \code{classification} and \code{no\_loss} at completeness $7/12$.

In \code{Profile.Tiny} use \code{credit} for the public advantage. Theorems \code{larger\_win}, \code{better} and \code{keep} and the encoding \code{install} implement the extra disclosure. In \code{pointwise} the quantifier is over inputs. Recovery is still averaged over questions.

\point{The inverse-polynomial margin}
In \code{Rate}, \code{gain} uses the reciprocal of a polynomial-time unary function plus four in the denominator. \code{distance} gives the two samplers. \code{reduce} composes the verifier with a many-one reduction. See \code{twice} for the second-level complete problem and \code{single} for the version with a leading existential block.

In \code{Line}, \code{joint} gives the lower cuts of $a(\mu)+R-1$ optimized over proof distributions. Use \code{identity} for \eqref{eq:jointscore}, \code{bound} for the sampler reduction and \code{collapse} for \eqref{eq:noticeable} with the two quantities allowed to vary jointly.

\point{The induction}
In \code{Counting}, \code{Machine} chooses each query using the previous replies. \code{Access} allows a finite composition of these deterministic programs. The number of levels of composition is fixed in the program. \code{Round} takes a strict majority over tapes. \code{rank\_three} puts the nested test in level three, \code{stable} proves the induction and \code{characterize} proves the fixed-improvement equivalence.

\point{External hypotheses}
The declarations take the indicated inclusions from statistical difference \cite{hl,bdrv,bm}, $\AM\subseteq\PH$, Toda's containment \cite{toda} and the indicated completeness facts \cite{toran,survey,kw} as applicable. In particular each of \code{Rate.twice} and \code{Line.collapse} takes a complete language as an argument. The instantiation with MajMajSAT uses its published completeness.

\pagepart
\subsection{Checking the two independent tests}\label{sec:scheduleguide}

Work in \code{Cut.Nested.Schedule}. Theorem \code{factor} proves \eqref{eq:factor} at fixed parameters. The constant-gap hypothesis appears when the required public score exceeds one third. In \code{separate} the requirements can vary on every input below or on the line and completeness stays a constant above one third. In this range the proof uses no statistical difference hypothesis.

\point{Theorem~\ref{thm:uniformtwo}}
Use \code{uniform}. The second test in its conclusion uses \code{Line.joint}. The equivalence \code{Line.identity} gives the public formulation. The replacement is existentially quantified before the input and both targets. The programs that combine two verifiers are in \code{compile}. Theorems \code{left} and \code{right} add the unused fields and preserve the error bound. The theorem \code{both} combines the reply strategies.

\point{Corollary~\ref{thm:twocovers}}
In \code{classify}, \code{family} describes the verifier and \code{condition} the two covers and polynomial-space test. The indices of the covers are polynomial-time unary functions. In \code{necessary} use \code{Resolution.arbitrary} for the first cover and \code{outside} for the second. In \code{sufficient} use \code{high} for the first choice, \code{Line.many} for the second and \code{standard} for the third. The bound on the third choice uses \code{floorRate}.

\pagepart
\subsection{Two explanations for one question}\label{sec:duplexguide}

Within \code{LateParity.Physical.Cut.Duplex}, start with \code{games}. On a member this definition requires the joint verifier to have a winning law generated by a finite uniform seed and fair on pairs. The seed need not map injectively to proofs. The quantum condition is the lower bound on the prediction score of the same verifier.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Lean declaration\\
\midrule
One strategy on all public tapes & \code{choose}, \code{paths}\\
Exchanging the original and new moves & \code{twice}, \code{coupled}\\
Recovering the entire submission & \code{matched}, \code{Matched.names}\\
Repeating with the same orientation & \code{Matched.parallel}\\
Recovering the original test & \code{forget}, \code{losing}\\
Uniform verifier from a machine & \code{from\_space}\\
Conditional probabilities & \code{Matched.average}, \code{posterior}\\
Winning law after the check & \code{guarantee}\\
Writing the question & \code{agrees}, \code{encoding}\\
Both scores on one verifier & \code{make}\\
Table~\ref{tab:public}, second row & \code{two\_proofs}, \code{no\_loss}\\
Two special cases & \code{polynomial\_space}, \code{endpoint}\\
\bottomrule
\end{tabular}
\end{center}

For Section~\ref{sec:recover} append \code{Recovery} to the prefix. The parameter $d$ of \code{languages} bounds the probability of a wrong reconstruction. Use $d=1-r$. The declarations \code{upper} and \code{unique} give \eqref{eq:recover} and exact disclosure. The biased construction is in \code{posterior}, \code{make} and \code{sharp}. The posterior in \code{strict} is specified by a weighted identity for every real test of the question and the proof.

For the fixed advantage use \code{fixed\_improvement}. The class formula \code{all\_games} uses the constant-gap statistical difference result and the counting inclusion of \eqref{eq:publicchain} as premises. The implication \code{shift} also takes the indicated hierarchy inclusions.

\pagepart
\subsection{Showing the proof to the opponent}\label{sec:discloseguide}

These declarations are in \code{LateParity.Physical.Cut.Disclose}. The definition \code{hold} fixes the proof before either score is evaluated. The definitions \code{announced}, \code{gates} and \code{together} require, respectively, the classical score, the quantum score and both scores with the same witness.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Deterministic choice on members & \code{pure}\\
The two inequalities in \eqref{eq:publicsd} & \code{variation}, \code{proximity}\\
Polynomial samplers for the proof & \code{messages\_ok}, \code{distance}\\
Two witnesses, one question & \code{Source.compile}, \code{realize}\\
The endpoint with a majority witness & \code{edge}, \code{standard}\\
The prediction experiment at fixed proof & \code{Gate.high}, \code{Gate.low}\\
One comparison verifier for every proof & \code{Gate.compile}, \code{Gate.reduce}\\
Public row of Table~\ref{tab:public} & \code{classify}, \code{Gate.classify}\\
When disclosure preserves the class & \code{inclusion\_iff}\\
Consequences of disclosure & \code{collapse}, \code{below\_collapse}\\
Disclosure to a quantum predictor & \code{quantum\_collapse}\\
\bottomrule
\end{tabular}
\end{center}

\point{Which mathematical results enter as premises?}
The definition \code{selected} expresses the existential distance test with the indicated tolerances. The definition \code{projection} uses polarized samplers and a guess with small error conditional on either bit. The two descriptions agree at the standard parameters by \cite{sv}. The implication used by \code{standard} is \code{polarize}. For general constant gaps \code{constantGap} uses \cite[Theorem~4.5]{hl} followed by \cite{sv}.

The counting containment passed to \code{classify} and \code{Gate.classify} is \eqref{eq:publicchain}. In the collapse statements the symbols for Arthur--Merlin and the polynomial hierarchy are parameters. I supply the inclusions from \cite{sv,bm,toda} in the paper. At the standard bounds \code{inclusion\_iff} uses only the polarization premise.

\pagepart
\subsection{One classical address}\label{sec:oneguide}

Use \code{LateParity.Physical.Duplicate.Spot.Compact.Single}. The main theorem is \code{Pair.optimal}. It includes the bit counts, the common address bound for the question and both verdicts, the honest strategy, the conditional law of the proof, its mutual information with the question and soundness against every submission. Use \code{necessary} to rule out zero lookups.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Lean declaration\\
\midrule
Uniform columns and both tails & \code{regular\_book}\\
Probability of a correct claim & \code{tilt}\\
Equation~\eqref{eq:onemargin} and the mean & \code{strict}, \code{exact\_mean}\\
Reading the opposite list & \code{audit}, \code{test}\\
Bounds for a fixed submission & \code{upper}, \code{ceiling}\\
Probability of guessing one & \code{right}, \code{right\_range}\\
Average error on equal inputs & \code{dense}, \code{ordinary}\\
Both soundness estimates & \code{dense\_cap}, \code{ordinary\_cap}\\
The same rule against all proofs & \code{against}, \code{sound}\\
Two candidates before handling ties & \code{one\_lookup}\\
Encoding a repeat & \code{Pair.encode}, \code{Pair.repeated}\\
Payoff with repeats encoded & \code{Pair.row}\\
Conditional law & \code{Pair.fair}, \code{Pair.after\_question}\\
Information and decoding error & \code{Pair.one\_bit}, \code{Pair.guessing}\\
\bottomrule
\end{tabular}
\end{center}

For \code{Pair.fair}, apply the test identity to the indicator of a question and a proof. The two displayed candidates are distinct at every honest draw and one is the actual proof. This also gives the definition used for polynomial-time games in Section~\ref{sec:duplexguide}.

\pagepart
\subsection{The information in the question}\label{sec:infoguide}

Use \code{LateParity.Physical.Cut.Disclose.Leakage}. Logarithms in the formal development are natural. To state a bound in bits multiply the bound by $\ln 2$.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Lean declaration\\
\midrule
The quantity being bounded & \code{learned}, \code{information}\\
Equation~\eqref{eq:heavymass} & \code{tail}\\
Empirical averages & \code{dispersion}, \code{spread}\\
Deviation on light pairs & \code{mean\_error}, \code{list}\\
All reply rules at once & \code{uniform}, \code{sample\_list}\\
List length and loss & \code{size\_bound}\\
Public verifier & \code{relax}\\
Theorem~\ref{thm:info} & \code{standard}, \code{unchanged}\\
Hierarchy consequence & \code{consequence}, \code{alternative}\\
\bottomrule
\end{tabular}
\end{center}

The definition \code{logarithmic} takes the bound in the form $\ln K(w)$ with $K(w)\ge2$ computable in unary in polynomial time. A polynomial upper bound suffices. At $2/3$ the proof in \code{standard} spends $1/24$ in completeness and uses the original verifier for the counting inclusion. See also \code{Disclose.Seed.unchanged} for polynomial support.

For the finite lookup bounds use \code{LateParity.Physical.Duplicate.Pin}. The declarations \code{remove} and \code{identified} turn a good estimate of the entire proof into a public choice. The public lower bound with loss is \code{robust}. Announcing a list gives \code{seeded\_slack}. The proof of Theorem~\ref{thm:dilemma} uses \code{compress\_or\_fix} before choosing the disjoint input in \code{tradeoff}. The quantifier over winning laws comes after that choice.

\pagepart
\subsection{The one-bit proof and the private message}\label{sec:newguide}

Both groups are under \code{LateParity.Physical}. The first is in \code{Cut.OneBit} and the second in \code{Duplicate.Spot}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
A maximizing one-bit prover & \code{proofClass}\\
Reverse the verdict and language & \code{reversal}, \code{standard}\\
The statistical distance inequalities & \code{variation\_iff}, \code{below\_iff}\\
Sampling from a polynomial program & \code{reduce}\\
Complement the majority test & \code{complement\_majority}\\
The two directions in Theorem~\ref{thm:standardproof} & \code{necessary}, \code{sufficient}\\
Statistical difference polarization & \code{polarization} (premise)\\
Theorem~\ref{thm:standardproof} & \code{endpoint}\\
\midrule
Seventeen checks with a uniform block & \code{price}, \code{accepted}\\
A failed check & \code{verified\_row}, \code{verified\_pay}\\
Prediction estimate & \code{sound}\\
Uniform block estimate & \code{tail\_weight}, \code{uniform\_error}\\
Two lists with the same labels & \code{limited}, \code{no\_side}\\
\bottomrule
\end{tabular}
\end{center}

In the first group \code{statisticalClass} uses samplers far on members and close on nonmembers at arbitrary polynomial precision. The output of \code{necessary} is the fixed-distance promise and a majority test. The input of \code{sufficient} is the polarized promise and a majority test. The implication between the two sampler conditions is the polarization result in \cite{sv}. This proof of the standard case uses no general laconic-prover upper bound.

The second group proves the component estimates using a uniform block. In \code{separation} the verifier makes seventeen checks and two additional lookups. Section~\ref{sec:pinguide} gives the proofs for the shorter procedure in Theorem~\ref{thm:spot}. The proof without a private message is in \code{Duplicate.at\_target} and \code{Duplicate.log\_cost}.

For the successive roundings in Section~\ref{sec:sizes} see \code{Cut.GridBits.rounding\_values} and \code{Cut.GridBits.consecutive}.

\pagepart
\subsection{Private random bits}\label{sec:pinguide}

Use the prefix \code{LateParity.Physical.Duplicate}. The first group is in \code{Pin}. The second group is in \code{Spot}, with the rows after the seed length in \code{Spot.Compact.Split}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Lean declaration\\
\midrule
A frequent public proof & \code{popular}\\
Fixing entries & \code{increment}, \code{stable}\\
Partition by the adaptive transcript & \code{same}, \code{local\_test}\\
Equation~\eqref{eq:pinclose} & \code{left}, \code{right}, \code{averaged}\\
Equation~\eqref{eq:pinescape} & \code{extend}, \code{escape}, \code{estimate}\\
Equation~\eqref{eq:pinloss} & \code{rotate}, \code{cylinder}, \code{loss}\\
Equation~\eqref{eq:pinupper} & \code{upper}, \code{ceiling}\\
Preserving two computations & \code{preserve}, \code{keep\_rule}\\
Equation~\eqref{eq:pinlower} & \code{charge}, \code{gap}\\
Equation~\eqref{eq:publiccost} & \code{conflict}, \code{public\_bound}\\
Public proof in bits & \code{announced}, \code{public\_bits}\\
Move the seed to the verifier & \code{reveal\_row}, \code{reveal\_no}\\
Equation~\eqref{eq:seedbits} & \code{seeded}, \code{private\_bits}\\
\midrule
One table for every set & \code{sequence}, \code{best\_table}, \code{book\_le}\\
Number of private bits & \code{seed\_length}\\
Nonadaptive lookup cost & \code{cost}\\
Equation~\eqref{eq:checkprob} & \code{survival\_rate}\\
Disjoint lists and equal lists & \code{complete}, \code{two}, \code{both\_scores}\\
The two constructions & \code{two\_lookups}\\
\bottomrule
\end{tabular}
\end{center}

In \code{Pin.seed} the uniform seed is an index into a list of messages. I quantify over every reply rule. The lower bound treats the number of possible messages and the size of the seed space separately. The probability law on a dishonest proof is unrestricted. The prediction statement in \code{Duplicate.both} uses the error ratio on the same verifier.

\pagepart
\subsection{The four rows and the choice of verifier}\label{sec:assemblyguide}

The following declarations belong to \code{LateParity.Physical.Cut}. I give the rest of each name below. The statements use \code{Paired.held} for three class equalities. One asks for both scores on one verifier. The others use one score at a time.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Table~\ref{tab:grid} and Theorem~\ref{thm:grid} & \code{GridBits.four\_places}\\
All finite relaxations and exact bounds & \code{Levels.four}\\
Row A & \code{Levels.first}\\
Row B & \code{Levels.between\_two}\\
Row C & \code{Levels.upward}\\
Row D & \code{Levels.lowest}\\
Rounding error & \code{GridBits.estimates}\\
Finite ranges, common gap & \code{GridBits.four\_grid}\\
One unchanged verifier & \code{GridBits.constant\_program}\\
Order of choice & \code{GridBits.quantifiers}, \code{GridBits.swap}\\
The $\NP=\PS$ equivalence & \code{GridBits.nonuniform}\\
\midrule
Theorem~\ref{thm:assemble} & \code{Assembly.universal}\\
The two promised sets & \code{Assembly.grid}, \code{Assembly.attainable}\\
Extracting a test & \code{Assembly.local\_test}\\
The shift construction & \code{Assembly.boost}\\
Testing a fixed proof & \code{Assembly.detect}\\
The conditional mixture & \code{Assembly.capped\_chance}\\
Handling a tie & \code{Assembly.cap\_any}\\
Arbitrary ranges & \code{Levels.characterize}, \code{Levels.unchanged}\\
\bottomrule
\end{tabular}
\end{center}

In \code{GridBits.story}, \code{result} includes both the exact difference of one third and the conclusion for every separated finite relaxation. In \code{Levels.characterize} a different program is allowed for each relaxation. The declarations \code{GridBits.quantifiers} and \code{GridBits.swap} state the comparison explicitly for simultaneous recognition. In row C, \code{Rounding.exact\_quota} identifies the integer cutoff and \code{Rounding.amplify} proves the error bound at a fixed proof.

I use the identification of existential majority with $\npp$ from \cite{lgm,fr}. The four rows use a private proof throughout and do not require the one-bit upper bound used for the game without a proof.

\pagepart
\subsection{A verifier for arbitrary bounds}\label{sec:universalguide}

The declarations in this table are in \code{LateParity.Physical.Cut.Thresholds} unless I name another namespace. In the first column I use $P$ for the test probability, including the maximum over private strings when present.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{thm:allbounds} & \code{characterization}\\
Assumption \eqref{eq:allbounds} & \code{Bounds}\\
With a proof & \code{proofRoute}, \code{Plain.room}\\
Without a proof & \code{coinRoute}, \code{exactly}, \code{permitted}\\
Single polynomial & \code{literal}\\
\midrule
Two possible ways to pass & \code{alternatives}\\
$P>0$ with a proof & \code{corrected\_pos}, \code{supported}\\
Extracting the test & \code{extract\_proof}, \code{proof\_eq}\\
Obtaining the game & \code{Plain.from\_room}\\
$P>0$ without a proof & \code{coin\_support}\\
Amount left for nonmembers & \code{price}, \code{coin\_slack}\\
The two samplers & \code{cover\_read}, \code{extract\_test}\\
\midrule
Parity encoding & \code{many}, \code{polar\_cover}\\
Product of samplers & \code{parallel}, \code{parallel\_ok}\\
Member variation & \code{parallel\_close}\\
Decoding on nonmembers & \code{parallel\_far}, \code{parallel\_apart}\\
Repeating on failure & \code{more}, \code{retry\_yes}, \code{retry\_no}\\
One verifier & \code{construct}, \code{all\_bounds}\\
\bottomrule
\end{tabular}
\end{center}

In the proof-free row the predicate \code{polarized} supplies the two samplers for statistical zero knowledge. These are different from the samplers in \code{exactly}. The implication from a one-bit interactive proof to polarized samplers is a premise, \code{Unassisted.laconic}. I use the results of Hu and Liu \cite{hl} and Sahai and Vadhan \cite{sv} for this implication. The proof with a private string, \code{proof\_eq}, is independent of it.

For the fixed bounds in Section~\ref{sec:rational} use the namespace \code{RationalTest}. The theorem \code{every\_fixed} uses approximability only when $s=2c-1>0$. The specialization \code{rational\_ceiling} uses \code{rational}, \code{program}, \code{exact\_rate} and \code{estimate}.

\pagepart
\subsection{The precision result}\label{sec:precisionguide}

Use \code{LateParity.Physical.Cut.Precision} unless another namespace is specified. The conclusion \code{Paired.both} requires the claimed class with each score and with both scores together, separately for each rule about the proof. The premise \code{Unassisted.laconic} is described in Section~\ref{sec:pairguide}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Table~\ref{tab:move} & \code{third\_operating\_points}\\
Equation \eqref{eq:excess} & \code{standard\_gap}, \code{standard\_distance}\\
No exact fair tosses & \code{standard\_unsampled}\\
Theorem~\ref{thm:motion}, constant & \code{thirds}, \code{fixed\_above}\\
Polynomial exponent & \code{bracket\_third}, \code{standard\_coarse}\\
Larger exponent & \code{standard\_near}, \code{standard\_pair}\\
Corollary~\ref{cor:recenter} & \code{recenter}, \code{standard\_shift}\\
\midrule
Theorem~\ref{thm:wordlaw} & \code{approx\_criterion}, \code{written\_eq}\\
Approximate reference & \code{approximable}, \code{interiorAt}, \code{third\_test}\\
Equations \eqref{eq:miss}, \eqref{eq:false} & \code{allowance}, \code{written}, \code{fits}\\
Equation \eqref{eq:inward} & \code{approx\_inward}, \code{approx\_near}\\
Two records without proof & \code{NoProof.win\_gap}\\
Equation \eqref{eq:roundup} & \code{sampled\_above}, \code{approx\_read}\\
Counting language & \code{approx\_proof}, \code{approx\_coin}\\
Equation \eqref{eq:smallvote} & \code{adjusted\_prob}, \code{gain\_bound}\\
Equation \eqref{eq:roomfront} & \code{approx\_write}, \code{approx\_patch}\\
\midrule
Corollary~\ref{cor:agreement} & \code{agreement\_thirds}, \code{select\_thirds}\\
Corollary~\ref{cor:pin} & \code{selected}, \code{selected\_near}, \code{agree\_on}\\
Section~\ref{sec:fixedfull} & \code{strict\_example}, \code{parallel}, \code{close}\\
Fixed ceilings & \code{approx\_four}, \code{two\_thirds}\\
\bottomrule
\end{tabular}
\end{center}

In \code{fits} the exponent $d(w)$ is computable in polynomial time in unary. In \code{written} it is a polynomial in the input length. The proof of \code{written\_eq} gives both conversions. I use \code{Resolution.dominates} to express eventual domination of all such exponents. For a reference I can sample exactly the shorter proof is \code{criterion}.

\pagepart
\subsection{The fixed ceilings and the two rows}\label{sec:pairguide}

Use the prefix \code{LateParity.Physical.Cut}. The definition \code{Paired.both} requires both rows. Each row asserts equality of three sets of languages. Two are obtained by choosing the score. The third requires one encoding which meets both sets of bounds.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Every column of Table~\ref{tab:fixed} & \code{Paired.nine\_sixteenths}\\
Exactly $1/8$ & \code{Paired.example\_at}\\
Exactly $1/8+2^{-n-3}$ & \code{Paired.example\_above}\\
All sampled constants & \code{Paired.four}\\
Positive slack, variable on inputs & \code{Paired.above}\\
All three rows of Table~\ref{tab:orderlaw} & \code{Paired.orders}\\
Theorem~\ref{thm:pairform} & \code{Paired.normal}\\
\midrule
No proof, coinciding questions & \code{NoProof.collision\_iff}\\
Cost of finding one pair & \code{NoProof.collision\_weight}\\
Equation~\eqref{eq:coinproof} & \code{NoProof.variation}, \code{NoProof.valueRef}\\
Theorem~\ref{thm:coinproof} & \code{NoProof.win}, \code{NoProof.lose}\\
Two samplers and a coin test & \code{NoProof.buffer}\\
Strict and weak bounds & \code{NoProof.disjoint}\\
Coin test at equality & \code{NoProof.tie}\\
\midrule
Both rows at gap one half & \code{NoProof.comparison}\\
Fixed zero soundness & \code{Paired.zero}\\
Fixed positive soundness below $r$ & \code{Paired.below}\\
\bottomrule
\end{tabular}
\end{center}

The argument \code{Unassisted.laconic} in these statements is the implication from a constant-gap game with an empty first message to polarized samplers. It uses the one-bit prover theorem of Hu and Liu \cite{hl}, complementation and polarization \cite{sv}. The Lean code takes this implication as a premise. The construction going the other way accepts the samplers as input. The upper bounds for the row with a proof use a polynomial-space computation and do not require this premise.

For example, \code{Paired.example\_above} uses a separator at $9/16$ and $1/4$. The lower bound calls \code{Paired.above} with the polynomial $n+3$. Its proof uses a reference of probability $1/8$ in both rows.

\pagepart
\subsection{The endpoints and the one-bit proof}\label{sec:edgeguide}

Use the prefix \code{LateParity.Physical.Cut.Endpoint} for the declarations without a namespace below. The entry \code{oneSided} is the sampler condition of \eqref{eq:onesided}, with any fixed bound strictly between zero and one. It places the disjointness condition on nonmembers.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Closed interval $-1/3\le z\le1/3$ & \code{closed}\\
Completeness one, positive ceiling & \code{Precision.perfect\_member}\\
Both errors zero & \code{exact\_pair}, \code{exact\_decision}\\
Zero soundness, $c>1/2$, $c<1$ & \code{Paired.zero}\\
Zero soundness, $0<c<1/2$ & \code{perfect\_nonmember}\\
Exactly $c=1/2$, $s=0$ & \code{half}\\
\midrule
Encoding the message & \code{messages\_ok}, \code{tagged\_injective}\\
From a verifier to two samplers & \code{positive\_case}, \code{negative\_case}, \code{read}\\
Disjointness & \code{apart\_iff}, \code{apart\_map}\\
Changing the variation bound & \code{mult}, \code{amplify}\\
A variable number of shares & \code{blocks\_near}, \code{blocks\_apart}\\
Running time & \code{repeatPair}, \code{repeat\_ok}\\
The collision event & \code{collision\_yes}, \code{collision\_zero}\\
Strict gain above $1/2$ & \code{raise}, \code{beyond}\\
\midrule
Complements of perfect proofs & \code{complement\_eq}, \code{third\_left}\\
Upper bounds & \code{inside\_np}, \code{inside\_szk}\\
\bottomrule
\end{tabular}
\end{center}

The predicate \code{apart} asks for a decoder correct on every tape. The predicate \code{near} quantifies over all tests with values in $[0,1]$. The proof of \code{mult} bounds the difference of the two expectations directly. It only needs the upper bound on the variation of the new pair.

For Corollary~\ref{cor:reverse} I reverse acceptance on the complement. In the namespace \code{Precision} use \code{approx\_four} at equality and \code{fixed\_above} for $S>C/2$. For $S<C/2$ use \code{Paired.below}. Section~\ref{sec:pairguide} explains the premises on statistical zero knowledge.

\pagepart
\subsection{Eliminating the opponent}\label{sec:plainguide}

For the column with a proof use the prefix \code{LateParity.Physical.Cut.Plain}. The definition \code{same} asks for the same language class under each score, both scores and the mixed requirement taking the quantum lower bound and classical upper bound. The individual values of the scores can differ.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Table~\ref{tab:orderlaw}, first row & \code{eliminate}\\
A single sampled endpoint & \code{member}, \code{nonmember}\\
Table~\ref{tab:orderlaw}, second row & \code{Cut.Iso.exact\_midpoint}\\
Table~\ref{tab:orderlaw}, third row up to $1/3$ & \code{above}, \code{afford}, \code{direct}\\
Common domain of the three rows & \code{order}\\
\midrule
Positive pass probability & \code{possible}, \code{positive}\\
Comparison with a reference & \code{splitAt}, \code{split\_count}\\
Majority in \eqref{eq:away} & \code{vote}, \code{vote\_prob}\\
New verifier from this majority & \code{reconstruct}\\
Shifting the reference & \code{tilt\_down}, \code{tilt\_up}\\
One weak and one strict inequality & \code{edge\_upper}, \code{member\_lower}, \code{nonmember\_lower}\\
\midrule
Theorem~\ref{thm:plain} & \code{criterion}, \code{normal}\\
Equation \eqref{eq:plain} & \code{margin}, \code{plain\_upper}, \code{plain\_lower}\\
Equation \eqref{eq:plainstrict} & \code{oneTest}, \code{read}, \code{write}\\
Unrestricted half-gap statement & \code{half\_all}, \code{lift\_zero}\\
Identically zero reference & \code{zero\_program}\\
\bottomrule
\end{tabular}
\end{center}

To read \code{criterion}, set $t=(1+r)/2$. The first line of \code{margin} uses $2t-1$. The theorem \code{eliminate} requires a polynomial-time sampling procedure for $r$ or for $s$. It takes no description of the other real-valued function. The proof uses one fixed set of fair-coin programs across all input lengths.

The theorem \code{half\_all} covers the mixed requirement as well. The set \code{allCoins} allows the probability of the reference event to be zero. The class \code{anyPower} uses a polynomial in the input length.

\pagepart
\subsection{The twelve classifications in Table~\ref{tab:scale}}\label{sec:scaleguide}

Start with \code{LateParity.Physical.Cut.Scale.six} for either score. For a single verifier that meets both requirements use \code{six\_joint}. The rest of the names on this page are relative to \code{Cut.Scale} except where indicated.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement or definition & Lean name\\
\midrule
Individual cell, row, full theorem & \code{cell}, \code{row}, \code{table}\\
Distribution of the reference bit & \code{Cut.Iso.Reference}\\
Restrictions on $r$ & \code{sampled}, \code{lengthScale}, \code{eighth}\\
Half gap, smallest gap & \code{constant\_gap}, \code{width}\\
Columns $0$, $r$ and $2r$ & \code{column}\\
Two replies on one tape & \code{extract}\\
Transcript construction & \code{construct}\\
Sufficiency of \eqref{eq:sparegap} & \code{tight}\\
\midrule
$\MA$ & \code{fixed\_upper}, \code{fixed\_lower}, \code{fixed\_exact}\\
Independent trials of the same proof & \code{everyTrial}, \code{all\_prob}\\
Guessing the proof & \code{guess}, \code{average\_bound}, \code{average\_max}\\
Equations \eqref{eq:guessproof} and \eqref{eq:guessed} & \code{newScale}, \code{remove}\\
Padding to a length polynomial & \code{pad}\\
$\SBP$ & \code{small\_upper}, \code{small\_lower}, \code{half\_exact}\\
\midrule
Postselection and its denominator & \code{Post.decides}, \code{Post.conditional}\\
Flag probability, joint success & \code{event\_eq}, \code{hit\_eq}\\
$\PostBPP$ & \code{post\_upper}, \code{post\_lower}, \code{post\_exact}\\
\bottomrule
\end{tabular}
\end{center}

For $\SBP$ I used the two acceptance bounds of \cite[Definition~2]{kretschmer}. In \code{toss} the test has no proof. The notation \code{part s k} stands for $2^{-k}s$. For $\PostBPP$ I used the two outputs in \cite[Definition~3]{bjs}. The proof works with the joint and marginal probabilities before dividing. The flag probability is positive on every word.

The names \code{Cut.space} and \code{Cut.boundary} stand for polynomial space and existential majority respectively. I use \cite{lgm,fr} for the usual identification of existential majority with $\npp$.

\pagepart
\subsection{Pointwise changes of verifier}\label{sec:priceguide}
Use the namespace \code{LateParity.Physical.Cut} below. In \code{Iso.three} choose the Boolean parameter once for all three rows of Table~\ref{tab:price}. The definitions \code{Margin.additiveAt} and \code{Iso.replaceAt} quantify over the old verifier before the new one. The new verifier is one encoded family for all inputs.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{thm:square} & \code{Price.four}, \code{Price.four\_both}\\
One chosen nonmember & \code{Price.one\_exception}\\
The right column & \code{Price.uniform\_eq}, \code{Price.common\_eq}\\
Corollary~\ref{cor:exchange} & \code{Price.exchange}\\
\midrule
Theorem~\ref{thm:price}, either score & \code{Iso.three}\\
First two rows together & \code{Margin.threshold\_theorem}\\
Third row including zero preservation & \code{Iso.all\_original}\\
Starting verifiers & \code{Margin.constants\_one}\\
Corollary~\ref{cor:price} & \code{Margin.save\_any}, \code{Margin.perfect\_cost}\\
\midrule
Cost of the transcript & \code{Canonical.absolute\_band}\\
Preserving zeros & \code{Margin.guard\_same}, \code{Margin.guard\_band}\\
Full allowance & \code{Margin.allowance\_large}\\
Smaller allowance & \code{Margin.allowance\_small}\\
Shifted tapes & \code{ShiftProof.cover}, \code{ShiftProof.small}\\
One acceptance test & \code{ShiftProof.unpack}, \code{ShiftProof.limited}\\
Perfect completeness & \code{ShiftProof.perfect}\\
\midrule
Opposite replies & \code{Margin.gain}\\
Spacing of proof scores & \code{Margin.floor\_gap}\\
No conflict at the maximum & \code{Margin.gap}\\
Corrected probability & \code{Margin.value\_eq}\\
Bounds on its maximum & \code{Margin.lower\_level}, \code{Margin.upper\_level}\\
Theorem~\ref{thm:strict} & \code{Margin.advance}, \code{Margin.criterion}\\
\midrule
Reference comparison & \code{Iso.test\_prob}\\
Majority test & \code{Iso.upper}\\
Two reference tapes & \code{Iso.bias\_prob}, \code{Iso.spacing}\\
Converse & \code{Iso.interpolate}, \code{Iso.lower}\\
Theorem~\ref{thm:threeway} & \code{Iso.exact\_midpoint}\\
Corollary~\ref{cor:anypair} & \code{Margin.identity}, \code{Margin.improved\_bounds}\\
\bottomrule
\end{tabular}
\end{center}

To check the coin count in Section~\ref{sec:buy}, start at \code{Margin.read\_draw} and use \code{Margin.draw\_chance} and \code{Margin.flag\_ok}. The bounds before compiling the test are \code{Margin.yes\_margin} and \code{Margin.no\_margin}. The same compiled test serves for both scores.

\par\begingroup\raggedright
For Table~\ref{tab:orders} see \code{Price.quantifiers}, \code{Price.coin\_count}, \code{Price.saving} and \code{Price.each\_fixed}. Theorem~\ref{thm:limits} is \code{Price.exact\_limit}. The finite change for faster growth is in \code{Price.tail\_price} with \code{Cut.Resolution.exponential}.
\par\endgroup


\pagepart
\subsection{Finite families and random draws}\label{sec:finiteguide}

I give the names relative to \code{LateParity.Physical.Cut.Price}. A starting verifier is in \code{starters}. The relation \code{answers} requires a single encoded program meeting the new member and nonmember guarantees on all words. Its Boolean argument chooses the score.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Theorem~\ref{thm:bandmain} & \code{Cut.Canonical.absolute\_band} outside \code{Price}\\
Check of one original verifier & \code{check\_one}\\
Common starting verifier & \code{pair}, \code{finite\_family}\\
Transfer of an answer & \code{restrict\_answer}\\
Finite sets of starting verifiers & \code{batch\_iff}\\
One entry works for all & \code{one\_of\_list}\\
Theorem~\ref{thm:family} and Table~\ref{tab:square} & \code{finite\_square}\\
\midrule
One counterexample for a finite set & \code{concurrent}\\
Supremum of failure probabilities & \code{worst}\\
Equation~\eqref{eq:chance} in lower-bound form & \code{succeeds\_iff}\\
Positive mass on a universal entry & \code{in\_support}\\
Theorem~\ref{thm:chance} at any fixed probability & \code{random\_square}\\
Section~\ref{sec:application} & \code{equivalences}, \code{one\_percent}\\
\bottomrule
\end{tabular}
\end{center}

The probability law in \code{succeeds\_iff} uses an index type and nonnegative real masses summing to one. Several indices may select the same program. The mass of a subset is the sum restricted to its indices. The proof of \code{worst} compares every finite subsum to the mass of the failures at a single starting verifier.

In \code{equivalences}, Lean compares \code{Cut.space} and \code{Cut.boundary}. I identify the latter class by the existential majority characterization \cite{lgm,fr}. Section~\ref{sec:application} then uses the published equalities for precise quantum verification \cite{preqma,preqcma}.

\pagepart
\subsection{The nine choices of bounds}\label{sec:axisguide}

The names in the table below are in \code{Cut.Conflict} within \code{LateParity.Physical}. I use \code{admits} for a class defined by one score. Its Boolean parameter selects the game or the quantum experiment. I use \code{jointly} for one verifier meeting the bounds in both experiments.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Table~\ref{tab:nine} for either score & \code{nine\_one}\\
Table~\ref{tab:nine} for both & \code{nine}\\
Corollary~\ref{cor:joint} & \code{combine\_iff}\\
Four moves and the zero alternative & \code{strengthen\_iff}, \code{even\_zero}\\
\midrule
Test in \eqref{eq:tworecords} & \code{clash}, \code{conflicts\_np}\\
Theorem~\ref{thm:positive} & \code{witness}, \code{vanish}\\
Perfect soundness & \code{zero}\\
Adding the second witness & \code{compiled}, \code{use\_guard}, \code{tighten}\\
Theorem~\ref{thm:twoends}, exact & \code{inside\_outside}, \code{either\_side}\\
Theorem~\ref{thm:twoends}, limits & \code{inside\_approx}, \code{two\_approaches}\\
\midrule
Condition \eqref{eq:tolerance} & \code{tolerance}, \code{upper\_cost}\\
Theorem~\ref{thm:tolerance} & \code{any\_soundness}, \code{any\_one}\\
Reducing the error to zero on $T$ & \code{separate}, \code{make\_perfect}\\
Any positive completeness & \code{close}\\
Theorem~\ref{thm:middle} & \code{forced\_ma}, \code{ma\_cost}, \code{middle}\\
\bottomrule
\end{tabular}
\end{center}

\point{Where the language classes enter}
The predicate \code{Check} describes a polynomial-time witness test of a prescribed length. In \code{represent} and \code{Check.in\_np} I go between these tests and PaperLib's definition of $\mathsf{NP}$. The class \code{Cut.boundary} uses one existential majority test. Its identification with $\npp$ uses \cite{lgm,fr}.

For the repeated $\MA$ test use \code{Cut.Vote.small\_error}. The theorem allows the required exponent to depend on the input. The proof uses one witness, one array of independent tapes and a polynomial-time count. In \code{Cut.Conflict} the proof of \code{middle} adds the witness for $B$ after the repetition.


\pagepart
\subsection{Agreement, selective amplification and twelve coins}\label{sec:upgradeguide}
\begingroup\raggedright

I give the locations for the main results under \code{LateParity.Physical}. The Lean statement for a lower bound on the quantum score quantifies over every achievable strategy. An upper bound allows any strictly larger error. In particular I use equality without assuming that some finite strategy attains an infimum.

\point{The new verifier}
In \code{Cut.Canonical} see \code{attained} for \eqref{eq:equal}, \code{private\_band} for the error interval on nonmembers and \code{synchronize} for the replacement from a given verifier. The conclusion quantifies over every old lower bound on either score. The submission maximizing the number of tapes with both replies accepted is selected in the proof of the bound. The verifier never computes that maximum.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Declaration within \code{Cut}\\
\midrule
Arbitrary specifications up to one & \code{Canonical.all\_targets}\\
No private proof & \code{Unassisted.allSolo}\\
One extra selector & \code{Canonical.max\_level}\\
Preserve all old member guarantees & \code{Canonical.improve\_iff}\\
Prescribe the set $S$ & \code{Canonical.selective}\\
One polynomial for every missed word & \code{Resolution.polynomial\_criterion}\\
Polynomially bounded precision & \code{Resolution.coarse\_all}, \code{coarse\_solo}\\
Two strictly subcritical targets & \code{Resolution.subcritical}\\
Drop the question at $t=1$ & \code{Canonical.perfect}, \code{perfect\_solo}\\
\bottomrule
\end{tabular}
\end{center}
The statements about $\SZK$ use the statistical characterization and inclusion from \cite{sv,hl}. The identification of perfect completeness with $\MA$ uses \cite{zf}.

\point{The counterexample}
In \code{Signal.Stability.Certificate} the lemmas \code{oddA}, \code{evenA} and \code{evenB} give the three matrix certificates by expansion into squares. See \code{origin} for the lower bound on $h_0$, \code{lower\_sum} for the arithmetic, \code{first} and \code{last} for the two orderings, and \code{mixed} for arbitrary randomized strategies. In \code{Cut.Ambiguity}, \code{gap} applies the bound to the tagged message. Use \code{machine} for the uniform implementation and \code{overlap} for the two scores. The theorem \code{every\_language} puts the choice of score inside the quantifier over words.
\par\endgroup
\pagepart
\subsection{Reading the proof at the second threshold}\label{sec:twoguide}
\begingroup\raggedright

For Theorem~\ref{thm:envelope} start in \code{Cut.Envelope}. The value of the experiment with $J$ is \code{phi}. Its value at $1/3$ is \code{pivot}. The upper bound applies to any verifier. The matching lower bound uses the specific verifier accepting zero on every tape. Passing from dyadic probabilities to $1/3$ uses \code{modulus}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Declaration within \code{Cut}\\
\midrule
Bound for a given game value & \code{Envelope.upper}\\
Constant question & \code{Envelope.best}, \code{Envelope.sharp}\\
Location of $\tau$ & \code{Envelope.bracket\_low}, \code{bracket\_high}\\
Cost of a randomized reply & \code{Envelope.per\_row\_cap}\\
Tapes force a strict gap & \code{Packing.tape}\\
Pass to and from the constraints & \code{Packing.feasible}, \code{Packing.extract}\\
Disjoint promises & \code{Packing.accept}, \code{Packing.reject}\\
Recognize the intermediate set & \code{Packing.partition}\\
Agreement for all $t(w)\ge\tau$ & \code{Packing.closed}\\
Exactly at $\tau$ & \code{Packing.endpoint}\\
Two nested languages & \code{Packing.criterion}\\
Two prescribed sets & \code{Packing.prescribed}\\
The four precision targets & \code{Packing.four\_targets}\\
\bottomrule
\end{tabular}
\end{center}

\point{The second calculation}
In \code{Signal.Stability.Secondary} see \code{pOdd}, \code{pEven} and \code{qEven} for the matrices used in Appendix~\ref{sec:second}, \code{accumulate} for their sum, \code{direct} and \code{reverse\_order} for the orders of the four labels and \code{paired} for \eqref{eq:costly}.

\point{Where I use the parallel algorithm}
The proposition \code{Cut.Packing.parallel} specifies a polynomial-space decision for the feasible and relaxed-infeasible cases of \eqref{eq:coverlp}--\eqref{eq:packlp}. Theorems using this external result take the proposition as an explicit hypothesis. Section~\ref{sec:lp} instantiates the published algorithm \cite{young,ito}. The proof in Lean checks the constraints and both directions of the reduction. The construction of a verifier from the two languages is independent of this algorithm. See \code{Packing.low\_option}, \code{compile} and \code{sufficient}.
\par\endgroup



\pagepart
\subsection{How many choices remain}\label{sec:ambiguityguide}
\begingroup\raggedright

In \code{Cut.Canonical}, \code{replace\_iff} and \code{solo\_replace\_iff} give Theorem~\ref{thm:oneupgrade}. The hypothesis \code{run.no} concerns only the game on nonmembers. The new lower bound of a half comes from the count on which the construction is based. It is independent of the old lower bound.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Declaration within \code{Cut.Packing}\\
\midrule
Both bounds on the same word & \code{overlap}\\
All ways of assigning membership & \code{choicesEquiv}\\
Exactly $2^k$ languages & \code{number}\\
Strict inequality from the tape count & \code{bound\_overlap}\\
Finitely many choices for each verifier & \code{finite\_criterion}\\
One verifier for every subset of $F_p$ & \code{all\_subsets}\\
Countably many languages in total & \code{countability}\\
Both scores simultaneously & \code{fixed\_iff}\\
Replacement for every compatible pair & \code{removable}\\
A language for which replacement fails & \code{obstruction}\\
\bottomrule
\end{tabular}
\end{center}

\point{Finite codes}
In \code{Cut.FiniteCode}, the result \code{countable\_space} is about the same class \code{space} used throughout. The stack machine type permits an arbitrary alphabet on an auxiliary stack. I give a symbol a finite name by recording the answer to each read instruction in each control state, together with its output bit on the output stack. The lemma \code{answer\_eq} checks a read. The theorem \code{compile} gives a finite tree for each instruction and \code{correct} transports the output on a halting run. See \code{diagonal} for the subset outside $\PS$.

\point{Dependencies}
The equivalence of the first two conditions of Theorem~\ref{thm:finite}, including the infinite family in the converse, uses no assumption about a parallel solver. The positive conclusion about $\PS$ uses the same solver as Theorem~\ref{thm:two}.
\par\endgroup

\pagepart
\subsection{Precision with the question fixed by the input}\label{sec:blankguide}

I use the prefix \code{LateParity.Physical.Cut} on this page. For the three rows of Theorem~\ref{thm:shortfall}, see \code{NoQuestion.precision}. The first two Lean equalities concern the first two rows of the table. The third Lean equality requires a common verifier for those two rows. Each equality allows a different verifier for the row with the fixed question. The quantifier over tolerances precedes the choice of verifier. The verifier is never given the tolerance as an input.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Declaration within \code{NoQuestion}\\
\midrule
Constant question & \code{blank}\\
Two strings and one probability & \code{pair}, \code{witness}, \code{reverse}\\
From the prediction score to a gap & \code{separate}\\
One majority with a proof & \code{Flip.predict}, \code{high}, \code{low}\\
Every target at or below $\tau$ & \code{profile}, \code{Single.profileSolo}\\
At $\tau$ & \code{endpoint}, \code{Single.equality}\\
Fixed threshold above $\tau$ & \code{above}, \code{Single.fixed}\\
\midrule
Repeated independent outcomes & \code{Flip.every\_chance}\\
Bias in \eqref{eq:nohint} & \code{Flip.conjunction\_bias}\\
Signs and size of the gap & \code{Flip.negative}, \code{Flip.elevated}\\
No guessed probabilities & \code{Single.elevated\_pair}, \code{Single.sound}\\
\midrule
Equal tolerances & \code{shift\_iff}, \code{precision}\\
Removing the question at $\tau$ & \code{erase\_iff}\\
Removing it for all $b(w)\le\tau$ & \code{universal}\\
\bottomrule
\end{tabular}
\end{center}

\point{The verifier used in the converse}
In \code{Blank} see \code{exact\_score} for the score when zero is always accepted, \code{cushion} for the uniform bound even on a failed majority test, \code{sufficient} for the private proof construction and \code{profiles} for both versions. The translation from a time bound to one polynomial is \code{Blank.polynomial}.

\point{Dependencies}
The third row of Theorem~\ref{thm:shortfall} is characterized directly. The first two rows without a private proof use the same external statistical characterization as Theorem~\ref{thm:profile}. Neither the proof of \eqref{eq:blank} nor its comparison with \eqref{eq:cover} uses the parallel algorithm. The assertion about dropping the question for every language compares with the unrestricted problem at $\tau$ and uses \code{Packing.parallel}.

\pagepart
\subsection{One private bit and one replacement}\label{sec:bitguide}

\point{The two maxima}
In \code{Cut.Resolution}, \code{sharp} uses a private bit to attain the bound in \eqref{eq:paircoin}. The theorems \code{requires} and \code{sufficient} give the minimum coin count when a private bit is available. The table below concerns the calculation without any private proof.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Within \code{Cut.Envelope.TapeCount}\\
\midrule
Rounded reply counts & \code{counts\_ok}, \code{rounded}, \code{choose}\\
Both scores, all questions & \code{maxima}\\
Two overlapping intervals & \code{floor\_split}, \code{smaller}, \code{larger}\\
Exact expression in \eqref{eq:optimum} & \code{major}, \code{predicted}, \code{exact\_scores}\\
Both bounds in \eqref{eq:missing} & \code{stability}, \code{adjust}, \code{quadratic}\\
Odd and even coin counts & \code{both\_odd}, \code{even\_loss}, \code{earlier}\\
Strictly between the scores & \code{even\_scores}\\
Zero coins and two coins & \code{zero}, \code{two\_coins}\\
Minimum number of coins & \code{required}, \code{attain}\\
\bottomrule
\end{tabular}
\end{center}

\point{One replacement}
For Theorem~\ref{thm:oneupgrade} in \code{Cut.Canonical} use \code{replace\_iff} and \code{solo\_replace\_iff}. The version without a private message uses the statistical characterization in \cite{sv,hl}. For an original verifier already meeting the baseline, see \code{exponential\_all} in \code{Cut.Canonical} and \code{Cut.Unassisted}. In each namespace \code{dominate\_all} allows a general exponent.

In \code{Cut.Canonical}, \code{high\_count} uses the tape bound to make the inequality in \eqref{eq:overshoot} strict. The lemmas \code{patch\_member} and \code{patch\_outside} control both changes to the acceptance count on short words. In the conclusion for a nonmember the construction takes $u=P_*(w)$ from Section~\ref{sec:oneconstruction}. It is a lower bound for both scores of the old verifier. The two new scores lie between $u$ and $\min\{1/3,u+2^{-d(n)}\}$.

\pagepart
\section{Checking the comparisons}\label{sec:formalexact}

I omit the prefix \code{LateParity.Physical.Signal}. The Lean namespace \code{Flow} refers to probability flow on the graph in Section~\ref{sec:rows}. The bit is hidden exactly when inflow equals outflow at every vertex.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Quadratic and linear bounds & \code{Bias.quadratic}, \code{Bias.linear}\\
Pointwise change of measurement & \code{Bias.conditional}, \code{Flow.savings\_rule}\\
Circuits and zero-sum games & \code{MatrixGame.exact\_value}\\
Explicit linear constraints & \code{MatrixGame.constraints}\\
Separating function and support & \code{Flow.alternatives}, \code{Flow.closure}\\
Removing private randomness & \code{Flow.cycle\_test}\\
Configuration rows & \code{Flow.one\_random\_bit}\\
Uniform transition compiler & \code{Flow.Local.uniform}\\
Satisfying submissions & \code{Flow.witness\_gap}\\
Two adjacent matches & \code{Flow.six}, \code{Flow.seven}\\
\midrule
A relabelling for all losses & \code{Flow.universal\_reset}, \code{Flow.universal\_line}\\
Optimal guessing biases & \code{Flow.consecutive}, \code{Flow.path}\\
Transfer of quantum policies & \code{Flow.worst\_reset}, \code{Flow.worst\_line}\\
Suprema of attainable gains & \code{Flow.least\_reset}, \code{Flow.least\_line}\\
The exponential scale & \code{Flow.visible}, \code{Flow.run\_cap}\\
Number of origins & \code{Flow.value\_cost}, \code{Flow.sixty\_four}\\
Output bits needed to match the gain & \code{Flow.width}\\
\bottomrule
\end{tabular}
\end{center}

\point{The lookup bound}
In \code{LateParity.Physical.Duplicate} see \code{constructions}, \code{necessities}, \code{lower}, \code{log\_cost} and \code{example64} for Theorem~\ref{thm:lists}. The lemma \code{transfer} proves \eqref{eq:transfer} using \code{lift\_inj} and \code{miss}.

\point{Comparing scores}
See \code{Cut.Referee.curvature} and \code{Cut.Referee.distinct} for \eqref{eq:curve} and \eqref{eq:different}. In \code{Signal.Stability} use \code{energy}, \code{small\_cross}, \code{relaxed}, \code{support} and \code{transfer}. For the two equal accuracies use \code{Signal.Flow.equal\_accuracy}.

\point{Without the first message}
In \code{Cut.Unassisted} use \code{paid\_close}, \code{paid\_far} and \code{constant} for the construction on a given pair of samplers. See \code{Rival.Segment.reduce} for Section~\ref{sec:compress} and \code{Cut.Unassisted.trichotomy} for the two scores. The latter takes the inclusion \code{laconic} from \cite{hl,sv}.

\point{Quantum questions}
In \code{Duplicate.Coherent}, \code{half} and \code{perfect} treat the sign measurement. See \code{zero} and \code{one\_over} for \eqref{eq:surplus}, \code{disjoint} and \code{equal} for the two guarantees. In \code{Duplicate.Hybrid.Instrument} see \code{threshold} and \code{example64} for the measured model. See \code{Duplicate.Tiny} for \eqref{eq:twoPP}.

\point{Circuits}
The compiler takes a polynomial-time transition with a polynomial width bound and termination at every configuration. The output uses zero or one private bit. The construction \code{MatrixGame.alternation} needs termination only from the initial configuration.

\point{Use of published theorems}
For Theorem~\ref{thm:cost} I use alternating polynomial space \cite{cks}, polynomial-time linear programming \cite{kh} and Savitch's theorem \cite{savitch}. The Lean results in this table concern the reductions and estimates. The standard complexity theorems, the physical interpretation of the gate model and the machine encodings for the additional cases in Section~\ref{sec:range} have their arguments or references in the text.


\point{Author statement}
I used OpenAI Codex to develop proofs, write and check Lean code and prepare this paper.

\clearpage
\begingroup\small
\setlength{\bibsep}{2.5pt plus .3pt}


\endgroup
\end{document}